%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Smooth data, many futures II: uniqueness up to the shock, ordinary gases, and data without symmetry},pdfauthor={Sebastian Drazsky}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\intr}{\operatorname{int}}
\newcommand{\id}{\operatorname{id}}

\newcommand{\ginv}{g^{-1}}
\newcommand{\sg}{\sqrt{|g|}}
\newcommand{\Dc}{\mathcal{D}}
\newcommand{\Oc}{\mathcal{O}}
\newcommand{\Uc}{\mathcal{U}}
\newcommand{\Cc}{\mathcal{C}}

\newcommand{\Pc}{\mathcal{P}}
\newcommand{\sv}{\mathsf{s}}

\newcommand{\Te}{\Theta}
\newcommand{\responsibility}[1]{#1}
\newcommand{\step}[1]{\par\addvspace{4pt plus 1.5pt}\noindent\emph{#1}\ }

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\begin{document}
\setbox0\hbox{\normalfont\tiny$a_{a_a}$\scriptsize$a_{a_a}$\footnotesize$a_{a_a}$\small$a_{a_a}$}

\title[Smooth data, many futures II]{Smooth data, many futures II:\\ uniqueness up to the shock, ordinary gases,\\ and data without symmetry}
\author{Sebastian Drazsky}
\address{Independent researcher}
\urladdr{https://sebastiandrazsky.com}
\date{1 January 2027}

\begin{abstract}
We determine where the future of smooth data for Einstein's equations with a perfect fluid ceases to be unique, and how common this is. Solutions have a $C^{1,1}$ metric and a bounded measurable fluid, and entropy does not decrease. First, every solution with a Lipschitz fluid is contained in every maximal solution with the same data; no symmetry and no common gauge is assumed. Second, uniqueness ends at a shock: the largest part of the shock solution that contains its own past and is common to all maximal solutions is the part which the start of the shock cannot influence, and the maximal solutions form a continuum. This holds for radiation, all ideal gases of index $1<\Gamma<2$ and the monatomic gas of kinetic theory, for open sets of spherically symmetric data. Third, without symmetry such data are dense: any smooth data with positive density can be changed in any given ball, by arbitrarily little in $W^{2,q}\times W^{1,q}$ for every $q<\infty$, so that this happens. For such data there is a continuum of developments with the same Cauchy surface, each of which properly contains the maximal smooth one. The non-uniqueness rests on convex integration from a separate preprint.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\input{sections/intro}
\input{sections/uniqueness}
\input{sections/gas}
\input{sections/density}
\input{sections/ai}

\raggedbottom
\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: sections/intro.tex
\section{Introduction}\label{sec:intro}

In \cite{Paper2}, below called the first paper, we proved that smooth data do not determine the future in general relativity with a perfect fluid, once a shock has formed: for radiation there are $C^\infty$ data with a continuum of futures, all with a $C^{1,1}$ metric, the exact equation of state, all conservation laws and the second law of thermodynamics. Three questions remained. Where does the loss of uniqueness begin? Does it happen for an ordinary gas, with conserved particles, a temperature and an entropy? Does it need symmetric data? We answer them here, in Theorems~\ref{thm:I} to~\ref{thm:IV}.

\subsection{Results}\label{sec:introresults}
The fluid is either barotropic, $p=p(\eps)$, for instance \emph{radiation}, $p=\eps/3$, or it is a \emph{gas}: its particles are conserved, and the entropy $s$ per particle is a further unknown. A \emph{development} of data on a $3$-manifold $S_0$ is in this introduction a future of the data: a solution of
\begin{equation}\label{eq:introEE}
G^{ab}[g]=8\pi\big[(\eps+p)\,u^au^b+p\,g^{ab}\big]
\end{equation}
on a manifold with the boundary $S_0$, on which it induces the data, such that $S_0$ is a Cauchy surface. \emph{We consider only the following class, which contains ordinary shock waves:} the metric is $C^{1,1}$, the equation holds almost everywhere, the fluid is measurable and locally bounded, and entropy does not decrease, also at $S_0$ (Section~\ref{sec:un-class}). Causality refers to the light cones. A development is \emph{contained} in another one if there is an injective isometric $C^2$ map between them that carries fluid to fluid and is the identity on $S_0$. It is \emph{maximal} if it is not a proper part of another one. Two developments are \emph{isometric relative to $S_0$} if there is an isometry between them that is the identity on $S_0$.

A solution is \emph{strong} if the fluid variables are locally Lipschitz; vacuum and regular surfaces of stars are allowed, see Definition~\ref{def:un-strong}. All $C^\infty$ solutions with positive density are strong.

\begin{mainthm}[uniqueness as long as the fluid is Lipschitz]\label{thm:I}
Let $p(\eps)$ be a law of class $C^{1,1}$ for $\eps>0$ with $p\to0$ for $\eps\to0$ and $0<p'\le1$, or let the fluid be a gas that satisfies \eqref{eq:un-G}, for instance an ideal gas of adiabatic index $1<\Gamma\le2$. Let data on $S_0$ be given that are induced by a strong solution near $S_0$.
\begin{enumerate}
\item Every development is contained in a maximal one. Every strong development is contained in \emph{every} maximal one.
\item All maximal developments contain the same largest strong development, up to isometry relative to $S_0$. If one maximal development is strong, it is the only one.
\item If law and data are $C^\infty$ and $\eps>0$ on $S_0$, every maximal development contains the future of $S_0$ in the maximal globally hyperbolic $C^\infty$ development of Choquet-Bruhat and Geroch \cite{ChoquetBruhatGeroch1969}.
\end{enumerate}
\end{mainthm}

So before the fluid becomes singular nothing else is possible, not even among solutions with a fluid that is only measurable. No symmetry is assumed, and the two solutions need not have common coordinates or a common gauge. Without the entropy inequality the theorem is false for every smooth solution for radiation (Proposition~\ref{prop:un-entropy}). At a shock uniqueness is lost, and we can say exactly where.

\begin{mainthm}[unique until the shock, and not longer]\label{thm:II}
Let the fluid be an ideal gas with $1<\Gamma<2$, the monatomic gas of kinetic theory, or a fluid with a $C^\infty$ law $p(\eps)$ for $\eps>0$ with $p\to0$ for $\eps\to0$ and $0<p'<1$, for instance radiation. Let $M$ be a development with a shock as in Theorem~\textup{\ref{thm:III}} or~\textup{\ref{thm:IV}} or, for a law $p(\eps)$, as in \textup{\cite[Theorems~5.3 and~5.6]{Paper2}}; if a background is involved, let it be $C^\infty$ with positive density. Let $X$ be the sphere, or the piece of a sphere, on which the shock starts.
\begin{enumerate}
\item Every maximal development contains $M\setminus J^+(X)$.
\item Let $W\subset M$ be relatively open and contain with each point its causal past in $M$. If $W$ meets $J^+(X)$, there is a maximal development that does not contain $W$.
\item There is a continuum of maximal developments, no two of which are isometric relative to $S_0$.
\end{enumerate}
\end{mainthm}

``Until the shock'' is therefore not a statement about a moment of time. The part of $M$ that is determined by the data consists of the points whose causal past does not meet $X$. Some of them are late, and $X$ itself is not among them.

\begin{mainthm}[ordinary gases]\label{thm:III}
Let the fluid be an ideal gas $p=(\Gamma-1)(\eps-n)$ with any $1<\Gamma<2$, or the monatomic gas of kinetic theory.
\begin{enumerate}
\item Let $0<r_1<r_2$. Among the spherically symmetric $C^\infty$ data on the shell $r_1\le r\le r_2$ in which the area radius $r$ increases outwards and $2m<r$ there is a set that is open in $C^3$, that has elements in every $C^0$ neighbourhood of all data on polar slices, and that has the following property. For each element the data on a smaller open shell $S'$ have a development $M$ with exactly one shock $\Sigma$. It starts with strength $0$ on a sphere $X$, and $M$ is $C^\infty$ outside $J^+(X)$. If $t$ is a polar time and $t=t_*$ on $X$, its strength grows like $\sqrt{t-t_*}$, and the jump of the entropy per particle like $(t-t_*)^{3/2}$.
\item For every sphere $\mathcal A\subset\Sigma\setminus X$ there is a continuum of developments of the same data that are equal to $M$ outside $J^+(\mathcal A)$, metric included, and no two of which are isometric relative to $S'$.
\item The same is true with a complete initial surface in place of $S'$, for a set of data that are equal to those of a given background outside a shell. It is open in $C^3$ among such spherically symmetric data and has elements in every $C^0$ neighbourhood of the background data. The background can be a static star with vacuum outside, or a static $C^\infty$ solution on $\RR^3$ that is asymptotically flat and has positive density. Outside the shell $M$ is then as smooth as the background.
\end{enumerate}
\end{mainthm}

\begin{mainthm}[data with many futures are dense]\label{thm:IV}
Let the fluid be radiation or a gas as in Theorem~\textup{\ref{thm:III}}. Let any $C^\infty$ data with positive density on a connected $3$-manifold $S_0$ be given, a point $x_0\in S_0$, a neighbourhood $U$ of $x_0$, $\nu>0$ and $1\le\mathsf q<\infty$. There are $C^\infty$ data on $S_0$ that satisfy the constraint equations, are equal to the given data outside a compact subset of $U$, and differ from them by less than $\nu$ in $W^{2,\mathsf q}$ for $\bar g$ and in $W^{1,\mathsf q}$ for $k$, the density, the velocity and, for a gas, $s$, with the following properties.
\begin{enumerate}
\item They have a development $M$ with a surface $X$, a piece of a sphere, on which a shock $\Sigma$ starts with strength $0$, and $M$ is $C^\infty$ outside $J^+(X)$.
\item Let $z\in\Sigma\setminus X$ be close to $X$, and let $\mathcal A$ be the piece in $M$ of the sphere through $z$. There is a continuum of developments of the new data that contain $M\setminus J^+(\mathcal A)$ with the same metric and the same fluid, and no two of which are isometric relative to $S_0$.
\item There is a continuum of developments of the new data, no two of them isometric relative to $S_0$, each of which contains the future of $S_0$ in the maximal globally hyperbolic $C^\infty$ development of these data as a proper open subset.
\end{enumerate}
The same holds for every $C^\infty$ law $p(\eps)$ with $0<p'<1$, if $(\eps+p)\,p''+2p'(1-p')>0$ at $x_0$.
\end{mainthm}

Neither symmetry nor any condition at infinity is assumed. In $C^2\times C^1$ the change can be made smaller than $C_0\,\mathsf d(x_0)+\nu$, where $\mathsf d(x_0)$ measures how far the Weyl tensor at $x_0$ is from that of a spherically symmetric solution, and up to the constant $C_0$ this is optimal for the method (Theorem~\ref{thm:dense}(ii), Proposition~\ref{prop:sharp}). For radiation, and for ideal gases with $\frac43<\Gamma<\frac53$ and $c_s^2<\frac53-\Gamma$ at the start of the shock, the futures in Theorems~\ref{thm:III} and~\ref{thm:IV} can also be chosen equal to $M$, metric included, outside an arbitrarily small set. For $\Gamma\le\frac43$ and for $\Gamma\ge\frac53$ convex integration cannot start from the metric of $M$; Proposition~\ref{prop:gnoway} and Remark~\ref{rem:gregions} say for which regions this is proved. For these gases the metric behind the shock is changed first.

\subsection{How the proofs work}
\emph{Uniqueness.} Two solutions that agree in the past are compared on a small ball near the first point where they might differ. We choose on the weak solution surfaces of prescribed mean curvature with spatially harmonic coordinates, relative to the strong one. This elliptic gauge loses no derivative, so it exists for $C^{1,1}$ metrics. In it an energy for the metrics and the relative entropy of the fluids control each other, and the difference vanishes. A gluing argument leads from local to maximal developments.

\emph{Gases.} The construction of the shock from a generic cusp in the first paper is extended to a flow with variable entropy. The new difficulty is the streamline that starts at the cusp: there the entropy is exactly of class $C^{1,1/2}$. For the other futures we replace the flow in a wedge behind a sphere of the shock by one with constant lower density and pressure. In the wedge only a part of the energy tensor is kept on average, which leaves enough freedom for every gas considered here, and the theorem of \cite{Paper1} turns the average into an exact solution.

\emph{Data without symmetry.} Close to a point smooth data differ little from data of a suitable spherically symmetric solution. We replace them there by the data of this solution with a short compression pulse, and we cut off the difference by means of potentials, so that the constraint equations remain true. The shock forms in the domain of dependence of the small ball, and what lies outside has no influence on it.

\subsection{Relation to other work}
\emph{Our two earlier texts.} We use the definitions and elementary facts of \cite[Section~2]{Paper2}, the construction of the shock and of open sets of data in \cite[Sections~4 and~5]{Paper2}, and for changes with an unchanged metric \cite[Theorem~3.7]{Paper2}. Theorem~\ref{thm:I}, Theorem~\ref{thm:II}(i), Theorem~\ref{thm:III}(i) and the first statement of Theorem~\ref{thm:IV} do not depend on \cite{Paper1}. All statements on a continuum of developments, Theorem~\ref{thm:II}(ii) and Proposition~\ref{prop:un-entropy} depend on Theorem~B and Lemma~5.4 of the preprint \cite{Paper1}.

\emph{Weak--strong uniqueness} by relative entropy is due to Dafermos \cite{Dafermos1979} and DiPerna \cite{DiPerna1979}; for the Euler equations on a given curved spacetime see LeFloch \cite{LeFloch2013}. We have not found a theorem of this kind in which the metric is unknown and only $C^{1,1}$. \emph{The development of shocks} was solved in spherical symmetry by Christodoulou and Lisibach for relativistic barotropic fluids in Minkowski space \cite{ChristodoulouLisibach2016} and by Yin for the non-relativistic gas \cite{Yin2004}; the singularity of the entropy at the streamline was found by Buckmaster, Drivas, Shkoller and Vicol \cite{BuckmasterDrivasShkollerVicol2022} in the plane. \emph{Dense sets of data with many solutions} are known for the Euler equations without gravity \cite{ChenVasseurYu2021,ChiodaroliFeireisl2024,BoutrosMarkfelder2026}. There the data that are constructed are not smooth. $C^\infty$ data with several admissible solutions were found in \cite{ChiodaroliKremlMachaSchwarzacher2021}. For dust in general relativity Nolan \cite{Nolan2003} found non-unique extensions beyond a shell crossing. More on earlier work is in Section~\ref{sec:un-remarks} and Remarks~\ref{rem:glit} and~\ref{rem:dlit}, and in \cite[Section~1.5]{Paper2}.

\subsection{What is not claimed}\label{sec:intronot}
Theorem~\ref{thm:IV} gives a dense set of data and no open one, and in the small ball the new data contain a tiny piece that is exactly spherically symmetric. Among all $C^\infty$ data with positive density, those with such a piece in a given compact set are nowhere dense in $C^2\times C^1$ (Proposition~\ref{prop:meagre}). Where $\mathsf d(x_0)\ne0$, closeness in $C^2\times C^1$ is not proved here; see the text after Proposition~\ref{prop:twokilling}. The set in Theorem~\ref{thm:III} is open only among spherically symmetric data. All statements on shocks hold for a time without a lower bound. We do not say that two given maximal developments have nothing more in common than $M\setminus J^+(X)$, or that no physical principle selects one of them; viscosity may do this. We do not refute strong cosmic censorship, which is about extensions beyond a Cauchy horizon. Gases that coexist with vacuum are not treated in Theorems~\ref{thm:I} and~\ref{thm:II}. More limits are listed in Section~\ref{sec:un-remarks} and Remarks~\ref{rem:gopen} and~\ref{rem:dnot}.

\subsection{Organisation, and the use of AI}
Section~\ref{sec:unique} proves Theorem~\ref{thm:I}, and the statement of Theorem~\ref{thm:II} for the data of \cite[Theorem~A]{Paper2}. Section~\ref{sec:gas} proves Theorem~\ref{thm:III} and, in Section~\ref{sec:gsharp}, Theorem~\ref{thm:II} for spherically symmetric data. Section~\ref{sec:density} proves Theorem~\ref{thm:IV} and the rest of Theorem~\ref{thm:II}. Sections~\ref{sec:unique} and~\ref{sec:gas} can be read independently of each other up to Section~\ref{sec:gsharp}.

The results and proofs were developed with an AI system (Claude, by Anthropic) that was directed by the author. No human expert has checked the proofs at the date of this text. The same is true for the texts \cite{Paper1,Paper2}, on which we rely as described above; they have not been refereed. Section~\ref{sec:ai} says what was done to find errors, and what has not been verified.

%% file: sections/uniqueness.tex
\section{The future is unique up to the shock}\label{sec:unique}

By \cite[Theorem~A]{Paper2} smooth data for a radiation fluid can have a continuum of futures after a shock has formed. We now show where this begins. We stay in the class of solutions in which the many futures live: the metric is of class $C^{1,1}$, the fluid is only bounded and measurable, and entropy does not decrease. In this class a solution with a Lipschitz fluid is contained in \emph{every} maximal solution with the same data (Theorem~\ref{thm:un-max}). For the data of \cite[Theorem~A]{Paper2} the largest part that contains its own past and is common to all maximal futures is exactly the part that the sphere on which the shock begins cannot influence (Theorem~\ref{thm:un-sharp} and Corollary~\ref{cor:un-A}). Neither symmetry nor common coordinates are assumed. The uniqueness results hold for general fluids and gases, and vacuum regions and regular surfaces of stars are allowed. Theorem~\ref{thm:gsharp} and Corollary~\ref{cor:dunique} give the same exact answer for the gases of Section~\ref{sec:gas} and for the data without symmetry of Section~\ref{sec:density}.

The first statement is a theorem on weak--strong uniqueness for the coupled system: the metric is unknown, too. We compare the fluids by the relative entropy of Dafermos \cite{Dafermos1979} and DiPerna \cite{DiPerna1979}, and the metrics by an energy. The difficulty is the gauge. In wave coordinates the energy estimates control the second derivatives of the change of coordinates in $L^2$ and not in $L^\infty$ if the curvature is only bounded, so one cannot expect to stay in the class $C^{1,1}$. We use an \emph{elliptic} gauge relative to the strong solution instead: surfaces of prescribed mean curvature with spatially harmonic coordinates, on a small ball on whose boundary the two solutions agree already. This gauge loses no derivative. It is a local form of the gauge of Andersson and Moncrief \cite{AnderssonMoncrief2003}.

\subsection{Solutions and data}\label{sec:un-class}
We use the conventions of \cite[Section~2]{Paper2}; in particular $J^\pm$ and Cauchy surfaces are defined by causal curves and depend only on the light cones. $I^\pm$ are the corresponding sets for timelike curves. Manifolds have dimension $4$, are Hausdorff, have a countable basis and are of class $C^{2,1}$; metrics are time-oriented and of class $C^{1,1}$. A structure of class $C^{2,1}$ contains one of class $C^\infty$, so this is the setting of \cite{Paper2}. Charts of class $C^{2,1}$ are convenient, because isometries of $C^{1,1}$ metrics have this regularity. We do not assume that manifolds are connected.

\emph{Barotropic laws.} Let $0\le\eps_s<\eps_*\le\infty$. The pressure is a continuous function $p(\eps)$ on $[\eps_s,\eps_*)$, of class $C^{1,1}_{loc}$ on $(\eps_s,\eps_*)$, with
\begingroup\renewcommand{\theHequation}{tag.L}
\begin{equation}\label{eq:un-L}
p(\eps_s)=0,\qquad0<c_s^2=p'(\eps)\le1\quad\text{for }\eps>\eps_s .\tag{L}
\end{equation}\endgroup
Where there is fluid, $\eps\in[\eps_s,\eps_*)$ and $\eps>0$; in vacuum we put $\eps=p=n=0$. For radiation and for ordinary gases $\eps_s=0$; the case $\eps_s>0$ describes liquids. The function $n(\eps)$ of \cite[(2.1)]{Paper2} is continuous up to $\eps_s$, and $n\to0$ for $\eps\to0$ if $\eps_s=0$. Let $w=\eps+p$, $h=w/n$ and $h_s=\lim_{\eps\to\eps_s}h\ge0$. Then
\begin{equation}\label{eq:un-thermo}
d\eps=h\,dn,\qquad dp=n\,dh,\qquad\frac{dh}h=c_s^2\,\frac{dn}n,\qquad p\le\eps,\qquad\frac nh\ \text{is nondecreasing in }n ,
\end{equation}
the last two because $c_s^2\le1$.

\emph{Gases.} The states are $(n,s)\in(0,\infty)\times I$ with an open interval $I$. The density $\eps(n,s)>0$ is of class $C^{2,1}_{loc}$. With $h=\partial_n\eps=w/n$ and the temperature $\Te=\frac1n\partial_s\eps$ we assume
\begingroup\renewcommand{\theHequation}{tag.G}
\begin{equation}\label{eq:un-G}
\Te>0,\qquad0<c_s^2=\frac{\partial_np}h\le1,\qquad\frac{\partial\Te}{\partial s}\Big|_p>0,\tag{G}
\end{equation}\endgroup
and that for every $s$ the map $n\mapsto p$ is a bijection of $(0,\infty)$. The third condition in \eqref{eq:un-G} says that the heat capacity at constant pressure is positive. We have $dh=\frac1n\,dp+\Te\,ds$. The ideal gas $p=(\Gamma-1)(\eps-n)$, $1<\Gamma\le2$, satisfies \eqref{eq:un-G}: here $p=e^{(\Gamma-1)s}n^\Gamma$, $\Te=p/n$ and $c_s^2=\Gamma p/w$, and $h-1$ is a constant multiple of $p^{(\Gamma-1)/\Gamma}e^{(\Gamma-1)s/\Gamma}$, which is strictly convex in $s$ at fixed $p$.

\begin{definition}[weak solutions]\label{def:un-weak}
A \emph{weak solution} for a law \eqref{eq:un-L} is a manifold with a metric $g$ as above, a measurable function $\eps$ whose values lie locally in a compact subset of $\{0\}\cup[\eps_s,\eps_*)$, and, where $\eps>0$, a measurable field $u$ of future directed unit timelike vectors, such that $G^{ab}[g]=8\pi T^{ab}$ almost everywhere, $T=w\,uu+p\,\ginv$, and $\nabla_a(nu^a)\ge0$. For a gas $(n,s)$ is measurable with values locally in a compact subset of the set of states, and $\nabla_a(nu^a)=0$, $\nabla_a(s\,nu^a)\ge0$.
\end{definition}

\begin{lemma}\label{lem:un-bounds}
Let $v$ be a unit timelike vector at a point, $\lambda=-g(u,v)$ and $T(v,v)\le C_0$. Then $\eps\le C_0$, $w\lambda^2\le2C_0$ and $n\lambda\le C$, where $C$ depends only on $C_0$ and the law, for a gas also on the compact set of its states. For a weak solution $T$ and $nu$ are locally bounded, and $\nabla_aT^{ab}=0$.
\end{lemma}

\begin{proof}
$T(v,v)=w\lambda^2-p=\eps+w(\lambda^2-1)$. So $p\le\eps\le C_0$ and $w\lambda^2\le2C_0$. Here $p\le\eps$ holds also for a gas, because \eqref{eq:un-thermo} holds on every isentrope and $p\to0$ for $n\to0$. Moreover $(n\lambda)^2=\frac nh\,w\lambda^2$, and $n/h$ is bounded for $\eps\le C_0$ by \eqref{eq:un-thermo}, for a gas on the compact set of the states. $T$ is locally bounded, because the curvature is. The last statement is \cite[Lemma~2.2]{Paper2}.
\end{proof}

\begin{definition}[strong solutions]\label{def:un-strong}
A weak solution for a gas is \emph{strong} if $(n,s,u)$ is locally Lipschitz. A weak solution for a law \eqref{eq:un-L} is \emph{strong} if every point has a neighbourhood of one of three kinds:
\begin{itemize}
\item[\textup{(F)}] there is fluid with $\eps>\eps_s$, and $(\eps,u)$ is Lipschitz;
\item[\textup{(V)}] there is vacuum;
\item[\textup{(B)}] \emph{a regular surface of a star.} The law has $\eps_s=0$, $h_s>0$, and for small $n$ one has $\frac{dh}{dn}=n^{\varsigma-1}b(n)$ with $0<\varsigma\le1$ and bounded functions $b,\frac1b,n\frac{db}{dn}$. There are a Lipschitz function $\bar h>0$ and a Lipschitz field $\bar u$ of future directed unit timelike vectors, such that $\eps=\eps(\bar h)$ and $u=\bar u$ where $\bar h>h_s$, there is vacuum where $\bar h\le h_s$, and
\begin{equation}\label{eq:un-R}
R^1_b=\bar h\,\bar u^a\nabla_a\bar u_b+\partial_b\bar h+\bar u_b\,\bar u^a\partial_a\bar h,\qquad R^2=\bar u^a\partial_a\bar h+\bar h\,c_s^2\,\nabla_a\bar u^a
\end{equation}
satisfy $|R^1|+|R^2|\le C(h_s-\bar h)_+$ almost everywhere. Here $c_s:=0$ where $\bar h\le h_s$.
\end{itemize}
\end{definition}

In case (F) let $\bar h=h(\eps)$ and $\bar u=u$. Then $R^1=0$ and $R^2=0$ almost everywhere, since the part of $\nabla_aT^{ab}$ orthogonal to $u$ is $nR^1$ and $-u_b\nabla_aT^{ab}=nR^2/c_s^2$. In case (B) $\frac{dn}{dh}=n^{1-\varsigma}/b$ is bounded, so $n,\eps,p$ are Lipschitz functions of $\bar h$. In all cases $T$ is locally Lipschitz. A $C^\infty$ solution with $\eps>\eps_s$ is strong. The surface in (B) is the boundary to vacuum that is usual for polytropes of index $1+\varsigma\le2$:

\begin{lemma}\label{lem:un-star}
Let the law be as in \textup{(B)}. A static, spherically symmetric star with this law and with vacuum outside is a strong solution. An example is $\eps=n+\frac K\varsigma n^{1+\varsigma}$, $K>0$, $0<\varsigma\le1$.
\end{lemma}

\begin{proof}
Let $\ell$ be the length of the static Killing field $\xi$ and $\bar u=\xi/\ell$. Then $\bar u^a\nabla_a\bar u_b=\partial_b\ln\ell$ and $\nabla_a\bar u^a=\bar u^a\partial_a\ell=0$. In the star $\partial p=-w\,\partial\ln\ell$, so $h\ell$ is a constant $\mathsf c$. Put $\bar h=\mathsf c/\ell$ everywhere. At the surface $\bar h=h_s$. Outside, $\ell^2$ is a constant multiple of $1-2m/r$ and increases with $r$, so $\bar h<h_s$. In \eqref{eq:un-R} $R^1=R^2=0$ everywhere. Points inside and outside are of kind (F) and (V). In the example $h=1+\frac{1+\varsigma}\varsigma Kn^\varsigma$, $b=(1+\varsigma)K$, and $c_s^2=(1+\varsigma)Kn^\varsigma/h\le\varsigma$.
\end{proof}

\emph{Uniqueness of isometries.} Let $\phi$ be an isometric map of class $C^2$ from an open set with the metric $g$ into a manifold with the metric $g'$. As in \cite[Lemma~2.17]{Paper2} it satisfies
\begin{equation}\label{eq:un-isom}
\partial_a\partial_b\phi^d=\Gamma^c_{ab}\,\partial_c\phi^d-\Gamma'^d_{ef}(\phi)\,\partial_a\phi^e\,\partial_b\phi^f .
\end{equation}
Along curves this is an ordinary differential equation for $(\phi,d\phi)$ with a Lipschitz right side. Hence:
\begin{itemize}
\item[(U)] \emph{Two isometric $C^2$ maps from a connected open set into the same manifold that agree at one point together with their differentials are equal.}
\end{itemize}
Moreover, an isometric map of class $C^{1,1}$ satisfies \eqref{eq:un-isom} almost everywhere, so it is of class $C^{2,1}$.

\emph{Data.} Let data be given on a $3$-manifold $S_0$: the metric $\bar g$, the second fundamental form $k$, the fluid variables. We assume that they are induced by a weak solution $P$ in which $S_0$ is a spacelike Cauchy surface of class $C^{2,1}$, at almost every point of which the fluid variables are continuous, as in \cite[Definition~2.7]{Paper2}. The data are \emph{strong} if $P$ can be chosen strong. If the law is $C^\infty$, then \emph{$C^\infty$ data with $\eps>\eps_s$, and $C^\infty$ data for a gas, are strong}: the classical theorem on local existence \cite{FouresBruhat1958,ChoquetBruhatGeroch1969} gives a $C^\infty$ solution $P$ on both sides of $S_0$. We fix $P$, and let $P^-=J^-(S_0)$, formed in $P$.

\begin{definition}[developments]\label{def:un-dev}
A \emph{weak development} of the data is a weak solution $N$ in which $S_0$ is a Cauchy surface and $J^-(S_0)=P^-$, fluid included. It is a \emph{strong development} if it is a strong solution. An \emph{embedding} of a weak development in another one is an injective isometric $C^2$ map that carries fluid to fluid and is the identity on $P^-$. Then the first development is \emph{contained} in the second one. A weak development is \emph{maximal} if all its embeddings in weak developments are surjective.
\end{definition}

So only the future of $S_0$ is free, and the past $P^-$ is fixed for convenience. The next lemma says that $J^+(S_0)$ is just a future development in the wide sense of \cite[Definition~2.15]{Paper2}: a solution with the boundary $S_0$ that satisfies the entropy inequality up to and including $S_0$,
\begin{equation}\label{eq:un-entS0}
-\int_{N^+}nu^a\,\partial_a\varphi\,dV\ge\int_{S_0}\varphi\,n_0\,\big(-g(u_0,\mathsf n)\big)\,dS
\end{equation}
for all Lipschitz functions $\varphi\ge0$ with compact support in $N^+$. Here $\mathsf n$ is the future unit normal of $S_0$, and $n_0,u_0$ belong to the data. For a gas we require equality here, and the same inequality with $sn,s_0n_0$ in place of $n,n_0$.

\begin{lemma}[the past side]\label{lem:un-past}
\begin{enumerate}
\item If $N^+$ is a future development in the wide sense, then $P^-\cup N^+$, joined along $S_0$, is a weak development. Conversely, in a weak development $J^+(S_0)$ is a future development in the wide sense.
\item The embeddings of $P^-\cup N_1^+$ in $P^-\cup N_2^+$ are the injective isometric $C^2$ maps $N_1^+\to N_2^+$ that are the identity on $S_0$ and carry fluid to fluid, continued by the identity on $P^-$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The metric.} By Whitney's extension theorem \cite[Chapter~VI, Theorem~4]{Stein1970} there are charts $\Psi(x^0,x)$ of class $C^{2,1}$ of $N^+$ near a point of $S_0$ with
\[
\Psi(0,x)=x,\qquad\partial_0\Psi=\mathsf n,\qquad\partial_0^2\Psi^a=-\Gamma^a_{bc}\mathsf n^b\mathsf n^c\qquad\text{on }x^0=0,
\]
because these functions of $x$ are of class $C^{2,1}$, $C^{1,1}$ and $C^{0,1}$. In such a chart $\nabla_{\partial_0}\partial_0=0$ on $S_0$, hence $g_{00}=-1$, $g_{0i}=0$, $g_{ij}=\bar g_{ij}$, $\partial_0g_{00}=0$, $\partial_0g_{0i}=g(\partial_0,\nabla_{\partial_i}\partial_0)=\frac12\partial_ig_{00}=0$ and $\partial_0g_{ij}=-2k_{ij}$ on $S_0$. We take charts of the same kind for $P^-$. Then the metric and its first derivatives agree on $S_0$ from both sides, and the metric of $P^-\cup N^+$ is $C^{1,1}$. For the change between two such charts \eqref{eq:un-isom} gives the same second derivatives on $S_0$ from both sides, so it is of class $C^{2,1}$. Einstein's equations hold almost everywhere.

\emph{The entropy.} We test $\nabla_a(nu^a)\ge0$ on $P$ with $\varphi\min(\mathsf t/\rho,1)$, where $\mathsf t\ge0$ is a Lipschitz function on $P^-$ that is equal to $-x^0$ near $S_0$, and with $0$ in the future of $S_0$. For $\rho\to0$ this gives $-\int_{P^-}nu^a\partial_a\varphi\,dV\ge-\int_{S_0}\varphi\,n_0(-g(u_0,\mathsf n))\,dS$, since $nu$ is bounded near the support of $\varphi$ and continuous at almost all points of $S_0$. The sum with \eqref{eq:un-entS0} is $\nabla_a(nu^a)\ge0$ on $P^-\cup N^+$. In the converse direction we test on $N$ with $\varphi$, continued to the past of $S_0$ and multiplied there by $(1-\mathsf t/\rho)_+$, and obtain \eqref{eq:un-entS0} in the same way. For gases one argues in the same way with $n$, where both signs are allowed, and with $sn$.

\emph{The Cauchy surface.} Let $c$ be an inextendible causal curve of $P^-\cup N^+$. If it has a point in $N^+$, it reaches $S_0$ to the past, because $S_0$ is a Cauchy surface of $N^+$ in the sense of \cite[Remark~2.13]{Paper2}. Otherwise it lies in $P^-\setminus S_0$. An endpoint of $c$ in $P$ would lie in the closed set $P^-$; so $c$ is inextendible in $P$ and meets $S_0$, a contradiction. Near $S_0$ the function $x^0$ increases along $c$. Between two consecutive meetings with $S_0$ the curve would stay in the interior of $N^+$, and shortly before the second one it would be in $x^0<0$. So it meets $S_0$ only once. This proves (i).

(ii) Let $\chi:N_1^+\to N_2^+$ be such a map. On $S_0$ $d\chi$ is the identity on $TS_0$ and maps $\mathsf n$ to $\mathsf n$. In the charts above $d\chi=1$ on $S_0$, the coefficients in \eqref{eq:un-isom} are the same for both metrics there, and so the second derivatives of $\chi$ vanish on $S_0$. So $\chi$, continued by the identity, is $C^2$. The converse is clear.
\end{proof}

So ``contained'' and ``maximal'' mean the same for weak developments and for future developments in the wide sense, with maps that are the identity on $S_0$, and the results do not depend on the choice of $P$. If the law is barotropic and in $N^+$, as in $P$, the fluid is locally Lipschitz up to $S_0$ with $\eps>\eps_s$, then $P^-\cup N^+$ is a strong development. For this we have to know that both fluids have the same values on $S_0$. Both tensors $T$ are continuous up to $S_0$, so by the constraint equations $\bar g$ and $k$ determine $\mathsf E=T(\mathsf n,\mathsf n)$ and $\mathsf J=-T(\mathsf n,\cdot)|_{TS_0}$ there. As $(\mathsf E+p)(\mathsf E-\eps)=|\mathsf J|^2$, and as the left side is strictly decreasing in $\eps$ because of $p'\le1$, they determine $\eps$, and then $u$.

\subsection{Results}\label{sec:un-results}

\begin{theorem}[uniqueness as long as the fluid is regular]\label{thm:un-max}
Let strong data be given, for a law \eqref{eq:un-L} or for a gas \eqref{eq:un-G}.
\begin{enumerate}
\item Every weak development is contained in a maximal one. Every strong development is contained in every maximal weak development, and the embedding is unique.
\item For a weak development $N$ let $\operatorname{Sing}(N)$ be the closed set of all points that have no neighbourhood in which $N$ is strong. If $N$ is maximal, then
\[
\mathfrak D(N):=N\setminus J^+(\operatorname{Sing}(N))
\]
is a strong development, and it contains every strong development. If $N'$ is another maximal weak development, there is exactly one isometry of $\mathfrak D(N)$ onto $\mathfrak D(N')$ that is the identity on $P^-$.
\item If $\operatorname{Sing}(N)=\emptyset$ for one maximal weak development $N$, then every maximal weak development is isometric to $N$ relative to $P^-$.
\item Let the law and the solution $P$ be $C^\infty$, and $\eps>\eps_s$ in $P$ if the law is barotropic. Then \textup{(ii)} holds also if ``strong'' is replaced by ``$C^\infty$ and, for a barotropic law, $\eps>\eps_s$''. In this case $\mathfrak D(N)\cap J^+(S_0)$ is the future of $S_0$ in the maximal globally hyperbolic development of Choquet-Bruhat and Geroch \cite{ChoquetBruhatGeroch1969}.
\end{enumerate}
\end{theorem}

So all maximal weak developments contain the same largest strong development. A loss of uniqueness needs a singularity of the fluid: as long as the fluid stays Lipschitz, there is nothing else in the whole weak class. The next theorem says that at a shock uniqueness is really lost.

\begin{theorem}[unique until the shock, and not longer]\label{thm:un-sharp}
Let $M$ be a weak development of strong data, for a law \eqref{eq:un-L} or for a gas \eqref{eq:un-G}. Let $X\subset M\setminus P^-$ be a non-empty closed subset of $M$ with the following two properties.
\begin{itemize}
\item[\textup{(a)}] $M$ is strong near every point outside $J^+(X)$.
\item[\textup{(b)}] In no neighbourhood of a point of $X$ is $T$, for a gas $(n,s,u)$, Lipschitz.
\end{itemize}
\begin{enumerate}
\item Every maximal weak development of the data contains $M\setminus J^+(X)$. If $N$ is a maximal weak development that contains $M$, then $\mathfrak D(N)\cap M=M\setminus J^+(X)$.
\end{enumerate}
Now let the fluid be radiation, $p=\eps/3$, or a gas with a $C^\infty$ law, and suppose instead of \textup{(b)}:
\begin{itemize}
\item[\textup{(c)}] Every neighbourhood of every point of $X$ contains a shock point \cite[Definition~2.4]{Paper2}, for a gas one with the property \textup{(W)} of \cite[Definition~3.5]{Paper2}.
\end{itemize}
\begin{enumerate}[resume]
\item Let $N$ be a maximal weak development that contains $M$, and let $W\subset N$ be open with $J^-(W)\subset W$ and $P^-\setminus S_0\subset W$. If $W$ meets $J^+(X)$, then there is a maximal weak development of the data that does not contain $W$: there is no injective isometric $C^2$ map from $W$ into it that carries fluid to fluid and is the identity on $W\cap P^-$.
\item For every $A\subset\NN$ there is a maximal weak development $N_A$ of the data, such that for $A\ne A'$ no isometry of $N_A$ onto $N_{A'}$ is the identity on $P^-$.
\end{enumerate}
\end{theorem}

By (i) and (ii) $M\setminus J^+(X)$ is the largest open past set of $M$ that is contained in \emph{all} maximal weak developments. Two of them can have more in common, for example if they differ only in one burst behind the shock.

\begin{corollary}[the data of the first paper]\label{cor:un-A}
Let $p=\eps/3$, and let $M$ be the development of data as in \cite[Theorem~A(i) or (iii)]{Paper2}, and $X$ the sphere on which its shock begins. Every maximal future development in the wide sense contains $M\setminus J^+(X)$. Let $N^+$ be a maximal one that contains $M$, and $D'\subset N^+$ a relatively open set that contains with each point its causal past and that meets $J^+(X)$. Then $D'$ is not contained in every maximal one. There is a continuum of maximal ones, and no two of them are isometric relative to the initial surface.

For every $C^\infty$ law \eqref{eq:un-L} with $c_s<1$ and every $C^\infty$ background with $\eps>\eps_s$ the first of these statements holds for the solutions of \cite[Theorem~C]{Paper2}. It also holds for the solutions of \cite[Theorem~5.6]{Paper2} on the background of a static star in vacuum whose law is as in \textup{(B)}.
\end{corollary}

Thus the future of these smooth data is unique until the shock and a continuum after it, in one and the same class of solutions. ``Until the shock'' means: outside the causal future of the sphere on which it begins. This is not a statement about a time. The region that is determined contains points at late times whose past light cone does not meet this sphere, and it does not contain the sphere itself.

There is no contradiction to the theorem of Choquet-Bruhat and Geroch. It is a statement on smooth developments, and by Theorem~\ref{thm:un-max}(iv) the largest smooth development keeps its meaning in the weak class: it is a part of every maximal weak development.

Theorem~\ref{thm:un-sharp} assumes no symmetry, and it applies to every development with the properties (a) and (c), of a radiation fluid or of a gas. Its parts (ii) and (iii) use changes of $M$ that leave the metric as it is outside small sets, and this restricts the fluid. For the shocks of Sections~\ref{sec:gas} and~\ref{sec:density} the same statements hold without this restriction, for all $C^\infty$ laws \eqref{eq:un-L} with $c_s<1$ and for the gases of Theorem~\ref{thm:gasmain}, see Theorem~\ref{thm:gsharp} and Corollary~\ref{cor:dunique}. The entropy inequality cannot be omitted (Proposition~\ref{prop:un-entropy}). If the data are singular somewhere on $S_0$, for example at the surface of a star that is not regular in the sense of (B), a local version holds (Theorem~\ref{thm:un-weakdata}).

The proofs of Theorem~\ref{thm:un-max} and of Theorem~\ref{thm:un-sharp}(i) use nothing from \cite{Paper2} except elementary facts. Theorem~\ref{thm:un-sharp}(ii), (iii) uses \cite[Theorem~3.7]{Paper2}, which rests on \cite{Paper1}.

\subsection{The local theorem}\label{sec:un-local}

\begin{theorem}[local uniqueness]\label{thm:un-local}
Let $M$ be a strong and $N$ a weak solution for the same law, \eqref{eq:un-L} or \eqref{eq:un-G}. Let $z\in M$, and let $f$ be a function near $z$ that is smooth in some chart, with $f(z)=0$ and with $df$ timelike, increasing to the future. Let $\psi:\{f\le0\}\to N$, defined near $z$, be continuous, and on $\{f<0\}$ an injective isometric $C^2$ map that carries fluid to fluid, with $d\psi$ and $(d\psi)^{-1}$ bounded. Then there are a neighbourhood $\mathcal B$ of $z$ and an injective isometric $C^{2,1}$ map $\Psi:\mathcal B\to N$ that carries fluid to fluid and is equal to $\psi$ on $\mathcal B\cap\{f\le0\}$.
\end{theorem}

The proof takes Sections~\ref{sec:un-gauge} to~\ref{sec:un-surface}. We treat points of kind (F) first, and gases, vacuum and surfaces in Section~\ref{sec:un-surface}.

\step{Preparation.} By \eqref{eq:un-isom} the second derivatives of $\psi$ are bounded and Lipschitz on $\{f<0\}$. So $\psi$ is $C^{2,1}$ up to $\{f=0\}$ and extends to a $C^{2,1}$ map near $z$, whose differential at $z$ is invertible. We replace $N$ near $\psi(z)$ by its pull-back under this map. This is a weak solution $(g',\eps',u')$ near $z$ with
\[
(g',\eps',u')=(g,\eps,u)\qquad\text{on }\{f\le0\}.
\]
Take coordinates with $x^0=\mathrm{const}\cdot f$ and $g_{ab}(z)=\eta_{ab}$, the Minkowski metric, and enlarge them by a factor $1/\ell$. With the unit of length $\ell$ the law becomes $\ell^2p(\eps/\ell^2)$, which has the same properties. For small $\ell$ we have in a fixed coordinate ball
\begin{equation}\label{eq:un-small}
|g-\eta|+|\partial g|+|\partial^2g|+|g'-\eta|+|\partial g'|+|\partial^2g'|\le\delta
\end{equation}
almost everywhere, and the ball lies in a neighbourhood of $z$ of one kind. The small number $\delta$ is fixed in Sections~\ref{sec:un-gauge} and~\ref{sec:un-metric}; it will not depend on the fluid. Now put $x^0=t-\delta|x|^2$ and use the coordinates $(t,x)$, $|x|\le\frac54$. Then \eqref{eq:un-small} still holds, with $C\delta$ in place of $\delta$. Let $t_0=\delta/8$. If $t\le2t_0$ and $x^0>0$, then $|x|^2<\frac14$. So for $|t|\le2t_0$
\begin{equation}\label{eq:un-agree}
(g',\eps',u')=(g,\eps,u)\qquad\text{where }t\le0\text{ or }|x|\ge\tfrac12 .
\end{equation}
Let $\mathsf B$ be the ball $|x|<1$. $\Gamma^a_{bc}$ and $\Gamma'^a_{bc}$ are the connection coefficients of $g$ and $g'$. The letter $C$ denotes constants. Until \eqref{eq:un-ellineq} they are independent of $\delta$ and of the fluid.

\step{Notation.} For $g$ and the surfaces $t=\mathrm{const}$ let $\gamma_{ij}$ be the induced metric, $\mathsf n$ the future unit normal, $k_{ij}=-g(\nabla_{\partial_i}\mathsf n,\partial_j)$, $H=\tr_\gamma k$, and $\partial_t=\alpha\mathsf n+\beta^l\partial_l$ with the lapse $\alpha$ and the shift $\beta$. By \eqref{eq:un-small} $\gamma,\alpha,\beta$ have second derivatives, and $k,H$ and the connection coefficients $\Gamma[\gamma]$ have first derivatives in $(t,x)$ that are bounded by $C\delta$.

\subsection{The gauge}\label{sec:un-gauge}
We look for maps $\Psi_t(x)=(t,x)+Z_t(x)$, $x\in\overline{\mathsf B}$, with $Z=0$ on $|x|=1$. Let $\hat\gamma=\Psi_t^*g'$, let $\mathsf n'$ be the future unit normal of $\Psi_t(\mathsf B)$ in the metric $g'$ and $\hat k$ its second fundamental form. The equation is
\begin{equation}\label{eq:un-gauge}
\hat\gamma^{ij}\big(\partial_i\partial_j\Psi^a+\Gamma'^a_{bc}(\Psi)\,\partial_i\Psi^b\partial_j\Psi^c-\Gamma[\gamma]^l_{ij}\,\partial_l\Psi^a\big)=-H(t,x)\,\mathsf n'^a .
\end{equation}
By the formula of Gauss
\begin{equation}\label{eq:un-gauss}
\partial_i\partial_j\Psi^a+\Gamma'^a_{bc}(\Psi)\,\partial_i\Psi^b\partial_j\Psi^c=\Gamma[\hat\gamma]^l_{ij}\,\partial_l\Psi^a-\hat k_{ij}\,\mathsf n'^a ,
\end{equation}
so \eqref{eq:un-gauge} says
\begin{equation}\label{eq:un-gauge2}
\tr_{\hat\gamma}\hat k=H(t,x),\qquad V^l:=\hat\gamma^{ij}\big(\Gamma[\hat\gamma]-\Gamma[\gamma]\big)^l_{ij}=0 .
\end{equation}
The mean curvature is that of the strong solution, and the coordinates are harmonic relative to $\gamma$. As $\hat\gamma_{ij}=g'_{ab}(\Psi)\partial_i\Psi^a\partial_j\Psi^b$ and $\mathsf n'$ are functions of $(t,x,Z,\partial_xZ)$, we can write \eqref{eq:un-gauge} as
\begin{equation}\label{eq:un-fix}
\begin{gathered}
\Delta Z^a=\mathcal F^a(t,x,Z,\partial_xZ)-(\hat\gamma^{ij}-\delta^{ij})\,\partial_i\partial_jZ^a,\\
\mathcal F^a=-\hat\gamma^{ij}\big[\Gamma'^a_{bc}(\Psi)\,\partial_i\Psi^b\partial_j\Psi^c-\Gamma[\gamma]^l_{ij}\,\partial_l\Psi^a\big]-H\,\mathsf n'^a .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:un-gauge}
If $\delta$ is small, there is for every $t\in[-t_0,t_0]$ exactly one small solution $Z_t\in W^{2,4}(\mathsf B)$ of \eqref{eq:un-fix} with $Z_t=0$ on $\partial\mathsf B$. It has the following properties.
\begin{enumerate}
\item $\|Z_t\|_{W^{2,4}}\le C\delta\max(t,0)$ and $\|Z_t-Z_{t'}\|_{W^{2,4}}\le C\delta|t-t'|$. In particular $Z_t=0$ for $t\le0$.
\item $Z_t\in C^{2,1/4}(\overline{\mathsf B})$, and $|Z|+|\partial_xZ|+|\partial_x^2Z|+|\partial_tZ|+|\partial_x\partial_tZ|\le C\delta$ almost everywhere.
\item $\Psi$ is bi-Lipschitz on $[-t_0,t_0]\times\overline{\mathsf B}$, and $\partial_x\Psi$ and $\mathsf n'$ are Lipschitz in $(t,x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The functions $\Gamma',\Gamma[\gamma],H$ and their Lipschitz constants in $(t,x)$ are $O(\delta)$. So for small $|Z|,|\partial_xZ|$ the function $\mathcal F$ is Lipschitz in $(t,Z,\partial_xZ)$ with constant $C\delta$. If $g'=g$, then $Z=0$ solves \eqref{eq:un-gauge}. Hence $\mathcal F(t,x,0,0)=0$ for $t\le0$ by \eqref{eq:un-agree}, and $|\mathcal F(t,x,0,0)|\le C\delta\max(t,0)$. Recall that $W^{2,4}(\mathsf B)\subset C^{1,1/4}(\overline{\mathsf B})$ and that $\Delta:W^{2,4}\cap W^{1,4}_0\to L^4$ is an isomorphism. On the set $\|Z\|_{W^{2,4}}\le C_1\delta\max(t,0)$ the right side of the first line of \eqref{eq:un-fix} is Lipschitz as a map from $W^{2,4}$ to $L^4$ with constant $C\delta$: indeed $|\hat\gamma-\id|\le C\delta$, and a difference $(\hat\gamma_1-\hat\gamma_2)\partial_x^2Z_2$ is bounded by $C\|Z_1-Z_2\|_{C^1}\|Z_2\|_{W^{2,4}}$. In this set $\Psi$ stays where $g'$ is given. The contraction principle gives existence, uniqueness and the first bound in (i). For the second one compare the equations at $t$ and $t'$.

By (i) $\partial_xZ$ is in $C^{1/4}$, so \eqref{eq:un-fix} is a linear equation with coefficients and right side in $C^{1/4}(\overline{\mathsf B})$, and Schauder's estimate up to the boundary \cite[Chapter~6]{GilbargTrudinger2001} bounds $Z$ in $C^{2,1/4}$. By (i) $t\mapsto Z_t$ is Lipschitz with values in the reflexive space $W^{2,4}$. So for almost every $t$ it has a derivative $\partial_tZ_t$ in $W^{2,4}\subset C^{1,1/4}$ of norm at most $C\delta$. This proves (ii). By (ii) $\Psi$ is the identity plus a map with Lipschitz constant $C\delta$ on a convex set, and $\partial_x\Psi$ is Lipschitz; $\mathsf n'$ is a smooth function of $\partial_x\Psi$ and $g'(\Psi)$.
\end{proof}

Let $\hat g=\Psi^*g'$, with $\hat\gamma,\hat k$ and the lapse $\hat\alpha$ and shift $\hat\beta$ for the surfaces $t=\mathrm{const}$, that is, $\partial_t\Psi=\hat\alpha\mathsf n'+\hat\beta^l\partial_l\Psi$. By the lemma and \eqref{eq:un-gauss}
\begin{equation}\label{eq:un-hats}
|\partial_x\hat\gamma|+|\partial_t\hat\gamma|+|\hat k|+|\hat\alpha-1|+|\hat\beta|+|\partial_x\hat\alpha|+|\partial_x\hat\beta|\le C\delta .
\end{equation}
Nothing is known about $\partial_t\hat\alpha$ and $\partial_t\hat\beta$, and nothing will be needed. We write $\partial$ for $\partial_x$ and
\begin{gather*}
\mathsf q=\hat\gamma-\gamma,\qquad\kappa=\hat k-k,\qquad\nu=\hat\alpha-\alpha,\qquad\chi=\hat\beta-\beta,\\
D=|\mathsf q|+|\partial\mathsf q|+|\kappa|+|\nu|+|\partial\nu|+|\chi|+|\partial\chi| .
\end{gather*}
Let $\mathsf E,\mathsf J_i=-T(\mathsf n,\partial_i),\mathsf S_{ij}$ be the energy density, the momentum and the stress of $T$ in the frame $(\mathsf n,\partial_i)$ at $(t,x)$, let $\hat{\mathsf E},\hat{\mathsf J},\hat{\mathsf S}$ be those of $T'$ in the frame $(\mathsf n',\partial_i\Psi)$ at $\Psi(t,x)$, and let $\tau$ be the difference of these components.

\step{The outer region.} Let $A_0=\{\frac9{16}<|x|<1\}$ and $A=\{\frac58<|x|<1\}$. For $x\in A_0$ the point $\Psi(t,x)$ lies in the region $|x|>\frac12$, where $g'=g$.

\begin{lemma}\label{lem:un-outer}
On $A_0$
\begin{gather*}
|\mathsf q|\le C(|Z|+|\partial Z|),\qquad|\partial\mathsf q|+|\kappa|\le C(|Z|+|\partial Z|+|\partial^2Z|),\\
|\partial^2Z|\le C(|Z|+|\partial Z|+|\mathsf q|+|\partial\mathsf q|+|\kappa|),\qquad|\partial_tZ|\le C(|\nu|+|\chi|+|Z|+|\partial Z|),
\end{gather*}
and $\|Z\|_{H^2(A)}\le C\|Z\|_{L^2(A_0)}$ for every $t$.
\end{lemma}

\begin{proof}
$g$ and its connection coefficients are Lipschitz. The first two inequalities follow from $\hat\gamma_{ij}=g_{ab}(\Psi)\partial_i\Psi^a\partial_j\Psi^b$ and \eqref{eq:un-gauss}, and the third is the difference of \eqref{eq:un-gauss} and the same formula for $Z=0$. For the fourth subtract $\partial_t=\alpha\mathsf n+\beta^l\partial_l$ from $\partial_t\Psi=\hat\alpha\mathsf n'+\hat\beta^l\partial_l\Psi$:
\[
\partial_tZ=\nu\,\mathsf n'+\alpha(\mathsf n'-\mathsf n)+\chi^l\partial_l\Psi+\beta^l\partial_lZ .
\]
On $A_0$ the function $\mathcal F$ is formed with $g'=g$. So $\mathcal F(t,x,0,0)=0$, and \eqref{eq:un-fix} gives $|\hat\gamma^{ij}\partial_i\partial_jZ|\le C(|Z|+|\partial Z|)$. This is an elliptic inequality with Lipschitz coefficients, and $Z=0$ on $|x|=1$. The $L^2$ estimate up to this part of the boundary \cite[Chapter~8]{GilbargTrudinger2001}, with the interpolation of $\partial Z$ between $Z$ and $\partial^2Z$, gives the last statement.
\end{proof}

\step{Approximation.} In Section~\ref{sec:un-metric} we differentiate the curvature. To justify this we replace $g,g'$ by mollified metrics $g^\rho,g'^\rho$, and $T,T'$ by $G/8\pi$ of these. They satisfy \eqref{eq:un-small}, and they are equal for $t\le-\rho$ and for $|x|\ge\frac12+\rho$. Lemmas~\ref{lem:un-gauge} (with $\max(t+\rho,0)$) and~\ref{lem:un-outer} hold with the same constants, and by the implicit function theorem $Z^\rho$ is smooth in $(t,x)$ up to $|x|=1$. For $\rho\to0$ we have $\mathcal F^\rho\to\mathcal F$ uniformly, and so $Z^\rho\to Z$ in $W^{2,4}$, uniformly in $t$. Hence $\mathsf q^\rho\to\mathsf q$ in $H^1(\mathsf B)$ and $\kappa^\rho\to\kappa$ in $L^2(\mathsf B)$ uniformly in $t$, and $\nu^\rho,\chi^\rho$ and their first derivatives in $x$ converge weakly$^*$ in $L^\infty$. The curvatures are bounded and converge in $L^2$, and the maps $\Psi^\rho$ converge uniformly with uniform bi-Lipschitz bounds. So $\tau^\rho\to\tau$ in $L^2([-t_0,t_0]\times\mathsf B)$. In Section~\ref{sec:un-metric} we compute with the smooth metrics and omit $\rho$. The results are integrated inequalities, which pass to the limit.

\subsection{The metric}\label{sec:un-metric}
The following identities hold for every smooth metric with $T:=G/8\pi$. Covariant derivatives $\nabla$ and the curvature $R_{ij}$ are those of $\gamma$, and $\mathsf S=\tr_\gamma\mathsf S_{ij}$:
\begin{align}
\partial_t\gamma_{ij}&=-2\alpha k_{ij}+\mathcal L_\beta\gamma_{ij},\label{eq:un-dg}\\
\partial_tk_{ij}&=-\nabla_i\nabla_j\alpha+\alpha\big(R_{ij}+Hk_{ij}-2k_{il}k^l{}_j-8\pi[\mathsf S_{ij}-\tfrac12\gamma_{ij}(\mathsf S-\mathsf E)]\big)+\mathcal L_\beta k_{ij},\label{eq:un-dk}\\
\partial_tH-\beta^l\partial_lH&=-\Delta_\gamma\alpha+\alpha\big(|k|^2+4\pi(\mathsf E+\mathsf S)\big),\label{eq:un-lapse}\\
\nabla^jk_{jl}-\partial_lH&=8\pi\mathsf J_l .\label{eq:un-momentum}
\end{align}

\step{The curvature.} With $W_j=\hat\gamma_{jl}V^l$ one has for two metrics $\hat\gamma,\gamma$ with $\mathsf q=\hat\gamma-\gamma$
\[
\hat R_{ij}-R_{ij}=-\tfrac12\hat\gamma^{lm}\nabla_l\nabla_m\mathsf q_{ij}+\tfrac12(\nabla_iW_j+\nabla_jW_i)+O\big(|\mathrm{Riem}[\gamma]||\mathsf q|+|\partial\mathsf q|^2+|\mathsf q|^2\big),
\]
and in our gauge $W=0$. As $\partial\mathsf q$ is bounded,
\begin{equation}\label{eq:un-ricci}
\hat R_{ij}-R_{ij}=-\tfrac12\hat\gamma^{lm}\partial_l\partial_m\mathsf q_{ij}+O(|\mathsf q|+|\partial\mathsf q|).
\end{equation}

\step{The shift.} Let $\hat\Gamma=\Gamma[\hat\gamma]$ and, in this step, $\Gamma=\Gamma[\gamma]$. We differentiate $V^l=0$ in $t$. By \eqref{eq:un-dg} $\partial_t\hat\gamma$ consists of $-2\hat\alpha\hat k$ and $\mathcal L_{\hat\beta}\hat\gamma$. By \eqref{eq:un-momentum} and $\tr_{\hat\gamma}\hat k=H$ the first term contributes
\[
-2\hat k^{lj}\partial_j\hat\alpha+H\partial^l\hat\alpha-\hat\alpha\partial^lH-16\pi\hat\alpha\hat{\mathsf J}^l
\]
to $\hat\gamma^{ij}\partial_t\hat\Gamma^l_{ij}$, and the second one contributes $\hat\gamma^{ij}(\mathcal L_{\hat\beta}\hat\Gamma)^l_{ij}$. Here derivatives of $\hat\Gamma$ occur only in $\hat\beta^m\hat\gamma^{ij}\partial_m\hat\Gamma^l_{ij}$, and since $\hat\beta^m\partial_mV^l=0$ this is $\hat\beta^m\hat\gamma^{ij}\partial_m\Gamma^l_{ij}-\hat\beta^m\partial_m\hat\gamma^{ij}(\hat\Gamma-\Gamma)^l_{ij}$. With $\pi^{ij}=\hat\gamma^{ia}\hat\gamma^{jb}\partial_t\hat\gamma_{ab}$ we obtain
\begin{equation}\label{eq:un-shift}
\begin{aligned}
\hat\gamma^{ij}\partial_i\partial_j\hat\beta^l={}&\hat\gamma^{ij}\big(\hat\Gamma^m_{ij}\partial_m\hat\beta^l-2\hat\Gamma^l_{im}\partial_j\hat\beta^m-\hat\beta^m\partial_m\Gamma^l_{ij}+\partial_t\Gamma^l_{ij}\big)+\big(\hat\beta^m\partial_m\hat\gamma^{ij}+\pi^{ij}\big)(\hat\Gamma-\Gamma)^l_{ij}\\
&+2\hat k^{lj}\partial_j\hat\alpha-H\partial^l\hat\alpha+\hat\alpha\partial^lH+16\pi\hat\alpha\hat{\mathsf J}^l .
\end{aligned}
\end{equation}
For $\hat g=g$ this is the equation for $\beta$.

\begin{lemma}\label{lem:un-elliptic}
For small $\delta$
\begin{equation}\label{eq:un-elliptic}
\|(\nu,\chi)\|_{H^1(\mathsf B)}+\|\partial^2(\nu,\chi)\|_{L^2(|x|<7/8)}\le C\big(\|\mathsf q\|_{H^1(\mathsf B)}+\|\kappa\|_{L^2(\mathsf B)}+\|Z\|_{H^2(A)}+\|\tau\|_{L^2(\mathsf B)}\big).
\end{equation}
\end{lemma}

\begin{proof}
We subtract \eqref{eq:un-lapse} for $\alpha$ from the same equation for $\hat\alpha$, and \eqref{eq:un-shift} for $\beta$ from that for $\hat\beta$. The function $H$ is the same in both. By \eqref{eq:un-hats} and because $T'$, the first derivatives of $\alpha,\beta,H,\Gamma[\gamma]$ and the second derivatives of $\alpha,\beta$ are $O(\delta)$, we get
\begin{equation}\label{eq:un-ellineq}
|\hat\gamma^{ij}\partial_i\partial_j\nu|+|\hat\gamma^{ij}\partial_i\partial_j\chi|\le C\delta\big(|\nu|+|\partial\nu|+|\chi|+|\partial\chi|\big)+C\big(|\mathsf q|+|\partial\mathsf q|+|\kappa|+|\tau|\big).
\end{equation}
\emph{Boundary values.} For $|x|=1$ we have $\Psi_t(x)=(t,x)$, so $\hat\alpha\mathsf n'+\hat\beta^l\partial_l\Psi=\partial_t$. Hence there $(\hat\alpha,\hat\beta)=\mathfrak b(t,x,\partial Z)$ with a function $\mathfrak b$ that is smooth in $\partial Z$ and Lipschitz in $x$, and $\mathfrak b(t,x,0)=(\alpha,\beta)$. Let $\zeta(x)$ be a cut-off function, $1$ near $|x|=1$ and $0$ for $|x|\le\frac34$. The function $\zeta\,(\mathfrak b(t,x,\partial Z)-\mathfrak b(t,x,0))$ has the boundary values of $(\nu,\chi)$, and its $H^1$ norm is at most $C\|Z\|_{H^2(A)}$. We write $\hat\gamma^{ij}\partial_i\partial_j\nu=\partial_i(\hat\gamma^{ij}\partial_j\nu)-(\partial_i\hat\gamma^{ij})\partial_j\nu$ with $|\partial\hat\gamma|\le C\delta$, test with the difference of $\nu$ and this function, use Poincar\'e's inequality, and do the same for $\chi$. If $\delta$ is small, the terms with the factor $C\delta$ are absorbed. This is the estimate in $H^1$. The interior estimate for second derivatives gives the rest.
\end{proof}

Now $\delta$ is fixed. From here on the constants $C$ may depend on everything except $t$ and $\rho$.

\step{The energy.} Let $\phi(x)$ be smooth, $0\le\phi\le1$, $\phi=1$ for $|x|\le\frac34$ and $\phi=0$ for $|x|\ge\frac78$, and let
\[
F_1(t)=\int_{\mathsf B}\phi\,\Big(|\kappa|^2+\tfrac14\hat\gamma^{lm}\,\partial_l\mathsf q_{ij}\,\partial_m\mathsf q_{ij}+|\mathsf q|^2\Big)dx+\|Z\|^2_{L^2(A_0)}
\]
with sums over $i,j$. By Lemma~\ref{lem:un-outer} $\mathsf q,\partial\mathsf q,\kappa$ are controlled on $A$ by $\|Z\|_{L^2(A_0)}$, and on $\{|x|<\frac34\}$ by $F_1$. With the third inequality of this lemma and the interpolation of $\partial Z$ between $Z$ and $\partial^2Z$ on $A_0$ we get
\begin{equation}\label{eq:un-F1}
\|\mathsf q\|^2_{H^1(\mathsf B)}+\|\kappa\|^2_{L^2(\mathsf B)}+\|Z\|^2_{H^2(A_0)}\le CF_1 .
\end{equation}

\begin{proposition}\label{prop:un-metric}
For $t\in[-t_0,t_0]$
\[
F_1(t)+\int_{-t_0}^t\int_{\mathsf B}D^2\,dx\,dt'\le C\int_{-t_0}^t\big(F_1+\|\tau\|^2_{L^2(\mathsf B)}\big)\,dt' .
\]
\end{proposition}

\begin{proof}
The bound for $D$ is \eqref{eq:un-elliptic} together with \eqref{eq:un-F1}. For $F_1$ we subtract \eqref{eq:un-dg} and \eqref{eq:un-dk} for the two metrics and use \eqref{eq:un-ricci}:
\begin{equation}\label{eq:un-dq}
\begin{aligned}
\partial_t\mathsf q_{ij}&=-2\hat\alpha\kappa_{ij}+\hat\beta^l\partial_l\mathsf q_{ij}+\hat\gamma_{lj}\partial_i\chi^l+\hat\gamma_{il}\partial_j\chi^l+e^1_{ij},&|e^1|&\le CD,\\
\partial_t\kappa_{ij}&=-\partial_i\partial_j\nu-\tfrac12\hat\alpha\hat\gamma^{lm}\partial_l\partial_m\mathsf q_{ij}+\hat\beta^l\partial_l\kappa_{ij}+e^2_{ij},&|e^2|&\le C(D+|\tau|).
\end{aligned}
\end{equation}
The term $e^1_{ij}$ is $-2\nu k_{ij}+\chi^l\partial_l\gamma_{ij}+\mathsf q_{lj}\partial_i\beta^l+\mathsf q_{il}\partial_j\beta^l$. Its coefficients have bounded first derivatives, so also $|\partial e^1|\le CD$. In $\frac d{dt}\int\phi|\kappa|^2$ the second term of $\partial_t\kappa$ gives $-\int\phi\,\hat\alpha\,\kappa_{ij}\hat\gamma^{lm}\partial_l\partial_m\mathsf q_{ij}$. In the derivative of $\frac14\int\phi\,\hat\gamma^{lm}\partial_l\mathsf q_{ij}\partial_m\mathsf q_{ij}$ the first term of $\partial_t\mathsf q$ gives, after an integration by parts, the negative of this and terms that are bounded by $C\int|\kappa||\partial\mathsf q|$. So the terms with second derivatives of $\mathsf q$ cancel. The transport terms with $\hat\beta$ are bounded by $C\int(|\kappa|^2+|\partial\mathsf q|^2)$ after an integration by parts. All other terms are integrals over the support of $\phi$ of products of $\kappa$ or $\partial\mathsf q$ with $\partial^2\nu,\partial^2\chi$ or with terms bounded by $C(D+|\tau|)$. They are bounded by $C(F_1+\|\tau\|^2)$ because of \eqref{eq:un-elliptic} and \eqref{eq:un-F1}. The derivative of $\int\phi|\mathsf q|^2$ is of the same kind. By the fourth inequality of Lemma~\ref{lem:un-outer} $\frac d{dt}\|Z\|^2_{L^2(A_0)}\le C\int_{A_0}(|Z|^2+|\partial Z|^2+\nu^2+|\chi|^2)$. Altogether $\frac d{dt}F_1\le C(F_1+\|\tau\|^2)$, and $F_1(-t_0)=0$.
\end{proof}

\subsection{The fluid}\label{sec:un-fluid}
Now $\Psi,Z,\hat\gamma,\dots$ are again those of $g'$ itself. Let $z$ be of kind (F). Bars denote the strong fluid at the point $(t,x)$: $\bar h,\bar n,\bar\eps,\bar p,\bar c_s$, with values in a compact subset of $\{\eps>\eps_s\}$. Primes denote the weak fluid at $\Psi(t,x)$.

\step{The transplanted velocity.} Write the strong velocity as $u=\bar\varpi\,\mathsf n+\omega^i\partial_i$ and put
\[
v=\varpi\,\mathsf n'+\omega^i\partial_i\Psi,\qquad\varpi=(1+\hat\gamma_{ij}\omega^i\omega^j)^{1/2},
\]
a unit timelike field for $g'$. By Lemma~\ref{lem:un-gauge}(iii) $v$ and $\bar h$ are Lipschitz functions on the image of $\Psi$. Let $\hat T=\bar w\,vv+\bar p\,g'^{-1}$, $\bar w=\bar\eps+\bar p$. At a given point let
\[
\lambda=-g'(u',v)\ge1,\qquad u'=\lambda v+y,\quad y\perp v,\qquad|y|^2=\lambda^2-1 .
\]
The \emph{relative entropy current} is
\begin{equation}\label{eq:un-Q}
Q^a=-T'^{ab}v_b-\bar h\,n'u'^a+\bar p\,v^a .
\end{equation}

\begin{lemma}[coercivity]\label{lem:un-coercive}
Let $\mathcal Q=-v_aQ^a$, and $r=\bar h/h'$ if $n'>0$. Then
\begin{equation}\label{eq:un-Q0}
\mathcal Q=\tfrac12w'\big[(\lambda-r)^2+\lambda^2-1\big]+B,\qquad B=\bar p-p'-\frac{n'}{2h'}(\bar h^2-h'^2)\ge0,
\end{equation}
the part of $Q$ orthogonal to $v$ is $w'(\lambda-r)\,y$, and $Q$ is future causal or $0$. \textup{(}If $n'=0$, then $Q=\bar p\,v$.\textup{)} If $T'(v,v)\le C_0$, then with a constant $c>0$ that depends on $C_0$ and on the compact set of the strong states
\begin{equation}\label{eq:un-coercive}
\mathcal Q\ge c\,\big[(n'-\bar n)^2+w'|y|^2\big],\qquad|T'-\hat T|^2\le C\mathcal Q .
\end{equation}
\end{lemma}

\begin{proof}
We have $\mathcal Q=w'\lambda^2-p'-\bar h\,n'\lambda+\bar p$, $\bar h\,n'=w'r$ and $\frac12w'(r^2-1)=\frac{n'}{2h'}(\bar h^2-h'^2)$. This gives the formula for $\mathcal Q$. By \eqref{eq:un-thermo} $\frac{dp}{d(h^2)}=\frac n{2h}$ is nondecreasing, so $p$ is a convex function of $h^2$, and $B\ge0$. As $-T'^{ab}v_b=w'\lambda u'^a-p'v^a$, the orthogonal part of $Q$ is $w'\lambda y-\bar h\,n'y=w'(\lambda-r)y$. Its length is at most $\frac12w'[(\lambda-r)^2+|y|^2]\le\mathcal Q$, so $Q$ is causal.

\emph{The first inequality in \eqref{eq:un-coercive}.} Clearly $\frac12w'|y|^2\le\mathcal Q$. Let $\bar n\in[n_-,n_+]$, and choose $n_1<n_-$ in the set of positive densities, $n_1>n(\eps_s)$. By Lemma~\ref{lem:un-bounds} $n'$ is bounded.
\emph{(1) $n_1\le n'\le2n_+$.} Either $\lambda-1\ge\frac12|r-1|$ or $|\lambda-r|\ge\frac12|r-1|$, and $\lambda^2-1\ge\lambda-1$. So $\mathcal Q\ge c(r-1)^2\ge c(n'-\bar n)^2$, because $\frac{dh}{dn}=hc_s^2/n$ has a positive lower bound here.
\emph{(2) $n'>2n_+$.} Then $r\le1-c$ and $\mathcal Q\ge\frac12w'(1-r)^2\ge c$.
\emph{(3) $n'<n_1$.} If $n'=0$, then $\mathcal Q=\bar p\ge c$. Otherwise $r\ge h(n_-)/h(n_1)>1$. The minimum of $(\lambda-r)^2+\lambda^2-1$ over $\lambda\ge1$ is $(r-1)^2$ for $r\le2$ and $\frac12r^2-1\ge\frac14r^2$ for $r>2$, so this expression is at least $cr^2$, and $w'r^2=\frac{n'}{h'}\bar h^2$. Hence $\mathcal Q\ge c\,n'/h'$. If $n'/h'\le\delta_1$, then $B\ge\bar p-p(n_1)-\frac12\delta_1\bar h^2\ge c$ for a small constant $\delta_1$. So $\mathcal Q\ge c$ in all cases. In (2) and (3) $(n'-\bar n)^2$ is bounded.

\emph{The second inequality.} In an orthonormal frame with the time axis $v$ the components of $T'-\hat T$ are $\eps'-\bar\eps+w'|y|^2$, $w'\lambda y_i$ and $(p'-\bar p)\delta_{ij}+w'y_iy_j$. In case (1) $\eps$ and $p$ are Lipschitz functions of $n$; in (2) and (3) the differences are bounded and $\mathcal Q\ge c$. Finally $w'\lambda^2$ is bounded by Lemma~\ref{lem:un-bounds}.
\end{proof}

\begin{lemma}[divergence]\label{lem:un-div}
Let $a_b=v^a\nabla_av_b$ and $\vartheta=\nabla_av^a$ for the metric $g'$, and let $R^1,R^2$ be the expressions \eqref{eq:un-R} formed with $\bar h,v,g'$. In the sense of distributions $\nabla_aQ^a\le\mathcal R$ with
\begin{equation}\label{eq:un-div}
\begin{aligned}
\mathcal R={}&-n'(h'\lambda-\bar h)\,y\cdot a-n'\,y\cdot R^1-w'y^ay^b\nabla_av_b-\big[p'-\bar p-\bar h\bar c_s^2(n'-\bar n)\big]\vartheta\\
&+n'(\lambda-1)\,\bar h\bar c_s^2\,\vartheta-(n'\lambda-\bar n)R^2 .
\end{aligned}
\end{equation}
Where $\nabla v,R^1,R^2$ are bounded, $\mathcal R\le C(\mathcal Q+|R^1|^2+|R^2|^2)$.
\end{lemma}

\begin{proof}
As $\nabla_aT'^{ab}=0$, $\nabla_a(n'u'^a)\ge0$ and $\bar h>0$,
\[
\nabla_aQ^a\le-T'^{ab}\nabla_av_b-n'u'^a\partial_a\bar h+\nabla_a(\bar p\,v^a).
\]
We insert $T'^{ab}\nabla_av_b=w'(\lambda\,y\cdot a+y^ay^b\nabla_av_b)+p'\vartheta$, then $y\cdot\partial\bar h=y\cdot R^1-\bar h\,y\cdot a$ and $v\cdot\partial\bar h=R^2-\bar h\bar c_s^2\vartheta$, and $v\cdot\partial\bar p=\bar n\,v\cdot\partial\bar h$. The result is \eqref{eq:un-div}.

\emph{The estimate.} First term: $n'(h'\lambda-\bar h)=w'(\lambda-r)$, and $w'|\lambda-r||y|\le\mathcal Q$. Second: it is at most $w'|y|^2+\frac{n'}{h'}|R^1|^2$. Third: at most $Cw'|y|^2$. Fourth: $\bar h\bar c_s^2=\frac{dp}{dn}(\bar n)$, and $p$ is of class $C^{1,1}$ as a function of $n$ on compact sets of densities $n>n(\eps_s)$. So in case (1) of the last proof the bracket is at most $C(n'-\bar n)^2$, and otherwise it is bounded and $\mathcal Q\ge c$. Fifth: in the cases (1) and (2) $n'(\lambda-1)\le Cw'|y|^2$, and in case (3) $n'\lambda\le C\le C\mathcal Q$. Last: $|n'\lambda-\bar n|\le|n'-\bar n|+n'(\lambda-1)$, and $|n'-\bar n||R^2|\le(n'-\bar n)^2+|R^2|^2$.
\end{proof}

There is no term that is linear in the difference of the fluids. This is where the equations of the strong solution enter.

\begin{lemma}\label{lem:un-frame}
For almost every $(t,x)$ the connection of $g'$ in the frame $e_i=\partial_i\Psi$, $\mathsf n'$ is
\begin{gather*}
\nabla_{e_i}\mathsf n'=-\hat k_i{}^le_l,\qquad\nabla_{e_i}e_j=\Gamma[\hat\gamma]^l_{ij}e_l-\hat k_{ij}\mathsf n',\qquad\nabla_{\mathsf n'}\mathsf n'=\frac{\partial^l\hat\alpha}{\hat\alpha}\,e_l,\\
\nabla_{\mathsf n'}e_i=-\hat k_i{}^le_l+\frac{\partial_i\hat\alpha}{\hat\alpha}\,\mathsf n'+\frac{\partial_i\hat\beta^l}{\hat\alpha}\,e_l .
\end{gather*}
Moreover \eqref{eq:un-dg} for $\hat g$ and the first line of \eqref{eq:un-dq} are true for $g'$ itself, $\nabla v$ is bounded, and $|R^1|+|R^2|\le CD$ in \eqref{eq:un-div}.
\end{lemma}

\begin{proof}
$\hat\alpha,\hat\beta$ are only bounded as functions of $t$, so an argument is needed. By the proof of Lemma~\ref{lem:un-gauge} $\partial_t\Psi$ is for almost every $t$ in $C^{1,1/4}$ as a function of $x$, and $\partial_t\partial_i\Psi=\partial_i\partial_t\Psi$ almost everywhere. The fields $e_i$ and $\mathsf n'$ are Lipschitz on the open set $\Psi((-t_0,t_0)\times\mathsf B)$, and $\Psi$ is bi-Lipschitz, so the chain rule holds almost everywhere. With the connection coefficients of $g'$ this gives $\nabla_{\partial_t\Psi}e_i=\nabla_{e_i}\partial_t\Psi$. The first two formulas are the definition of $\hat k$ and \eqref{eq:un-gauss}. Insert $\partial_t\Psi=\hat\alpha\mathsf n'+\hat\beta^le_l$:
\[
\hat\alpha\,\nabla_{\mathsf n'}e_i+\hat\beta^l\nabla_{e_l}e_i=(\partial_i\hat\alpha)\,\mathsf n'-\hat\alpha\,\hat k_i{}^le_l+(\partial_i\hat\beta^l)\,e_l+\hat\beta^l\nabla_{e_i}e_l .
\]
As $\nabla_{e_l}e_i=\nabla_{e_i}e_l$, this is the last formula, and the third one follows from it, because $g'(\mathsf n',\mathsf n')=-1$ and $g'(\mathsf n',e_i)=0$. Equation \eqref{eq:un-dg} is $\partial_t\hat\gamma_{ij}=g'(\nabla_{\partial_t\Psi}e_i,e_j)+g'(e_i,\nabla_{\partial_t\Psi}e_j)$. The first line of \eqref{eq:un-dq} is the difference of these equations for $\hat g$ and $g$. It shows $|\partial_t\mathsf q|\le CD$.

For $g'=g$ we have $\Psi=\id$, $v=u$ and $R^1=0$, $R^2=0$. In general the coefficients of the connection in the frame are bounded and differ from those of $g$ by $O(D)$; the derivative in the direction of $\mathsf n'$ is $\hat\alpha^{-1}(\partial_t-\hat\beta^l\partial_l)$, and no derivative of $\hat\alpha,\hat\beta$ in $t$ occurs. The functions $\bar h$ and $\omega^i$ of $(t,x)$ are the same in both cases. Finally $\varpi-\bar\varpi=O(|\mathsf q|)$, and its first derivatives are $O(|\mathsf q|+|\partial\mathsf q|+|\partial_t\mathsf q|)=O(D)$. So $\nabla v$ is bounded, and the components of $R^1$ and $R^2$ are $O(D)$.
\end{proof}

\begin{proposition}\label{prop:un-fluid}
Let $Y(t)=\int_{\mathsf B}\phi\,\mathcal Q\,dx$. For almost every $t\in[0,t_0]$
\begin{equation}\label{eq:un-Y}
Y(t)\le C\int_0^t\Big(Y+\int_{\mathsf B}D^2\,dx+\|Z\|^2_{H^1(A)}\Big)dt' .
\end{equation}
\end{proposition}

\begin{proof}
$Q$ is bounded and future causal, and the angle between $v$ and $\mathsf n'$ is bounded. So $c\,\mathcal Q\le-\mathsf n'_aQ^a\le C\mathcal Q$, and $|Q|\le C\mathcal Q$. For $t\le0$ the two solutions are equal, and $Q=0$. We test $\nabla_aQ^a\le\mathcal R$ on $N$ with $\phi(x)\beta_0(t)$, composed with $\Psi^{-1}$, where the Lipschitz functions $\beta_0$ approximate the characteristic function of $[-\rho,t]$. The volume element is $\hat\alpha\sqrt{\det\hat\gamma}\,dt\,dx$, and $Q^a\partial_at=-\mathsf n'_aQ^a/\hat\alpha$. So for almost every $t$
\[
\int\phi\,(-\mathsf n'_aQ^a)\sqrt{\det\hat\gamma}\,dx\,\Big|_t\le\int_0^t\!\int\big(\phi\,\mathcal R+Q^a\partial_a\phi\big)\,\hat\alpha\sqrt{\det\hat\gamma}\,dx\,dt' .
\]
The first term on the right is bounded by Lemmas~\ref{lem:un-div} and~\ref{lem:un-frame}. The second one is different from $0$ only for $\frac34\le|x|\le\frac78$. There $(\eps',u')$ is the strong fluid at the point $\Psi(t,x)$, so $|n'-\bar n|+|u'-v|\le C(|Z|+|\partial Z|)$. For states of the strong fluid $\mathcal Q\le C(|n'-\bar n|^2+|u'-v|^2)$ by \eqref{eq:un-Q0}. Hence $|Q|\le C\mathcal Q\le C(|Z|^2+|\partial Z|^2)$.
\end{proof}

\step{End of the proof of Theorem~\ref{thm:un-local}, kind \textup{(F)}.} For $|x|\le\frac34$ the difference $\tau$ consists of the components of $T'-\hat T$, which are at most $C\mathcal Q^{1/2}$ by \eqref{eq:un-coercive}, and of the difference of the components of $\hat T$ in $(\mathsf n',e_i)$ and of $T$ in $(\mathsf n,\partial_i)$. The latter are the same functions of $(\bar\eps,\omega,\hat\gamma)$ and of $(\bar\eps,\omega,\gamma)$, so this difference is $O(|\mathsf q|)$. On $A$ we have $T'=T$, and since $T$ is Lipschitz $|\tau|\le C(|Z|+|\partial Z|)$. With \eqref{eq:un-F1}
\begin{equation}\label{eq:un-tau}
\|\tau\|^2_{L^2(\mathsf B)}\le C(F_1+Y).
\end{equation}
Let $F=F_1+Y$. All quantities vanish for $t\le0$. So Proposition~\ref{prop:un-metric}, \eqref{eq:un-Y}, \eqref{eq:un-F1} and \eqref{eq:un-tau} give $F(t)\le C\int_0^tF\,dt'$ for almost every $t\in[0,t_0]$. As $F$ is bounded, $F=0$. By Proposition~\ref{prop:un-metric} then $D=0$, that is, $\Psi^*g'=g$; and $\mathcal Q=0$ for $|x|\le\frac34$, so there $\eps'=\bar\eps$ and $u'=v$, which is the image of $u$ since $\varpi=\bar\varpi$. The derivatives $\partial_x\Psi$ and $\partial_t\Psi=\alpha\mathsf n'+\beta^l\partial_l\Psi$ are Lipschitz, so $\Psi$ is $C^{1,1}$, hence $C^{2,1}$ by \eqref{eq:un-isom}. It is injective. So it is an isometric embedding of $\{|t|<t_0,|x|<\frac34\}$, a neighbourhood of $z$, and it is the identity for $t\le0$. Every point of this set with $x^0<0$ is joined to $\{t<0\}$ by a line $x=\mathrm{const}$ in $\{x^0<0\}$, where $g'=g$. By (U) $\Psi=\id$ for $x^0<0$, hence also for $x^0=0$. Composed with the extension of $\psi$, by which we have identified a part of $N$ with a neighbourhood of $z$, $\Psi$ is the map in the theorem. This proves the theorem for points of kind (F). \qed

\subsection{Gases, vacuum and surfaces of stars}\label{sec:un-surface}

For the remaining cases it suffices to find a current $Q$ and a unit timelike Lipschitz field $v$ with the following properties; then Proposition~\ref{prop:un-fluid} and the end of the proof remain true. (1) $Q$ is future causal or $0$, and $|T'-\hat T|^2\le C\mathcal Q$ with $\mathcal Q=-v_aQ^a$ and with $\hat T$ as before; (2) $\nabla_aQ^a\le C(\mathcal Q+D^2)$; (3) $\mathcal Q\le C(|Z|^2+|\partial Z|^2)$ for $\frac34\le|x|\le\frac78$, and $\mathcal Q=0$ only if the two fluids are equal.

\step{Gases.} Let $v$ be as before, $\sigma=s'-\bar s$ and
\[
h^*=\bar h+\bar\Te\sigma,\qquad r=h^*/h',\qquad Q^a=-T'^{ab}v_b-h^*\,n'u'^a+\bar p\,v^a .
\]
Then the formulas for $\mathcal Q$ and $B$ in \eqref{eq:un-Q0} hold with $h^*$ in place of $\bar h$, and the orthogonal part of $Q$ is $w'(\lambda-r)y$. Where $B\ge0$, $Q$ is future causal or $0$, as in Lemma~\ref{lem:un-coercive}. But now $h^*$ can be negative, and the sign of $B$ has to be studied.

\emph{(1).} As a function of $(p,s)$ the enthalpy satisfies $dh=\frac1ndp+\Te\,ds$, and by \eqref{eq:un-G} it is strictly convex in $s$ at fixed $p$. So $h^*\le h(\bar p,s')$. On the isentrope $s'$ the relations \eqref{eq:un-thermo} hold; let $h_0=\lim_{n\to0}h(n,s')\ge0$, where also $p\to0$.
\begin{itemize}
\item \emph{$h^*>h_0$.} Let $p^*$ be the pressure with $h(p^*,s')=h^*$; then $p^*\le\bar p$. In
\[
B=[\bar p-p^*]+\Big[p^*-p'-\frac{n'}{2h'}(h^{*2}-h'^2)\Big]
\]
both brackets are $\ge0$, the second one as in Lemma~\ref{lem:un-coercive}.
\item \emph{$|h^*|\le h_0$.} As $n/h$ is nondecreasing on the isentrope, $p'=\int_{h_0}^{h'}\frac nh\,h\,dh\le\frac{n'}{2h'}(h'^2-h_0^2)$. So $B\ge\bar p>0$.
\item \emph{$h^*<-h_0$.} Then $\mathcal Q\ge w'\lambda^2-p'+\bar p>0$. As $\lambda(\lambda-|y|)=\frac\lambda{\lambda+|y|}\ge\frac12$ and $p'\le\eps'$,
\[
\mathcal Q-|w'(\lambda-r)y|\ge w'\lambda(\lambda-|y|)-p'+\bar p\ge\tfrac12w'-p'+\bar p>0 .
\]
\end{itemize}
So $Q$ is always future causal or $0$. If $\mathcal Q=0$, we are in the first case with $\lambda=1$, $h^*=h'$ and $p^*=\bar p$; by strict convexity $s'=\bar s$, and then $p'=\bar p$. By Lemma~\ref{lem:un-bounds} $\lambda$ is bounded, because $w'$ has a positive lower bound on the compact set of the states. So by compactness $\mathcal Q\ge c$ outside every neighbourhood of the diagonal. Near the diagonal $h^*=h(p^*,s')$ with $p^*$ near $\bar p$, so we are in the first case. There $n$ and $\frac1n$ are bounded and $\partial_s^2h|_p\ge c$, so $\bar p-p^*\ge c\sigma^2$; as in Lemma~\ref{lem:un-coercive} $\mathcal Q\ge c(r-1)^2\ge c(p'-p^*)^2$; and $(\bar p-p^*)^2\le C(\bar p-p^*)\le C\mathcal Q$. Together
\begin{equation}\label{eq:un-gascoercive}
\mathcal Q\ge c\,\big[(n'-\bar n)^2+(s'-\bar s)^2+|y|^2\big],
\end{equation}
and this implies $|T'-\hat T|^2\le C\mathcal Q$.

\emph{(2).} Now $\bar\Te>0$, $\nabla_a(n'u'^a)=0$ and $\nabla_a(s'n'u'^a)\ge0$. With $\bar\mu=\bar h-\bar\Te\bar s$ we have $h^*=\bar\mu+\bar\Te s'$ and $d\bar\mu+s'd\bar\Te=\frac1{\bar n}d\bar p+\sigma\,d\bar\Te$. Let $\Te_n=\partial_n\Te$ at fixed $s$ and
\[
R^1_b=\bar h\,a_b+\tfrac1{\bar n}(\partial_b\bar p+v_b\,v\cdot\partial\bar p),\qquad R^2=\tfrac1{\bar n}v\cdot\partial\bar p+\bar h\bar c_s^2\vartheta,\qquad R^3=v\cdot\partial\bar\Te+\bar n\bar\Te_n\vartheta .
\]
For the strong solution itself these expressions are $0$ almost everywhere: this is Euler's equation, and $u\cdot\partial n=-n\nabla_au^a$ together with $u\cdot\partial s=0$. As in Lemma~\ref{lem:un-frame} $|R^1|+|R^2|+|R^3|\le CD$. As in the proof of Lemma~\ref{lem:un-div} one finds $\nabla_aQ^a\le\mathcal R$ with
\begin{equation}\label{eq:un-gasdiv}
\begin{aligned}
\mathcal R={}&-n'(h'\lambda-\bar h)\,y\cdot a-n'\,y\cdot R^1-w'y^ay^b\nabla_av_b-\big[p'-\bar p-\bar h\bar c_s^2(n'-\bar n)-\bar n^2\bar\Te_n\sigma\big]\vartheta\\
&+n'(\lambda-1)\,\bar h\bar c_s^2\,\vartheta-(n'\lambda-\bar n)R^2-n'\sigma\,y\cdot\partial\bar\Te-n'\sigma\lambda R^3+(n'\lambda-\bar n)\,\bar n\bar\Te_n\sigma\,\vartheta .
\end{aligned}
\end{equation}
Since $p=n\partial_n\eps-\eps$, we have $\partial_sp|_n=n^2\Te_n$. So the square bracket is the remainder of second order of the $C^{1,1}$ function $p(n,s)$ at $(\bar n,\bar s)$. All terms are thus at most quadratic in $n'-\bar n,\sigma,y,R^1,R^2,R^3$, and by \eqref{eq:un-gascoercive} $\mathcal R\le C(\mathcal Q+D^2)$.

\emph{(3).} For $\frac34\le|x|\le\frac78$ the weak state is that of the strong solution at $\Psi(t,x)$, so $|n'-\bar n|+|s'-\bar s|+|u'-v|\le C(|Z|+|\partial Z|)$. As a function of $(n',s',u')$ and $(\bar n,\bar s,v)$, $\mathcal Q$ is of class $C^{1,1}$, non-negative, and $0$ on the diagonal, so it is at most $C$ times the square of this.

\step{Vacuum, kind \textup{(V)}.} The strong solution is vacuum near $z$. Take $v=\mathsf n'$, $\hat T=0$ and $Q^a=-T'^{ab}v_b$. Then $\mathcal Q=T'(v,v)$. By Lemma~\ref{lem:un-bounds} and its proof the components of $T'$ in the frame of $v$ are at most $C\mathcal Q$, and $Q$ is causal, because $w'\lambda^2-p'-w'\lambda|y|\ge\frac12w'-p'\ge0$. By Lemma~\ref{lem:un-frame} $\nabla v$ is bounded, so $\nabla_aQ^a=-T'^{ab}\nabla_av_b\le C\mathcal Q$. As $T'$ is bounded, $|T'|^2\le C\mathcal Q$. For $|x|\ge\frac58$ $T'=0$ and $\mathcal Q=0$.

\step{Surfaces, kind \textup{(B)}.} Now $\bar h,\bar u$ are those of Definition~\ref{def:un-strong}, $\bar n=n(\bar h)$, $\bar p=p(\bar h)$, and both are $0$ where $\bar h\le h_s$. The field $v$ is formed with $\bar u$, and $Q$ is \eqref{eq:un-Q}. If $\bar h(z)>h_s$ or $\bar h(z)<h_s$, then $z$ is of kind (F) or (V). So we may assume $\bar h\le\frac32h_s$ near $z$. Let $m=(h_s-\bar h)_+$. Lemma~\ref{lem:un-div} holds up to \eqref{eq:un-div}, since $v\cdot\partial\bar p=\bar n\,v\cdot\partial\bar h$ also where $\bar h\le h_s$. In Lemma~\ref{lem:un-frame} we now get $|R^1|+|R^2|\le C(D+m)$.

\emph{(1).} For $\bar h\ge h_s$ $Q$ is causal by Lemma~\ref{lem:un-coercive}, where only the convexity of $p$ as a function of $h^2$ was used. For $\bar h<h_s$ $Q$ is the current for $\bar h=h_s$ plus the future causal vector $m\,n'u'$. Next, since $\eps'=w'-p'$,
\[
\mathcal Q=[\eps'+\bar p-\bar h\,n']+n'(\lambda-1)\,[h'(\lambda+1)-\bar h].
\]
As $\bar h\le\frac32h_s\le\frac34h'(\lambda+1)$, the second term is at least $\frac14w'|y|^2$. As $\bar h=h(\bar n)-m$ and $\bar p=\bar n\,h(\bar n)-\bar\eps$, the first term is $\mathcal H(n',\bar n)+mn'$ with
\[
\mathcal H(n',\bar n)=\eps(n')-\eps(\bar n)-h(\bar n)(n'-\bar n)=\int_{\bar n}^{n'}(n'-t)\,\frac{dh}{dn}(t)\,dt .
\]
The density $n'$ is bounded. On $(0,C]$ $\frac{dh}{dn}(t)$ lies between two positive multiples of $t^{\varsigma-1}$, and this is at least $c$, because $\varsigma\le1$. So
\begin{equation}\label{eq:un-surfcoercive}
\mathcal Q\ge c\,\big[(n'-\bar n)^2+\mathcal H(n',\bar n)+mn'+w'|y|^2\big].
\end{equation}
$|T'-\hat T|^2\le C\mathcal Q$ follows as before, because $\eps$ and $p$ are Lipschitz functions of $n$ on $[0,C]$. We need two more consequences.
\begin{itemize}
\item[($\alpha$)] $n'(h'-h(\bar n))^2\le C\mathcal H(n',\bar n)$. Up to constants the left side is at most $n'(n'^\varsigma-\bar n^\varsigma)^2$, which is homogeneous of degree $1+2\varsigma$, and $\mathcal H$ is at least $\int_{\bar n}^{n'}(n'-t)t^{\varsigma-1}dt$, homogeneous of degree $1+\varsigma$. For $\max(n',\bar n)=1$ the quotient is bounded, since the denominator vanishes only for $n'=\bar n$, where both vanish of second order. So in general it is at most $C\max(n',\bar n)^\varsigma\le C$.
\item[($\beta$)] $\big|p'-\bar p-\frac{dp}{dn}(\bar n)(n'-\bar n)\big|\le C\mathcal H(n',\bar n)$, because $\frac{d^2p}{dn^2}=\frac{dh}{dn}+n\frac{d^2h}{dn^2}$ is at most $C\frac{dh}{dn}$ in absolute value.
\end{itemize}

\emph{(2).} We estimate the terms of \eqref{eq:un-div}. In the first one $h'\lambda-\bar h=h'(\lambda-1)+(h'-h(\bar n))+m$. Here $w'(\lambda-1)|y|\le w'|y|^2$; $n'|h'-h(\bar n)||y|\le C\big(w'|y|^2+n'(h'-h(\bar n))^2\big)$, and we use ($\alpha$); $n'm|y|\le C(w'|y|^2+n'm)$. The second one is at most $Cn'|y|(D+m)\le C(w'|y|^2+D^2+n'm)$. The third is clear. The fourth is ($\beta$); note that $\bar n=\bar c_s=0$ where $\bar h\le h_s$. For the fifth, $n'(\lambda-1)\le Cw'|y|^2$, as $h'\ge h_s>0$. The last one is at most $C(|n'-\bar n|+n'(\lambda-1))(D+m)$, and $|n'-\bar n|m=n'm$. By \eqref{eq:un-surfcoercive} $\mathcal R\le C(\mathcal Q+D^2)$.

\emph{(3).} For $\frac34\le|x|\le\frac78$ the weak fluid is given by $h''=\bar h(\Psi(t,x))$ and $\bar u(\Psi(t,x))$. The first bracket of $\mathcal Q$ is $p(\bar h)-p(h'')-n(h'')(\bar h-h'')$, also if $n'=0$. As a function of $\bar h\in(0,\infty)$, $p$ is $C^{1,1}$ with the derivative $n$. So this bracket is at most $C|Z|^2$, and the second term of $\mathcal Q$ is at most $C|\bar u(\Psi)-v|^2\le C(|Z|^2+|\partial Z|^2)$. If $\mathcal Q=0$, then $n'=\bar n$ and $w'|y|^2=0$, so the fluids are equal.

This completes the proof of Theorem~\ref{thm:un-local}. \qed

\subsection{From local to global}\label{sec:un-global}
We follow Choquet-Bruhat and Geroch \cite{ChoquetBruhatGeroch1969} and Sbierski \cite{Sbierski2016}. The metrics are only $C^{1,1}$, so we list the facts on causality that we quote. Let $N$ be a manifold with a $C^{1,1}$ metric. By $x\ll y$ and $x\le y$ we mean $y\in I^+(x)$ and $y\in J^+(x)$.
\begin{itemize}
\item[(C1)] Every point has arbitrarily small convex neighbourhoods. In them the exponential maps $\exp_y$ are bi-Lipschitz homeomorphisms \cite[Theorem~4.1]{KunzingerSteinbauerStojkovic2014}, \cite[Theorem~4]{Minguzzi2015}.
\item[(C2)] In a convex neighbourhood the function $x\mapsto g(\exp_q^{-1}x,\exp_q^{-1}x)$ is of class $C^{1,1}$, and its differential is $2g(\xi,\cdot)$ with the end velocity $\xi$ at $x$ of the geodesic from $q$ to $x$ with parameter in $[0,1]$. If there is a causal curve from $q$ to $x$ in this neighbourhood, this geodesic is causal, and up to the parametrisation it is the only longest causal curve from $q$ to $x$ in it \cite[Theorems~5 and~6]{Minguzzi2015}.
\item[(C3)] $x\le y\ll z$ and $x\ll y\le z$ imply $x\ll z$; the relation $\ll$ is open; $J^\pm(A)\subset\overline{I^\pm(A)}$ \cite[Proposition~3.6, Corollaries~3.12 and~3.16]{KunzingerEtAl2014}.
\item[(C4)] Let $N$ have a Cauchy surface. Then $N$ is strongly causal; the relation $\le$ is closed; $J^+(K_1)\cap J^-(K_2)$ is compact for compact sets $K_1,K_2$; an inextendible causal curve leaves every compact set; there is a smooth function with timelike differential that increases to the future, a \emph{time function}; two points $x\le y$ are joined by a longest causal curve \cite[Propositions~5.6, 3.3, Corollary~3.4, Proposition~3.5, Corollary~5.8, Proposition~6.4]{Saemann2016}.
\item[(C5)] If $S_0$ is a Cauchy surface, then $J^-(x)\cap J^+(S_0)$ and $J^-(x)\cap S_0$ are compact.
\end{itemize}
For (C5) note that $J^+(S_0)$ is closed, as its complement $J^-(S_0)\setminus S_0$ is open \cite[Lemma~2.8]{Paper2}. Suppose that $y_j\in J^-(x)\cap J^+(S_0)$ has no convergent subsequence. Causal curves from $x$ to $y_j$ then leave every compact set, and by \cite[Lemma~2.9]{Paper2} they have a limit curve from $x$ to the past without endpoint. It stays in $J^+(S_0)$, but, continued to the future, it is inextendible and enters $J^-(S_0)\setminus S_0$, a contradiction.

A subset $W$ is a \emph{past set} if $J^-(W)\subset W$. In a weak development $N$ let $N^-=P^-\setminus S_0=I^-(S_0)$. This is the same open set in all weak developments.

Let $M$ be a strong and $N$ a weak development of the same strong data.

\step{Step 1: common parts.} A \emph{common part} is a pair $(W,\psi)$ of an open past set $W\subset M$ with $M^-\subset W$ and an injective isometric $C^2$ map $\psi:W\to N$ that carries fluid to fluid and is the identity on $M^-$. One example is $W=M^-$.

\emph{(a) $\psi(W)$ is a past set of $N$.} Let $c'$ be a causal curve from $\psi(x)$ to the past. As long as it runs in the open set $\psi(W)$, $c=\psi^{-1}\circ c'$ is a causal curve in $J^-(x)\subset W$. If $c$ enters $M^-$, then from there on $c'$ stays in $N^-\subset\psi(W)$. Suppose that $c'$ leaves $\psi(W)$ before that, first at the parameter $t_*$. For $t<t_*$ $c(t)$ lies in the compact set $J^-(x)\cap J^+(S_0)\subset W$. So there are $t_j\to t_*$ with $c(t_j)\to x_*\in W$, and $c'(t_*)=\psi(x_*)\in\psi(W)$, a contradiction.

\emph{(b) Two common parts $(W_1,\psi_1)$, $(W_2,\psi_2)$ agree on $W_1\cap W_2$}, by (U) along a timelike curve to the past until $M^-$, which stays in $W_1\cap W_2$.

\emph{(c) The union $(U,\psi)$ of all common parts is a common part.} We have to show that $\psi$ is injective. Let $\psi_1(x)=\psi_2(y)$. A timelike curve from this point to the past until $N^-$ lies in $\psi_1(W_1)\cap\psi_2(W_2)$ by (a), and along it $\psi_1^{-1}=\psi_2^{-1}$ by (U). So $x=y$.

\step{Step 2: corresponding boundary points.} We say that $p\in\partial U$ and $p'\in N\setminus\psi(U)$ \emph{correspond} if there are $x_j\in U$ with $x_j\to p$ and $\psi(x_j)\to p'$. Suppose that there are such points. By (C3) $I^-(p)\subset U$ and $I^-(p')\subset\psi(U)$.

\emph{(a) For $y\in U$, $y\ll p$ if and only if $\psi(y)\ll p'$.} Let $y\ll x\ll p$. Then $x\ll x_j$ for large $j$, and since $U$ is a past set, $\psi(x)\ll\psi(x_j)$. So $\psi(x)\le p'$ and $\psi(y)\ll p'$. The converse is proved in the same way.

\emph{(b) If a timelike curve $c$ in $U$ ends at $p$, then $\psi\circ c$ ends at $p'$.} Let $\mathcal V'$ be a neighbourhood of $p'$. By (C4) there is $x'\ll p'$ with $J^+(x')\cap J^-(p')\subset\mathcal V'$, and $x=\psi^{-1}(x')\ll p$ by (a). So $c$ is finally in $I^+(x)\cap I^-(p)$, and $\psi\circ c$ in $\mathcal V'$.

\emph{(c) There is a bi-Lipschitz homeomorphism $\hat\psi$ of a neighbourhood of $p$ onto a neighbourhood of $p'$ that is equal to $\psi$ in $U$, and every point of $\partial U$ near $p$ has a corresponding point.} Let $c$ be a timelike geodesic in $I^-(p)\subset U$ that ends at $p$, and $y$ a point of $c$ close to $p$. By (b) $\psi\circ c$ is a geodesic that ends at $p'$. In convex neighbourhoods of $p$ and $p'$ let $\hat\psi=\exp_{\psi(y)}\circ\,d\psi(y)\circ\exp_y^{-1}$. If $x\in U$ is near $p$, the geodesic from $y$ to $x$ is timelike, so it lies in $J^-(x)\subset U$, and $\hat\psi(x)=\psi(x)$. Now let $x_j\in U$ and $x_j\to x\in\partial U$. Then $\psi(x_j)\to\hat\psi(x)$. If this were a point $\psi(x')$ with $x'\in U$, then $x_j\to x'$, and $x=x'\in U$, a contradiction.

\emph{(d) Every $x\in\partial U\cap J^-(p)$ has a corresponding point.} If $x\in S_0$, then $x$ itself is one, because $\psi=\id$ on $M^-$, and it is not in $\psi(U)$, as in (c). Otherwise $x$ lies in the future of $S_0$. Take $y_j\ll x$ on a timelike curve with $y_j\to x$. Then $y_j\ll p$, and by (a) the points $\psi(y_j)$ lie in $J^-(p')\cap J^+(S_0)$ for large $j$, which is compact. Limit points are not in $\psi(U)$, as in (c).

\step{Step 3: a point at which $\partial U$ is not null.} The set $\partial U\cap J^-(p)$ is contained in $J^+(S_0)$, so it is compact. Let $\hat p$ be a point of it where a time function is smallest. Then
\begin{equation}\label{eq:un-phat}
J^-(\hat p)\setminus\{\hat p\}\subset U,
\end{equation}
because $J^-(\hat p)\subset\overline{I^-(\hat p)}\subset\overline U$, and a point $x\ne\hat p$ of $\partial U\cap J^-(\hat p)$ would have a smaller time. Let $\mathcal V$ be a convex neighbourhood of $\hat p$ in which all points of $\partial U$ have corresponding points, and $\mathcal V_1\subset\mathcal V$ a neighbourhood of $\hat p$ such that causal curves with endpoints in $\mathcal V_1$ stay in $\mathcal V$. There is a point $\bar q\gg\hat p$ in $\mathcal V_1$ with
\[
\mathcal A:=J^-(\bar q)\setminus U\subset\mathcal V_1 .
\]
Otherwise there are $\bar q_j\to\hat p$ and $x_j\in J^-(\bar q_j)\setminus(U\cup\mathcal V_1)$. As $M^-\subset U$, these $x_j$ lie in a compact set, and a limit point is in $J^-(\hat p)\setminus(U\cup\mathcal V_1)$, against \eqref{eq:un-phat}. The set $\mathcal A$ is compact and contains $\hat p$. For $x\in\mathcal A$ let $L(x)$ be the length of the longest causal curve from $x$ to $\bar q$. By (C2) $L(x)^2=-g(\exp_{\bar q}^{-1}x,\exp_{\bar q}^{-1}x)$, so $L$ is continuous. Let $\tilde p\in\mathcal A$ be a point where $L$ is largest. Then $L(\tilde p)\ge L(\hat p)>0$, and $\tilde p\in\partial U$, for otherwise there would be points $x\ll\tilde p$ in $\mathcal A$ with larger $L$. Near $\tilde p$ every point $x$ with $L(x)>L(\tilde p)$ belongs to $U$. By (C2) $L$ is there of class $C^{1,1}$, with a timelike differential, and it decreases to the future. In a chart let
\[
f(x)=-dL(\tilde p)(x-\tilde p)+C'|x-\tilde p|^2 .
\]
If $C'$ is large, $L(\tilde p)-L(x)<f(x)$ for $x\ne\tilde p$ near $\tilde p$. So $f$ is smooth, near $\tilde p$ $df$ is timelike and $f$ increases to the future, and
\begin{equation}\label{eq:un-f}
\{f\le0\}\setminus\{\tilde p\}\subset U\qquad\text{near }\tilde p .
\end{equation}

\step{Step 4: a larger common part.} By Step~2(c) at $\tilde p$ and by \eqref{eq:un-f}, $\psi$ satisfies on $\{f\le0\}$ the hypotheses of Theorem~\ref{thm:un-local}, with $\psi(\tilde p):=\hat\psi(\tilde p)$. So there is an injective isometric map $\Phi$ of a coordinate ball $B_\varrho(\tilde p)$ into $N$ that carries fluid to fluid and is equal to $\psi$ on $\{f\le0\}\setminus\{\tilde p\}$. Let $\mathcal N=\{x\in B_{\varrho/2}(\tilde p):f(x)<\varsigma_0\}$. If $\varsigma_0>0$ is small, then $\mathcal N\setminus U\subset B_{\varrho/4}(\tilde p)$, by \eqref{eq:un-f} and compactness.

\emph{$U\cup\mathcal N$ is a past set.} Along a causal curve from a point of $\mathcal N$ to the past $f$ decreases. So before it enters $U$ it stays in $\mathcal N\setminus U\subset B_{\varrho/4}(\tilde p)$.

\emph{$\Phi=\psi$ on $\mathcal N\cap U$.} If $\varsigma_0$ is small, the integral curve of the past directed gradient of $f$ that starts at such a point reaches $\{f<0\}$ within $B_\varrho(\tilde p)$, and it stays in $U$. Use (U).

So $\psi$ and $\Phi$ together are an isometric map $\psi_1$ on $U\cup\mathcal N$. \emph{It is injective.} Let $\psi_1(x)=\psi_1(y)$. Let $c$ be a past directed timelike geodesic from $x$, and $c_1$ the geodesic from $y$ with $d\psi_1(\dot c_1(0))=d\psi_1(\dot c(0))$, both inextendible in $M$. They stay in $U\cup\mathcal N$ and enter $M^-$, and $\psi_1\circ c=\psi_1\circ c_1$ on the common interval of the parameter. We may assume that the interval of $c$ is not longer than that of $c_1$. Let $c(t)\in M^-$. Suppose that $c_1(t)\in J^+(S_0)$. Then $c_1$ meets $S_0$ at some $t_1\ge t$, and $\psi_1(c_1(t_1))=c_1(t_1)\in S_0$. But $\psi_1\circ c_1$ is in $N^-$ at the parameter $t$, since $\psi_1(c_1(t))=\psi_1(c(t))=c(t)$, and it stays there. This is a contradiction. So $c_1(t)\in M^-$ and $c_1(t)=c(t)$, with the same velocity. Hence $c=c_1$ and $x=y$.

So $(U\cup\mathcal N,\psi_1)$ is a common part that contains $\tilde p\notin U$. This contradicts the definition of $U$. We have proved: \emph{there are no corresponding boundary points.}

\step{Step 5: the union.} In particular $S_0\subset U$, since a point of $S_0\setminus U$ corresponds to itself. Let $\mathcal X$ be the disjoint union of $M$ and $N$ with $x$ and $\psi(x)$ identified for $x\in U$. By Step~4 it is Hausdorff. So it is a manifold with a $C^{1,1}$ metric, and it is a weak solution, because this is a local property. $M$ and $N$ are past sets of $\mathcal X$: a causal curve that leaves $N$ to the past would run in $U$ and then leave $\psi(U)$ inside $M$, but $U$ is a past set of $M$; in the same way for $M$ with Step~1(a).

\emph{$S_0$ is a Cauchy surface of $\mathcal X$.} Let $c$ be an inextendible causal curve. If it has a point $x\in J^+(S_0)$, say in $M$, its part before $x$ lies in $M$ and is inextendible to the past there, so it meets $S_0$. If it has no such point, it is an inextendible curve of $M$ in $M^-$, which is impossible. If it met $S_0$ twice, its part before the second meeting would lie in the past set $N$, where $S_0$ is a Cauchy surface; this is impossible, too.

So we have shown:
\begin{equation}\label{eq:un-union}
\text{$M$ and $N$ are contained in a common weak development.}
\end{equation}
If $N$ is maximal, then $N=\mathcal X$, and $M$ is contained in $N$. The embedding is unique by Step~1(b).

\step{Step 6: maximal developments.} The following holds for arbitrary data. Embeddings of weak developments are unique, by (U) along timelike curves to the past, and their images are past sets, as in Step~1(a). Let a family of weak developments be given that is totally ordered by inclusion. Its union $\mathcal X$ is Hausdorff, since two points lie in one member. A causal curve of $\mathcal X$, followed to the past from a point of a member, stays in this member. So $S_0$ is a Cauchy surface of $\mathcal X$, as in Step~5. \emph{$\mathcal X$ has a countable basis.} Let $\mathcal T$ be the set of all vectors $\xi$ at points of $P^-\setminus S_0$ for which $\exp\xi$ is defined in $\mathcal X$. This is an open subset of the tangent bundle of $P^-\setminus S_0$, so it has a countable basis, and $\exp$ is continuous on it. Every $x\in\mathcal X$ lies in a member, and there it is the end of a longest causal curve that starts at a point $y\ll x$ of $P^-\setminus S_0$. By (C2) this curve is a geodesic. So $\mathcal X$ is a continuous image of $\mathcal T$. Hence every open covering of $\mathcal X$ has a countable subcovering, in particular one by charts. So $\mathcal X$ is a weak development. Manifolds with a countable basis have at most the cardinality of the continuum. So the isometry classes of weak developments form a set, and Zorn's lemma gives a maximal weak development that contains a given one. This and \eqref{eq:un-union} prove Theorem~\ref{thm:un-max}(i). \qed

\subsection{What all maximal developments have in common}\label{sec:un-common}

\step{Proof of Theorem~\ref{thm:un-max}(ii), (iii), (iv).}
Let $N$ be a maximal weak development, and $\operatorname{Sing}=\operatorname{Sing}(N)$. As $P$ is strong, $\operatorname{Sing}\subset J^+(S_0)$. \emph{$J^+(\operatorname{Sing})$ is closed.} Let $x_j\to x$ with $x_j\ge y_j\in\operatorname{Sing}$, and $\hat x\gg x$. For large $j$ the points $y_j$ lie in the compact set $J^-(\hat x)\cap J^+(S_0)$, and a limit point $y$ of them is in $\operatorname{Sing}$ and satisfies $y\le x$. So $\mathfrak D(N)$ is open, and it is a past set. $P$ is a strong development. By (i) it is contained in $N$, so a neighbourhood of $S_0$ in $N$ is strong and $S_0\cap\operatorname{Sing}=\emptyset$. As $P$ is strong, all points of $P^-\setminus S_0$ are strong points, too. Hence $P^-\subset\mathfrak D(N)$. As in \cite[Proposition~2.11]{Paper2} $S_0$ is a Cauchy surface of $\mathfrak D(N)$, because causal curves in $\mathfrak D(N)$, followed to the past, stay there. So $\mathfrak D(N)$ is a strong development. Let $M$ be any strong development. By (i) it is contained in $N$. Its image is a past set in which $N$ is strong. So it does not meet $J^+(\operatorname{Sing})$, and $M$ is contained in $\mathfrak D(N)$. If $N'$ is another maximal weak development, $\mathfrak D(N)$ and $\mathfrak D(N')$ are thus contained in each other, and by (U) the compositions of the embeddings are the identity. This proves (ii).

If $\operatorname{Sing}(N)=\emptyset$, then $N=\mathfrak D(N)$ is a strong development, so it is contained in every maximal weak development $N'$. As $N$ is maximal, $N'$ is isometric to it. This is (iii).

(iv) A $C^\infty$ development with $\eps>\eps_s$, or for a gas, is strong. So the proof of (ii) applies if $\operatorname{Sing}(N)$ is replaced by the set of all points that have no neighbourhood in which metric and fluid are $C^\infty$ in suitable $C^{2,1}$ charts, with $\eps>\eps_s$. The changes between two such charts are $C^\infty$ by \eqref{eq:un-isom}, so $\mathfrak D(N)$ is a $C^\infty$ development, and it contains every other one. Let $\mathcal M$ be the maximal development of \cite{ChoquetBruhatGeroch1969}. It contains $P$ and $\mathfrak D(N)$, by maps that are the identity near $S_0$. Conversely $P^-\cup J^+_{\mathcal M}(S_0)$ is a $C^\infty$ development in our sense, so it is contained in $\mathfrak D(N)$. By (U) the futures of $S_0$ in both are isometric. \qed

\step{Proof of Theorem~\ref{thm:un-sharp}(i).} Let $N$ be a maximal weak development that contains $M$; it exists by Theorem~\ref{thm:un-max}(i). $M$ is a past set of $N$. So $J^+(\operatorname{Sing}(N))\cap M$ is the causal future in $M$ of the set $\operatorname{Sing}(N)\cap M$. By (b) $X\subset\operatorname{Sing}(N)$, because near a point where $N$ is strong $T$, for a gas $(n,s,u)$, is Lipschitz. By (a) $\operatorname{Sing}(N)\cap M\subset J^+(X)$. Together $J^+(\operatorname{Sing}(N))\cap M=J^+(X)\cap M$, that is, $\mathfrak D(N)\cap M=M\setminus J^+(X)$. By Theorem~\ref{thm:un-max}(ii) $\mathfrak D(N)$ is contained in every maximal weak development. \qed

\medskip
Condition (c) implies (b): at a shock point of a radiation fluid $\eps$ jumps, and $-\eps$ is an eigenvalue of $T^a{}_b$; for a gas $s$ jumps.

\subsection{Sharpness}\label{sec:un-sharp}

\begin{lemma}[a changed cell is seen]\label{lem:un-cell}
Let $\mathcal B$ be a manifold and $O\subset\mathcal B$ an open set such that every point of $\partial O$ is a limit of points of $\mathcal B\setminus\overline O$. Let $(g_1,p_1,\dots)$ and $(g_2,p_2,\dots)$ be two solutions of Einstein's equations on $\mathcal B$ with metrics of class $C^{1,1}$ and perfect fluids, equal outside $O$, such that $p_1$ and $p_2$ are continuous in $O$ and have different limits at a point $x_0\in\partial O$ from $O$. Let $\hat N$ be a manifold with a $C^{1,1}$ metric that contains $(\mathcal B,g_2)$ as an open part. Then there is no injective isometric $C^2$ map $\chi:(\mathcal B,g_1)\to\hat N$ that is the identity on $\mathcal B\setminus\overline O$.
\end{lemma}

\begin{proof}
Suppose that there is one. By continuity $\chi=\id$ on $\partial O$. So for $x\in O$ near $x_0$ the point $\chi(x)$ is near $x_0$, hence in $\mathcal B$. As $\chi$ is injective, it is in $O$. The map $\chi$ carries $G[g_1]$ to $G[g_2]$ almost everywhere, and so the pressures, which are the threefold eigenvalues of $T^a{}_b$. By continuity $p_2(\chi(x))=p_1(x)$ for all $x\in O$ near $x_0$. For $x\to x_0$ also $\chi(x)\to x_0$, a contradiction.
\end{proof}

\step{Proof of Theorem~\ref{thm:un-sharp}(ii).} There are points $x\in W$ and $y\in X$ with $y\le x$. As $W$ is a past set, $y\in W$. As $M$ is a past set of $N$, $W\cap M$ is an open past set of $M$. By (c) there is a shock point $q\in W\cap M$ in the future of $S_0$, for a gas with (W). Let $\Uc$ be a neighbourhood of $q$ in $M$ with compact closure in $W\cap(M\setminus P^-)$. We apply \cite[Theorem~3.7]{Paper2}, which changes the solution only in $\Uc$, to $M$, $q$, $\Uc$, with one burst: there is a weak solution $(M,g_1)$ that is equal to $(M,g)$ outside an open cell $O$ with compact closure $\overline O\subset\Uc$ and for which $S_0$ is a Cauchy surface. \textup{(}There $S_0$ is smooth, but the proof, \cite[Lemma~2.10]{Paper2}, needs only that $S_0$ is of class $C^1$.\textup{)} So it is a weak development of the same data. In $O$ the pressures $p$ of $g$ and $p_1$ of $g_1$ are continuous up to $\partial O$, and $p_1<p$ on $\overline O$. In suitable coordinates $\overline O$ is a closed cylinder. Let $N_1$ be a maximal weak development that contains $(M,g_1)$. Suppose that there is an injective isometric $C^2$ map $\chi:W\to N_1$ that is the identity on $W\cap P^-$.

Let $x_0\in\overline O$ be a point where a time function of $(M,g)$ is smallest. A timelike curve from $x_0$ to the past until $M^-$ lies in $W\cap M$ and meets $\overline O$ only in $x_0$. Let $\mathcal B\subset W\cap M$ be a small ball around $x_0$ in the coordinates mentioned. Then $\mathcal B\setminus\overline O$ is connected. Outside $\overline O$ the metrics $g$ and $g_1$ are the same. So by (U) $\chi$ is the identity along the curve and on $\mathcal B\setminus\overline O$. This contradicts Lemma~\ref{lem:un-cell} for $\mathcal B$, $O\cap\mathcal B$ and the solutions $g$ and $g_1$ in place of $g_1$ and $g_2$. So $N_1$ does not contain $W$. \qed

\step{Proof of Theorem~\ref{thm:un-sharp}(iii).} Let $q\in M\setminus P^-$ be a shock point, for a gas with (W), $M_0$ the component of $M$ that contains it, and let $(M,g_A)$, $A\subset\NN$, be the solutions of \cite[Theorem~3.7]{Paper2} with the cells $O_1,O_2,\dots$ in a neighbourhood of $q$, for which $S_0$ is a Cauchy surface. Let $N_A$ be a maximal weak development that contains $(M,g_A)$. Let $A\ne A'$, and let $\xi$ be an isometry of $N_A$ onto $N_{A'}$ that is the identity on $P^-$. Exchanging $A$ and $A'$ if necessary, we find $j\in A\setminus A'$. The set $M_0\setminus\overline{\bigcup_iO_i}$ is connected \cite[Section~3.6]{Paper2} and meets $P^-$, and on it all $g_A$ are equal. So $\xi$ is the identity there by (U). Let $x_0\in\partial O_j$, and let $\mathcal B\subset M_0$ be a small ball around $x_0$ whose closure does not contain $q$ and meets no other $\overline{O_i}$. The restriction of $\xi$ to $\mathcal B$ contradicts Lemma~\ref{lem:un-cell} for $O_j\cap\mathcal B$, $g_A$ and $g_{A'}$, because $g_{A'}=g$ in $O_j$, and there the pressure is different. \qed

\begin{remark}\label{rem:un-countable}
Countably many maximal weak developments suffice in (ii). As $X$ has a countable dense subset, there are neighbourhoods $\Uc_1,\Uc_2,\dots$ of shock points as in (c), with compact closures, such that every neighbourhood of every point of $X$ contains one of these closures. The proof above gives for each $i$ a maximal weak development $N_i$, with a burst in $\Uc_i$, that does not contain $W$ if $\overline{\Uc_i}\subset W$. So for every $W$ as in (ii) one of the $N_i$ does not contain $W$.
\end{remark}

\step{Proof of Corollary~\ref{cor:un-A}.} The data are $C^\infty$ with $\eps>0$, so they are strong. In the case of \cite[Theorem~A(iii)]{Paper2} the initial surface is the smaller shell $S'$. By Lemma~\ref{lem:un-past} $P^-\cup M$ is a weak development, and maximal future developments in the wide sense correspond to maximal weak developments. The sphere $X$ is compact. By \cite[Theorem~A, Theorem~5.6(i), (ii) and Theorem~5.3(ii)]{Paper2} $M$ is $C^\infty$ with $\eps>0$ outside $J^+(X)$, the shock starts on $X$, and all its later points are shock points. This is (a) and (c). For the second statement let $W=D'\cup(P^-\setminus S_0)$. This is an open past set of $P^-\cup N^+$. An embedding of $D'$ in a maximal future development is continued by the identity on $P^-$, as in Lemma~\ref{lem:un-past}(ii). So Theorem~\ref{thm:un-sharp} gives all statements on radiation.

For the solutions of \cite[Theorem~C]{Paper2} on a $C^\infty$ background the same references give (a), and (b) holds because $\eps$ jumps at the shock. Now let the background be a static star as in the corollary. By \cite[Theorem~5.6]{Paper2} $M$ is $C^\infty$ in the star outside $J^+(X)$, and it is unchanged near the surface and outside. So (a) holds by Lemma~\ref{lem:un-star}, and (b) as before. The data are strong: inside the star they are $C^\infty$ with $\eps>0$ and have a $C^\infty$ solution on both sides of $S_0$, and near the surface and outside they are those of the static solution. In a shell inside the star, near its surface, both are $C^\infty$ solutions with the same data. So they are isometric near $S_0$ there, and together they form a strong solution $P$ on a neighbourhood of $S_0$. If this neighbourhood is small enough, $S_0$ is a Cauchy surface of it, by the proof of \cite[Lemma~2.14]{Paper2} for both sides of $S_0$. \qed

\subsection{The entropy inequality is needed}\label{sec:un-entropy}

\begin{proposition}\label{prop:un-entropy}
Let $p=\eps/3$, and let $(M,g)$ be a $C^\infty$ solution with $\eps>0$ and with a smooth spacelike Cauchy surface $S_0$. Let $\Uc$ be a non-empty open set in the future or in the past of $S_0$, and $0<y<1$. There are an open cell $O$ with compact closure in $\Uc$ and a metric $\tilde g$ of class $C^{1,1}$ on $M$ for which $S_0$ is a Cauchy surface, and which satisfies Einstein's equations almost everywhere for a radiation fluid with bounded velocity. Outside $O$ it is equal to $g$, fluid included, and in $O$ its pressure is $y^4p$. Moreover:
\begin{enumerate}
\item If $\Uc$ lies in the future of $S_0$, there is no manifold with a $C^{1,1}$ metric in which both $(M,g)$ and $(M,\tilde g)$ can be embedded by injective isometric $C^2$ maps that agree near $S_0$.
\item If $\Uc$ lies in the past of $S_0$, there is an open set $M_1\subset M$ that contains $O$ and $J^+(S_0)$, such that $(M_1,\tilde g)$ is a weak solution, the entropy inequality included, with the Cauchy surface $S_0$. Again $(M,g)$ and $(M_1,\tilde g)$ have no common extension in the sense of \textup{(i)}.
\end{enumerate}
\end{proposition}

So without the entropy inequality Theorem~\ref{thm:un-max} is false for \emph{every} $C^\infty$ solution for radiation with $\eps>0$, and with it there is no uniqueness to the past.

\begin{proof}
Let $\mathsf t$ be a time function of $(M,g)$ as in (C4), $q_0\in\Uc$ and $t_1=\mathsf t(q_0)$. We use the construction of \cite[Sections~3.4 and~3.5]{Paper2} for radiation with one cell and with the surface $\{\mathsf t=t_1\}$ in place of the shock. Let $\overline{B_0}\subset\{\mathsf t=t_1\}$ be a small closed ball around $q_0$, and let $O$ consist of the streamlines that start in $B_0$, for the proper times $0<\sv<\sv_1$. For small $\sv_1$ the closure of $O$ is in $\Uc$, and in the smooth coordinates $(\zeta,\sv)$, $\zeta\in\overline{B_0}$, the flux is $\sg\,nu=j(\zeta)\,\partial_{\sv}$ with $j>0$. Choose $\theta$ with \cite[(3.7)]{Paper2}, that is, $y^3<1-\theta<\frac12y(3+y^4)^{1/2}$; this is possible for every $y\in(0,1)$. Then $(g,(1-\theta)nu,y^4p)$ is a strict subsolution on $O$, and as in \cite[Section~3.5]{Paper2} one obtains $\tilde g$, arbitrarily close to $g$ in $C^1$. In that section the shock is used only for the entropy. Here nothing is produced at the start of the cell, and the entropy current of $\tilde g$ has the divergence
\begin{equation}\label{eq:un-debt}
\theta\,j(\zeta)\,1_{B_0}(\zeta)\,\big[\delta(\sv-\sv_1)-\delta(\sv)\big].
\end{equation}
If $\tilde g$ is close to $g$, $S_0$ is a Cauchy surface for $\tilde g$ by \cite[Lemma~2.10]{Paper2} or its time-reversed form, and $d\mathsf t$ is timelike for $\tilde g$.

(i) Let $\iota,\iota_1$ be such embeddings of $(M,g)$ and $(M,\tilde g)$ in $\hat N$. Let $x_0\in\overline O$ be a point where $\mathsf t$ is smallest. As in the proof of Theorem~\ref{thm:un-sharp}(ii), with a timelike curve from $x_0$ to $S_0$, $\iota=\iota_1$ on $\mathcal B\setminus\overline O$ for a small ball $\mathcal B$ around $x_0$. We identify $\mathcal B$ with $\iota_1(\mathcal B)$. Then $\iota$ contradicts Lemma~\ref{lem:un-cell}.

(ii) Let $M_1=M\setminus J^-(\overline{B_0})$, where $J^-$ is formed with $\tilde g$. The set that is removed is closed and lies in $\{\mathsf t\le t_1\}$ and in the past of $S_0$. So $M_1$ is open and contains $O$ and $J^+(S_0)$. By \eqref{eq:un-debt} entropy is not destroyed in $M_1$. $M_1$ contains with a point its causal future. Let $c$ be an inextendible causal curve of $M_1$. It has no future endpoint in $M$, since such a point would be in $M_1$. So if $c$ has a point in $J^-(S_0)$, it meets $S_0$. Otherwise it lies in $J^+(S_0)\setminus S_0$, a past endpoint in $M$ would lie in $J^+(S_0)\subset M_1$, so $c$ is inextendible in $M$ and meets $S_0$, a contradiction. It meets $S_0$ only once, as in $M$. The proof that there is no common extension is that of (i), with a point $x_0$ where $\mathsf t$ is largest and a timelike curve from it to the future until $S_0$.
\end{proof}

\subsection{Data that are singular somewhere on the initial surface}\label{sec:un-weakdata}
The data may fail to be strong at some points of $S_0$. An example is a static star whose law does not satisfy the condition in (B), for instance a star that consists of a liquid, $\eps_s>0$. Then uniqueness holds away from the influence of these points. For arbitrary data and a weak development $N$ let
\[
\mathfrak D^+(N)=\{x\in J^+(S_0):J^-(x)\cap J^+(S_0)\cap\operatorname{Sing}(N)=\emptyset\}.
\]
For strong data and maximal $N$ this is $\mathfrak D(N)\cap J^+(S_0)$.

\begin{theorem}\label{thm:un-weakdata}
Let $N$ and $N'$ be maximal weak developments of the same data, for a law \eqref{eq:un-L} or a gas \eqref{eq:un-G}. Then $S_0\cap\operatorname{Sing}(N)=S_0\cap\operatorname{Sing}(N')$, and there is exactly one isometry of $\mathfrak D^+(N)$ onto $\mathfrak D^+(N')$ that carries fluid to fluid and is the identity on $S_0\setminus\operatorname{Sing}(N)$.
\end{theorem}

\begin{corollary}\label{cor:un-star}
Let $M$ be a solution of \cite[Theorem~5.6]{Paper2} on the background of a static star in vacuum, for any law \eqref{eq:un-L} with $c_s<1$ that is $C^\infty$ for $\eps>\eps_s$, and let $X$ be the sphere on which its shock begins. Every maximal future development in the wide sense contains all points of $M$ whose causal past meets neither $X$ nor the surface of the star on $S_0$.
\end{corollary}

\begin{proof}[Proof of the corollary]
As in the proof of Corollary~\ref{cor:un-A}, the data are induced by a weak solution $P$. Let $N$ be a maximal weak development that contains $P^-\cup M$. The solution $M$ is strong outside $J^+(X)$ and the surface of the star. This surface is static, so its points lie in the future of its points on $S_0$. Hence the points in question are in $\mathfrak D^+(N)$.
\end{proof}

Theorem~\ref{thm:un-weakdata} follows from a version of Theorem~\ref{thm:un-max}(i) for a part of the initial surface.

\begin{proposition}\label{prop:un-part}
Let data on $S_0$ be given, and $S_r\subset S_0$ open. Let $M$ be a strong solution with the Cauchy surface $S_r$, such that $P_r^-:=J^-_M(S_r)$ is a relatively open part of $P^-$, metric and fluid included. Let $N$ be a weak development of the data on $S_0$. There is a weak development $\mathcal X$ of these data that contains $N$ and into which $M$ is embedded by a map $\Phi$ that is the identity on $P_r^-$. For every $x\in J_M^+(S_r)$ one has $J^-(\Phi(x))\cap J^+(S_0)\subset\Phi(J_M^+(S_r))$. The map $\Phi$ is unique. If $N$ is maximal, $\mathcal X=N$.
\end{proposition}

\begin{proof}
Let $D_r=\{x\in J^+_N(S_0):J^-(x)\cap S_0\subset S_r\}$. This set is relatively open in $J^+(S_0)$, because for $\hat x\gg x$, $\hat x\to x$, the compact sets $J^-(\hat x)\cap S_0$ shrink to $J^-(x)\cap S_0$. \emph{$N_r:=P_r^-\cup D_r$ is a weak development of the data on $S_r$, with the past $P_r^-$.} It is open in $N$. Let $c$ be an inextendible causal curve of $N_r$. If it has a point $x\in D_r$, then to the past it stays in the compact set $J^-(x)\cap J^+(S_0)\subset D_r$ until it meets $S_0$, in $S_r$. Otherwise it lies in $P_r^-\setminus S_r$ and is inextendible in $M$, because $P_r^-$ is closed in $M$; so it meets $S_r$, a contradiction. It meets $S_r$ only once, because $S_0$ is a Cauchy surface of $N$.

The data on $S_r$ are strong, and $M$ is a strong development of them. By Steps 1 to 4 of Section~\ref{sec:un-global} there is a largest common part $(U,\psi)$ of $M$ and $N_r$, $S_r\subset U$, and there are no corresponding boundary points in $M$ and $N_r$. \emph{There are none in $M$ and $N$ either.} Let $x_j\in U$, $x_j\to p\in M\setminus U$ and $\psi(x_j)\to p'\in N$. As $P_r^-\subset U$, $p$ and, for large $j$, $x_j$ lie in the future of $S_r$, so $p'\in J^+(S_0)$. Fix $\hat p\gg p$ in $M$, and let $K$ be the compact set $J_M^-(\hat p)\cap S_r$. For large $j$ $J^-(\psi(x_j))\cap S_0\subset K$. Indeed, a causal curve in $N$ from $\psi(x_j)$ to the past until $S_0$ lies in $D_r$, hence in the past set $\psi(U)$ of $N_r$, and its image under $\psi^{-1}$ is a causal curve from $x_j\ll\hat p$ to the same point of $S_r$. Now let $x\in S_0$ with $x\le p'$. Take $y_i\ll x$ with $y_i\to x$. Then $y_i\ll p'$, so $y_i\ll\psi(x_j)$ for some large $j$, and a timelike curve between these points meets $S_0$ in a point $y_i'\in K$. A limit point $y'\in K$ of the $y_i'$ satisfies $x\le y'$. As $S_0$ is a Cauchy surface, $x=y'\in K$. So $J^-(p')\cap S_0\subset K\subset S_r$, that is, $p'\in D_r\subset N_r$. Then $p$ and $p'$ correspond in $M$ and $N_r$, a contradiction.

So the union $\mathcal X$ of $N$ and $M$, glued along $\psi:U\to\psi(U)$, is Hausdorff and a weak solution. $N$ is a past set of $\mathcal X$, since a curve that leaves it to the past would leave the past set $U$ of $M$. A causal curve from a point of $J_M^+(S_r)$ to the past stays in $M$ until it meets $S_0$: a point of $\psi(U)$ in the future of $S_0$ lies in $D_r$, so the curve stays in $D_r$ until it meets $S_0$, and $\psi(U)$ is a past set of $N_r$ by Step~1(a). \emph{$S_0$ is a Cauchy surface of $\mathcal X$.} Let $c$ be an inextendible causal curve. If it has a point $x$ in $J_N^+(S_0)$ or in $J_M^+(S_r)$, then to the past it stays in the compact set $J_N^-(x)\cap J_N^+(S_0)$, or $J_M^-(x)\cap J_M^+(S_r)$, as long as it does not meet $S_0$. So it meets $S_0$. Otherwise it lies in $P^-\setminus S_0$ and is inextendible in $N$, a contradiction. It meets $S_0$ only once, because before a point of $S_0$ it runs in $N$. So $\mathcal X$ is a weak development, and the inclusion $\Phi$ of $M$ has the property stated for $J^-(\Phi(x))$. It is unique by (U) along timelike curves to $S_r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:un-weakdata}]
Let $S_r=S_0\setminus\operatorname{Sing}(N)$, let $\mathfrak D^-(N)$ be the set of all $x\in P^-$ for which $J^+(x)\cap P^-$ does not meet $\operatorname{Sing}(N)$, and $M=\mathfrak D^-(N)\cup\mathfrak D^+(N)$. As in Section~\ref{sec:un-common}, $\mathfrak D^\pm(N)$ are relatively open in $J^\pm(S_0)$, and they contain no points of $S_0$ except those of $S_r$. So $M$ is an open subset of $N$ in which $N$ is strong. An inextendible causal curve of $M$ through a point of $\mathfrak D^+(N)$, followed to the past, or through a point of $\mathfrak D^-(N)$, followed to the future, stays in $\mathfrak D^\pm(N)$ until it meets $S_0$. So $S_r$ is a Cauchy surface of $M$. By Proposition~\ref{prop:un-part} there is an embedding $\Phi$ of $M$ in $N'$ that is the identity on $\mathfrak D^-(N)$. The set $\Phi(\mathfrak D^+(N))$ consists of points where $N'$ is strong, and it contains with a point $x$ the set $J^-(x)\cap J^+(S_0)$. So it is contained in $\mathfrak D^+(N')$, and $S_r\subset S_0\setminus\operatorname{Sing}(N')$. Now exchange $N$ and $N'$. By (U), along timelike curves to $S_0$, the two compositions are the identity. An isometry as in the theorem preserves the direction of time, since it maps $J^+(S_0)$ to itself near $S_r$. So its differential is the identity on $S_r$, and it is unique, too.
\end{proof}

\subsection{Limits and earlier work}\label{sec:un-remarks}

\step{What is not covered.} (1) \emph{Weak metrics that are less regular than $C^{1,1}$.} The proof uses bounded curvature in \eqref{eq:un-hats} and \eqref{eq:un-ricci}. (2) \emph{Dust}, $c_s=0$: \eqref{eq:un-coercive} fails. (3) \emph{Gases with vacuum}, and surfaces of stars that do not have the regularity (B), for instance for polytropes with an index above $2$. Such points are allowed in weak solutions for a law \eqref{eq:un-L}, but they count as singular. We claim nothing about their future; uniqueness may well hold there. (4) \emph{Stability.} We prove uniqueness and no estimate for the difference of solutions with different data. (5) \emph{Other barotropic laws at the shock.} Theorem~\ref{thm:un-max} and Theorem~\ref{thm:un-sharp}(i) hold for all laws \eqref{eq:un-L}. For (ii) and (iii) one needs solutions that are changed behind a shock. Without symmetry \cite[Theorem~3.7]{Paper2} gives them for radiation and for gases with (W); for other laws we have them only behind shocks as in Sections~\ref{sec:gas} and~\ref{sec:density}. (6) \emph{Points outside $M$.} By Theorem~\ref{thm:un-sharp}(ii) no part of a maximal $N\supset M$ that meets $J^+(X)$ is common to all maximal developments. We do not know whether $N$ can be chosen such that $N\setminus J^+(X)$ is common to all: the continuation $N$ of $M$ may have further singularities that are not in the future of $X$. (7) ``Maximal'' and ``globally hyperbolic'' refer to light cones. In the literature on shocks without gravity these words refer to the sound cones, and the shock lies inside the maximal classical development \cite{Christodoulou2019,AbbresciaBlueSbierskiSpeck2025}.

\step{Earlier work.} Relative entropy goes back to Dafermos \cite{Dafermos1979} and DiPerna \cite{DiPerna1979}, see \cite{Dafermos2016}. For balance laws with a convex entropy on a \emph{given} curved spacetime, the Euler equations included, LeFloch \cite{LeFloch2013} proved weak--strong uniqueness and stability. By its abstract the strong solution need only be continuous there, and vacuum is allowed, so for a given metric this is in part stronger than what we use. See also \cite{BeigLeFloch2014}, and \cite{LeFloch2026} for elastic materials and fluids. For the Newtonian equations with a physical vacuum boundary Luo, Xin and Zeng \cite{LuoXinZeng2014} proved uniqueness of classical solutions. For Einstein's equations with matter Parlongue \cite{Parlongue2011} proved local geometric uniqueness without loss of derivatives for solutions of the same regularity. The maximal development of smooth data is due to Choquet-Bruhat and Geroch \cite{ChoquetBruhatGeroch1969}, see also \cite{Sbierski2016}. What we have not found in the literature is weak--strong uniqueness with an unknown metric and without a common gauge. Our search was short, and of \cite{LeFloch2013,LeFloch2026,Parlongue2011} we have read only the abstracts.

%% file: sections/gas.tex
\section{Ordinary gases}\label{sec:gas}

In \cite[Sections 4 and 5]{Paper2} the fluid is barotropic: one function of state is enough. In this section the fluid is a gas. The number of its particles is conserved, the entropy per particle is a further unknown, and it jumps at a shock. We show that smooth data of a gas form a shock and have a continuum of futures after that, for every ideal gas of adiabatic index between $1$ and $2$ and for the monatomic gas of kinetic theory.

\subsection{Results}\label{sec:gresults}

\emph{The gas.} The definitions of solutions, shock points, developments and isometries relative to the initial surface are those of \cite[Section 2]{Paper2}. A gas has the density $n>0$ of its particles, the entropy $s$ per particle, the temperature $\Te>0$ and a law $p=p(\eps,n)$, with $w=\eps+p$ and
\begin{equation}\label{eq:ggibbs}
n\,\Te\,ds=d\eps-\frac wn\,dn .
\end{equation}
We write $p_\eps=\frac{\partial p}{\partial\eps}\big|_n$, $p_n=\frac{\partial p}{\partial n}\big|_\eps$ and $c=c_s$ for the speed of sound. So $c^2=\frac{\partial p}{\partial\eps}\big|_s=p_\eps+\frac nw\,p_n$, and we assume $0<c<1$. Solutions satisfy Einstein's equations almost everywhere, $\nabla_a(nu^a)=0$ and $\nabla_a(s\,nu^a)\ge0$. Two conditions on a state of the gas are used. The first is genuine nonlinearity at fixed entropy,
\begin{equation}\label{eq:gG}
N:=\frac12\Big(\frac1c-c+w\,\frac{\partial c}{\partial p}\Big|_s\Big)=\frac{(\eps+p)\,p''+2p'(1-p')}{4c^3}>0,\qquad{}'=\frac\partial{\partial\eps}\Big|_s .
\end{equation}
This is \cite[(1.2)]{Paper2} on the isentropes. The second is
\begin{equation}\label{eq:gE}
-c^2<p_\eps<2-c^2 .
\end{equation}
For the \emph{ideal gas} $p=(\Gamma-1)(\eps-n)$ with $1<\Gamma<2$, where $p_\eps=\Gamma-1$, and for the \emph{monatomic gas of kinetic theory} both hold at every state (Proposition~\ref{prop:kinetic}).

\begin{theorem}[smooth data for a gas, many futures]\label{thm:gasmain}
Let the fluid be an ideal gas with any $1<\Gamma<2$ or the monatomic gas of kinetic theory.
\begin{enumerate}
\item \emph{Data on a shell.} Let $0<r_1<r_2$. Consider the spherically symmetric $C^\infty$ data on the shell $r_1\le r\le r_2$ in which the area radius $r$ increases outwards and $2m<r$. They consist of four free functions of $r$, namely the pressure, the velocity, the entropy per particle and the slope of the surface, and of the mass at $r_1$. Among them there is a set $\Oc_I$ that is open in $C^3$, has elements in every $C^0$ neighbourhood of all data on polar slices, and has the following property. For every element of $\Oc_I$ the data on a smaller open shell $S'$ have a development $M$ with a sphere $X$ such that $M$ is $C^\infty$ outside $J^+(X)$. On $X$ a shock $\Sigma$ starts with strength $0$. If $t$ is a polar time and $t=t_*$ on $X$, then the strength of the shock grows like $\sqrt{t-t_*}$ and the jump of the entropy per particle like $(t-t_*)^{3/2}$. For every sphere $\mathcal A$ of $\Sigma\setminus X$ there is a continuum of developments of the same data that are equal to $M$ outside $J^+(\mathcal A)$, metric included, and no two of which are isometric relative to $S'$.
\item \emph{Data on complete surfaces.} Let a background be given, for instance a static star of the gas with vacuum outside, or a static solution that is $C^\infty$, asymptotically flat and has $\eps>0$ on all of $\RR^3$, and let $|r-r_*|\le\delta_0$ be an admissible shell in it (see Section~\textup{\ref{sec:gopen}}). Among the spherically symmetric data that are equal to those of the background outside the shell there is a set that is open in $C^3$, has elements in every $C^0$ neighbourhood of the background data, and whose elements have all the properties in \textup{(i)}, with the complete initial surface in place of $S'$.
\end{enumerate}
\end{theorem}

All these futures obey the same law of the gas, Einstein's equations, the conservation of particles and the second law, and they are equal until after the shock has formed. For any other gas the same holds near polar data with \eqref{eq:gG} and \eqref{eq:gE} at the sphere $r=r_*$, for all $\mathcal A$ close to $X$. The precise statements are Theorems~\ref{thm:gasshell}, \ref{thm:gasglobal} and~\ref{thm:wedge}. ``Open'' means open among spherically symmetric data. For $C^\infty$ data with $n>0$ everywhere the largest part that contains its own past and is common to all \emph{maximal} futures is exactly the part that the sphere $X$ cannot influence (Theorem~\ref{thm:gsharp}).

\emph{The shock of a gas.} Behind the shock the entropy is not constant, and there is a third family of characteristics, the streamlines. One of them, $\mathcal L$, starts at the first singular sphere $X$. We show in Theorem~\ref{thm:gcusp} that every generic cusp of a smooth flow of the gas continues with exactly one shock, unique in its class, and we find the exact regularity at $\mathcal L$: if $\mathfrak q$ counts the particles outwards and $\mathfrak q=\mathfrak q_*$ on $\mathcal L$, then
\begin{equation}\label{eq:gexact}
s=\hat{\mathfrak s}(\mathfrak q)+\mathsf c\,(\mathfrak q-\mathfrak q_*)_+^{3/2}\,(1+\dots),\qquad\mathsf c>0,
\end{equation}
behind the shock, where $\hat{\mathfrak s}$ is the smooth entropy function of the flow before the shock. So the entropy, and for the gases in Theorem~\ref{thm:gasmain} the densities $n$ and $\eps$, too, are exactly of class $C^{1,1/2}$ across $\mathcal L$, while pressure and velocity are of class $C^{2,1/2}$. There is no contact discontinuity. The same picture, a weak contact singularity with $C^{1,1/2}$ entropy and $C^2$ pressure, is known for the shock development of the Euler equations in the plane with azimuthal symmetry \cite{BuckmasterDrivasShkollerVicol2022}. For the non-relativistic gas in spherical symmetry the shock was constructed in \cite{Yin2004}, and for relativistic barotropic fluids in Minkowski space in \cite{ChristodoulouLisibach2016}. Here gravity is added, and the result holds for every law with \eqref{eq:gG}.

\emph{Why the metric is changed.} For $\frac43<\Gamma<\frac53$ and $c^2<\frac53-\Gamma$ at $X$ the futures can be chosen on the same manifold and equal to $M$, metric included, outside an arbitrarily small set (Corollary~\ref{cor:gkept}). For $\Gamma\le\frac43$ and for $\Gamma\ge\frac53$ this method cannot work: with the metric of the given solution convex integration in the form of \cite{Paper1} has no starting point behind the shock (Proposition~\ref{prop:gnoway}). So we first change the metric in a \emph{wedge} that starts at the sphere $\mathcal A$ of the shock. The wedge exists for every gas with \eqref{eq:gE} and for every barotropic law with $0<p'<1$ (Theorem~\ref{thm:wedge}).

\emph{What the results rest on.} The theorems on formation and development of the shock, Theorems~\ref{thm:gcusp}, \ref{thm:gasshell} and~\ref{thm:gasglobal}, use only \cite[Sections 2, 4 and 5]{Paper2} and this section. The continuum of futures, Theorem~\ref{thm:wedge} and Corollary~\ref{cor:gkept}, uses in addition Theorem~B and Lemma~5.4 of the preprint \cite{Paper1}, in the form of \cite[Theorem 3.2 and Lemma 3.3]{Paper2}. Theorem~\ref{thm:gsharp} joins them with Section~\ref{sec:unique}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,>={Stealth[length=2mm]}]
\fill[blue!6] (0,0) .. controls (0.55,0.75) and (1.2,1.6) .. (1.75,2.2) -- (2.35,4.2) -- (-3.3,4.2) -- (-3.3,3.4) .. controls (-2.0,1.9) and (-0.9,0.9) .. (0,0);
\fill[orange!45] (1.75,2.2) -- (2.35,4.2) -- (3.45,4.2) -- cycle;
\draw[very thick] (0,0) .. controls (0.55,0.75) and (1.2,1.6) .. (1.75,2.2);
\node at (0.62,1.35) {$\Sigma$};
\draw[thick] (1.75,2.2) -- (2.35,4.2) node[above] {$S_-$};
\draw[thick] (1.75,2.2) -- (3.45,4.2) node[above] {$S_+$};
\node at (2.55,3.6) {$\Omega$};
\draw[dashed] (1.75,2.2) -- (-0.45,4.2);
\draw[dashed] (1.75,2.2) -- (4.15,4.2);
\draw (0,0) .. controls (0.1,1.2) and (0.05,2.8) .. (0.0,4.2) node[above] {$\mathcal L$};
\draw (0,0) .. controls (-0.9,0.9) and (-2.0,1.9) .. (-3.3,3.4) node[left] {$\Cc$};
\fill (0,0) circle (1.6pt) node[below] {$X$};
\fill (1.75,2.2) circle (1.6pt) node[right=2pt] {$\mathcal A$};
\node at (-1.3,3.1) {behind};
\node at (3.4,1.3) {ahead};
\draw (-4.2,-1.0) -- (4.6,-1.0) node[right] {$S_0$};
\draw[->] (-4.5,1.2) -- (-4.5,2.6) node[above] {time};
\end{tikzpicture}
\caption{The shock $\Sigma$ from the first singular sphere $X$, the streamline $\mathcal L$ and the ingoing sound ray $\Cc$ from $X$, and the wedge $\Omega$ that starts at a sphere $\mathcal A$ of the shock. In $\Omega$ density, pressure and entropy per particle are constant and the velocity is only continuous. Dashed: the future light cone of $\mathcal A$, outside of which nothing is changed. Between the dashed lines and the walls $S_-$, $S_+$ the solution is that behind the shock and the continued flow ahead.}
\label{fig:gwedge}
\end{figure}

\subsection{Two gases}\label{sec:gtwo}

\begin{proposition}\label{prop:kinetic}
\begin{enumerate}
\item \emph{Ideal gas.} Let $p=(\Gamma-1)(\eps-n)$ with $1<\Gamma<2$, for $0<n<\eps$. Then $c^2=\Gamma p/w<\Gamma-1=p_\eps$ and $N=\frac{\Gamma+1-3c^2}{4c}>0$, and \eqref{eq:gE} holds, at every state.
\item \emph{The monatomic gas of kinetic theory} \cite{Juettner1911,Synge1957}. For particles of mass $1$ let
\[
p=n\,\Te,\qquad\frac wn=h(\Te):=\frac{K_3(1/\Te)}{K_2(1/\Te)},\qquad\Te>0,
\]
with the modified Bessel functions $K_\nu$. Then $p$ is a $C^\infty$ function of $(\eps,n)$ on $\{0<n<\eps\}$. With $c_v:=\frac{d(\eps/n)}{d\Te}$, \eqref{eq:ggibbs} holds for $s=\int c_v\,\frac{d\Te}\Te-\ln n$, and at every state
\[
c_v>\frac32,\qquad0<c^2<\frac5{12},\qquad N>0,\qquad c^2<p_\eps=\frac1{c_v}<\frac23 .
\]
So \eqref{eq:gG} and \eqref{eq:gE} hold at every state. Moreover $p/\eps$ increases strictly with $\Te$, from $0$ to $\frac13$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Equation \eqref{eq:ggibbs} holds with $\Te=p/n$ and $s=\frac1{\Gamma-1}\ln(p\,n^{-\Gamma})$. As $w=n+\frac{\Gamma p}{\Gamma-1}$ we have $c^2=\Gamma p/w<\Gamma-1$. On an isentrope $dw=(1+c^{-2})dp$, so $w\,\partial_pc=\frac c2\big(\frac wp-1-\frac1{c^2}\big)=\frac c2\big(\frac{\Gamma-1}{c^2}-1\big)$, and this gives $N$. It is positive because $3c^2<3\Gamma-3<\Gamma+1$. Finally $-c^2<0<\Gamma-1<1<2-c^2$.

(ii) Let $z=1/\Te$ and $H=z\,h$. We use $K_\nu'=-K_{\nu+1}+\frac\nu zK_\nu=-K_{\nu-1}-\frac\nu zK_\nu$, $K_3=K_1+\frac4zK_2$ and $\int_1^\infty\gamma\sqrt{\gamma^2-1}\,e^{-z\gamma}\,d\gamma=\frac{K_2(z)}z$. Let $\mathbb E$ be the mean for the probability density on $\{\gamma>1\}$ that is proportional to $\gamma\sqrt{\gamma^2-1}\,e^{-z\gamma}$.

\emph{Energy.} We have $\mathbb E[\gamma]=-\frac d{dz}\ln\frac{K_2}z=h-\Te=\frac\eps n$, so $c_v=z^2\,\mathrm{Var}\,\gamma>0$. As $\eps/n$ runs from $1$ to $\infty$, $\Te$ is a smooth function of $\eps/n>1$, and $p_\eps=1/c_v$. Moreover $d\eps-\frac wn\,dn=n\,c_v\,d\Te-\Te\,dn=n\Te\,ds$.

\emph{$c_v>\frac32$.} The variable $x=z(\gamma-1)>0$ has a density proportional to $\varrho(x)=x^{1/2}(1+\frac xz)(2+\frac xz)^{1/2}e^{-x}$, and $c_v=\mathrm{Var}\,x$. We have
\[
(x\varrho)'=(a-x)\,\varrho,\qquad a(x)=\frac32+\frac x{z+x}+\frac x{2(2z+x)} .
\]
If we integrate this equation, and then the equation multiplied by $x$, we get $\mathbb E[x]=\mathbb E[a]$ and $\mathbb E[x^2]=\mathbb E[x]+\mathbb E[xa]$. So $c_v=\mathbb E[a]+\mathrm{Cov}(x,a)$. The function $a$ is increasing, so the covariance is not negative, and $a>\frac32$.

\emph{Speed of sound.} $H=4+zK_1/K_2>4$. On an isentrope $\frac{d\Te}\Te=\frac1{c_v}\frac{dn}n$, hence $dp=p\,(1+\frac1{c_v})\frac{dn}n$ and $d\eps=h\,dn$. So $c^2=\frac1H(1+\frac1{c_v})<\frac14\cdot\frac53$.

\emph{$N>0$.} A dot is $\Te\frac d{d\Te}=-z\frac d{dz}$. The rules for $K_\nu'$ give $\dot H=z^2+4H-H^2$. So $c_v=\frac{d(h-\Te)}{d\Te}=H+\dot H-1=z^2+5H-H^2-1$. We differentiate this and eliminate $z^2$:
\[
\dot H=c_v+1-H,\qquad\dot c_v=5H-(c_v+1)(2H-3) .
\]
On the isentrope $w\,\partial_p\ln c^2=\frac H{c_v+1}(\ln c^2)^{\textstyle\cdot}=\frac{(\ln c^2)^{\textstyle\cdot}}{c_vc^2}$, and $(\ln c^2)^{\textstyle\cdot}=-\frac{\dot c_v}{c_v(c_v+1)}-\frac{\dot H}H$. So
\[
4c_v^2\,c\,N=2c_v^2(1-c^2)+c_v\,(\ln c^2)^{\textstyle\cdot}=2c_v^2+c_v-3-\frac{3c_v(c_v+1)}H+\frac{(2c_v-3)H}{c_v+1} .
\]
The last term is positive and $H>4$, so $4c_v^2cN>\frac54c_v^2+\frac14c_v-3>\frac{45}{16}+\frac38-3=\frac3{16}$.

\emph{The quotient $p/\eps=\frac1{H-1}$.} We have $\dot H=\frac{z^2}{K_2^2}\big(K_2^2-K_1K_3\big)<0$ by the Cauchy--Schwarz inequality for $K_\nu(z)=\frac12\int_\RR e^{-z\cosh\xi+\nu\xi}\,d\xi$. So $H$ decreases in $\Te$, from $\infty$ to $4$. Moreover $H>H+\dot H=c_v+1$, so $c^2=\frac{c_v+1}{Hc_v}<\frac1{c_v}$.
\end{proof}

\begin{remark}\label{rem:gkin}
(1) \emph{The criterion of \cite[Lemma 3.6]{Paper2} never applies to the gas of kinetic theory.} It asks that $p_\eps=1/c_v$ lies strictly between $\frac13$ and $\frac23-c^2$. But $\frac1{c_v}>\frac13$ and $\frac1{c_v}+c^2>\frac23$ at every state. To see this let $g=H-4=zK_1/K_2>0$ and ${}'=\frac d{dz}$. By the proof above $zg'=g^2+4g-z^2$ and $c_v=z^2+3-3g-g^2$, so $3-c_v=zg'-g=z^2(K_1/K_2)'$. This is positive, because $-(\ln K_\nu)'$ is the mean of $\cosh\xi$ on $\{\xi>0\}$ for the density proportional to $e^{-z\cosh\xi}\cosh\nu\xi$, and $\cosh2\xi/\cosh\xi$ increases in $\xi$, so that this mean is larger for $\nu=2$ than for $\nu=1$. For the second inequality one computes
\[
3Hc_v\Big(\frac1{c_v}+c^2-\frac23\Big)=(5+2g)\big(R(g)-z^2\big),\qquad R(g):=\frac{12g+11g^2+2g^3}{5+2g} .
\]
$R$ is an increasing map of $(0,\infty)$ onto itself, $R'(g)=\frac{60+110g+52g^2+8g^3}{(5+2g)^2}$. Let $\gamma(z)=R^{-1}(z^2)$. Where $g=\gamma$ we have
\[
z(g'-\gamma')=g^2+4g-R-\frac{2R}{R'}=-\frac{30\,g\,(g+4)}{(5+2g)^3R'(g)}<0 .
\]
So if $g\le\gamma$ at some $z_0$, then $g<\gamma$ for all $z>z_0$. But for $z\to\infty$ the expansions of $K_1,K_2$ give $g=z-\frac32+\frac{15}{8z}-\frac{15}{8z^2}+O(z^{-3})$, and then $(5+2g)(R(g)-z^2)=\frac{15}{4z}+O(z^{-2})>0$, a contradiction.

(2) The ideal gas with $\Gamma=\frac53$ is the gas of kinetic theory only in the limit of low temperature. It violates Taub's inequality $(h-\Te)(h-4\Te)\ge1$, which kinetic theory demands \cite{Taub1948}: for it the left side is $1-\frac94\Te^2$. (3) \emph{Known parts of Proposition~\textup{\ref{prop:kinetic}(ii)}.} That $c^2<\frac13$, which is more than we need, was proved in \cite{Calvo2013}. Genuine nonlinearity, $N>0$, was proved in \cite[Proposition 3.2]{RuggeriXiaoZhao2020}, together with $c^2<\frac13$ \cite[Theorem 3.1]{RuggeriXiaoZhao2020} and the solution of the Riemann problem for this gas in special relativity \cite[Theorem 1.1]{RuggeriXiaoZhao2020}; see also \cite{RuggeriXiaoZhao2021}. The proof above is a different one and does not use these results.
\end{remark}

\subsection{The equations with entropy}\label{sec:gequations}

We use the notation of \cite[Section 4]{Paper2}: the static frame $e_0,e_1$, $\mathbf t(z)=\cosh z\,e_0+\sinh z\,e_1$, $u=\mathbf t(\psi)$, $e=\sinh\psi\,e_0+\cosh\psi\,e_1$, $c=\tanh\theta$, $f=1-2m/r$, the components $\mathsf e,\mathsf j,\mathsf s$ of $T$, the vector fields $L_\pm=u\pm ce$, the functions $F_\pm$ of \cite[(4.6)]{Paper2}, and $\mathsf h(z)=\sqrt f\,\big(\sinh z,\,4\pi r^2(\mathsf e\sinh z-\mathsf j\cosh z)\big)$. A label system consists of functions $\alpha,\beta$, constant on the ingoing and on the outgoing sound rays, and $\partial_\alpha=AL_-$, $\partial_\beta=BL_+$. For a gas we take the pressure and the entropy as variables of state and put
\[
\varkappa(p,s)=\frac1{cw},\qquad\omega_\pm=d\psi\pm\varkappa\,dp,\qquad P=\omega_+(\partial_\alpha),\qquad Q=\omega_-(\partial_\beta),\qquad\mathfrak p=4\pi r^2nc .
\]
For an isentropic flow $\omega_\pm=dR_\pm$. Let $\mathfrak q$ be the particle number, defined by $u(\mathfrak q)=0$ and $e(\mathfrak q)=4\pi r^2n$; such a function exists because $\nabla_a(nu^a)=0$. In a smooth flow $u(s)=0$, so $s=\mathfrak s(\mathfrak q)$ with one function $\mathfrak s$, the \emph{entropy function} of the flow.

\begin{lemma}[the label system of a gas]\label{lem:glabels}
Let $\lambda_\alpha=\frac12(P-AF_-)$ and $\lambda_\beta=\frac12(BF_+-Q)$.
\begin{enumerate}
\item[\textup{(a)}] A smooth solution for the gas satisfies
\begin{equation}\label{eq:gcon}
\begin{gathered}
p_\alpha=cw\,\lambda_\alpha,\qquad\psi_\alpha=\tfrac12(P+AF_-),\qquad(r,m)_\alpha=\frac A{\cosh\theta}\,\mathsf h(\psi-\theta),\qquad\mathfrak q_\alpha=-\mathfrak p\,A,\\
p_\beta=cw\,\lambda_\beta,\qquad\psi_\beta=\tfrac12(BF_++Q),\qquad(r,m)_\beta=\frac B{\cosh\theta}\,\mathsf h(\psi+\theta),\qquad\mathfrak q_\beta=\mathfrak p\,B,
\end{gathered}
\end{equation}
and
\begin{equation}\label{eq:gAB}
\begin{gathered}
A_\beta=-(N+c)\lambda_\beta A-N\lambda_\alpha B-\mathsf bAB,\ \ B_\alpha=-N\lambda_\beta A-(N+c)\lambda_\alpha B-\mathsf bAB,\ \ \mathsf b:=\tfrac{2\sqrt f\sinh\psi}r,\\
P_\beta=(BF_+)_\alpha+\mathsf C,\qquad Q_\alpha=(AF_-)_\beta+\mathsf C,\qquad\mathsf C:=\varkappa_s\,(s_\beta\,p_\alpha-s_\alpha\,p_\beta),
\end{gathered}
\end{equation}
where $s_\alpha=-\mathfrak s'(\mathfrak q)\,\mathfrak p A$ and $s_\beta=\mathfrak s'(\mathfrak q)\,\mathfrak p B$. With $V=(A,P,p,\psi,r,m,\mathfrak q)$ and $W=(B,Q)$ the $\beta$-equations for $V$ and the $\alpha$-equations for $W$ are a system
\begin{equation}\label{eq:glabel}
V_\beta=\Phi(V,W),\qquad W_\alpha=\Psi(V,W).
\end{equation}
Nothing in it is divided by $A$ or $B$. $\mathfrak s'$ occurs only in the equations for $P$ and $Q$, linearly, and $\mathfrak s''$ does not occur. Moreover
\begin{equation}\label{eq:gAbeta}
A_\beta=-\tfrac12NPB+A\cdot(\text{a smooth function of }V,W,s).
\end{equation}
\item[\textup{(b)}] Conversely, a smooth solution of \eqref{eq:gcon} and \eqref{eq:gAB} with $A,B>0$ is a solution for the gas.
\item[\textup{(c)}] Let $\mathfrak s\in C^{1,1}$, let $V,W$ be Lipschitz functions that satisfy \eqref{eq:glabel}, and let $Z$ be the vector of the differences of the two sides in the first line of \eqref{eq:gcon}. Then $Z_\beta=\mathsf M\,Z$ almost everywhere on almost every line $\alpha=\mathrm{const}$, with a bounded matrix $\mathsf M$. So $Z=0$ on every $\beta$-segment that starts at a point with $Z=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $u(s)=0$, the balance of energy is $u(p)=-c^2w\,\nabla_au^a$, and the balance of momentum contains only $e(p)$. So the two equations in $u(p),e(p),u(\psi),e(\psi)$ are those of the isentropic law $p(\cdot,s)$, and \cite[(4.6)]{Paper2} becomes $\omega_\pm(L_\pm)=F_\pm$. This and the definitions of $P,Q,\mathfrak q$ give \eqref{eq:gcon}. The equations for $A_\beta,B_\alpha$ express $[\partial_\alpha,\partial_\beta]=0$. As $[L_-,L_+]=2u(c)\,e+2c\,[u,e]$, only the derivative $u(c)=\frac{\partial c}{\partial p}\big|_su(p)$ of $c$ enters. So they are \cite[(4.8)]{Paper2} with the function $N$ of \eqref{eq:gG}. Finally $d\omega_\pm=\pm\varkappa_s\,ds\wedge dp$, and evaluation on $(\partial_\alpha,\partial_\beta)$ gives the equations for $P_\beta$ and $Q_\alpha$. In them $(BF_+)_\alpha$ and $(AF_-)_\beta$ are formed with \eqref{eq:gcon} and with the equations for $B_\alpha$ and $A_\beta$, so $\mathfrak s'$ occurs linearly. \eqref{eq:gAbeta} is seen from $\lambda_\alpha=\frac12(P-AF_-)$.

(b) The proof of \cite[Lemma 4.1(b)]{Paper2} applies: $\omega_\pm(L_\pm)=F_\pm$ are the balance of momentum and $u(p)=-c^2w\nabla_au^a$; the equations for $\mathfrak q$ say $\nabla_a(nu^a)=0$ and, as $s=\mathfrak s(\mathfrak q)$, $u(s)=0$; and by \eqref{eq:ggibbs} these three give the balance of energy.

(c) Let $D_\alpha,D_\beta$ be the formal derivatives of functions of $(V,W)$ that one gets from \eqref{eq:gcon} and \eqref{eq:gAB}. The right sides in the second line of \eqref{eq:gcon} do not contain $A,P$, and those in the first line do not contain $B,Q$. So for $x=p,\psi,r,m,\mathfrak q$ the derivative $\partial_\beta$ of the difference for $x$ is $D_\alpha D_\beta x-D_\beta D_\alpha x$ plus terms that are linear in $Z$ with bounded coefficients. We show that $D_\alpha D_\beta x=D_\beta D_\alpha x$ for all values of $(V,W)$.

\emph{$x=p$.} We have $D_\beta\lambda_\alpha-D_\alpha\lambda_\beta=\frac12\big(P_\beta-(AF_-)_\beta-(BF_+)_\alpha+Q_\alpha\big)=\mathsf C$ and $p_\beta\lambda_\alpha=p_\alpha\lambda_\beta$. As $\lambda=\varkappa\,p_{\alpha}$ or $\varkappa\,p_\beta$ and $(cw)_s=-\varkappa_s/\varkappa^2$, we get $D_\beta(cw\lambda_\alpha)-D_\alpha(cw\lambda_\beta)=cw\,\mathsf C-\frac{\varkappa_s}\varkappa(s_\beta p_\alpha-s_\alpha p_\beta)=0$.

\emph{$x=\psi$.} $D_\beta(P+AF_-)-D_\alpha(BF_++Q)=\mathsf C-\mathsf C=0$.

\emph{$x=\mathfrak q$.} On an isentrope $\frac{dn}n=\frac{\varkappa\,dp}c$ and $\frac{dc}c=\varkappa\,(2N-\frac1c+c)\,dp$ by \eqref{eq:gG}, so $\partial_p\ln(nc)=\varkappa\,(2N+c)$. As $As_\beta+Bs_\alpha=0$,
\[
D_\beta(\mathfrak pA)+D_\alpha(\mathfrak pB)=\mathfrak p\Big[A_\beta+B_\alpha+(2N+c)(A\lambda_\beta+B\lambda_\alpha)+\frac2r\,(Ar_\beta+Br_\alpha)\Big],
\]
and $Ar_\beta+Br_\alpha=2\sqrt f\sinh\psi\,AB$. By \eqref{eq:gAB} the bracket is $0$.

\emph{$x=r,m$.} The terms with $\mathfrak s'$ in $D_\beta\big(\frac A{\cosh\theta}\mathsf h(\psi-\theta)\big)-D_\alpha\big(\frac B{\cosh\theta}\mathsf h(\psi+\theta)\big)$ are $\mathfrak s'\mathfrak pAB\,\partial_s\big[\frac1{\cosh\theta}(\mathsf h(\psi-\theta)+\mathsf h(\psi+\theta))\big]$. The bracket is $2\sqrt f\,\sinh\psi\,(1,-4\pi r^2p)$, because $\mathsf e\sinh\psi-\mathsf j\cosh\psi=-p\sinh\psi$. It does not depend on $s$ at fixed $p$. The other terms are those of the isentropic law $p(\cdot,s)$, and their sum is $0$ for all values of $(V,W)$ by the proof of \cite[Lemma 4.1(c)]{Paper2}.
\end{proof}

\emph{Data.} Data of a gas on a surface $S$ over $I=[r_1,r_2]$ are four functions $p>0,\psi,s,\zeta\in C^\infty(I)$ and the number $m(r_1)$, with $2m<r$; the mass function is given by \cite[(4.12)]{Paper2}. The particle number on $S$ is given by
\begin{equation}\label{eq:gqdata}
\frac{d\mathfrak q}{dr}=\frac{4\pi r^2n\cosh(\psi-\zeta)}{\sqrt f\cosh\zeta}>0
\end{equation}
and its value at one point, and $\mathfrak s=s\circ\mathfrak q^{-1}$. On $S$ let $\alpha=-r$, $\beta=r$, let $A,B$ be as in \cite[(4.13)]{Paper2}, and
\begin{equation}\label{eq:ginitial}
P=BF_+-(\psi_r+\varkappa p_r),\qquad Q=\psi_r-\varkappa p_r+AF_- .
\end{equation}
Then $Z=0$ on $S$: as $\partial_r=\partial_\beta-\partial_\alpha$ on $S$, this is \eqref{eq:ginitial} for $p$ and $\psi$ and \cite[(4.12)]{Paper2} for $r$ and $m$, and for $\mathfrak q$ it follows from $\cosh(\psi-\theta-\zeta)+\cosh(\psi+\theta-\zeta)=2\cosh\theta\cosh(\psi-\zeta)$. With Lemma~\ref{lem:glabels}(c) in place of \cite[Lemma 4.1(c)]{Paper2}, \cite[Lemma 4.2]{Paper2} holds for the gas word for word, for functions $\mathfrak s$ that are defined in a neighbourhood of all values of $\mathfrak q$ and depend smoothly on parameters. The conditions (C) and (D) of \cite[Definition 4.3]{Paper2} are now conditions on data of a gas.

\subsection{Weak shocks of a gas}\label{sec:gweak}

A shock moves outwards into the fluid. Quantities ahead of it carry a hat, $[\,\cdot\,]$ is the value behind minus the value ahead, and $\mathbf t(z)$ is tangent to the shock. For a gas the jump conditions are \cite[(4.21)]{Paper2} and the conservation of particles, $\hat n\sinh(z-\hat\psi)=n\sinh(z-\psi)=:j$.

\begin{lemma}[weak shocks of a gas]\label{lem:gweak}
Let \eqref{eq:gG} hold for all $(\hat p,\hat s)$ in a compact set $\mathsf K$. There are $\delta_0>0$ and $C^\infty$ functions $E_0,\dots,E_4$ of $(\delta,\hat p,\hat s)$ on $(-\delta_0,\delta_0)\times\mathsf K$ such that for $0<\delta<\delta_0$ and all $\hat\psi$ the state $(p,\psi,s)$ with
\begin{equation}\label{eq:gjump}
\int_{\hat p}^p\varkappa(p',\hat s)\,dp'=\tfrac12\delta,\qquad\psi=\hat\psi+\tfrac12\delta+\delta^3E_0,\qquad s=\hat s+\delta^3E_4
\end{equation}
satisfies all jump conditions with a $z$ for which \cite[(4.23)]{Paper2} holds with these $E_1,E_2,E_3$. At $\delta=0$
\[
E_1=E_2=\frac N4,\qquad E_3=1,\qquad E_4=\frac{N\,w}{24\,n\,\Te}>0 .
\]
The shock is supersonic relative to the gas ahead and subsonic relative to the gas behind, $j>0$, and $s>\hat s$.
\end{lemma}

\begin{proof}
\step{The adiabat.} Let $h=w/n$ and $\mathsf V=w/n^2$. By \eqref{eq:ggibbs} $dh=\frac{dp}n+\Te\,ds$. In the rest frame of the shock the conditions say that $j$, $p+j^2\mathsf V$ and $h^2+j^2\mathsf V^2$ are the same on both sides. If we eliminate $j^2=-[p]/[\mathsf V]$, we get Taub's equation \cite{Taub1948}
\[
\mathsf H(p,s):=h^2-\hat h^2-(p-\hat p)(\mathsf V+\hat{\mathsf V})=0 .
\]
At $p=\hat p$, $\partial_s\mathsf H=2h\Te>0$. So near $\hat p$ the equation determines $s$ as a smooth function of $(p,\hat p,\hat s)$. On the isentrope $\partial_p(h^2)=2\mathsf V$, hence $\mathsf H(p,\hat s)=2\int_{\hat p}^p\mathsf V\,dp'-(p-\hat p)(\mathsf V+\hat{\mathsf V})=-\frac16\mathsf V_{pp}\,(p-\hat p)^3+O((p-\hat p)^4)$, and
\[
s-\hat s=\frac{\mathsf V_{pp}}{12\,h\Te}\,(p-\hat p)^3+O\big((p-\hat p)^4\big).
\]
On the isentrope $\frac{dw}{dp}=1+c^{-2}$ and $\frac{dn}{dp}=\frac n{c^2w}$. So $\mathsf V_p=\frac{1-c^{-2}}{n^2}<0$ and $\mathsf V_{pp}=\frac2{n^2c^3w}\big(w\frac{\partial c}{\partial p}+\frac1c-c\big)=\frac{4N}{n^2c^3w}$. As $p-\hat p$ is a smooth function of $\delta$ with first term $\frac12cw\,\delta$, this gives $E_4$. Moreover $-[\mathsf V]/[p]$ is smooth and positive, so $j>0$ is well defined.

\step{Comparison with the isentropic law.} The formulas for $\tanh^2(z-\hat\psi)$, $\tanh^2(z-\psi)$ and $\tanh^2(\psi-\hat\psi)$ in the proof of \cite[Lemma 4.5]{Paper2} follow from the balance of energy and momentum alone, so they hold here, with $\eps=\eps(p,s)$. We compare with the state $(p,\hat s)$, whose energy density differs from $\eps$ by $\delta^3$ times a smooth function. Then the first two expressions change by $\delta^2$ times a smooth function, and so does the third one divided by $(p-\hat p)^2$. So $z-\hat\psi$ and $z-\psi$ change by $O(\delta^2)$, $\psi-\hat\psi$ by $\delta^3$ times a smooth function, and $\theta$ by $O(\delta^3)$. For the state $(p,\hat s)$ \cite[Lemma 4.5]{Paper2} applies, with the law $p(\cdot,\hat s)$ and the smooth parameter $\hat s$. Its parameter $[R_+]$ is $\delta+O(\delta^3)$ here, a smooth function of $\delta$ and conversely. So $\psi=\hat\psi+\frac12\delta+\delta^3E_0$ with a smooth $E_0$. The statements on $E_1,E_2,E_3$ at $\delta=0$ are statements of zeroth and first order on $z-\hat\psi-\hat\theta$ and $\psi+\theta-z$, so they remain true. As $E_1,E_2>0$, the statement on the speeds follows.
\end{proof}

\begin{lemma}[matching]\label{lem:gmatch}
\textup{\cite[Lemma 4.6]{Paper2}} holds for two solutions of the label system of the gas, one behind and one ahead, whose states at corresponding points are related by \eqref{eq:gjump}: the two curves have the same tangent vector $\mathfrak l\,\mathbf t(z)$ if and only if
\begin{equation}\label{eq:gM}
\alpha'A=\delta E_1B,\qquad\sigma'\hat A=-\delta E_2\,\chi'\hat B,\qquad B=E_3\,\chi'\hat B,
\end{equation}
and then $(r,m,\mathfrak q)=(\hat r,\hat m,\hat{\mathfrak q})$ along the curve if this holds at one point, or in the limit at one end while $\mathfrak l$ is bounded.
\end{lemma}

\begin{proof}
The proof there uses only \cite[(4.23)]{Paper2} and the balance of energy and momentum. For $\mathfrak q$ we have $\mathbf t(z)\,\mathfrak q=4\pi r^2n\sinh(z-\psi)=4\pi r^2j$, and this is the same on both sides.
\end{proof}

\subsection{The shock from a generic cusp of a gas}\label{sec:gcusp}

Let $(\hat V,\hat W)$ be a $C^\infty$ solution of \eqref{eq:gcon} and \eqref{eq:gAB} with a $C^\infty$ entropy function $\hat{\mathfrak s}$ in a neighbourhood of a point $p_*$ of the label plane, with $\hat B>0$ and with \eqref{eq:gG} at $p_*$, and let $p_*$ be a generic cusp:
\begin{equation}\label{eq:gcusp}
\hat A=0,\qquad\hat A_\alpha=0,\qquad\hat A_{\alpha\alpha}>0,\qquad\hat A_\beta<0\qquad\text{at }p_* .
\end{equation}
We move $p_*$ to the origin. An index $0$ or $*$ denotes values of this solution at $p_*$. By \eqref{eq:gAbeta} $P_0>0$. As in \cite[Section 4.6]{Paper2} let $\gamma_0=\frac12N_0P_0B_0>0$, and normalise $\alpha$ such that $\hat A=\gamma_0(3\alpha^2-\beta)+O(|\alpha|^3+|\alpha\beta|+\beta^2)$. Let $\kappa_0:=\mathfrak p_*B_0=\hat{\mathfrak q}_\beta(p_*)>0$. Behind the shock always $\beta=y^2$, and $\mathcal T=\mathcal T_{y_0}=\{(\alpha,y):0\le y\le\alpha\le y_0\}$.

\begin{theorem}[shock from a cusp, exact regularity]\label{thm:gcusp}
There are $y_0>0$, functions $\sigma,\chi\in C^{1,1}([0,y_0])\cap C^\infty((0,y_0])$, $V,W\in C^0(\mathcal T)$ and an entropy function $\mathfrak s_b\in C^1$ with the following properties.
\begin{enumerate}
\item \emph{Behind the shock.} For $y>0$ $(V,W)$ satisfies \eqref{eq:gcon} and \eqref{eq:gAB} with $s=\mathfrak s_b(\mathfrak q)$, and $(V,W)=(\hat V,\hat W)$ for $y=0$. For $\mathfrak q\le\mathfrak q_*$ we have $\mathfrak s_b=\hat{\mathfrak s}$. Moreover $B>0$ and $A\ge\gamma_0\alpha^2$.
\item \emph{Ahead of the shock.} $\sigma=-y+O(y^2)$, $\chi=y^2+O(y^3)$, $\chi_y>0$ for $y>0$, and $\hat A\ge\gamma_0\alpha^2$ at all points $(\alpha,\beta)$ with $\beta=\chi(y)$, $0<y\le y_0$, $-y_0\le\alpha\le\sigma(y)$.
\item \emph{At the shock.} For $0<y\le y_0$ the point $(\alpha,y)=(y,y)$ behind and the point $(\sigma(y),\chi(y))$ ahead have the same $r,m,\mathfrak q$, the two curves have there the same tangent vector $\mathfrak l\,\mathbf t(z)$, and the states satisfy all jump conditions, in the form \eqref{eq:gjump}, with
\begin{equation}\label{eq:gstrength}
\delta=2P_0\,y+O(y^2),\qquad[s]=8P_0^3E_4(p_*)\,y^3+O(y^4)>0 .
\end{equation}
\item \emph{Regularity.} Let $\mathcal L=\{\mathfrak q=\mathfrak q_*\}$ be the streamline from $p_*$. It is the curve $\alpha=(B_0\beta/\gamma_0)^{1/3}(1+O(\beta^{1/3}))$. For $\mathfrak q\ge\mathfrak q_*$
\begin{equation}\label{eq:gsc}
\mathfrak s_b(\mathfrak q)-\hat{\mathfrak s}(\mathfrak q)=\mathsf c\,(\mathfrak q-\mathfrak q_*)^{3/2}\big(1+O((\mathfrak q-\mathfrak q_*)^{1/2})\big),\qquad\mathsf c=8P_0^3E_4(p_*)\,\kappa_0^{-3/2}>0 .
\end{equation}
For $y>0$ $V$ and $W$ are $C^\infty$ off $\mathcal L$, up to the shock $\alpha=y$. Across $\mathcal L$, $y>0$, as functions of the labels, $s,\eps,n,P,Q$ are of class $C^{1,1/2}$, $A,B$ of class $C^{1,1}$, and $p,\psi,r,m,\mathfrak q$ of class $C^{2,1/2}$. For $s$ the exponent $\frac12$ cannot be improved, and for $\eps$ and $n$ it cannot be improved if $p_\eps\ne c^2$ and $p_\eps\ne0$ at $p_*$, which is true for both gases of Proposition~\ref{prop:kinetic}. Across $\beta=0$, $\alpha>0$, the fluid variables are of class $C^{1,1/2}$.
\item \emph{Uniqueness.} Let two solutions with \textup{(i)} and with the matching and the jump conditions \eqref{eq:gjump} in \textup{(iii)}, $0<\delta<\delta_0$, be given on $\mathcal T_{y_1}$, for which the function $\mathbf x$ of \eqref{eq:gunknown} is Lipschitz on $[0,y_1]$. Then they agree for $y\le y_2$ with some $y_2>0$.
\end{enumerate}
\end{theorem}

So there is no contact discontinuity. Entropy, density and temperature have the weak singularity $(\mathfrak q-\mathfrak q_*)_+^{3/2}$ on $\mathcal L$, and pressure and velocity do not see it to second order. In (v) nothing is assumed on the values $\mathbf x(0)$, that is, on speed and strength of the shock at its beginning. The class is smaller than in \cite[Theorem 4.7(iv)]{Paper2}, where $\mathbf x$ is only continuous.

The proof follows that of \cite[Theorem 4.7]{Paper2}. What is new is this. The entropy behind the shock is an unknown function of $\mathfrak q$ that is made at the shock and transported along the streamlines, and $\mathfrak s_b'$ is a coefficient in the equations behind. So there are two more unknowns, and $\mathfrak s_b'$ is only H\"older continuous at $\mathcal L$. Hence the solution is not smooth in $y$, and the bounds for its derivatives are proved with a vector field that is tangent to $\mathcal L$, to the shock and to $\beta=0$.

\begin{proof}
$C$ denotes constants that do not depend on $K,\nu,L,y_0$, and $C_K$ constants that may depend on $K$. The numbers are chosen in the order $K$, $\nu$, $L$, $y_0$. $\langle\varphi\rangle(y)=\int_0^12\lambda\varphi(\lambda y)\,d\lambda$ or $\int_0^12\lambda\varphi(y,\lambda y)\,d\lambda$, and $\mathsf D=y\frac d{dy}$.

\step{Step 1: unknowns and map.} The unknown is $\mathbf x=(e,k,q,\varsigma,\rho,\mathsf g)$, six functions on $[0,y_0]$, with
\begin{equation}\label{eq:gunknown}
W_d=\big(B_0(1+e),\,Q_0+\varsigma\big),\qquad\chi=y^2\langle1+k\rangle,\qquad\sigma=-y\,(1+q).
\end{equation}
$W_d$ prescribes $W$ on the shock. The functions $\rho,\mathsf g$ define the entropy behind: let
\begin{equation}\label{eq:gsb}
\begin{gathered}
\zeta_{\rm sh}(y)=y\,\langle1+\rho\rangle^{1/2},\qquad\mathcal Y=\zeta_{\rm sh}^{-1},\qquad G=\mathsf g\circ\mathcal Y,\qquad\zeta=\Big(\frac{(\mathfrak q-\mathfrak q_*)_+}{\kappa_0}\Big)^{1/2},\\
\mathfrak s_b=\hat{\mathfrak s}\ \text{ for }\mathfrak q\le\mathfrak q_*,\qquad\mathfrak s_b'(\mathfrak q)=\hat{\mathfrak s}'(\mathfrak q)+G(\zeta),
\end{gathered}
\end{equation}
with $G$ constant beyond $\zeta_{\rm sh}(y_0)$. As $\zeta_{\rm sh}^2=\int_0^y2y'(1+\rho)\,dy'$, $\zeta_{\rm sh}$ is increasing for small $\rho$. At the fixed point $\kappa_0\zeta_{\rm sh}(y)^2$ will be the number of particles that have crossed the shock. For given $\mathbf x$ let $(V,W)$ be the solution of
\begin{equation}\label{eq:ginner}
V=\hat V(\alpha,0)+\int_0^y2y'\,\Phi\,dy',\qquad W=W_d(y)+\int_y^\alpha\Psi\,d\alpha',\qquad s=\mathfrak s_b(\mathfrak q),
\end{equation}
on $\mathcal T$ (Lemma~\ref{lem:ginner}). On the shock we write $V,W$ for the values at $(y,y)$ and hats for values at $(\sigma,\chi)$; $E_0,\dots,E_4$ are taken at $(\delta,\hat p,\hat s)$. Let
\begin{equation}\label{eq:gquot}
\begin{gathered}
\mathsf A=\frac A{y^2}=\frac{\hat A(y,0)}{y^2}+\langle\Phi_A\rangle,\qquad\hat{\mathsf A}=\frac{\hat A(\sigma,\chi)}{y^2},\qquad\frac{p-\hat p}y=\frac{\hat p(y,0)-\hat p(\sigma,\chi)}y+y\,\langle\Phi_p\rangle,\\
\mathsf d=\frac\delta y=2\,\frac{p-\hat p}y\int_0^1\varkappa\big(\hat p+\lambda(p-\hat p),\hat s\big)\,d\lambda,\qquad\mathsf J=\hat{\mathfrak p}\,\hat B\,(1+k)(1+\delta E_2),
\end{gathered}
\end{equation}
where $\Phi_A,\Phi_p$ are the right sides of the equations for $A,p$. As in \cite[(4.30)]{Paper2} no derivative is lost by the division by powers of $y$. The map is $\mathcal F(\mathbf x)=\mathbf x^+$ with
\begin{equation}\label{eq:gmap}
\begin{aligned}
1+e^+&=\frac{\mathsf A}{2B_0\,\mathsf dE_1},\qquad1+k^+=\frac{B_0(1+e^+)}{\hat BE_3},\qquad1+\rho^+=\frac{\mathsf J}{\kappa_0},\qquad\mathsf g^+=\frac{(\delta^3E_4)^{\textstyle\cdot}}{\mathsf J},\\
q^+(y)&=\int_0^1\lambda^{5/2}\,\mathsf f(\lambda y)\,d\lambda,\qquad\mathsf f:=\tfrac52q-1+\frac{2(1+k)\hat B\,\mathsf dE_2}{\hat{\mathsf A}},\\
Q_0+\varsigma^+&=(1+k)\big(\hat Q-\delta E_2\hat B\hat F_-\big)-\delta E_1BF_-+\mathsf R .
\end{aligned}
\end{equation}
Here a dot is the derivative with respect to $\beta$ along the shock, written without derivatives of $\mathbf x$:
\begin{equation}\label{eq:gdots}
\begin{gathered}
\dot\sigma=-\frac{(1+k)\hat B\,\mathsf dE_2}{y\,\hat{\mathsf A}},\qquad\dot p=cw\Big[\lambda_\beta+\frac{\lambda_\alpha}{2y}\Big],\qquad\dot{\hat p}=\hat c\hat w\big[\dot\sigma\,\hat\lambda_\alpha+(1+k)\hat\lambda_\beta\big],\qquad\dot{\hat s}=\hat{\mathfrak s}'(\hat{\mathfrak q})\,\mathsf J,\\
\tfrac12\dot\delta=\varkappa(p,\hat s)\,\dot p-\varkappa(\hat p,\hat s)\,\dot{\hat p}+\dot{\hat s}\int_{\hat p}^p\varkappa_s(p',\hat s)\,dp',\\
\mathsf R=\tfrac12\dot\delta+(\delta^3E_0)^{\textstyle\cdot}-\varkappa(p,\hat s+\delta^3E_4)\,\dot p+\varkappa(\hat p,\hat s)\,\dot{\hat p},
\end{gathered}
\end{equation}
and $(\delta^3E_0)^{\textstyle\cdot}$, $(\delta^3E_4)^{\textstyle\cdot}$ are formed with these by the chain rule. The quantities $y\dot p$, $y\dot{\hat p}$, $y\dot\delta$ and $\mathsf J$ are smooth functions of $y$ and of the values of the unknowns, and $\delta=y\,\mathsf d$. In $\mathsf R$ the terms of order $\frac1y$ and $1$ cancel:
\[
\mathsf R=\big[\varkappa(p,\hat s)-\varkappa(p,\hat s+\delta^3E_4)\big]\,\dot p+\dot{\hat s}\int_{\hat p}^p\varkappa_s\,dp'+(\delta^3E_0)^{\textstyle\cdot} .
\]
So $\mathsf R$ and $(\delta^3E_4)^{\textstyle\cdot}$ are $y$ times smooth functions of $y$ and of the values of $\mathbf x$, $\langle k\rangle$, of $V,W$ on the shock, and of $\langle\Phi_p\rangle$. Let
\[
|\mathbf x|_*=\sup\max\big(|e|,\,|k|,\,\tfrac32|q|,\,K^{-1}|\varsigma|,\,K^{-1}|\rho|,\,|\mathsf g|\big),
\]
let $\mathrm{Lip}_*$ be the same expression with Lipschitz constants in place of absolute values, and
\[
\mathcal B_L=\{\mathbf x\in C^0([0,y_0]):\ \mathbf x(0)=0,\ |\mathbf x|_*\le\nu,\ \mathrm{Lip}_*(\mathbf x)\le L\}.
\]
With the distance $|\mathbf x-\mathbf x'|_*$ this is a complete metric space.

\step{Step 2: the problem behind the shock for given $\mathbf x$.}

\begin{lemma}\label{lem:ginner}
Let $\nu\le\nu(K)$ and $y_0\le y_0(K,\nu,L)$ be small and $\mathbf x\in\mathcal B_L$.
\begin{enumerate}
\item[\textup{(a)}] \eqref{eq:ginner} has exactly one solution that satisfies \eqref{eq:gcon}. For it $|V-\hat V(\alpha,0)|\le C_Ky^2$, $|W-W_d(y)|\le C_K(\alpha-y)$, $A\ge\gamma_0\alpha^2$ and $\frac12\kappa_0\le\mathfrak q_\beta\le2\kappa_0$.
\item[\textup{(b)}] For $\mathbf x,\mathbf x'\in\mathcal B_L$ and $d=|\mathbf x-\mathbf x'|_*$ we have $|V-V'|\le C_Ky^2d$ and $|(W-W')(\alpha,y)-(W_d-W_d')(y)|\le C_K(1+L)\,y_0^{1/2}d$.
\item[\textup{(c)}] $V$ is Lipschitz with a constant $C_K$, and $|\partial_yW-W_d'(y)|\le C_K(1+Ly_0^{1/2})$ almost everywhere.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x=(\mathfrak q-\mathfrak q_*)/\kappa_0$, so $\zeta=\sqrt{x_+}$.

\emph{Two integrals.} If \eqref{eq:gcon}, $\frac12\le\mathfrak pB/\kappa_0\le2$ and $A\ge\gamma_0\alpha^2$ hold, then
\begin{equation}\label{eq:gtwo}
\int_{\{0<y'<y,\,x>0\}}x^{-1/2}\,2y'\,dy'\le Cy\ \ (\alpha\text{ fixed}),\qquad\int_{\{y<\alpha'<y_0,\,x>0\}}x^{-1/2}\,d\alpha'\le C\,\frac{y_0^{1/2}}y\ \ (y\text{ fixed}).
\end{equation}
The first is true because $x$ has a slope $\ge\frac12$ in the variable $y'^2$. For the second, $-x_\alpha=\mathfrak pA/\kappa_0\ge c_2\alpha^2\ge c_2y^2$ with some $c_2>0$; if $\alpha_1$ is the largest $\alpha'\le y_0$ with $x>0$, then $x(\alpha')\ge c_2y^2(\alpha_1-\alpha')$. If $|x-x'|\le\Delta$ for two such functions, then $|\zeta-\zeta'|\le\Delta\,\big(x^{-1/2}1_{x>0}+x'^{-1/2}1_{x'>0}\big)$.

\emph{Existence.} Suppose first that $G=0$ near $\zeta=0$. Then $\mathfrak s_b'$ is Lipschitz in $\mathfrak q$, so $\Phi,\Psi$ are Lipschitz in $(V,W)$ (after a change far away, which is not seen for small $y_0$). \eqref{eq:ginner} is a contraction in the norm $\sup e^{-\lambda(\alpha+y)}|\cdot|$ for large $\lambda$. As $|\mathfrak s_b'|\le C$, the solution has the first two bounds in (a), with $C_K$ independent of the Lipschitz constant of $G$, and it is Lipschitz in $\alpha$ and $y$. On $y=0$ we have $V=\hat V$, $\mathfrak q=\hat{\mathfrak q}(\alpha,0)\le\mathfrak q_*$ and $\mathfrak s_b=\hat{\mathfrak s}$, so $W=\hat W$, because both solve the same ordinary differential equation and agree at $\alpha=0$. So \eqref{eq:gcon} holds on $y=0$, and by Lemma~\ref{lem:glabels}(c) on $\mathcal T$. By \eqref{eq:gAbeta} $\Phi_A\ge-\gamma_0(1+C\nu+C_Ky_0)$, so $A\ge(3\gamma_0-Cy_0)\alpha^2-\gamma_0(1+C\nu+C_Ky_0)y^2\ge\gamma_0\alpha^2$. For general $G$ let $\vartheta_1$ be a cut-off function, $1$ on $[0,1]$ and $0$ on $[2,\infty)$, and $G_j=(1-\vartheta_1(j\zeta))\,G$. As $|G|\le2L\zeta$, the Lipschitz constants of $G_j$ are at most $CL$, and $G_j\to G$ uniformly. By the estimate (b), which we prove now for all solutions that satisfy \eqref{eq:gcon}, the solutions for $G_j$ converge uniformly, and the limit solves \eqref{eq:ginner} and \eqref{eq:gcon}.

\emph{\textup{(b)}.} Let $\delta_V=\sup|V-V'|/y^2$ and $\delta_W=\sup|W-W'|$. We have $\|G-G'\|\le\|\mathsf g-\mathsf g'\|+CL\sup|\mathcal Y-\mathcal Y'|\le C_K(1+Ly_0)\,d$ and
\[
|\mathfrak s_b'(\mathfrak q)-(\mathfrak s_b^\circ)'(\mathfrak q')|\le C\,|\mathfrak q-\mathfrak q'|+\|G-G'\|+CL\,|\zeta-\zeta'|,\qquad|x-x'|\le Cy^2\delta_V,
\]
where $\mathfrak s_b^\circ$ is the entropy function that belongs to $\mathbf x'$. With \eqref{eq:gtwo} the integral equations give
\[
\begin{gathered}
y^2\delta_V\le C_Ky^2\big(y_0^2\delta_V+\delta_W+\|G-G'\|\big)+CLy_0\,y^2\delta_V,\\
\big|(W-W')-(W_d-W_d')\big|\le C_Ky_0\big(\delta_V+\delta_W+\|G-G'\|\big)+CLy^2\,\delta_V\,\frac{y_0^{1/2}}y,
\end{gathered}
\]
the first one after taking the supremum on the left. If $y_0$ is small depending on $L$, then $\delta_V\le C_K(\delta_W+d)$ and $\delta_W\le C_Kd$, and (b) follows. This gives uniqueness, too.

\emph{\textup{(c)}.} For $G_j$ in place of $G$ we have $\partial_\alpha G(\zeta)=G'\,\frac{\mathfrak q_\alpha}{2\kappa_0\zeta}=O(L\alpha^2/\zeta)$ and $\partial_yG(\zeta)=G'\,\frac{y\,\mathfrak pB}{\kappa_0\zeta}=O(Ly/\zeta)$. By \eqref{eq:gtwo} their contributions to $V_\alpha$ and to $W_y$ are at most $CL\alpha^2y$ and $CLy_0^{1/2}$. All other terms in the linear equations for $V_\alpha$ and $W_y$ have bounded coefficients, $V_y=2y\Phi$, $W_\alpha=\Psi$, and $W_y(y,y)=W_d'-\Psi$. The bounds do not depend on $j$. Let $j\to\infty$.
\end{proof}

\step{Step 3: contraction.} We write $\mathsf p\equiv\mathsf p'$ if $\mathsf p-\mathsf p'$, as a function of $\mathbf x\in\mathcal B_L$, is Lipschitz with constant $C_K(\nu+(1+L)y_0^{1/2})$ for $|\cdot|_*$ and is $O(C_Ky_0)$ at $\mathbf x=0$. By Lemma~\ref{lem:ginner} and \eqref{eq:gAbeta} $\Phi_A\equiv-\gamma_0(1+e)$, and as in Step 3 of the proof of \cite[Theorem 4.7]{Paper2}
\[
\mathsf A\equiv\gamma_0(2-\langle e\rangle),\qquad\hat{\mathsf A}\equiv\gamma_0(2+6q-\langle k\rangle),\qquad\mathsf d\equiv P_0(2+q),\qquad E_1\equiv E_2\equiv\tfrac14N_0,\qquad E_3\equiv1,
\]
$\hat B\equiv B_0$ and $\mathsf J\equiv\kappa_0(1+k)$. So
\begin{equation}\label{eq:gfrozen}
e^+\equiv-\tfrac12\langle e\rangle-\tfrac12q,\qquad k^+\equiv e^+,\qquad\mathsf f\equiv k+\tfrac12\langle k\rangle,\qquad\varsigma^+\equiv Q_0k,\qquad\rho^+\equiv k,\qquad\mathsf g^+\equiv0 .
\end{equation}
($\rho$ enters the other components only through $\mathcal Y$, with a factor $C_KLy_0$, and $\varsigma$ only with a factor $C_Ky_0$.) As there, the components of the difference for two arguments, with the factors of $|\cdot|_*$, are bounded by $\frac56,\frac56,\frac9{14},\frac CK,\frac CK,0$ times $|\mathbf x-\mathbf x'|_*$, up to $C_K(\nu+(1+L)y_0^{1/2})$. Choose $K$ large, then $\nu$ small, and $y_0$ small depending on $L$. Then $\mathcal F$ is Lipschitz with constant $\frac9{10}$ on $\mathcal B_L$, and $|\mathcal F(0)|_*\le C_Ky_0\le\frac\nu{10}$.

\emph{$\mathcal F$ maps $\mathcal B_L$ into itself for a suitable $L$.} At $y=0$ we have $\mathsf A=2\gamma_0$, $\mathsf d=2P_0$, $E_1=\frac14N_0$; so $e^+(0)=0$, and then $k^+$, $\mathsf f$, $\varsigma^+$, $\rho^+$, $\mathsf g^+$ and $q^+$ are $0$ at $y=0$. For the Lipschitz constants differentiate \eqref{eq:gmap}. A term with $\mathbf x'(y)$ has as its coefficient a first partial derivative of the functions in \eqref{eq:gmap}. So these terms are the linearisation above, applied to $\mathbf x'$; in the averages $\varphi(\lambda y)$ becomes $\lambda\varphi'(\lambda y)$, which makes them smaller. The derivative of $V(y,y)$ is bounded by $C_K$, that of $W(y,y)$ is $W_d'$, and in $\langle\Phi_A\rangle'$ the derivative $\partial_yW$ is $W_d'$ up to $C_K(1+Ly_0^{1/2})$; $\Phi_A$ and $\Phi_p$ do not contain $\mathfrak s_b'$. The terms with $\mathbf x'$ in $\mathsf R$ and $\mathsf g^+$ have a factor $y$. So $\mathrm{Lip}_*(\mathbf x^+)\le\frac9{10}L+C_K(1+L)Ly_0^{1/2}+C_K$. Take $L=20C_K+20$ or larger, and then $y_0$ small. So $\mathcal F$ has exactly one fixed point $\mathbf x$ in $\mathcal B_L$, and $|\mathcal F^n(0)-\mathbf x|_*\le\nu\,(\frac9{10})^n$.

\step{Step 4: the fixed point solves the problem.} As for \cite[(4.31)]{Paper2}, the definition of $q^+$ gives $(1+q+yq_y)\hat{\mathsf A}=2(1+k)\hat B\mathsf dE_2$. So \eqref{eq:gM} holds and $\dot\sigma=\sigma_\beta$. Therefore $\dot{\hat p}$ is the true derivative of $\hat p$ along the shock, and that of $\hat{\mathfrak q}$ is $\hat{\mathfrak p}(\chi_\beta\hat B-\sigma_\beta\hat A)=\mathsf J$. By \eqref{eq:gcon} behind the shock $\dot p$ is the true derivative of $p(y,y)$. Hence $\dot\delta$, $(\delta^3E_0)^{\textstyle\cdot}$ and $(\delta^3E_4)^{\textstyle\cdot}$ are true derivatives.

\emph{Entropy.} At the fixed point $\kappa_0(1+\rho)=\mathsf J=\dot{\hat{\mathfrak q}}$. So $\hat{\mathfrak q}=\mathfrak q_*+\kappa_0\zeta_{\rm sh}(y)^2$ on the shock, that is, $\zeta=\zeta_{\rm sh}(y)$ and $G(\zeta)=\mathsf g(y)$ at $\mathfrak q=\hat{\mathfrak q}$. Hence $\frac d{d\beta}(\mathfrak s_b-\hat{\mathfrak s})(\hat{\mathfrak q})=\mathsf g\,\mathsf J=(\delta^3E_4)^{\textstyle\cdot}$, and both sides vanish at $y=0$:
\begin{equation}\label{eq:gsexact}
\mathfrak s_b(\hat{\mathfrak q})=\hat s+\delta^3E_4\qquad\text{exactly.}
\end{equation}

\emph{The other jump conditions.} Let $\mathbf e=\big(r-\hat r,\ m-\hat m,\ \mathfrak q-\hat{\mathfrak q},\ \psi-\hat\psi-\frac12\delta-\delta^3E_0\big)$ with the values at $(y,y)$ and at $(\sigma,\chi)$. It is continuous, and $\mathbf e(0)=0$. By \eqref{eq:gsexact} $s-\hat s-\delta^3E_4=\mathfrak s_b(\mathfrak q)-\mathfrak s_b(\hat{\mathfrak q})=O(|\mathbf e|)$. By \eqref{eq:gM} the $\beta$-derivatives of $r,m,\mathfrak q$ behind and ahead are $B$ times smooth functions of $\delta$ and of the state. If $\mathbf e=0$ and $s=\hat s+\delta^3E_4$, these are equal by Lemma~\ref{lem:gmatch}. So $|\frac{d}{d\beta}\mathbf e_i|\le C|\mathbf e|$ for $i=1,2,3$. For $\psi$ we use $\dot\psi=Q+\frac A{2y}F_-+\varkappa(p,s)\dot p$ and $\dot{\hat\psi}=(1+k)\hat Q+\dot\sigma\hat A\hat F_-+\varkappa(\hat p,\hat s)\dot{\hat p}$. By \eqref{eq:gM} and the last line of \eqref{eq:gmap}
\[
Q+\frac A{2y}F_--(1+k)\hat Q-\dot\sigma\hat A\hat F_-=\mathsf R,\qquad\text{so by \eqref{eq:gdots}}\quad\dot{\mathbf e}_4=\big[\varkappa(p,s)-\varkappa(p,\hat s+\delta^3E_4)\big]\,\dot p=O(|\mathbf e|/y).
\]
Therefore $\big|\frac{d\mathbf e}{dy}\big|\le2y\cdot\frac Cy|\mathbf e|$, and $\mathbf e=0$. So \eqref{eq:gjump} holds with $\delta=y\,\mathsf d\in(0,\delta_0)$. With \eqref{eq:gM} and Lemmas~\ref{lem:gweak} and~\ref{lem:gmatch} this is (iii), and $\delta=2P_0y+O(y^2)$ because $\mathbf x$ is Lipschitz and $\mathbf x(0)=0$. (i) is Lemma~\ref{lem:ginner}(a), and (ii) is Step 6 of the proof of \cite[Theorem 4.7]{Paper2}. As $\mathsf Dq=\mathsf f-\frac72q$, the functions $\sigma_y=-1-q-\mathsf Dq$ and $\chi_y=2y(1+k)$ are Lipschitz, so $\sigma,\chi\in C^{1,1}$. At $\hat{\mathfrak q}=\mathfrak q_*+\kappa_0y^2(1+O(y))$ we have $\mathfrak s_b-\hat{\mathfrak s}=\delta^3E_4=8P_0^3E_4(p_*)y^3(1+O(y))$. This is \eqref{eq:gsc}.

\emph{Uniqueness.} A solution as in (v) defines $\mathbf x$: $e,\varsigma$ are the values of $W$ on the shock, $k,q$ describe the curves, $1+\rho=\dot{\hat{\mathfrak q}}/\kappa_0$, and $\mathsf g(y)=(\mathfrak s_b'-\hat{\mathfrak s}')(\hat{\mathfrak q}(y))$. As \eqref{eq:gjump} holds with $\delta>0$ and the tangent vectors agree, \eqref{eq:gM} holds for $y>0$, and so do \eqref{eq:gmap} and \eqref{eq:gdots} with $\mathbf x^+=\mathbf x$; for $q$ this is true because $yq_y+\frac72q=\mathsf f$ has only one bounded solution. \emph{$\mathbf x(0)=0$:} $W$ is continuous on $\mathcal T$ and equal to $\hat W$ on $y=0$, so $e(0)=\varsigma(0)=0$. As $\delta\to0$, $E_3\to1$, and the third equation of \eqref{eq:gM} gives $k(0)=0$. Then $\rho(0)=k(0)=0$. By \eqref{eq:gAbeta} $A(y,y)/y^2\to2\gamma_0$, and the first equation of \eqref{eq:gM} gives $\delta/y\to\frac{4\gamma_0}{N_0B_0}=2P_0$. On the other hand $\delta/y\to P_0(2+q(0))$ by \eqref{eq:gquot}. So $q(0)=0$. Finally $\mathsf g=(\delta^3E_4)^{\textstyle\cdot}/\mathsf J=O(y)$. Now let two solutions be given, and choose $L$ in Step 3 so large that it is a Lipschitz constant for both. By \eqref{eq:gcon} $\mathfrak q(\alpha,y')\le\mathfrak q(y,y)=\hat{\mathfrak q}(y)$ for $y'\le y\le\alpha$. So on $\mathcal T_{y_2}$ only the values of $\mathsf g$ on $[0,y_2]$ are used, and the restriction of $\mathbf x$ to $[0,y_2]$ is a fixed point of the map $\mathcal F$ for $y_0=y_2$. For small $y_2$ it lies in $\mathcal B_L$. So the two solutions agree on $\mathcal T_{y_2}$.

\step{Step 5: derivatives of all orders for $y>0$.} We show that
\begin{equation}\label{eq:gclaim}
\mathbf x\in C^\infty\big((0,\tfrac45y_0]\big)\qquad\text{and}\qquad|\mathsf D^k\mathbf x|\le C_k\ \text{ for all }k .
\end{equation}

\emph{A vector field.} Let $\xi=\beta/\alpha^3$ and $\xi_c=\gamma_0/B_0$. By \eqref{eq:gcon} and $\hat A(\alpha,0)=3\gamma_0\alpha^2+O(\alpha^3)$
\begin{equation}\label{eq:gx}
x=\frac{\mathfrak q-\mathfrak q_*}{\kappa_0}=\beta\,\big(1+O(\nu+y_0)\big)-\xi_c\,\alpha^3\big(1+O(\alpha)\big).
\end{equation}
So $x\ge\beta/3$ for $\xi\ge2\xi_c$, and $x<0$ for $\xi\le\frac12\xi_c$. Let $\vartheta_0(\xi)$ be a smooth cut-off function, $1$ on $[\frac12\xi_c,2\xi_c]$ and $0$ outside $[\frac14\xi_c,4\xi_c]$, and
\[
\mathcal X=\alpha\,\partial_\alpha+\phi\,\beta\,\partial_\beta,\qquad\phi=2+\vartheta_0(\xi)\,(\phi_1-2),\qquad\phi_1=\frac{\alpha A}{\beta B}.
\]
On the support of $\vartheta_0$ the function $\phi_1=\frac{A/\alpha^2}{\xi B}$ lies between positive constants, hence so does $\phi$ everywhere. We have $\mathcal X\mathfrak q=\mathfrak p\,\beta B\,(\phi-\phi_1)$. This is $0$ where $\vartheta_0=1$, so \emph{$\mathcal X$ is tangent to the streamlines near $\mathcal L$.} On the shock $\xi=1/y>4\xi_c$, so $\mathcal X=\mathsf D$ there, and on $\beta=0$ $\mathcal X=\alpha\partial_\alpha$. With $\mathsf m:=\partial_\beta(\phi\beta)$ and $\mu:=\phi_\alpha/\phi$ one checks
\begin{equation}\label{eq:gcomm}
\partial_\beta\mathcal X\varphi=(\mathcal X+\mathsf m)\,\varphi_\beta,\qquad\partial_\alpha\mathcal X\varphi=(\mathcal X+1-\alpha\mu)\,\varphi_\alpha+\mu\,\mathcal X\varphi .
\end{equation}
Since $\beta B_\beta=(\mathcal XB-\alpha\Psi_B)/\phi$ and $\alpha A_\alpha=\mathcal XA-\phi\beta\Phi_A$, the functions $\mathsf m-2$ and $\alpha\mu$, which are supported in $\supp\vartheta_0$, are smooth functions of $\alpha,\xi,A/\alpha^2,V,W$ and, linearly, of $\mathcal XB$ (for $\mathsf m$) or $\mathcal XA/\alpha^2$ and $\mathcal XB$ (for $\alpha\mu$; here $\alpha B_\alpha=\alpha\Psi_B$). Moreover $\mathcal X\alpha=\alpha$ and $\mathcal X\xi=(\phi-3)\xi$. For fixed $y$ the support of $\vartheta_0$ is an interval of $\alpha$ of bounded logarithmic length.

\emph{Iterates.} Let $\mathbf x_n=\mathcal F^n(0)$, with the solution $(V_n,W_n)$ of \eqref{eq:ginner}. By \eqref{eq:gcon} $\zeta_n(\alpha,y)\le\zeta_n(y,y)$. For the fixed point $\zeta(y,y)=\zeta_{\rm sh}(y)$ by Step 4, and by Lemma~\ref{lem:ginner}(b) the squares of both sides change by at most $C_Ky^2|\mathbf x_n-\mathbf x|_*$. So
\begin{equation}\label{eq:gcausal}
\mathcal Y_n(\zeta_n(\alpha,y))\le(1+\epsilon_n)\,y,\qquad\epsilon_n:=C_K\,\nu\,(\tfrac9{10})^n .
\end{equation}
Let $y^{(0)}=y_0$ and $y^{(n+1)}=y^{(n)}/(1+2\epsilon_n)$. For small $\nu$ all $y^{(n)}\ge\frac45y_0$, and $\mathbf x_{n+1}$ on $[0,y^{(n+1)}]$ depends only on $\mathbf x_n$ on $[0,y^{(n)}]$. \emph{The case $k=1$} is contained in Steps 2 and 3: $|\mathsf D\mathbf x_n|_*\le Ly$; $\mathcal XV=\alpha V_\alpha+\phi\beta\Phi$ and $\mathcal XW=\alpha\Psi+\frac12\phi yW_y$ are bounded; and as $\Phi_A$ does not contain $\mathfrak s_b'$, $A_\alpha=O(\alpha)$, so $|\mathcal XA|\le C\alpha^2$ and $|\alpha\mu|\le C$. By induction on $k\ge2$ let $|\mathsf D^j\mathbf x_n|_*\le C_j$ on $(0,y^{(n)}]$ for $j<k$ and all $n$. For $\Lambda\ge1$ let
\[
\mathsf N_n=\sup_{0<y\le y^{(n)}}e^{-\Lambda y}\,|\mathsf D^k\mathbf x_n|_*(y),\qquad\mathsf E(y)=e^{\Lambda y}\,\mathsf N_n .
\]
We omit $n$. We may calculate as if $G=0$ near $\zeta=0$: replace $G$ by the functions $G_j$ of Step 2. This keeps the bounds of $(\zeta\partial_\zeta)^iG$, and everything is smooth for $y>0$. As $|G_j-G|\le CL/j$, the proof of Lemma~\ref{lem:ginner}(b) shows that $V$, and with it $\zeta^2$, changes by at most $C_KLy^2/j$. So for $j\ge j(n)$ \eqref{eq:gcausal} holds with $2\epsilon_n$ in place of $\epsilon_n$. The bounds below do not depend on $j$ and pass to the limit. $C_k$ denotes constants that do not depend on $\Lambda,n,j$. We use
\begin{equation}\label{eq:gweights}
\int_0^y\mathsf E\le\frac{\mathsf E(y)}\Lambda,\qquad(\alpha-y)\,\mathsf E(y)\le\frac{\mathsf E(\alpha)}\Lambda,\qquad\alpha\,\mathsf E(\tfrac\alpha2)\le\frac{\mathsf E(\alpha)}\Lambda,\qquad\int_0^\alpha2y'\mathsf E\,dy'\le\frac{2\alpha}\Lambda\,\mathsf E(\alpha).
\end{equation}

\emph{Bounds of order $k$.} For $\alpha\le y^{(n+1)}$ and $n$ so large that $e^{2\Lambda\epsilon_ny_0}\le2$ we claim
\begin{gather}
|\mathcal X^kV|(\alpha,y)\le C_k\big(1+\Lambda^{-1}\mathsf E(\alpha)\big),\qquad|\mathcal X^kW|(\alpha,y)\le C_k\big(1+\mathsf E(y)+\Lambda^{-1}\mathsf E(\alpha)\big),\label{eq:gorder}\\
|\mathcal X^kW(\alpha,y)-\mathsf D^kW_d(y)|\le C_k\big(1+\Lambda^{-1}\mathsf E(\alpha)\big)\quad\text{for }\xi\ge4\xi_c,\label{eq:gorderd}
\end{gather}
and $|\mathcal X^jV|,|\mathcal X^jW|\le C_j$, $|\mathcal X^jA|\le C_j\alpha^2$ for $j<k$. We prove this for $k$ and assume it for smaller orders. As $k\ge2$, every quantity of order $k$ occurs linearly.

(1) \emph{$\mathfrak s_b'$.} $\mathcal X^kG(\zeta)=0$ for $\xi<2\xi_c$, because there $G(\zeta)$ is constant along $\mathcal X$ or $0$. For $\xi\ge2\xi_c$ we have $\mathcal X\zeta/\zeta=\mathcal X\mathfrak q/(2(\mathfrak q-\mathfrak q_*))$ and $\mathfrak q-\mathfrak q_*\ge\kappa_0\beta/3$. So $|\mathcal X^kG(\zeta)|\le C_k\big(1+|(\zeta\partial_\zeta)^kG|+|\mathcal X^k\mathfrak q|/\beta\big)$. As $\zeta_{\rm sh}/(y\zeta_{\rm sh}')=\langle1+\rho\rangle/(1+\rho)=:\iota$, $(\zeta\partial_\zeta)^kG=(\iota\mathsf D)^k\mathsf g$ at the point $\mathcal Y(\zeta)\le(1+2\epsilon_n)y$, and this is at most $C_k(1+2\mathsf E(y))$. On $\beta=0$ $\mathcal X^k\mathfrak q=(\alpha\partial_\alpha)^k\hat{\mathfrak q}(\alpha,0)=O(\alpha^3)$, which for $\xi\ge2\xi_c$ is $O(\beta)$, and $\partial_\beta\mathcal X^k\mathfrak q=(\mathcal X+\mathsf m)^k(\mathfrak pB)$. So
\[
|\mathcal X^k\mathfrak s_b'|(\alpha,y)\le C_k\Big(1+\mathsf E(y)+\sup_{y'\le y}\big(|\mathcal X^kV|+|\mathcal X^kW|\big)(\alpha,y')\Big).
\]

(2) \emph{$V$.} $\partial_\beta\mathcal X^kV=(\mathcal X+\mathsf m)^k\Phi$. The terms of order $k$ are $\mathcal X^k\Phi$ and $\Phi\,\mathcal X^{k-1}\mathsf m$, the latter with $\mathcal X^kB$. So the right side is at most $C_k\big(1+|\mathcal X^kV|+|\mathcal X^kW|+|\mathcal X^k\mathfrak s_b'|\big)$, and $\mathcal X^kV=(\alpha\partial_\alpha)^k\hat V$ on $\beta=0$.

(3) \emph{$W$.} By \eqref{eq:gcomm}, used $k$ times, $\partial_\alpha\mathcal X^kW$ consists of $\mathcal X^k\Psi$, of terms $\mathcal X^i\mu\cdot\mathcal X^{k-i}W$ with $i<k$, of $\Psi\,\mathcal X^{k-1}(\alpha\mu)$ and of lower terms. So
\[
|\partial_\alpha\mathcal X^kW|\le C_k\big(1+|\mathcal X^kV|+|\mathcal X^kW|+|\mathcal X^k\mathfrak s_b'|\big)+\frac{C_k}\alpha\,1_{\supp\vartheta_0}\Big(1+|\mathcal X^kW|+\frac{|\mathcal X^kA|}{\alpha^2}\Big),
\]
with $\mathcal X^kW=\mathsf D^kW_d(y)$ at $\alpha=y$. On $\supp\vartheta_0$ we have $\beta\le4\xi_c\alpha^3$, so by (2)
\[
\frac{|\mathcal X^kA|}{\alpha^2}\le C_k\Big(1+\alpha\sup_{y'\le y}\big(|\mathcal X^kV|+|\mathcal X^kW|+|\mathcal X^k\mathfrak s_b'|\big)(\alpha,y')\Big).
\]

(4) \emph{Gronwall.} Let
\[
\mathsf v(\alpha)=\sup_{y'\le\alpha'\le\alpha}|\mathcal X^kV|(\alpha',y'),\qquad\text{and for fixed $y$}\quad\mathsf w(\alpha)=\sup_{y'\le\min(y,\alpha)}|\mathcal X^kW|(\alpha,y').
\]
They are finite, because for $G=0$ near $\zeta=0$ the equations in (2) and (3) are linear integral equations for $\mathcal X^kV,\mathcal X^kW$ with bounded coefficients. By (1) $|\mathcal X^k\mathfrak s_b'|(\alpha',y')\le C_k(1+\mathsf E(y')+\mathsf v(\alpha')+\mathsf w(\alpha'))$ for $y'\le\min(y,\alpha')$.

\emph{The terms with $\frac1\alpha$.} On $\supp\vartheta_0$ we have $y'\le C\alpha'^{3/2}\le\frac12\alpha'$. So the last inequality in (3) and (1) give there, for $y'\le y$,
\[
\frac1{\alpha'}\,\frac{|\mathcal X^kA|(\alpha',y')}{\alpha'^2}\le\frac{C_k}{\alpha'}+C_k\big(1+\mathsf E(\tfrac{\alpha'}2)+\mathsf v(\alpha')+\mathsf w(\alpha')\big):
\]
the factor $\alpha$ in (3) cancels $\frac1{\alpha'}$. What remains with $\frac1{\alpha'}$ is a constant and the value $|\mathcal X^kW|(\alpha',y')$ \emph{at the same $y'$}. For fixed $y'$ the integral of $\frac1{\alpha'}1_{\supp\vartheta_0}$ over $\alpha'$ is bounded.

\emph{$W$.} Let $y'\le\min(y,\alpha)$, and integrate (3) at fixed $y'$ from the shock $\alpha'=y'$ to $\alpha$. The value at the shock is $|\mathsf D^kW_d(y')|\le C_k(1+\mathsf E(y'))$. Gronwall's inequality at fixed $y'$ removes the terms with $|\mathcal X^kW|(\alpha',y')$. With \eqref{eq:gweights} we get $|\mathcal X^kW|(\alpha,y')\le C_k\big(1+\mathsf E(y)+\Lambda^{-1}\mathsf E(\alpha)+\int_0^\alpha(\mathsf v+\mathsf w)\,d\alpha'\big)$, so $\mathsf w(\alpha)$ has this bound. Now the coefficient of $\mathsf w$ is bounded, and the other terms do not decrease in $\alpha$. So by Gronwall's inequality
\begin{equation}\label{eq:gw}
\mathsf w(\alpha)\le C_k\Big(1+\mathsf E(y)+\Lambda^{-1}\mathsf E(\alpha)+\int_0^\alpha\mathsf v\,d\alpha'\Big).
\end{equation}

\emph{$V$.} Integrate (2) at fixed $\alpha$ over $y'^2\le y^2\le\alpha^2$, and remove $\sup_{y''\le y'}|\mathcal X^kV|(\alpha,y'')$ by Gronwall's inequality. With (1), \eqref{eq:gw} for $y'$ in place of $y$, and \eqref{eq:gweights} we get $\mathsf v(\alpha)\le C_k(1+\Lambda^{-1}\mathsf E(\alpha)+\int_0^\alpha\mathsf v\,d\alpha')$. Gronwall's inequality in $\alpha$ gives the first bound in \eqref{eq:gorder}, and \eqref{eq:gw} the second.

\emph{\eqref{eq:gorderd}.} On the path in (3) from the shock to $(\alpha,y)$ $\xi=y^2/\alpha'^3$ decreases. If $\xi\ge4\xi_c$ at its end, the path does not meet the interior of $\supp\vartheta_0$, and the integral of the right side in (3) is at most $C_k\big(1+(\alpha-y)\mathsf E(y)+\int_y^\alpha(\mathsf v+\mathsf w)\,d\alpha'\big)\le C_k(1+\Lambda^{-1}\mathsf E(\alpha))$. The bound for $\mathcal X^kA$, which is needed for the next order, follows from (3) once $\mathsf N_n$ is bounded; outside $\supp\vartheta_0$ it follows from $\mathcal X^kA=(\alpha\partial_\alpha)^k\hat A+\int_0^\beta(\mathcal X+\mathsf m)^k\Phi_A\,d\beta'$ and $\beta\le\alpha^2$.

(5) \emph{The averages.} Let $I(\alpha,\beta)=\int_0^\beta\Phi_A\,d\beta'$. As $\mathcal X$ is tangent to $\beta=0$, \eqref{eq:gcomm} gives
\[
\mathsf D^k\langle\Phi_A\rangle=y^{-2}\big[(\mathcal X-2)^kI\big](y,y^2)=y^{-2}\int_0^{y^2}(\mathcal X+\mathsf m-2)^k\Phi_A\,d\beta .
\]
The part $\beta\le4\xi_cy^3$ is at most $C_ky\,\big(1+\mathsf E(\frac y2)+\Lambda^{-1}\mathsf E(y)\big)\le C_k(1+\Lambda^{-1}\mathsf E(y))$. In the rest $\mathsf m=2$, and by \eqref{eq:gAbeta}, \eqref{eq:gorder} and \eqref{eq:gorderd}
\[
\mathcal X^k\Phi_A=-\tfrac12NP\,B_0\,\mathsf D^ke(y')+O\big(C_k(1+\Lambda^{-1}\mathsf E(y))\big)+O\big(C_ky^2\,\mathsf E(y')\big).
\]
So $\mathsf D^k\langle\Phi_A\rangle=-(\gamma_0+O(\nu+y_0))\,\langle\mathsf D^ke\rangle+O(C_k(1+\Lambda^{-1}\mathsf E(y)))$. In the same way $\mathsf D^k(y\langle\Phi_p\rangle)=O(C_k(1+\Lambda^{-1}\mathsf E(y)))$. Moreover $\mathsf D^k[V(y,y)]=\mathcal X^kV(y,y)$, $\mathsf D^k[W(y,y)]=\mathsf D^kW_d$, $\mathsf D^k\langle k\rangle=\langle\mathsf D^kk\rangle$ and $\mathsf D^kq^+=\int_0^1\lambda^{5/2}(\mathsf D^k\mathsf f)(\lambda y)\,d\lambda$.

\emph{Conclusion.} Apply $\mathsf D^k$ to \eqref{eq:gmap}. The terms with $\mathsf D^k\mathbf x_n$ have first partial derivatives as coefficients. So they form the map \eqref{eq:gfrozen}, applied to $\mathsf D^k\mathbf x_n$, up to a relative error $C_K(\nu+y_0)$ that does not depend on $k$, plus $O(C_k(1+\Lambda^{-1}\mathsf E(y)))$. $\mathsf E$ is increasing, so averages do not increase the bounds. Hence $\mathsf N_{n+1}\le(\frac9{10}+C_k\Lambda^{-1})\,\mathsf N_n+C_k$ for $n\ge n(\Lambda)$; for $n<n(\Lambda)$ the same estimates, with $\mathsf E(y)$ replaced by its supremum, show that $\mathsf N_n$ is finite. Take $\Lambda=20C_k$. So the $\mathsf N_n$ are bounded, and the limit $\mathbf x$ satisfies \eqref{eq:gclaim}. We rename $y_0$.

\step{Step 6: regularity of the solution.} For the solution itself \eqref{eq:gorder} says that $\mathcal X^kV,\mathcal X^kW$ are bounded for all $k$.

\emph{Off $\mathcal L$, $y>0$.} As $\mathsf g\in C^\infty((0,y_0])$, $\mathfrak s_b$ is $C^\infty$ for $\mathfrak q\ne\mathfrak q_*$. We have $V_\beta=\Phi$, $W_\alpha=\Psi$, $W_\beta=(\mathcal XW-\alpha\Psi)/(\phi\beta)$ and $V_\alpha=(\mathcal XV-\phi\beta\Phi)/\alpha$. By induction every derivative of $V,W$ is a smooth function of the $\mathcal X^kV,\mathcal X^kW$ and of derivatives of $\mathfrak s_b$ at $\mathfrak q$. So $V,W$ are $C^\infty$ off $\mathcal L$, up to $\alpha=y$.

\emph{At $\mathcal L$, $y>0$.} By \eqref{eq:gcomm} the $\mathcal X^kV,\mathcal X^kW$ are Lipschitz. $\mathfrak s_b'$ is H\"older continuous with exponent $\frac12$, since $G$ is Lipschitz in $\zeta$. So the first derivatives of $P,Q$ are of class $C^{1/2}$. The equations for $A,B$ do not contain $\mathfrak s_b'$, so the first derivatives of $A,B$ are Lipschitz. By \eqref{eq:gcon} the first derivatives of $p,\psi,r,m,\mathfrak q$ are smooth functions of $V,W,s$, which are of class $C^{1,1/2}$. For $s=\mathfrak s_b(\mathfrak q)$, $\eps(p,s)$ and $n(p,s)$ use \eqref{eq:gsc} and $\mathfrak q_\beta>0$. By \eqref{eq:ggibbs}
\begin{equation}\label{eq:gepss}
\frac{\partial\eps}{\partial s}\Big|_p=\frac{(c^2-p_\eps)\,n\Te}{c^2},\qquad\frac{\partial n}{\partial s}\Big|_p=-\frac{p_\eps\,n^2\Te}{c^2w},
\end{equation}
so the exponent $\frac12$ is sharp for $s$ always, for $\eps$ if $p_\eps\ne c^2$ and for $n$ if $p_\eps\ne0$ at $p_*$.

\emph{Across $\beta=0$, $\alpha>0$.} $|W(\alpha,y)-W(\alpha,0)|\le Cy=C\sqrt\beta$, so $V,W$ are H\"older continuous with exponent $\frac12$, and $p_\alpha/A$, $p_\beta/B$, $\psi_\alpha/A$, $\psi_\beta/B$ are functions of $V,W$. The form of $\mathcal L$ follows from \eqref{eq:gx}, in which $O(\nu+y_0)$ can be replaced by $O(\alpha)$, since $\mathbf x=O(y)$. This proves (iv) and the theorem.
\end{proof}

\begin{remark}\label{rem:gcusp}
(1) With the reflection $e_1\to-e_1$, $\mathfrak q\to-\mathfrak q$ one gets shocks that move inwards into the fluid. (2) Also if the flow ahead is isentropic, $\hat{\mathfrak s}'=0$, the flow behind is not, by \eqref{eq:gsc}. So the solution is not that of \cite[Theorem 4.7]{Paper2} for the law $p(\cdot,\hat s)$. (3) The proof gives all derivatives with respect to $\mathcal X$ and all derivatives $(y\frac d{dy})^k$ of path and strength of the shock. We do not know whether $\sigma$ and $\chi$ are smooth functions of $y=\sqrt\beta$ up to $y=0$, as they are for barotropic laws.
\end{remark}

\subsection{Space-time, pulses and open sets of data}\label{sec:gopen}

From the cusp to the space-time and to open sets of data the arguments are those of \cite[Sections 4.4, 4.7 and 5]{Paper2}. We state the results for the gas and give the steps that change.

\emph{Space-time.} Let data of the gas satisfy (C). We take the label solution near $p_*$ as $(\hat V,\hat W)$ in Theorem~\ref{thm:gcusp} and glue it to the solution behind the shock as in \cite[Section 4.7]{Paper2}. The sets $\mathcal G$, $\mathcal N$, $\mathcal P$, the polar time $t$, the ingoing sound ray $\Cc=\{\beta=0,\alpha>0\}$ and the null coordinates $x^\pm$ are defined as there, and $\mathcal L$ is the streamline from $p_*$.

\begin{proposition}\label{prop:gspace}
\begin{enumerate}
\item \textup{\cite[Proposition 4.10]{Paper2}} holds for the gas, with the following formulas in \textup{(b)} and \textup{(c)}. On $\Sigma$
\[
\delta=c_1\sqrt{t-t_*}\,\big(1+O(\sqrt{t-t_*})\big),\qquad[s]=c_3\,(t-t_*)^{3/2}\big(1+O(\sqrt{t-t_*})\big),
\]
with $c_1=2P_0\,(\partial_\beta t(p_*))^{-1/2}>0$ and $c_3=c_1^3E_4(p_*)>0$. On the slice $t=t_*$, with $r_\sharp=r(p_*)$,
$\frac{p-p_*}{c_0w_0}$ and $\psi-\psi_*$ are both equal to
\[
-\tfrac12P_0\,\mathsf k\,(r-r_\sharp)^{1/3}\big(1+O(|r-r_\sharp|^{1/3})\big),\qquad\mathsf k=\Big(\frac{\cosh(\psi+\theta)}{2\gamma_0\sinh\theta\sqrt f}\Big)^{1/3}(p_*).
\]
\item \textup{\cite[Proposition 4.11]{Paper2}} holds for the gas with $\Cc\cup\mathcal L$ in place of $\Cc$: the metric is $C^{1,1}$ on $\mathcal P\times S^2$, also at $p_*$; metric and fluid are $C^\infty$ outside $\Sigma\cup\Cc\cup\mathcal L\cup\{p_*\}$ and on both sides up to $\Sigma\setminus\{p_*\}$; across $\Cc$ and $\mathcal L$ the fluid variables are $C^{1,1/2}$. $\mathcal P\times S^2$ is a solution for the gas with $\nabla_a(nu^a)=0$, and $\nabla_a(s\,nu^a)$ is the positive measure $j\,[s]$ on $\Sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The proof there uses only the equations for slices and for $dr/d\alpha$ along them, in which no derivative of the fluid occurs, the form of $\hat A$ at $p_*$, and (i), (ii) of Theorem~\ref{thm:gcusp}. The formulas follow from $t-t_*=\partial_\beta t(p_*)\,y^2(1+O(y))$ on $\Sigma$, from \eqref{eq:gstrength}, and from $p_\alpha=\frac12c_0w_0P_0+O(|\alpha|)$, $\psi_\alpha=\frac12P_0+O(|\alpha|)$ on the slice through $p_*$. The path $r=r_\Sigma(t)$ is $C^\infty$ for $t>t_*$, because $\sigma,\chi$ are $C^\infty$ for $y>0$ and $t,r$ are smooth ahead of $\Sigma$.

(ii) The proof there uses the following facts, which hold for the gas: the fluid is continuous off $\Sigma\cup\{p_*\}$ and its derivatives in the directions $e_0,e_1$ are at most $C(1+\frac1A)$, because $L_-p=cw\lambda_\alpha/A$, $L_-\psi=\frac12(P/A+F_-)$, the corresponding expressions with $B$ are bounded, and $L_\pm s=\pm\mathfrak s'\,\mathfrak p$ is bounded; the Gauss curvature is $\frac{2m}{r^3}-4\pi w$; and the balance of energy and momentum on $\Sigma$. A light ray that does not pass through $p_*$ meets the timelike curves $\Cc$ and $\mathcal L$ at most once each and transversally, and there the fluid is $C^1$ by Theorem~\ref{thm:gcusp}(iv). So Steps 1 to 5 hold with $\Cc\cup\mathcal L$ in place of $\Cc$. In Step 7 the particle current is bounded, conserved outside a null set, and its flux through $\Sigma$ is continuous; so $\nabla_a(nu^a)=0$. The entropy current is treated in the same way.

\emph{Step 6 needs a new argument.} The atlas there consists of the labels and of $(x^+,x^-)$ on $\mathcal V=\{x^\pm>x^\pm(p_*)\}$. So one has to show that $x^\pm$ are $C^\infty$ functions of the labels on $\mathcal V$ outside $\Sigma\cup\Cc\cup\mathcal L$. For barotropic laws this follows because the equation for light rays behind the shock is smooth in $(\alpha,y)$ up to $y=0$. For the gas it is not smooth at $\mathcal L$, and at $\Cc$ we know smoothness only along $\Cc$. But this is enough. We show that the flow map of the light rays from one side of $\Cc$ or $\mathcal L$ to the other is $C^\infty$; elsewhere the equation for the rays is smooth.

\emph{At a point of $\Cc$.} There $\mathfrak q<\mathfrak q_*$, so $\mathfrak s_b=\hat{\mathfrak s}$ is smooth, and $V,W$ are continuous in $(\alpha,\beta)$. By induction on $k$ all derivatives $\partial_\alpha^kV,\partial_\alpha^kW$ are continuous for $\beta\ge0$: $\partial_\alpha^kW=\partial_\alpha^{k-1}\Psi$, and $\partial_\alpha^kV$ solves a linear differential equation in $\beta$ with continuous coefficients and the initial value $\partial_\alpha^k\hat V(\alpha,0)$. For $\beta\le0$ they are continuous, too, and at $\beta=0$ they agree. A light ray satisfies $\frac{d\alpha}{d\beta}=-\varrho^{\mp1}\frac BA$. The right side and all its $\alpha$-derivatives are continuous in $(\alpha,\beta)$, so the flow from $\{\beta=-\epsilon\}$ to $\{\beta=\epsilon\}$ is $C^\infty$ in $\alpha$.

\emph{At a point of $\mathcal L$.} Take $(\mathfrak q,\beta)$ as coordinates. By \eqref{eq:gcon} the derivative with respect to $\beta$ at fixed $\mathfrak q$ is $\partial_\beta+\frac BA\,\partial_\alpha=\frac B{\alpha A}\,\mathcal X$, with the field $\mathcal X$ of Step 5 in the proof of Theorem~\ref{thm:gcusp}. By Steps 5 and 6 there all $\mathcal X^kV,\mathcal X^kW$ are continuous, and $\mathcal Xs=0$ near $\mathcal L$. As $l_\pm=e_0\pm e_1=e^{\mp\psi}(u\pm e)$, $l_\pm\mathfrak q=\pm4\pi r^2n\,e^{\mp\psi}\ne0$. So a light ray satisfies $\frac{d\beta}{d\mathfrak q}=\frac{l_\pm\beta}{l_\pm\mathfrak q}$, which by \cite[(4.15)]{Paper2} is a smooth function of $V,W,s$. It and all its $\beta$-derivatives at fixed $\mathfrak q$ are continuous in $(\mathfrak q,\beta)$, so the flow from $\{\mathfrak q=\mathfrak q_*-\epsilon\}$ to $\{\mathfrak q=\mathfrak q_*+\epsilon\}$ and back is $C^\infty$ in $\beta$.

With this the rest of Step 6 holds. In the choice of coordinates at $p_*$ only the light rays through $p_*$ occur, near which, outside $p_*$, the solution is smooth.
\end{proof}

\begin{proposition}[openness]\label{prop:gopen}
\textup{\cite[Proposition 5.1]{Paper2}} holds for the gas: if $C^\infty$ data on $I$ satisfy \textup{(C)}, or \textup{(C)} and \textup{(D)}, then so do all $C^\infty$ data on $I$ that are close to them in $C^3$, that is, for which $p,\psi,s,\zeta$ are close in $C^3(I)$ and $m(r_1)$ in $\RR$.
\end{proposition}

\begin{proof}
By \eqref{eq:gqdata} $\mathfrak q$ is close in $C^4(I)$. Normalise $\mathfrak q$ by $\mathfrak q(r_1)=0$, $\mathfrak q(r_2)=1$; a constant factor in $\mathfrak q$ only replaces $\mathfrak p$ by a multiple. Then $\mathfrak s=s\circ\mathfrak q^{-1}$ is for all data a function on $[0,1]$. We continue it to $\RR$ by a fixed linear extension operator that is continuous in every $C^k$ \cite{Seeley1964}. As $\mathfrak q_r>0$, $\mathfrak s$ is close in $C^3$, so $\mathfrak s'$ is close in $C^2$. By \cite[(4.13)]{Paper2} and \eqref{eq:ginitial} the initial values $(V,W)$ are close in $C^2$. As $\Phi$ and $\Psi$ contain $\mathfrak s$ and $\mathfrak s'$, but not $\mathfrak s''$, the label solutions are close in $C^2(G)$. The rest is the proof of \cite[Proposition 5.1]{Paper2}. It uses only that $A$ is close in $C^2(G)$ and the equations for slices and light rays, which contain no derivative of the fluid.
\end{proof}

\begin{proposition}[pulses]\label{prop:gpulse}
Let $(p_{\rm b},\psi_{\rm b},s_{\rm b},m_{\rm b})$ be $C^\infty$ polar data of the gas on $I=[r_1,r_2]$, let \eqref{eq:gG} hold at $r_*$, and let $r_1<r_1'<r_*-\delta_1<r_*+\delta_1<r_2'<r_2$. For every $\nu>0$ there are $C^\infty$ polar data on $I$ with the same entropy function $s_{\rm b}(r)$ that satisfy \textup{(C)} and \textup{(D)} with these $r_1',r_2'$ and with $G\subset\Delta_\nu$, that are equal to the given data for $|r-r_*|\ge\delta_1$, $m$ included, and for which $|p-p_{\rm b}|+|\psi-\psi_{\rm b}|+|m-m_{\rm b}|\le\nu$.
\end{proposition}

\begin{proof}
This is the proof of \cite[Proposition 4.4]{Paper2} with the following changes.

\emph{Data.} Let $\ell(p,s)=\int^p\varkappa(p',s)\,dp'$ with a fixed lower limit, and let $\Theta$ be the function there (not the temperature) for the isentropic law $p(\cdot,s_0)$, $s_0=s_{\rm b}(r_*)$, and the state at $r_*$. For $|r-r_*|\le\frac14\delta_1$ let
\[
\psi-\ell(p,s_{\rm b})=\psi_{\rm b}-\ell(p_{\rm b},s_{\rm b}),\qquad\psi+\ell(p,s_{\rm b})=\psi_{\rm b}+\ell(p_{\rm b},s_{\rm b})+\Theta\Big(\frac{r-r_*}\eta\Big),
\]
and $(p,\psi)=(p_{\rm b}+c_\eta b_+,\psi_{\rm b})$ otherwise. As $\frac{\partial\mathsf e}{\partial p}\big|_s=\frac{\cosh^2\psi}{c^2}+\sinh^2\psi>0$, a suitable $c_\eta=O(\eta)$ restores the mass. \emph{Far from the pulse} nothing changes. The number of particles in the pulse is in general not that of the given data, but a constant added to $\mathfrak q$ changes nothing in the equations.

\emph{Near the pulse} let $\mathfrak q=0$ at $r_*$, $\mathfrak q=\eta\,\mathfrak q_1$, and scale the labels, $P$ and $Q$ as there. On the initial line $\mathfrak q_1$ is a smooth function of $(x,\eta)$ with $\partial_x\mathfrak q_1>0$. So $\mathfrak s=s_{\rm b}(r_*+\eta\,x(\mathfrak q_1,\eta))$ and $\mathfrak s'(\mathfrak q)=s_{\rm b}'(r)/\mathfrak q_r$ are smooth functions of $(\mathfrak q_1,\eta)$ up to $\eta=0$, and $\mathfrak s=s_0$ at $\eta=0$. In the equation for $\partial_{\beta_1}P_1=\eta^2P_\beta$ the terms with $\mathfrak s'$ are $\eta^2\varkappa_s\mathfrak s'\mathfrak p\,(Bp_\alpha+Ap_\beta)$ with $p_\alpha=\eta^{-1}p_{\alpha_1}$, $p_\beta=\eta^{-1}p_{\beta_1}$, and $-\eta^2B\,\frac{\partial F_+}{\partial s}\,\mathfrak s'\mathfrak pA$. So they have a factor $\eta$, and the same is true for $Q_1$. Moreover $\partial_{\beta_1}\mathfrak q_1=\mathfrak pB$. So the scaled system is smooth in $(V,W,\eta)$, and at $\eta=0$ it is the system there for the law $p(\cdot,s_0)$ together with an equation for $\mathfrak q_1$, which does not act back. The rest of the proof is unchanged.
\end{proof}

\begin{theorem}[data on a shell]\label{thm:gasshell}
Let $I=[r_1,r_2]$, $r_1>0$, and let $\Oc_I$ be the set of all $C^\infty$ data of the gas on $I$ that satisfy \textup{(C)} and \textup{(D)}.
\begin{enumerate}
\item $\Oc_I$ is open in $C^3$. Let $\mathbf d$ be polar $C^\infty$ data of the gas on $I$, and let \eqref{eq:gG} hold at an interior point $r_*$ of $I$. Then every $C^0$ neighbourhood of $\mathbf d$ contains elements of $\Oc_I$ that are equal to $\mathbf d$ outside a given neighbourhood of $r_*$ and have the same entropy per particle as a function of $r$.
\item Every $\mathbf d\in\Oc_I$ has on the open shell $S'=\{r_1'<r<r_2'\}$ of \textup{(C)} a development $M_I$. There is one sphere $X$ in it such that $M_I$ is $C^\infty$ outside $J^+(X)$. On $X$ a shock $\Sigma$ starts with strength $0$. All points of $\Sigma\setminus X$ are shock points, and near each of them metric and fluid are $C^\infty$ on both sides up to $\Sigma$. The fluid ahead enters $\Sigma$ faster than sound and leaves it slower than sound. The metric is $C^{1,1}$, also at $X$. Outside $X\cup\Sigma$ and two hypersurfaces from $X$, the ingoing sound ray $\Cc$ and the streamline $\mathcal L$, across which the fluid is $C^{1,1/2}$, $M_I$ is $C^\infty$. Strength and jump of the entropy are as in Proposition~\textup{\ref{prop:gspace}(i)}, where $t$ is any polar time, and at $\mathcal L$ \eqref{eq:gsc} holds.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) is Propositions~\ref{prop:gopen} and~\ref{prop:gpulse}. (ii) follows from Theorem~\ref{thm:gcusp} and Proposition~\ref{prop:gspace} as \cite[Theorem 5.3(ii)]{Paper2} does from the corresponding statements there. The proof that $S'$ is a Cauchy surface uses only the triangles in \cite[Proposition 4.11(a)]{Paper2} and \cite[Lemma 5.2]{Paper2}.
\end{proof}

\emph{Backgrounds.} A background for the gas is defined as in \cite[Definition 5.4]{Paper2}, with a solution for the gas in which vacuum is allowed outside the shell, and a shell $|r-r_*|\le\delta_0$ is admissible if near it at $t=0$ metric and fluid are $C^\infty$ with $p,n>0$ and if \eqref{eq:gG} holds at $r_*$.

\begin{lemma}[backgrounds for the two gases]\label{lem:gback}
\begin{enumerate}
\item A static solution $(\eps,p)$ of Einstein's equations with isotropic pressure is, where $0<p<(\Gamma-1)\,\eps$, a static solution for the ideal gas with $n=\eps-\frac p{\Gamma-1}$, and where $0<p<\frac13\eps$, one for the gas of kinetic theory, with $\Te$ determined by $p/\eps$ and $n=p/\Te$.
\item Let $\eps_1\in C_c^\infty(\RR^3)$ be radial, not increasing in $r$, positive for $r<R$ and $0$ for $r\ge R$. For small $\sigma>0$ there is a static star with $\eps=\sigma\eps_1$, with vacuum outside, $2m<r$, $p\in C_c^\infty(\RR^3)$ and $0<p\le C\sigma\eps$ for $r<R$. For small $\sigma$ it is a background for the ideal gas with given $1<\Gamma<2$ and for the gas of kinetic theory, and every shell in the star is admissible.
\item Buchdahl's solution \cite[Proposition 5.5(ii)]{Paper2}, which is $C^\infty$ and asymptotically flat with $\eps>0$ on $\RR^3$, is for $q<\frac{3(\Gamma-1)}{3\Gamma-2}$ a background for the ideal gas and for $q<\frac12$ one for the gas of kinetic theory. Every shell is admissible.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $T^{ab}$ is that of the gas, $n$ is a positive function by Proposition~\ref{prop:kinetic}(ii), and $\nabla_a(nu^a)=0$, $u(s)=0$ are trivial in a static flow.

(ii) $m=\int_0^r4\pi r'^2\eps\,dr'\le C\sigma r^3$ is given by $\eps$. Let $k=\frac{m+4\pi r^3p}{r^2(1-2m/r)}$ and solve $p'=-(\eps+p)\,k$ from $p(R)=0$ inwards as long as $p\le\sigma$. There $0\le k\le C\sigma$, so $p$ does not increase in $r$, and neither does $\eps$. So $p(r)=\int_r^R(\eps+p)\,k\,dr'\le C\sigma\,(\eps+p)(r)$, hence $p\le2C\sigma\eps\le C'\sigma^2$ for small $\sigma$. This is less than $\sigma$, so the solution reaches $r=0$ with these bounds, and $p>0$ for $r<R$. All derivatives of $\eps$ vanish at $R$, hence so do those of $p$, and at $r=0$ $k/r$ is a smooth function of $r^2$. It remains to show that the entropy current tends to $0$ at the surface. A smooth function $\eps\ge0$ satisfies $|\eps'|\le C_\sigma\sqrt\eps$, so $\eps\ge\frac12\eps(r)$ on an interval of length $c_\sigma\sqrt{\eps(r)}$ to the right of $r$. Near $R$ we have $k\ge c_\sigma>0$, so $p\ge c_\sigma'\,\eps^{3/2}$. As $\frac12\eps\le n\le\eps$, the temperature lies between $c\,\eps^{1/2}$ and a constant, and $|s|\le C_\sigma(1+|\ln\eps|)$ for both gases. So $sn\to0$.

(iii) $\frac p\eps=\frac{\mathsf F}{3(1-\mathsf F)}$ with $0<\mathsf F\le q$. The condition is $\frac q{3(1-q)}<\Gamma-1$ or $<\frac13$.

In all cases \eqref{eq:gG} holds at every state by Proposition~\ref{prop:kinetic}, and the speed of light is bounded as in the proof of \cite[Proposition 5.5]{Paper2}.
\end{proof}

\begin{theorem}[data on complete surfaces]\label{thm:gasglobal}
Let a background for the gas and an admissible shell $|r-r_*|\le\delta_0$ in it be given. Let $\Dc$ be the set of all spherically symmetric data of the gas on $S_0=S_{\rm b}$ that are equal to those of the background for $|r-r_*|\ge\delta_0$ and are $C^\infty$ data for $r_1\le r\le r_2$. There is a set $\Oc\subset\Dc$ that is open in $C^3$ and has elements in every $C^0$ neighbourhood of the background data, such that every element of $\Oc$ has a development $M$ with the properties \textup{(i)} to \textup{(iv)} of \textup{\cite[Theorem 5.6]{Paper2}}, with these changes: the fluid is $C^{1,1/2}$ across the ingoing sound ray $\Cc$ and the streamline $\mathcal L$ from $X$, and $C^\infty$ in the shell outside $\Sigma\cup\Cc\cup\mathcal L\cup X$; strength and jump of the entropy are as in Proposition~\textup{\ref{prop:gspace}(i)}, and at $\mathcal L$ \eqref{eq:gsc} holds. The uniqueness statement near $X$ is Theorem~\textup{\ref{thm:gcusp}(v)}.
\end{theorem}

\begin{proof}
The proof of \cite[Theorem 5.6]{Paper2} applies, with Propositions~\ref{prop:gspace}, \ref{prop:gopen} and~\ref{prop:gpulse} and Theorem~\ref{thm:gcusp} in place of the corresponding statements. Besides them it uses the light rays, the lapse $\mu$, the domain of dependence of the label problem, and the values of $A,B$ on the initial surface, for which nothing changes. Left of the pulse the particle number of the new solution differs from that of the background by a constant, which does not enter the equations.
\end{proof}

\subsection{When the metric can be kept, and when not}\label{sec:gkept}

By Theorems~\ref{thm:gasshell} and~\ref{thm:gasglobal} smooth data of a gas have a development with a shock. First we ask whether the solution behind the shock can be changed as in \cite[Section 3]{Paper2}, where the given metric and its tensor $T$ are the starting point of the convex integration.

\begin{corollary}\label{cor:gkept}
Let $M$ be a development as in Theorem~\textup{\ref{thm:gasshell}} or~\textup{\ref{thm:gasglobal}} for the ideal gas with $\frac43<\Gamma<\frac53$, and let $c^2<\frac53-\Gamma$ at $X$. Let $\Uc$ be a neighbourhood of a point of $\Sigma$ that is close to $X$ and not on $X$. The data have a continuum of developments on the same manifold $M$ that are equal to $M$ outside $\Uc$, metric included, and pairwise not isometric relative to the initial surface. They can be chosen arbitrarily close to $M$ in $C^1$. The same is true for every gas for which $p_\eps$ lies strictly between $\frac13$ and $\frac23-c^2$ at $X$.
\end{corollary}

\begin{proof}
The points of $\Sigma\setminus X$ are shock points. The hypothesis at $X$ is an open condition on the state, so it holds behind $\Sigma$ near $X$. By \cite[Lemma 3.6]{Paper2} these points satisfy the condition (W) there; for the ideal gas $p_\eps=\Gamma-1$, and $\Gamma-1<\frac23-c^2$ is $c^2<\frac53-\Gamma$. Now \cite[Corollary 3.8]{Paper2} is the claim.
\end{proof}

The hypothesis holds, for instance, near all stars of Lemma~\ref{lem:gback}(ii) with small $\sigma$, for every $\frac43<\Gamma<\frac53$. For the gas of kinetic theory it holds at no state (Remark~\ref{rem:gkin}(1)). For the ideal gas outside the range $\frac43<\Gamma<\frac53$ no choice of the constants, of the current or of the region helps, in the following sense.

\begin{proposition}[what cannot work with the metric kept]\label{prop:gnoway}
Let $p=(\Gamma-1)(\eps-n)$ with $1<\Gamma\le\frac43$ or $\frac53\le\Gamma<2$. Let $\Uc$ be an open subset of a solution for this gas with $\nabla_a(nu^a)=0$ on $\Uc$, and let $O\subset\Uc$ be open, connected and not empty, such that on $O$ the flow $(\eps,p,n,u)$ is continuous with $n>0$. Let $J$ be a bounded continuous vector field on $O$.
\begin{enumerate}
\item If $J=nu$, then at no point of $O$ there is a state $(\eps',p',n')$ of the gas with $p'\ge0$, $n'>0$ and
\begin{equation}\label{eq:gsub}
\tr T=3p'-\eps',\qquad T-p'\ginv-\frac{\eps'+p'}{n'^2}\,JJ>0,\qquad|J|>n' .
\end{equation}
\item Let the field that is $J$ on $O$ and $nu$ on $\Uc\setminus O$ be conserved in $\Uc$. Let there be an open set $\Uc'\subset\Uc$, a Lipschitz function $\tau$ on $\Uc'$ and a number $T_0$ such that $O_0:=\{x\in O\cap\Uc':\tau(x)<T_0\}$ is not empty and has compact closure in $\Uc'$, and such that $u^\flat=-\mathsf N\,d\tau$ with $\mathsf N>0$ on $O_0$. Then there are no functions $\eps',p'\ge0,n'>0$ on $O$ that belong to states of the gas and satisfy \eqref{eq:gsub} at every point of $O$.
\end{enumerate}
\end{proposition}

By \cite[Definition 3.1]{Paper2} \eqref{eq:gsub} is what convex integration in the form of \cite[Theorem B]{Paper1} needs. No condition on the entropy is used.

\begin{proof}
Let $\mathsf a=-J\cdot u$, $k=\frac1{\Gamma-1}$ and $a=3-k$. Positivity in \eqref{eq:gsub} on covectors orthogonal to $u$ gives $\pi:=p-p'>0$, and on $u^\flat$ it gives $\eps+p'>\frac{\eps'+p'}{n'^2}\mathsf a^2$. As $J$ is timelike, $|J|\le|\mathsf a|$. So
\begin{equation}\label{eq:gtwosided}
n'^2<\mathsf a^2<n'^2\,\frac{\eps+p'}{\eps'+p'} .
\end{equation}
Since $\eps-3p=n-a\,p$, the trace condition says $n'=n-a\pi$.

\emph{Let $\Gamma\le\frac43$.} Then $a\le0$, so $n'\ge n$ and $|\mathsf a|>n$.

\emph{Let $\Gamma\ge\frac53$.} Then $\frac32\le a<2$. We show that the right side of \eqref{eq:gtwosided} is less than $n^2$, so $|\mathsf a|<n$. By scaling let $n=1$. Then $x:=a\pi\in(0,1)$, because $n'>0$. With $\mathsf D=\eps+p=1+(k+1)p$ we have $\eps+p'=\mathsf D-\pi$ and $\eps'+p'=\mathsf D-4\pi$, and
\[
n'^2(\eps+p')-(\eps'+p')=\pi\,\mathsf F,\qquad\mathsf F=3-2a\mathsf D+a^2\pi\mathsf D+2a\pi-a^2\pi^2 .
\]
As $\frac{\partial\mathsf F}{\partial\mathsf D}=a(x-2)<0$ and $p\ge\pi$, $\mathsf F$ is at most its value at $p=\pi$, which is $(3-2a)+(3a-6)\,x+(3-a)\,x^2$. This polynomial is strictly convex, $\le0$ at $x=0$ and $0$ at $x=1$. So $\mathsf F<0$.

In both cases $|\mathsf a|\ne n$. This proves (i), where $\mathsf a=n$. In (ii) $\mathsf a$ is continuous and $O$ is connected. So $\mathsf a-n$ has no zero and one sign on $O$: for $\Gamma\ge\frac53$ it is negative; for $\Gamma\le\frac43$ either $\mathsf a>n$ on $O$ or $\mathsf a<-n$ on $O$. The field $\mathsf K$ that is $J-nu$ on $O$ and $0$ outside is conserved in $\Uc$. Let $\eta_1\in C_c^\infty(\Uc')$ be $1$ near $\overline{O_0}$, and let $\varphi=\eta_1\,(T_0-\tau)_+$, continued by $0$. This is a Lipschitz function with compact support in $\Uc$. Almost everywhere on $O\setminus O_0$ we have $d\varphi=0$, and on $O_0$ $d\varphi=-d\tau$. Hence
\[
0=\int_O\mathsf K^a\partial_a\varphi\,dV=-\int_{O_0}\frac{\mathsf a-n}{\mathsf N}\,dV .
\]
As $O_0$ is open and not empty, this is a contradiction.
\end{proof}

\begin{remark}\label{rem:gregions}
\emph{Which regions are covered.} Let $M$ be a development as in Theorem~\ref{thm:gasshell} or~\ref{thm:gasglobal} for such a $\Gamma$. The conclusion of (ii) holds for all open connected sets $O\ne\emptyset$ behind $\Sigma$ of one of the following two kinds, with $\Uc=M$: (1) $\overline O$ is compact and contained in the part $t>t_*$ of the shell behind $\Sigma$, $\Sigma$ included; (2) $O$ consists of pieces of streamlines, as long as one likes, that start on $\Sigma$ at the points of an open connected set $B\subset\Sigma$ with compact closure in $\Sigma\setminus X$. The regions in the proof of \cite[Theorem 3.7]{Paper2} are of the second kind.

\emph{Proof.} On compact subsets of the part $t>t_*$ behind $\Sigma$ the flow is a Lipschitz function of $(t,r)$, because $A,B>0$ there. So the lines orthogonal to the flow are the solutions of $\frac{dt}{dr}=\mathsf s_\perp(t,r)$ with a Lipschitz function $\mathsf s_\perp$, which we continue to a bounded Lipschitz function on the plane. Let $\tau(t,r)$ be the value at $r=r_*$ of the solution through $(t,r)$. It is Lipschitz on bounded sets, increases in $t$, and is constant along the lines orthogonal to the flow. So $u^\flat=-\mathsf N\,d\tau$ with $\mathsf N>0$. In case (1) take $T_0$ larger than all values of $\tau$ on $\overline O$ and $\Uc'$ a bounded neighbourhood of $\overline O$. In case (2) let $\mathcal A_0$ be the earliest sphere of $\Sigma$ that meets $\overline B$. The gas crosses $\Sigma$ only from ahead to behind, so $O$ lies between the streamline from $\mathcal A_0$ and $\Sigma$. Near $\mathcal A_0$ this is a sector with two timelike sides. $\tau$ is there larger than its value $\tau_0$ on $\mathcal A_0$, and the diameter of the part of the sector with $\tau<T_0$ tends to $0$ for $T_0\to\tau_0$. As $B$ has points close to $\mathcal A_0$, $O_0$ is not empty for $T_0>\tau_0$, and for $T_0$ close to $\tau_0$ its closure is compact in a small neighbourhood $\Uc'$ of $\mathcal A_0$. \qed

Not covered are regions that begin at $X$ and regions without a beginning in the sense of (ii). The proposition excludes a method. It does not say that there are no other solutions with the metric of $M$.
\end{remark}

\subsection{The wedge}\label{sec:gwedge}

Now we change the metric, too. Only the components of $T$ in the plane orthogonal to the spheres are kept, and only at one sphere $\mathcal A$ of the shock. The pressure in the directions of the sphere may jump, and so the trace of $T$ is free. The price is that the change is not confined to a small set given in advance. It starts at $\mathcal A$ and lies between two walls that move apart, see Figure~\ref{fig:gwedge}.

\begin{theorem}[a continuum of futures from every sphere of a shock]\label{thm:wedge}
Let $M$ be a spherically symmetric development of data on a connected surface $S_0$, for a gas or for a barotropic law with $0<p'<1$. Let $\Sigma$ be a spherically symmetric timelike hypersurface of shock points in the future of $S_0$, let $\mathcal A\subset\Sigma$ be a sphere, and suppose the following near $\mathcal A$: $r>2m$, and $r$ increases outwards; metric and fluid are $C^\infty$ on both sides up to $\Sigma$, with positive density; the fluid ahead of $\Sigma$ is on the side of larger $r$; and $\Sigma$ is faster than sound relative to the fluid ahead. Let $a$ be the state ahead of $\Sigma$ at $\mathcal A$ and $b$ the state behind. So $s_b>s_a$ for a gas, and for a law the flux of $nu$ increases strictly through $\Sigma$. For a gas let in addition \eqref{eq:gE} hold for the state $b$. Then there is a continuum of developments $M_\lambda$, $\lambda\in\mathsf\Lambda$, of the same data with the following properties.
\begin{enumerate}
\item $M_\lambda$ contains $M\setminus J^+(\mathcal A)$ with its metric and its fluid, and a neighbourhood of $\mathcal A$. In $J^+(\mathcal A)$ there is an open set $\Omega_\lambda$ that starts at $\mathcal A$ and lies between two smooth timelike walls: $S_+$, tangent to $\Sigma$ at $\mathcal A$, and $S_-$, which starts at $\mathcal A$ with a velocity strictly between those of $u_b$ and of $\Sigma$ that can be chosen. To the left of $S_-$ the solution is that of $M$ behind $\Sigma$. To the right of $S_+$ it is the flow ahead of $\Sigma$, continued as a $C^\infty$ solution beyond $\Sigma$. In it $S_+$ is a hypersurface that does not depend on $\lambda$.
\item In $\Omega_\lambda$ the metric is of class $C^2$, the velocity is continuous, and $\eps,p,n$, for a gas also $s$, are constants $\eps'_\lambda<\eps_b$, $p'_\lambda<p_b$, $n'_\lambda<n_b$, $s_a<s'_\lambda<s_b$ that belong to the law. $\eps'_\lambda\ne\eps'_{\lambda'}$ for $\lambda\ne\lambda'$.
\item The metric $g_\lambda$ is of class $C^{1,1}$. For a gas $\nabla_a(nu^a)=0$. The walls $S_+$ and $S_-$ produce entropy strictly.
\item $g_\lambda$ is obtained from a spherically symmetric metric $g_0$ of class $C^{1,1}$ that is equal to $g$ outside $J^+(\mathcal A)$, by a change inside $\Omega_\lambda$ that is as small in $C^1$ as one likes.
\item For $\lambda\ne\lambda'$ $M_\lambda$ and $M_{\lambda'}$ are not isometric relative to $S_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
For a barotropic law let $n(\eps)$ be the density of \cite[(2.1)]{Paper2}. The fluxes of $nu$ through $\Sigma$ at $\mathcal A$ on the two sides have the ratio $\Lambda_0>1$. For a gas let $\Lambda_0=1$. We write $x_b$ for the value of a quantity $x$ behind $\Sigma$ at $\mathcal A$.

\step{Step 1: the numbers.} We look for a state $(\eps',p',n')$ of the law and a number $0\le\iota<1$, which is $0$ for a gas, with
\begin{equation}\label{eq:gnumbers}
0<p_b-p'<\eps_b-\eps',\qquad n'<(1-\iota)\,n_b,\qquad(1-\iota)^2n_b^2\,(\eps'+p')<n'^2(\eps_b+p'),
\end{equation}
and in addition $s_a<s'<s_b$ for a gas, and $0<\iota$, $(1-\iota)\Lambda_0>1$ for a law. Let $\eps'=\eps_b-\delta'$ with small $\delta'>0$.

\emph{Gas.} Let $n'=n_b-\xi\,\frac{n_b}{w_b}\,\delta'$ with $0<\xi<\frac12$. As $\frac nw\,p_n=c^2-p_\eps$, we have $p_b-p'=\delta'\big(p_\eps+\xi\,(c^2-p_\eps)\big)+O(\delta'^2)$. The quotient of the two sides of the third condition is $1-\frac{1-2\xi}{w_b}\,\delta'+O(\delta'^2)$, and by \eqref{eq:ggibbs} $n\Te\,(s_b-s')=(1-\xi)\,\delta'+O(\delta'^2)$. So for small $\delta'$ all conditions hold if $0<p_\eps+\xi\,(c^2-p_\eps)<1$. For $0<\xi<\frac12$ this number takes all values strictly between $p_\eps$ and $\frac12(p_\eps+c^2)$, or it is constant and equal to $c^2\in(0,1)$. The interval meets $(0,1)$ if and only if \eqref{eq:gE} holds. We fix such a $\xi$.

\emph{Law.} Let $p'=p(\eps')$, $n'=n(\eps')$, $\iota=\frac23\,\frac{\delta'}{w_b}$. Then $p_b-p'=c^2\delta'+O(\delta'^2)$, $n'/n_b=1-\frac{\delta'}{w_b}+O(\delta'^2)$, and the quotient of the two sides of the third condition is $1+\frac{\delta'}{w_b}-2\iota+O(\delta'^2)=1-\frac{\delta'}{3w_b}+O(\delta'^2)$.

In both cases all small $\delta'$ are allowed. They are the parameters $\lambda$. We fix one of them, and we omit the index $\lambda$ until Step 7.

\step{Step 2: the exteriors.} The flow ahead of $\Sigma$ continues beyond $\Sigma$ near $\mathcal A$ as a $C^\infty$ solution. For $\Sigma$ is faster than sound relative to it, so in a label system of this flow $\Sigma$ is a curve $(\sigma,\chi)$ with $\sigma'<0<\chi'$, and the Cauchy problem for the label system with the values on this curve has a $C^\infty$ solution on both sides of it, by the proof of \cite[Lemma 4.2]{Paper2}. Ahead of $\Sigma$ it is the given flow, by uniqueness. We use coordinates $(v,r)$ such that $v$ is constant on ingoing light rays,
\begin{equation}\label{eq:gvr}
g=-e^{2b}f\,dv^2+2e^b\,dv\,dr+r^2d\Omega^2,\qquad f=1-\frac{2m}r,
\end{equation}
with the future null vectors $l=e^{-b}\partial_v+\frac12f\,\partial_r$ and $k=-\partial_r$, $g(l,k)=-1$. On the right we use them for the flow ahead and its continuation, with functions $b_+,m_+$, and on the left for the solution behind $\Sigma$, with $b_-,m_-$. On $\mathcal A$ let $v=0$, $r=r_{\mathcal A}$ and $b_+=b_-=:b_0$. For a metric \eqref{eq:gvr} let $T:=\frac1{8\pi}G$, and
\[
\mathsf x=T(\partial_r,\partial_r),\qquad\mathsf y=T(l,k),\qquad\mathsf z=T(l,l),\qquad P_\perp=T(\mathsf e,\mathsf e)
\]
for unit vectors $\mathsf e$ tangent to the spheres. For every such metric
\begin{gather}
b_r=4\pi r\,\mathsf x,\qquad m_r=4\pi r^2\big(\mathsf y+\tfrac12f\,\mathsf x\big),\qquad m_v=4\pi r^2e^b\big(\mathsf z-\tfrac14f^2\,\mathsf x\big),\qquad\tr T=2P_\perp-2\mathsf y,\label{eq:gvrein}\\
\mathsf y_r=e^{-b}\,\mathsf x_v+\tfrac12f\,\mathsf x_r+\tfrac1r\big(\mathsf x-2\mathsf y-2P_\perp\big)-8\pi r\,\mathsf x\,\mathsf y .\label{eq:gvrbianchi}
\end{gather}
The last equation is a component of $\nabla_aT^{ab}=0$. For a perfect fluid $\mathsf y=\frac12(\eps-p)$.

\emph{Walls.} Let $\ell=\partial_v+\kappa\,\partial_r=e^bl+\vartheta k$ with $\vartheta=\frac12fe^b-\kappa>0$ be tangent to a timelike curve, across which $b$ and $m$ are continuous. The derivative of $m$ along $\ell$ is the same on both sides. By \eqref{eq:gvrein} this says $e^b[\mathsf z]+\frac12fe^b[\mathsf y]-\vartheta[\mathsf y]-\frac12f\vartheta[\mathsf x]=0$. So
\begin{equation}\label{eq:gwall}
[\mathsf y]=\vartheta e^{-b}[\mathsf x]\quad\Longrightarrow\quad[\mathsf z]=\vartheta^2e^{-2b}[\mathsf x],\qquad[T]=e^{-2b}[\mathsf x]\,\ell\ell\ \text{ in the plane of $(v,r)$},
\end{equation}
and then the flux $T(\nu,\cdot)$ of energy and momentum through the wall is continuous, $\nu(\ell)=0$. Conversely, on $\Sigma$ this flux is continuous, so there $[T]$ is a multiple of $\ell\ell$ in this plane and $[\mathsf y]=\vartheta e^{-b}[\mathsf x]$.

Let $\ell_+=\partial_v+\kappa_+\partial_r$ be tangent to $\Sigma$ at $\mathcal A$, and let $\ell_-=\partial_v+\kappa_-\partial_r$ at $\mathcal A$ have the chosen velocity between $u_b$ and $\ell_+$. So $\kappa_-<\kappa_+$, because the fluid crosses $\Sigma$ from the right to the left. Let $\mathsf x_0,\mathsf y_0,\mathsf z_0$ be the values of $\mathsf x,\mathsf y,\mathsf z$ behind $\Sigma$ at $\mathcal A$.

\step{Step 3: the metric between the walls.} Let $O=\{0<v<\delta,\ \kappa_-v<r-r_{\mathcal A}<\kappa_+v\}$, $K=\kappa_+-\kappa_->0$, and use $(v,z)$ with $r=r_{\mathcal A}+\kappa_-v+Kvz$, $0\le z\le1$, as coordinates. We construct in $O$ a metric \eqref{eq:gvr} with
\[
\tr T=\mathsf t_0:=3p'-\eps'
\]
exactly, which matches the right exterior on $S_+=\{z=1\}$ and the left exterior on $S_-=\{z=0\}$, and for which $\mathsf x,\mathsf y,\mathsf z\to\mathsf x_0,\mathsf y_0,\mathsf z_0$ at $\mathcal A$. If $\mathsf x$ is given in $O$, then by \eqref{eq:gvrein}, \eqref{eq:gvrbianchi} the metric is determined by its values on $S_+$ and
\begin{equation}\label{eq:gradial}
b_r=4\pi r\,\mathsf x,\quad m_r=4\pi r^2\big(\mathsf y+\tfrac12f\,\mathsf x\big),\quad\mathsf y_r=e^{-b}\,\mathsf x_v+\tfrac12f\,\mathsf x_r+\tfrac1r\big(\mathsf x-4\mathsf y-\mathsf t_0\big)-8\pi r\,\mathsf x\,\mathsf y .
\end{equation}
Indeed, for a solution of these equations the first two say that $\mathsf x,\mathsf y$ are the components of $T$, and by comparison with \eqref{eq:gvrbianchi} $2P_\perp=2\mathsf y+\mathsf t_0$. Let
\[
\mathsf x=\mathsf x_0+x_1(v)\,\varphi_1(z)+x_2(v)\,\varphi_2(z)
\]
with two functions $\varphi_1,\varphi_2\ge0$ in $C_c^\infty((0,1))$, not $0$, the support of $\varphi_1$ to the left of that of $\varphi_2$. On the left we need a new null coordinate: let $v\mapsto\bar v=v\,(1+x_3(v))$ be the relation between $v$ and the coordinate $\bar v$ of the left exterior. Then in the left exterior $b=b_-(\bar v,r)+\ln\bar v'(v)$, while $\mathsf x,\mathsf y,\mathsf z$ and $m$ do not change. We integrate \eqref{eq:gradial} from $z=1$ to $z=0$ with the values
\[
b=b_+,\qquad m=m_+,\qquad\mathsf y=\mathsf y_++\vartheta_+e^{-b_+}(\mathsf x_0-\mathsf x_+)\qquad\text{at }z=1,
\]
$\vartheta_+=\frac12fe^{b_+}-\kappa_+$. By \eqref{eq:gwall} this is the matching at $S_+$. At $z=0$ the matching requires
\begin{equation}\label{eq:gleft}
\mathsf y-\mathsf y_--\vartheta_-e^{-b}(\mathsf x_0-\mathsf x_-)=0,\qquad\tfrac1v\,(m-m_-)=0,\qquad1+x_3+\dot x_3=e^{b-b_-},
\end{equation}
with $\vartheta_-=\frac12fe^b-\kappa_-$ and the values of the left exterior at $(\bar v,r)$. A dot is $v\frac d{dv}$. These are three equations for $x_1,x_2,x_3$. As $\partial_r=\frac1{Kv}\partial_z$ and $\partial_v|_r=\partial_v|_z-\frac{\kappa_-+Kz}{Kv}\,\partial_z$, \eqref{eq:gradial} is $b_z=4\pi rKv\,\mathsf x$, $m_z=4\pi r^2Kv\,(\mathsf y+\frac12f\mathsf x)$,
\begin{equation}\label{eq:gyz}
\mathsf y_z=\sum_{j=1}^2\Big[e^{-b}\big(K\dot x_j\,\varphi_j-(\kappa_-+Kz)\,x_j\,\varphi_j'\big)+\tfrac12f\,x_j\,\varphi_j'\Big]+Kv\Big[\tfrac1r\big(\mathsf x-4\mathsf y-\mathsf t_0\big)-8\pi r\,\mathsf x\,\mathsf y\Big].
\end{equation}
So the left sides of \eqref{eq:gleft}, minus the right side in the third equation, are $C^\infty$ functions of $(v,x,\dot x)$ near $0$, also at $v=0$, where $x$ and $\dot x$ are regarded as independent variables; the second one because $m=m_-=m_{\mathcal A}$ for $v=0$. We compute them at $v=0$.

Let $\bar\varphi_j=\int_0^1\varphi_j\,dz$ and $\hat\varphi_j=\int_0^1z\varphi_j\,dz$. At $v=0$ $b=b_0$, $f=f_0$, and $\mathsf y=\mathsf y_0$ at $z=1$, by the relation on $\Sigma$ in Step 2. With $\int\varphi_j'=0$, $\int z\varphi_j'=-\bar\varphi_j$, $\int z^2\varphi_j'=-2\hat\varphi_j$ we get from \eqref{eq:gyz}
\[
\begin{gathered}
\mathsf y|_{z=0}-\mathsf y_0=-e^{-b_0}K\sum_j(\dot x_j+x_j)\,\bar\varphi_j,\\
\int_0^1(\mathsf y-\mathsf y_0)\,dz=-\int_0^1z\,\mathsf y_z\,dz=-\sum_j\Big[e^{-b_0}\big(K(\dot x_j+2x_j)\,\hat\varphi_j+\kappa_-x_j\,\bar\varphi_j\big)-\tfrac12f_0\,x_j\,\bar\varphi_j\Big].
\end{gathered}
\]
The derivative of $m_+$ along $\ell_+$ at $\mathcal A$ is the same as that of $m$ behind $\Sigma$, which is $m_{-,v}+\kappa_+m_{-,r}$. So at $v=0$
\[
\begin{aligned}
\tfrac1v(m-m_-)\big|_{z=0}&=(m_{-,v}+\kappa_+m_{-,r})-4\pi r^2K\int_0^1\big(\mathsf y+\tfrac12f\mathsf x\big)dz-\big((1+x_3)\,m_{-,v}+\kappa_-m_{-,r}\big)\\
&=-x_3\,m_{-,v}+4\pi r^2K\sum_j\Big[e^{-b_0}K(\dot x_j+2x_j)\,\hat\varphi_j+\big(e^{-b_0}\kappa_--f_0\big)\,x_j\,\bar\varphi_j\Big],
\end{aligned}
\]
because $m_{-,r}=4\pi r^2(\mathsf y_0+\frac12f_0\mathsf x_0)$. The determinant $\bar\varphi_1\hat\varphi_2-\bar\varphi_2\hat\varphi_1$ is positive, by the position of the supports. So $Y=(\sum x_j\bar\varphi_j,\ \sum x_j\hat\varphi_j,\ x_3)$ are coordinates in place of $x$, and at $v=0$ \eqref{eq:gleft} is the linear system
\[
\dot Y=-\mathsf L\,Y,\qquad\mathsf L=\begin{pmatrix}1&0&0\\ a_1&2&a_2\\0&0&1\end{pmatrix}
\]
with constants $a_1,a_2$. By the implicit function theorem \eqref{eq:gleft} is equivalent to $\dot Y=-\mathsf LY+v\,H(v,Y)$ for small $v,Y,\dot Y$, with a $C^\infty$ function $H$. Solutions that are bounded for $v\to0$ satisfy
\[
Y(v)=v\int_0^1\varrho^{\mathsf L}\,H\big(\varrho v,Y(\varrho v)\big)\,d\varrho .
\]
For small $\delta$ the right side is a contraction in a small ball of $C^0([0,\delta])$. The iterates are bounded in every $C^k$, because the derivative of highest order is multiplied by at most $C\delta$. So there is a solution $Y\in C^\infty([0,\delta])$, and $Y(0)=0$.

\emph{Result.} $b,m,\mathsf x,\mathsf y,\mathsf z$ are $C^\infty$ functions of $(v,z)\in[0,\delta]\times[0,1]$, and at $v=0$ $\mathsf x,\mathsf y,\mathsf z$ have the constant values $\mathsf x_0,\mathsf y_0,\mathsf z_0$; for $\mathsf z$ use the third equation in \eqref{eq:gvrein}. For a smooth function of $(v,z)$ that is constant at $v=0$ the derivatives in $(v,r)$ are bounded. So $T$ is Lipschitz in $(v,r)$ on $\overline O$. By \eqref{eq:gvrein} so are $b_r,m_r,m_v$. The same is true for $b_v$, which is at $v=0$ equal to $b_{+,v}+\kappa_+(b_{+,r}-4\pi r\mathsf x_0)$ for all $z$. Moreover $2P_\perp=2\mathsf y+\mathsf t_0\to\mathsf t_0+\eps_b-p_b$ at $\mathcal A$.

\step{Step 4: the metric $g_0$ is $C^{1,1}$.} We glue the right exterior (to the right of $\Sigma$ for $v\le0$ and of $S_+$ for $v\ge0$), $\overline O$, and the left exterior (to the left of $\Sigma$ and of $S_-$). For $v\le0$ let $v$ on the left be the null coordinate that agrees with $v$ on $\Sigma$, so $\bar v=v$ and $b_+=b_-$ on $\Sigma$. Hence $b_{+,v}+\kappa_+b_{+,r}=b_{-,v}+\kappa_+b_{-,r}$ at $\mathcal A$. With the value of $b_v$ just found and $b_{-,r}=4\pi r\mathsf x_0$ the derivative of $\ln\bar v'=b-b_-$ along $S_-$ is $0$ at $v=0$, so $\bar v$ is a $C^{2,1}$ function of $v$ near $0$. In the coordinates $(v,r)$ the result is a metric \eqref{eq:gvr} near $\mathcal A$ for which $b$ and $m$ are continuous and piecewise $C^{1,1}$. We show that there are null coordinates $x^\pm$ in which it is $C^{1,1}$. This is Steps 2 to 5 in the proof of \cite[Proposition 4.11]{Paper2}, with $\Sigma\cup S_+\cup S_-$ in place of $\Sigma$, with $\mathcal A$ in place of $p_*$, and with a spacelike base curve $\mathcal S$ in $M$ shortly before $\mathcal A$. The facts used there are the following. (1) Light rays are unique, since they are the lines $v=\mathrm{const}$ and the solutions of $\frac{dr}{dv}=\frac12fe^b$; and each meets $\Sigma\cup S_+$ and $\Sigma\cup S_-$ at most once, transversally. (2) $r$, $m$ and the induced metric agree on both sides of the curves. So the static frame $e_0,e_1$ is the same on both sides, and the curves have the tangent vectors $\mathbf t(z)$ with the same $z$. (3) The connection form of the static frame is $\mathfrak a\,e^0+\mathfrak k\,e^1$ with $\mathfrak a=f^{-1/2}\big(\frac m{r^2}+4\pi rT(e_1,e_1)\big)$ and $\mathfrak k=\frac{4\pi r}{\sqrt f}T(e_0,e_1)$, for every spherically symmetric metric. On the tangent vector of a wall it does not jump, because $T(\nu,\cdot)$ is continuous there. (4) The Gauss curvature of the surface is $\frac{2m}{r^3}+4\pi\tr_hT-8\pi P_\perp$, where $\tr_hT=-2\mathsf y$ is the trace in the plane of $(v,r)$. It is bounded and piecewise Lipschitz. Here $\frac1A$ does not occur, and all estimates are simpler than there. The result is $g_0=-e^{2\varpi}dx^+dx^-+r^2d\Omega^2$ with $\varpi,r\in C^{1,1}$. Outside $J^+(\mathcal A)$ $x^\pm$ are the null coordinates of $M$ for the base curve $\mathcal S$. In $O$ they are $C^\infty$ functions of $(v,r)$, as one sees by following the light rays from $\mathcal S$ through the exteriors, which are smooth up to the walls. So $g_0$ is $C^\infty$ in $\Omega:=O\times S^2$.

\step{Step 5: a strict subsolution in $\Omega$.} \emph{The current.} On $S_\pm$ let $\varphi_\pm(v)=r^2e^bn\,(\kappa_\pm u^v-u^r)$ with the values of the exterior flows; $\varphi_\pm\,dv\,d\omega$ is the number of particles that cross the wall from the right to the left. At $v=0$ $\varphi_\pm>0$, because $\ell_+$ is faster than the fluid ahead and $\ell_-$ is faster than $u_b$. For small $v$ this remains true. Let $\Psi_\pm(v)$ vanish at $v=0$, let $\Psi_+'=(1-\iota)\Lambda_0\,\varphi_+$, $\Psi_-'=(1-\iota)\,\varphi_-$, and
\[
\Psi=z\,\Psi_+(v)+(1-z)\,\Psi_-(v),\qquad r^2e^b\,(J_0^v,J_0^r)=(\Psi_r,-\Psi_v).
\]
So $\nabla_aJ_0^a=0$, and the flux of $J_0$ through $S_+$ and $S_-$ from the right to the left is $\Psi_+'$ and $\Psi_-'$. At $v=0$ these are the fluxes of $(1-\iota)\,n_bu_b$ through $\ell_+$ and $\ell_-$, for $\ell_+$ by the definition of $\Lambda_0$. A vector in the plane is determined by its fluxes through two directions, and $J_0$ is at $v=0$ independent of $z$. So $J_0\to(1-\iota)\,n_bu_b$ at $\mathcal A$, and like $T$ it is Lipschitz on $\overline O$.

\emph{The conditions.} At $\mathcal A$ let $e_b\perp u_b$ be the unit vector in the plane and $h_S$ the inverse metric of the sphere. There
\[
T-p'\ginv-\frac{\eps'+p'}{n'^2}J_0J_0=(p_b-p')\,e_be_b+(P_\perp-p')\,h_S+\Big(\eps_b+p'-(\eps'+p')\frac{(1-\iota)^2n_b^2}{n'^2}\Big)u_bu_b,
\]
and $2(P_\perp-p')=(\eps_b-\eps')-(p_b-p')$. By \eqref{eq:gnumbers} this is positive definite, and $|J_0|=(1-\iota)\,n_b>n'$. The trace of $T$ is $3p'-\eps'$ exactly. By continuity $(g_0,J_0)$ is on $\Omega$ a strict subsolution \cite[Definition 3.1]{Paper2} for the law that consists of the constant functions $\eps',p',n'$, if $\delta$ is small, and all inequalities hold with a positive margin. So \cite[(3.3)]{Paper2} holds on $\Omega$ with one constant.

\step{Step 6: the solutions.} Take $(\frac12(x^++x^-),(r_{\mathcal A}+\frac12(x^+-x^-))\,\mathbf n)$, $\mathbf n\in S^2$, as coordinates near $\mathcal A$ in $\RR^4$; we may assume that $x^\pm$ vanish on $\mathcal A$. Let $\mathsf d$ be the distance to the complement of $\Omega$ and $\eta>0$ small. \cite[Theorem 3.2 and Lemma 3.3]{Paper2} with $\eta_0=\eta\min(1,\mathsf d^2)$ give in $\Omega$ a metric $g_\lambda\in C^2(\Omega)$ and a continuous $u$ with
\[
\begin{gathered}
G[g_\lambda]=8\pi\big((\eps'+p')\,uu+p'g_\lambda^{-1}\big),\\
|g_\lambda-g_0|+|\partial(g_\lambda-g_0)|\le\eta\min(1,\mathsf d^2),\qquad|\partial^2(g_\lambda-g_0)|\le C,\\
\sqrt{|g_\lambda|}\,n'u^a=\sqrt{|g_0|}\,J_0^a+\partial_b\beta^{ab},\qquad|\beta|\le\eta\min(1,\mathsf d^2),\qquad|\partial_b\beta^{ab}|\le C .
\end{gathered}
\]
Outside $\Omega$ let $g_\lambda=g_0$ with the fluid of the exteriors. By the argument in \cite[Section 3.5]{Paper2} under ``Regularity'' $g_\lambda\in C^{1,1}$. Einstein's equations hold almost everywhere. By \cite[Lemma 3.4]{Paper2} the field $1_\Omega\,\partial_b\beta^{ab}$ has divergence $0$ across $\partial\Omega$. So the divergence of $nu$ on the walls is given by the difference of the fluxes of $J_0$ and of the exterior flows. For a gas it is $0$. For a law it is $\big((1-\iota)\Lambda_0-1\big)\varphi_+\,dv\,d\omega$ on $S_+$ and $\iota\,\varphi_-\,dv\,d\omega$ on $S_-$, and both are positive. For a gas the entropy per particle is constant in $\Omega$, so in the same way
\[
\nabla_a(s\,nu^a)=\varphi_+\,(s'-s|_{S_+})\,dv\,d\omega\ \text{ on }S_+,\qquad\nabla_a(s\,nu^a)=\varphi_-\,(s|_{S_-}-s')\,dv\,d\omega\ \text{ on }S_-,
\]
where $s|_{S_\pm}$ are the values in the exteriors. As $s_a<s'<s_b$, both are positive for small $\delta$. On $\Sigma$ before $\mathcal A$ nothing has changed.

\step{Step 7: the space-time $M_\lambda$ and its Cauchy surface.} In $M$ let $x^\pm$ be null coordinates near $\mathcal A$ as in Step 4. The change from a chart of $M$ to $(x^\pm,\mathbf n)$ is $C^\infty$ on each side of $\Sigma$ and an isometry of $C^{1,1}$ metrics, so it is of class $C^{2,1}$. We may assume that $(x^\pm,\mathbf n)$ are $C^\infty$ coordinates of $M$ near $\mathcal A$: otherwise we replace the $C^\infty$ structure of $M$ near $\mathcal A$ by one that contains them, within the same $C^{2,1}$ structure. (With a cut-off function interpolate between $(x^\pm,\mathbf n)$ near $\mathcal A$ and an approximation that is $C^\infty$ on $M$.) For small $\rho>0$ let
\[
E_\rho=\{x^+>-\rho,\ x^->-\rho,\ x^++x^-<\rho\} .
\]
\emph{For small $\rho$ $J^+(\mathcal A)\cap(E_\rho\times S^2)=\{x^\pm\ge0\}$ in $M$.} Along future directed causal curves in $E_{\rho_0}\times S^2$, $\rho_0$ fixed, $x^+$ and $x^-$ do not decrease. If the claim is false, there are causal curves from $\mathcal A$ that leave $E_{\rho_0}\times S^2$ and end at points that tend to $\mathcal A$. $M$ is globally hyperbolic, so a subsequence converges to a causal curve $\gamma$ from a point of $\mathcal A$ to a point of $\mathcal A$ that is not contained in $\mathcal A$. A suitable rotation $R$ takes its end to its beginning. So the curves $\gamma,R\gamma,R^2\gamma,\dots$ form a causal curve without end in the past. It meets the invariant surface $S_0$ never or infinitely often, a contradiction.

Let $D=M\setminus J^+(\mathcal A)$. It is open, because $M$ is globally hyperbolic and $\mathcal A$ is compact, it contains $S_0$, and causal curves that start in $D$ do not leave it to the past. Let $M_\lambda$ be the union of $D$ and of $E_\rho\times S^2$ with the metric $g_\lambda$ of Step 6, with $\rho$ so small that this is contained in the set constructed there, and with $\Omega$ now replaced by its part $\Omega_\lambda$ over $E_\rho$. The two parts are glued along $\{x^+<0\text{ or }x^-<0\}$, where the metrics are equal. $M_\lambda$ is Hausdorff: if points of the overlap converge in $E_\rho\times S^2$ to a point with $x^\pm\ge0$, they converge in $M$ to the point with the same coordinates, which does not lie in $D$. The walls are timelike, so $\Omega_\lambda\subset\{x^\pm>0\}$.

\emph{$S_0$ is a Cauchy surface.} $F=x^++x^-$ has a timelike gradient for $g_0$, uniformly on $E_\rho\times S^2$. So for small $\eta$ it is strictly increasing along future directed causal curves of $g_\lambda$ there. Where $x^+<0$ or $x^-<0$ the metric is $g_0$, for which $x^\pm$ do not decrease along such curves. So a future directed causal curve does not leave $\{x^\pm\ge0\}$, and a past directed one does not enter it from $D$. For small $\rho$ the set $E_\rho\times S^2$ lies in the future of $S_0$ and does not meet $S_0$.

Let $\gamma$ be a causal curve in $M_\lambda$ without endpoints. First let $\gamma$ contain a point $x$ with $x^\pm\ge0$, and follow it from there to the past. It cannot stay in $\{x^\pm\ge0,\ F\le F(x)\}$, which is compact, by \cite[Lemma 5.2]{Paper2}. So it enters $D$ at a point in the future of $S_0$ and stays in $D$. There it is a causal curve of $M$, and it has no past endpoint in $M$, because this would lie in $D$. So it meets $S_0$. Now let $\gamma$ be contained in $D$. Again it has no past endpoint in $M$. If it has a future endpoint in $M$, this lies in $J^+(\mathcal A)$; we continue $\gamma$ in $M$, and the added part lies in $J^+(\mathcal A)$ and does not meet $S_0$. So $\gamma$ meets $S_0$. In both cases it meets $S_0$ only once, since it does not come back to $D$ and in $D$ it is a causal curve of $M$.

So $M_\lambda$ is a development of the same data, and (i) to (iv) are proved.

\step{Step 8: different $\lambda$.} Let $\lambda\ne\lambda'$, and let $\Phi_1:M_\lambda\to M_{\lambda'}$ be an isometry relative to $S_0$. Let $N$ be the union of $D$ and of the right exterior up to $S_+$, over a set $E_\rho$ that is small enough for both. It is connected, because $S_0$ is connected and every point of $D$ is joined with $S_0$ by a causal curve in $D$. It is contained in $M_\lambda$ and in $M_{\lambda'}$, with the same metric, since $S_+=\{r=r_{\mathcal A}+\kappa_+v\}$ does not depend on $\lambda$. By the proof of \cite[Lemma 2.17]{Paper2} $\Phi_1$ is the identity on $N$. By continuity it is the identity on $S_+$, and it maps points of $\Omega_\lambda$ near $S_+$ to points of $\Omega_{\lambda'}$. In $\Omega_\lambda$ and $\Omega_{\lambda'}$ the metrics are $C^2$, so $\Phi_1$ is $C^3$ there and maps the tensor $T$ of the one to that of the other. $T^a{}_b$ has the simple eigenvalue $-\eps'_\lambda$, the other one is $p'_\lambda>-\eps'_\lambda$. So $\eps'_\lambda=\eps'_{\lambda'}$, a contradiction.
\end{proof}

\begin{corollary}[barotropic laws]\label{cor:gwlaw}
Let $M$ be a development as in \cite[Theorem 5.3 or 5.6]{Paper2} for a law $p(\eps)$ with $0<p'<1$, radiation included. For every sphere $\mathcal A$ of $\Sigma\setminus X$ the data have a continuum of developments with the properties \textup{(i)} to \textup{(v)} of Theorem~\textup{\ref{thm:wedge}}. In particular, they are equal to $M$ outside $J^+(\mathcal A)$ and pairwise not isometric relative to the initial surface.
\end{corollary}

\begin{proof}
All points of $\Sigma\setminus X$ are shock points, near which metric and fluid are $C^\infty$ on both sides, and by \cite[Lemma 4.5]{Paper2} $\Sigma$ is there faster than sound relative to the fluid ahead and produces entropy strictly. So the hypotheses of Theorem~\ref{thm:wedge} are satisfied.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:gasmain}}]
By Proposition~\ref{prop:kinetic} the conditions \eqref{eq:gG} and \eqref{eq:gE} hold at every state of these gases. (i) Let $\Oc_I$ be the set in Theorem~\ref{thm:gasshell}. This theorem gives the openness, the elements in every $C^0$ neighbourhood of all polar data, and the development on $S'$, which is $C^\infty$ outside $J^+(X)$, with the stated growth of the strength and of the entropy. At every sphere $\mathcal A$ of $\Sigma\setminus X$ the hypotheses of Theorem~\ref{thm:wedge} are satisfied, by Lemma~\ref{lem:gweak}. (ii) follows in the same way from Theorem~\ref{thm:gasglobal}; the examples of backgrounds are those of Lemma~\ref{lem:gback}(ii) and (iii). For the smoothness outside $J^+(X)$ see \cite[Theorem 5.6(i)]{Paper2}: if the background is only $C^{1,1}$ at some places, then so is $M$ there.

\emph{Other gases.} Let \eqref{eq:gG} and \eqref{eq:gE} hold at $r=r_*$ for the given polar data. Both conditions are open. For the data of Proposition~\ref{prop:gpulse} with small $\nu$, and for all data close to them in $C^3$, the state at $X$ is close to the state at $r_*$: the solution up to $X$ depends only on the data in a small shell, exists only for a short time, and its values of $(p,\psi,s)$ stay close to the initial ones. So \eqref{eq:gE} holds at $X$, and behind $\Sigma$ near $X$. The set of all elements of $\Oc_I$ or $\Oc$ with \eqref{eq:gE} at $X$ is open in $C^3$, because the state at $X$ depends continuously on the data. For them Theorem~\ref{thm:wedge} applies at all spheres $\mathcal A$ close to $X$.
\end{proof}

\subsection{Unique until the shock, for all these fluids}\label{sec:gsharp}

The futures that show the loss of uniqueness in the proof of Theorem~\ref{thm:un-sharp} keep the metric outside small sets, and this restricts the fluid. With the wedge the same statement holds for all fluids of this section. Weak developments, their embeddings and the past $P^-$ of $S_0$ are those of Section~\ref{sec:un-class}. We join the part of $M$ in the future of $S_0$ to $P^-$ as in Lemma~\ref{lem:un-past} and call the result $M$ again.

\begin{theorem}[unique until the shock, and not longer]\label{thm:gsharp}
Let $M$ be one of the following developments, $S_0$ its initial surface and $X$ the sphere on which its shock $\Sigma$ starts.
\begin{itemize}
\item[\textup{(1)}] For an ideal gas with $1<\Gamma<2$ or the monatomic gas of kinetic theory: the development in Theorem~\textup{\ref{thm:gasmain}(i)}, with $S_0=S'$, or that in \textup{(ii)} on a $C^\infty$ background with $n>0$ everywhere.
\item[\textup{(2)}] For a $C^\infty$ law \eqref{eq:un-L} with $c_s<1$: the development in \textup{\cite[Theorem 5.3]{Paper2}} for data with $\eps>\eps_s$, with $S_0=S'$, or that in \textup{\cite[Theorem 5.6]{Paper2}} on a $C^\infty$ background with $\eps>\eps_s$, or on the background of a static star in vacuum if the law is as in \textup{(B)} of Definition~\textup{\ref{def:un-strong}}.
\end{itemize}
Then the following holds.
\begin{enumerate}
\item Every maximal weak development of the data contains $M\setminus J^+(X)$.
\item Let $N$ be a maximal weak development that contains $M$, and let $W\subset N$ be open with $J^-(W)\subset W$ and $P^-\setminus S_0\subset W$. If $W$ meets $J^+(X)$, then there is a maximal weak development of the data that does not contain $W$, in the sense of Theorem~\textup{\ref{thm:un-sharp}(ii)}.
\item There is a continuum of maximal weak developments of the data such that no isometry between two different ones is the identity on $P^-$.
\end{enumerate}
\end{theorem}

So $M\setminus J^+(X)$ is the largest open past set of $M$ that is contained in all maximal weak developments. For radiation this is Theorem~\ref{thm:un-sharp} with another proof.

\begin{proof}
(i) \emph{The gases satisfy \eqref{eq:un-G}.} For the ideal gas see Section~\ref{sec:un-class}. For the gas of kinetic theory $ds=c_v\,\frac{d\Te}\Te-\frac{dn}n$ and $d\eps=h\,dn+n\Te\,ds$ by Proposition~\ref{prop:kinetic}(ii), so $(n,s)\in(0,\infty)\times\RR$ are smooth coordinates on the set of states: at fixed $n$ the entropy $s$ increases with $\Te$ from $-\infty$ to $\infty$, because $c_v>\frac32$. At fixed $s$ we have $\frac{dp}p=(1+\frac1{c_v})\frac{dn}n$, so $p$ increases with $n$ from $0$ to $\infty$. At fixed $p$ we have $\frac{dn}n=-\frac{d\Te}\Te$, hence $ds=(c_v+1)\frac{d\Te}\Te$ and $\frac{\partial\Te}{\partial s}\big|_p=\frac\Te{c_v+1}>0$. Finally $c_s^2<\frac5{12}$.

The data are strong, and $M$ is strong near every point outside $J^+(X)$: $M$ is $C^\infty$ there with $n>0$ or $\eps>\eps_s$, except for the surface of the star and the vacuum in the last case of (2), for which see the proof of Corollary~\ref{cor:un-A}. $X$ is compact and lies in the future of $S_0$. Every neighbourhood of every point of $X$ contains points of $\Sigma\setminus X$, where $s$ jumps, for a law $\eps$. So the hypotheses (a) and (b) of Theorem~\ref{thm:un-sharp} are satisfied, and its part (i) is the claim.

\emph{A changed wedge is seen.} Let $\mathcal A$ be a sphere of $\Sigma\setminus X$, $a\in\mathcal A$, and let $\eps_a,\eps_b$ be the densities on the two sides of $\Sigma$ at $\mathcal A$. As we have seen in the proofs of Corollary~\ref{cor:gwlaw} and Theorem~\ref{thm:gasmain}, Theorem~\ref{thm:wedge} applies at $\mathcal A$. It changes $M$ only in the future of $S_0$. So by Lemma~\ref{lem:un-past} the $M_\lambda$ are weak developments of the same data with the past $P^-$. We use only those $\lambda$ with $\eps'_\lambda\ne\eps_a$; always $\eps'_\lambda<\eps_b$. Let $N_\lambda$ be a maximal weak development that contains $M_\lambda$. Let $R=M\setminus J^+(\mathcal A)$. This is an open past set of $M$, and also of $M_\lambda$ and of $N_\lambda$. We claim:
\begin{itemize}
\item[\textup{($*$)}] \emph{Let $\mathcal B$ be $M$ or one of the $M_{\lambda'}$, let $V\subset\mathcal B$ be an open past set with $a\in V$ and $P^-\setminus S_0\subset V$, and let $\chi:V\to N_\lambda$ be an injective isometric $C^2$ map that carries fluid to fluid and is the identity on $V\cap P^-$. Then in every neighbourhood of $a$ in $\mathcal B$ the density is equal to $\eps'_\lambda$ on a set of positive measure.}
\end{itemize}
Let $x\in V\cap R$. A past directed timelike curve from $x$ to a point of $P^-\setminus S_0$ stays in the open past set $V\cap R$. So by (U) in Section~\ref{sec:un-class} $\chi(x)=x$. By Step 7 in the proof of Theorem~\ref{thm:wedge} $J^+(\mathcal A)$ is near $a$ the set $\{x^\pm\ge0\}$, in $M$ and in $M_\lambda$. So $a$ is a limit of points of $V\cap R$, in $V$ and in $N_\lambda$, and $\chi(a)=a$ by continuity. The map $\chi$ is open, and $a$ is a limit of points of $\Omega_\lambda$. So $\chi$ maps a non-empty open subset of every given neighbourhood of $a$ into $\Omega_\lambda$, where the density is $\eps'_\lambda$. This proves ($*$).

(ii) There is a point $y\in W\cap X$, since $W$ is a past set. $M$ is a past set of $N$. So $W\cap M$ is an open past set of $M$, and it contains a point $a\in\Sigma\setminus X$ close to $y$. Let $\mathcal A$ be the sphere of $a$. Suppose that $N_\lambda$ contains $W$, by a map $\chi$. By ($*$) with $\mathcal B=M$ and $V=W\cap M$ the density of $M$ takes the value $\eps'_\lambda$ on sets of positive measure arbitrarily near $a$. But near $a$ and outside $\Sigma$ it is as close as we like to $\eps_a$ or $\eps_b$, a contradiction. So $N_\lambda$ does not contain $W$.

(iii) Fix $\mathcal A$ and $a$, and let $\lambda\ne\lambda'$. Suppose that an isometry of $N_{\lambda'}$ onto $N_\lambda$ is the identity on $P^-$. It carries fluid to fluid, because it carries $T$ to $T$. Apply ($*$) to its restriction to $V=\mathcal B=M_{\lambda'}$. Near $a$ and outside the walls the density of $M_{\lambda'}$ is close to $\eps_a$ or $\eps_b$, or it is $\eps'_{\lambda'}$. All these numbers are different from $\eps'_\lambda$, a contradiction. By Theorem~\ref{thm:wedge} the $\lambda$ form a continuum.
\end{proof}

\subsection{Remarks}\label{sec:gremarks}

\begin{remark}[the wedge and the bursts of \cite{Paper2}]\label{rem:gcompare}
In both constructions the state behind the shock is replaced by one with lower density and pressure, and the missing momentum flux is carried by irregular motion. In \cite[Theorem 3.7]{Paper2} the whole tensor $T$ is kept, so the angular pressure and the trace, too, and this ties $\eps'-3p'$ to $\eps_b-3p_b$. This is the origin of the restriction in Corollary~\ref{cor:gkept}. In return the metric is unchanged outside the region, and the region can be small and can end. In the wedge only the four components of $T$ in the plane of $(t,r)$ are kept, at one sphere, and \eqref{eq:gnumbers} is weaker. For radiation both constructions apply.
\end{remark}

\begin{remark}[duration; computed, without error bounds]\label{rem:gduration}
The theorems do not give a lower bound for the time that the wedge lasts. We have computed the construction of Step 3 in floating point arithmetic for exteriors given by second order Taylor polynomials of flows of the gas, with $r=1$ and $m=0.1$ at $\mathcal A$, the gas behind at rest at $\mathcal A$, gradients of $\ln p,\psi,s$ between $0.1$ and $0.4$, and pressure ratios $p_b/p_a$ between $5$ and $40$. For ideal gases with $\Gamma=\frac43,\frac53,1.9$ and for the gas of kinetic theory all conditions of the proof hold up to a value of $v$ between $0.004$ and $0.05$. For weaker shocks this value is roughly proportional to $s_b-s_a$. This agrees with a simple estimate: because of $s'>s_a$ the number $\delta'$ in Step 1 is at most of the order $n\Te(s_b-s_a)$, and the margin in the subsolution, which is of the order $\delta'$, is used up at a rate that does not tend to $0$. So near the cusp we expect from this construction at most a time of the order $(t_1-t_*)^{3/2}$, where $t_1$ is the time of $\mathcal A$. This is not a theorem.
\end{remark}

\begin{remark}[what is open]\label{rem:gopen}
(1) The data are spherically symmetric, and ``open'' means open among such data. (2) We do not know whether $\sigma,\chi$ and the strength of the shock of a gas are smooth functions of $\sqrt\beta$ at the cusp. (3) Uniqueness at the cusp is proved among solutions with one shock for which $\mathbf x$ in \eqref{eq:gunknown} is Lipschitz, and only near $X$. (4) We do not know whether the metric can be kept for $\frac43<\Gamma<\frac53$ if $c^2\ge\frac53-\Gamma$ at $X$, and for the gas of kinetic theory, nor, for the other values of $\Gamma$, in the regions that Remark~\ref{rem:gregions} does not cover. (5) Gases with states that violate \eqref{eq:gE} are not treated in Theorem~\ref{thm:wedge}. (6) On the future light cone of $\mathcal A$ we claim only that the metric is $C^{1,1}$. (7) Nothing is proved about long times, about the stability of the stars in Lemma~\ref{lem:gback}, or about a principle that selects one of the futures. The velocity in $\Omega_\lambda$ is irregular; whether such solutions are limits of solutions with viscosity is not addressed.
\end{remark}

\begin{remark}[prior work]\label{rem:glit}
For barotropic fluids in Minkowski space the spherically symmetric shock development problem was solved in \cite{ChristodoulouLisibach2016}, and for the non-relativistic gas with entropy in \cite{Yin2004}, which we know only through later papers. The weak contact singularity at the streamline from the first singular point was found in \cite{BuckmasterDrivasShkollerVicol2022} for two-dimensional Euler flow with azimuthal symmetry; we have read only the abstract and summaries of this paper. New here, to our knowledge, are gravity, general relativistic gases, and open sets of data for the Einstein--Euler equations of a gas; the method is that of \cite[Section 4]{Paper2}. That a metric with shocks, which is at first only Lipschitz in convenient coordinates, is $C^{1,1}$ in others is known also at points where shocks of different families meet \cite{ReintjesTemple2015,Reintjes2017}. For laws $p=c_s^2\eps+\mathrm{const}$ with a constant $c_s^2\ne1$ a recent result, not refereed, gives this in spherical symmetry, away from the centre, for every weak solution with a Lipschitz metric and bounded curvature \cite{Chen2026PC44}. Our metric at $\mathcal A$ is found with null coordinates and not with these results. The gas of kinetic theory goes back to \cite{Juettner1911,Synge1957}, and the shock adiabat of Section~\ref{sec:gweak} to \cite{Taub1948}. That it is genuinely nonlinear and that $c^2<\frac13$ was known before, see Remark~\ref{rem:gkin}(3). Of \cite{RuggeriXiaoZhao2020} we have read the theorems quoted there and not their proofs, of \cite{Calvo2013} the abstract, and \cite{RuggeriXiaoZhao2021}, which seems to be the published version of \cite{RuggeriXiaoZhao2020}, we know only through later work. We have not made a complete search for earlier work on gases with entropy in general relativity.
\end{remark}

%% file: sections/density.tex
\section{Data without symmetry}\label{sec:density}

So far the data were spherically symmetric. In this section no symmetry is assumed. We show that smooth data with a continuum of futures are dense. For radiation, for ideal gases of index $1<\Gamma<2$, and for every other law where it is genuinely nonlinear, the following is true: near any given point with matter, any smooth data can be changed in an arbitrarily small ball, and as little as one likes in $W^{2,\mathsf q}\times W^{1,\mathsf q}$ for every $\mathsf q<\infty$, so that a shock forms and the future is no longer determined (Theorem~\ref{thm:dense}). The new data contain, in this ball, a tiny piece of a spherically symmetric solution. What the data are elsewhere does not matter (Theorem~\ref{thm:rest}). No two of the futures fit into one space-time, there is no largest development, and the maximal \emph{smooth} development can be extended inside the domain of dependence of the initial surface (Theorem~\ref{thm:nocommon}). Also here the largest part that contains its own past and is common to all maximal futures is the part that the start of the shock cannot influence (Corollary~\ref{cor:dunique}). The last part of the section says how strong and how weak this kind of density is (Propositions~\ref{prop:sharp} to~\ref{prop:twokilling}). We do not prove that data without symmetry and with several futures contain an open set.

\subsection{Results}\label{sec:dresults}

\emph{Setting.} Solutions, shock points, developments and isometries relative to the initial surface are those of \cite[Definitions 2.1, 2.4, 2.7 and 2.16]{Paper2}. So metrics are of class $C^{1,1}$; the fluid is barotropic, $p=p(\eps)$, for instance radiation, $p=\eps/3$, or it is a gas with the density $n$ of particles and the entropy $s$ per particle; Einstein's equations hold almost everywhere; entropy does not decrease, and for a gas particles are conserved; the initial surface is a Cauchy surface. All notions of causality refer to the light cones of the metric and not to the sound cones. The sound speed is $c_s$, and we assume $0<c_s<1$ throughout. The energy tensor is written $\mathbf T$ in this section, because $T$ will be a time.

Let $\mathbf d=(\bar g,k,\eps,u)$, for a gas with $n$ in addition, be data on a connected $3$-manifold $S_0$. Let $\mathsf n$ be the future unit normal of $S_0$, $k=\nabla\mathsf n$ (this sign is convenient for the constraints; in Section~\ref{sec:unique} it is the opposite one), and $u=\gamma(\mathsf n+v)$ with $v$ tangent to $S_0$ and $|v|<1$. We assume that $\mathbf d$ has a development $\hat M$, and we consider a point $x_0\in S_0$ near which $\hat M$ is $C^\infty$, with $\eps(x_0)>0$. \emph{If the data are $C^\infty$ with $\eps>0$ on all of $S_0$, the existence of $\hat M$ is no assumption}, because then there is a $C^\infty$ development \cite{FouresBruhat1958}. Nothing else is assumed: no symmetry, no completeness, nothing about infinity. If $\eps$ vanishes somewhere, $\hat M$ may be any development, for instance that of a star with a surface.

We use the two conditions on a state from Section~\ref{sec:gas}: genuine nonlinearity \eqref{eq:gG}, which for a law $p(\eps)$ is $(\eps+p)\,p''+2p'(1-p')>0$, and for gases \eqref{eq:gE}. For radiation $(\eps+p)\,p''+2p'(1-p')=\frac49$. For the ideal gas $p=(\Gamma-1)(\eps-n)$ with any $1<\Gamma<2$, and for the monatomic gas of kinetic theory, both conditions hold at every state (Proposition~\ref{prop:kinetic}).

Let $E_u$ and $B_u$ be the electric and the magnetic part of the Weyl tensor at $x_0$ \emph{in the rest frame of the fluid}. They are determined by the data, see \eqref{eq:dE1}, \eqref{eq:dB1}. We put
\begin{equation}\label{eq:dd}
\mathsf d(x_0)=\min_{\mu\in\RR,\ |\mathsf e|=1}\Big|E_u-\frac\mu2\,(3\,\mathsf e\otimes\mathsf e-1)\Big|+|B_u| .
\end{equation}
This number measures how far the Weyl tensor and the velocity of the fluid at $x_0$ are from those of a spherically symmetric solution. It depends on the space-time and the fluid at $x_0$ and not on the slice.

\begin{theorem}[data with many futures are dense]\label{thm:dense}
Let \eqref{eq:gG} hold at $x_0$, and for a gas also \eqref{eq:gE}. Let $U$ be a neighbourhood of $x_0$, $\nu>0$ and $1\le\mathsf q<\infty$. There are data $\mathbf d'=(\bar g',k',\eps',u')$ on $S_0$, for a gas with $n'$, that are $C^\infty$ near $x_0$ and wherever $\mathbf d$ is, and that have the following properties.
\begin{enumerate}
\item \emph{A small change in a small ball.} $\mathbf d'$ satisfies the constraint equations, is equal to $\mathbf d$ outside a compact set $K\subset U$, and
\begin{equation}\label{eq:dnorm}
\|\bar g'-\bar g\|_{W^{2,\mathsf q}}+\|k'-k\|_{W^{1,\mathsf q}}+\|\eps'-\eps\|_{W^{1,\mathsf q}}+\|v'-v\|_{W^{1,\mathsf q}}<\nu ,
\end{equation}
for a gas also $\|s'-s\|_{W^{1,\mathsf q}}<\nu$. For large $\mathsf q$ this contains closeness in $C^{1,a}\times C^{0,a}\times C^{0,a}\times C^{0,a}$, $a<1$ given.
\item \emph{Second derivatives.} In normal coordinates of $\bar g$ at $x_0$
\[
\sup|\partial^2(\bar g'-\bar g)|+\sup|\partial(k'-k)|\le C_0\,\mathsf d(x_0)+\nu
\]
with a number $C_0$ that depends only on $|v(x_0)|$. So where $\mathsf d(x_0)=0$ the data are close in $C^2\times C^1\times C^0\times C^0$.
\item \emph{A shock forms.} $\mathbf d'$ has a development $M$ with a surface $X$ in the future of $S_0$, a piece of a sphere. Outside $J^+(X)$ it is $C^\infty$ near $K$ and in the domain of dependence of $K$, and everywhere if $\hat M$ is $C^\infty$. On $X$ a shock $\Sigma$ starts with strength $0$. All points of $\Sigma\setminus X$ are shock points; near each of them metric and fluid are $C^\infty$ on both sides up to $\Sigma$. $X$ and $\Sigma$ lie in the domain of dependence of $K$. With $J(K)=J^+(K)\cup J^-(K)$, $S_0\setminus K$ is a Cauchy surface of $M\setminus J(K)$, with the data $\mathbf d$.
\item \emph{A continuum of futures.} Let $q\in\Sigma\setminus X$ be close to $X$.
\begin{enumerate}
\item[\textup{(a)}] Let $\mathcal A\ni q$ be the piece in $M$ of the sphere through $q$. There is a continuum of developments of $\mathbf d'$ that contain $M\setminus J^+(\mathcal A)$, with the same metric and the same fluid, and a neighbourhood of $q$, and no two of which are isometric relative to $S_0$.
\item[\textup{(b)}] Let the fluid be radiation, or a gas for which $p_\eps$ lies strictly between $\frac13$ and $\frac23-c_s^2$ at $x_0$. Given a neighbourhood $\Uc$ of $q$, there is also such a continuum of developments on the manifold $M$ itself that are equal to $M$, metric included, outside $\Uc$.
\end{enumerate}
\item \emph{Local symmetry.} On a small ball in $U$ the data $\mathbf d'$ are exactly those of a surface in a spherically symmetric solution. A centre of symmetry need not exist.
\end{enumerate}
\end{theorem}

For radiation, for every ideal gas with $1<\Gamma<2$, and for the monatomic gas of kinetic theory $x_0$ is therefore \emph{any} point with matter. All futures obey the same law of the fluid, all conservation laws and the second law, and they are the same until after a shock has formed. By Lemma~\ref{lem:typeD} below, $\mathsf d(x_0)=0$ at every point near which the solution is spherically, plane or hyperbolically symmetric, for instance in a Friedmann universe or in a static star. At a centre of symmetry, where the orbits are not surfaces and the lemma does not apply, this follows by continuity. Moreover $\mathsf d(x_0)=0$ at every conformally flat point. All this is true on every slice, symmetric or not. The condition in (iv)(b) is that of \cite[Lemma 3.6]{Paper2}. For the ideal gas it says $\frac43<\Gamma<\frac53$ and $c_s^2<\frac53-\Gamma$.

The next theorem is the reason why nothing has to be known about the data far away. For a hypersurface $B$ let $D^+(B)$ be the set of all points $x$ such that every past directed causal curve from $x$ that has no past endpoint meets $B$.

\begin{theorem}[the rest of the universe does not matter]\label{thm:rest}
Let $\mathbf d_0$ be spherically symmetric $C^\infty$ data on a shell that satisfy the conditions \textup{(C)} and \textup{(D)} of \cite[Definition 4.3]{Paper2}, for a gas those of Section~\textup{\ref{sec:gas}}. Let $M_I$ be their development on the smaller shell $S'$ in \cite[Theorem 5.3]{Paper2}, for a gas in Theorem~\textup{\ref{thm:gasshell}}, continued smoothly a little to the past of $S'$, and let $X$ be the sphere on which its shock $\Sigma$ starts. For a gas let \eqref{eq:gE} hold on $X$.
\begin{enumerate}
\item Let $B\subset M_I\setminus J^+(X)$ be a $C^\infty$ spacelike hypersurface that every causal curve of $M_I$ meets at most once, and let $q_*\in X\cap D^+(B)$. Let $\mathbf d$ be any data on a connected $3$-manifold $S_0$ that agree on an open set $S_1\subset S_0$ with the data of $B$ and that have a development which is $C^\infty$ near $S_1$. Then $\mathbf d$ has a development $M$ in which this shock starts on a neighbourhood of $q_*$ in $X$, and it has the continua of developments of Theorem~\textup{\ref{thm:dense}(iv)}, \textup{(b)} if the fluid is radiation or a gas for which $p_\eps$ lies strictly between $\frac13$ and $\frac23-c_s^2$ on $X$.
\item Let $B\subset S'$ be open and contain $J^-(q_*)\cap S'$ for a point $q_*\in X$. Then \textup{(i)} holds with the same $B$ for all spherically symmetric $C^\infty$ data on the shell that are sufficiently close to $\mathbf d_0$ in $C^3$.
\end{enumerate}
\end{theorem}

Data $\mathbf d_0$ of this kind exist in every $C^0$ neighbourhood of all polar data with \eqref{eq:gG} at one sphere \cite[Theorem 5.3(i)]{Paper2}. The set $B$ in (ii) can be a small ball in $S'$: by \cite[Proposition 4.4]{Paper2} the cusp forms as early as we like, so that $J^-(q_*)\cap S'$ is as small as we like.

\begin{theorem}[no common space-time, no largest development]\label{thm:nocommon}
Let $\mathbf d$ be the data $\mathbf d'$ of Theorem~\textup{\ref{thm:dense}} or the data $\mathbf d$ of Theorem~\textup{\ref{thm:rest}}, and let $\mathfrak F$ be one of the continua of developments in \textup{(a)} or \textup{(b)}.
\begin{enumerate}
\item Two different elements of $\mathfrak F$ cannot both be embedded in one space-time with a $C^{1,1}$ metric by isometric $C^2$ maps that preserve the time orientation and agree on $S_0$.
\item $\mathbf d$ has a continuum of maximal developments, no two of which are isometric relative to $S_0$. There is no development in which all others can be embedded.
\item Let $\mathbf d$ be $C^\infty$ with $\eps>0$ on all of $S_0$, and let $M_{\max}$ be the maximal globally hyperbolic $C^\infty$ development of $\mathbf d$, which is unique. There is a continuum of developments of $\mathbf d$, no two of them isometric relative to $S_0$, each of which contains $M_{\max}$ as a proper open subset.
\end{enumerate}
\end{theorem}

In (iii) $S_0$ is a Cauchy surface of the larger space-times. So $M_{\max}$ is extended inside the domain of dependence of $S_0$. No Cauchy horizon is crossed, the metric has no singularity, and gravity need not be strong.

\begin{corollary}[unique until the shock, without symmetry]\label{cor:dunique}
Let the fluid be an ideal gas with $1<\Gamma<2$, the monatomic gas of kinetic theory, or a $C^\infty$ law \eqref{eq:un-L} with $\eps_s=0$ and $c_s<1$, for instance radiation. Let $\mathbf d$ be $C^\infty$ with $\eps>0$ on all of $S_0$, and let \eqref{eq:gG} hold at $x_0$. Let $\hat M$ be a $C^\infty$ development of $\mathbf d$; it exists. Let $\mathbf d'$, $M$ and $X$ be as in Theorem~\textup{\ref{thm:dense}} for this $\hat M$, so that $M$ is $C^\infty$ outside $J^+(X)$. Then the statements \textup{(i)}, \textup{(ii)} and \textup{(iii)} of Theorem~\textup{\ref{thm:gsharp}} hold for $\mathbf d'$, $M$ and $X$. So $M\setminus J^+(X)$ is the largest open past set of $M$ that is contained in all maximal weak developments of $\mathbf d'$.
\end{corollary}

How good is the topology \eqref{eq:dnorm}? \emph{Locally symmetric near a point} will mean: near this point there is a three-dimensional Lie algebra of Killing fields whose orbits are spacelike surfaces. This is spherical, plane or hyperbolic symmetry. By Theorem~\ref{thm:dense}(v) the data $\mathbf d'$ have this property.

\begin{proposition}[Theorem~\ref{thm:dense}(ii) is sharp for this method]\label{prop:sharp}
There is a number $c_0>0$ that depends only on $|v(x_0)|$ with the following property. For every $\nu_1>0$ there are $\nu_0>0$ and a neighbourhood $U_0$ of $x_0$ such that for all $C^\infty$ data $\mathbf d'$ that are $\nu_0$-close to $\mathbf d$ on $U_0$ in $C^1\times C^0\times C^0\times C^0$ and whose solution is locally symmetric near a point of $U_0$, in normal coordinates of $\bar g$ at $x_0$, as in Theorem~\textup{\ref{thm:dense}(ii)},
\[
\sup_{U_0}|\partial^2(\bar g'-\bar g)|+\sup_{U_0}|\partial(k'-k)|\ \ge\ c_0\,\mathsf d(x_0)-\nu_1 .
\]
\end{proposition}

So with locally symmetric data one comes close to $\mathbf d$ in $C^2\times C^1$ at $x_0$ if and only if $\mathsf d(x_0)=0$, and otherwise the best distance lies between $c_0\,\mathsf d(x_0)$ and $C_0\,\mathsf d(x_0)$.

\begin{proposition}[locally symmetric data are rare in finer topologies]\label{prop:meagre}
Consider the set of all $C^\infty$ data on $S_0$ with $\eps>0$, with the topology of $C^j\times C^{j-1}$ convergence of $(\bar g,k)$ on compact sets, $2\le j\le\infty$; for a gas with convergence of $s$ in $C^{j-2}$ in addition. For $x\in S_0$ let $\mathsf d(x)$ be the number \eqref{eq:dd} at the point $x$, and let $K_0\subset S_0$ be compact. The data with $\mathsf d(x)>0$ for all $x\in K_0$ form an open and dense set. So the data whose solution is locally symmetric near some point of $K_0$ lie in a closed set without interior points.
\end{proposition}

So it depends on the topology how common the data $\mathbf d'$ of Theorem~\ref{thm:dense} are. Let $U$ be relatively compact. In the topology \eqref{eq:dnorm} there are such data in every neighbourhood of $\mathbf d$. But in $C^2\times C^1$ all data $\mathbf d'$ that the theorem gives for this $U$, for all $C^\infty$ data $\mathbf d$ with $\eps>0$ together, lie in one closed set without interior points; take $K_0=\overline U$. This says nothing about the set of \emph{all} data with several futures.

\begin{proposition}[data with two commuting Killing fields]\label{prop:twokilling}
In every neighbourhood of $\mathbf d$ in $C^2\times C^1\times C^0\times C^0$ there are data that are equal to $\mathbf d$ outside a compact subset of $U$, $C^\infty$ near $x_0$, and whose solution has two commuting Killing fields with spacelike two-dimensional orbits near $x_0$.
\end{proposition}

So density in $C^2\times C^1\times C^0\times C^0$ would follow, with the arguments below, from a theorem in one space dimension: that every solution with two such Killing fields can be changed by a pulse that is small in this topology so that a shock with smooth sides forms. We do not prove this here; in this class gravitational waves cross the shock. Weak solutions with shocks and gravitational waves exist globally in the related class of Gowdy symmetry on $T^3$, for data of low regularity \cite{LeFlochRendall2011,GrubicLeFloch2013}.

\emph{What the results rest on.} Theorem~\ref{thm:dense}(iv) and what is derived from it use Theorem~B and Lemma~5.4 of the preprint \cite{Paper1}. For radiation nothing from Section~\ref{sec:gas} is needed if (iv)(a) is left out, and then the results use only \cite{Paper1,Paper2} and standard theorems on smooth solutions. Statement (iv)(a) and all statements on gases with an entropy use Section~\ref{sec:gas}. Theorem~\ref{thm:dense}(i), (ii), (v) and Propositions~\ref{prop:sharp} to~\ref{prop:twokilling} use no theorem about shocks. Corollary~\ref{cor:dunique} uses Section~\ref{sec:unique}, too; its first statement does not use \cite{Paper1}.

\subsection{Domains of dependence}\label{sec:ddom}
In this subsection $\mathcal N$ is a space-time with a metric of class $C^{1,1}$ and $B\subset\mathcal N$ is an embedded $C^\infty$ spacelike hypersurface, not necessarily closed, that every causal curve of $\mathcal N$ meets at most once. $D^-(B)$ is defined like $D^+(B)$ with ``future'' in place of ``past'', and $D(B)=D^+(B)\cup D^-(B)$.

\begin{lemma}\label{lem:ddom}
\begin{enumerate}
\item[\textup{(a)}] $D(B)$ is open, and $B$ is a Cauchy surface of $D(B)$.
\item[\textup{(b)}] Let $x\in D^+(B)\setminus B$. Then $J^-(x)\cap B$ is compact. If $B'\subset B$ is relatively open and contains $J^-(x)\cap B$, then a neighbourhood of $x$ is contained in $D^+(B')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x_j\to x\in D^+(B)$, and let $\gamma_j$ be past directed causal curves from $x_j$ without past endpoint. By \cite[Lemma 2.9]{Paper2} a subsequence converges locally uniformly to such a curve $\gamma$ from $x$. It meets $B$ at a point $b=\gamma(\sigma)$. Near $b$ there are coordinates in which $B$ is $\{y^0=0\}$ and $y^0$ increases strictly along future directed causal curves. If $\sigma>0$, then $y^0$ is positive just before $b$ on $\gamma$ and negative just after it. So for large $j$ the curve $\gamma_j$ crosses $B$ near $b$. If $\sigma=0$, that is $x=b\in B$, this is still true if $y^0(x_j)\ge0$. We conclude: \emph{for a subsequence $\gamma_j$ meets $B$ at points that converge to $b$, if $x\notin B$, or if $x\in B$ and $y^0(x_j)\ge0$.} For $x\in B$ and $y^0(x_j)<0$ the same holds with future directed curves.

So $D(B)$ is open. For (b) let $b_j\in J^-(x_j)\cap B$ and let $\gamma_j$ run from $x_j$ through $b_j$. As $\gamma_j$ meets $B$ only once, a subsequence of $(b_j)$ converges to $b\in J^-(x)\cap B$. With $x_j=x$ this is the compactness. If points $x_j\to x$ were not in $D^+(B')$, there would be curves $\gamma_j$ as above that do not meet $B'$. For large $j$ $x_j\in D^+(B)$, so they meet $B$ in points $b_j\in B\setminus B'$, and a limit point is in $J^-(x)\cap B\setminus B'=\emptyset$.

It remains to show that an inextendible causal curve $\gamma$ of $D(B)$ meets $B$. Let $x\in D^+(B)$ be a point of it; the other case is the same. Follow $\gamma$ from $x$ to the past, and beyond a possible endpoint in $\mathcal N$ to a curve without past endpoint in $\mathcal N$. It meets $B$ at one point $b$. Let $y$ lie on it between $x$ and $b$. Every past directed causal curve from $y$ without past endpoint, put behind the piece from $x$ to $y$, meets $B$, and this piece does not. So $y\in D^+(B)$. Hence the curve does not leave $D(B)$ before it reaches $b\in B$, and $b\in\gamma$.
\end{proof}

\subsection{One piece of a shock is enough}\label{sec:dpiece}
We collect what is needed of a spherically symmetric solution with a shock. Consider the plane with coordinates $(x^+,x^-)$, and let $T=\frac12(x^++x^-)$. For a subset $\mathcal Q$ of this plane and $y\in\mathcal Q$ let
\[
\mathcal F(y)=\{x\in\mathcal Q:\ x^+(x)\ge x^+(y),\ x^-(x)\ge x^-(y)\}.
\]

\begin{definition}[shock piece]\label{def:piece}
A \emph{shock piece} $(\Pc,B,q_*)$ consists of a spherically symmetric solution on $\Pc=\mathcal Q\times S^2$, $\mathcal Q$ a connected open subset of the plane, a $C^\infty$ spacelike hypersurface $B\subset\Pc$ and a point $q_*=(p_*,\omega_0)\in\Pc$ such that the following holds.
\begin{itemize}
\item[\textup{(P1)}] $g=-e^{2\varpi}\,dx^+dx^-+r^2d\Omega^2$, where $\varpi$ and $r$ are $C^{1,1}$ functions of $(x^+,x^-)$ and both coordinates increase to the future; they are of class $C^{2,1}$ for the $C^\infty$ structure of $\Pc$.
\item[\textup{(P2)}] $\Pc$ is $C^\infty$ outside $\mathcal F(p_*)\times S^2$. A timelike curve $\Sigma\subset\mathcal Q\setminus\{p_*\}$ starts at $p_*$, and all points of $\Sigma\times S^2$ are shock points. The flow ahead of $\Sigma$, which is on the right, can be continued near each point of $\Sigma$ as a $C^\infty$ solution beyond $\Sigma$. There is a timelike curve in $\mathcal Q$ that ends at $p_*$, coming from the past, along which $|u(p)|\to\infty$, where $u(p)$ is the derivative of the pressure in the direction $u$.
\item[\textup{(P3)}] For $y\in\{p_*\}\cup\Sigma$ and $x\in\mathcal F(y)$ the closed rectangle of all $x'$ with $x^\pm(y)\le x'^\pm\le x^\pm(x)$ is contained in $\mathcal Q$.
\item[\textup{(P4)}] Every causal curve of $\Pc$ meets $B$ at most once, $B$ does not meet $\mathcal F(p_*)\times S^2$, and $q_*\in D^+(B)$.
\end{itemize}
\end{definition}

A causal vector satisfies $r^2|d\omega|^2\le e^{2\varpi}dx^+dx^-$. So $x^+$ and $x^-$ do not decrease along future directed causal curves, and $T$ increases strictly. In particular $\mathcal F(y)\times S^2$ is a closed \emph{future set}: a future directed causal curve that enters it does not leave it. As $\Sigma$ is timelike, $\Sigma\subset\mathcal F(p_*)$, and $\mathcal F(y)$ lies in the interior of $\mathcal F(p_*)$ for $y\in\Sigma$. (P1) to (P3) persist if $x^+$ and $x^-$ are replaced by increasing $C^\infty$ functions of themselves.

\begin{lemma}\label{lem:shellpiece}
Let spherically symmetric $C^\infty$ data on a shell satisfy \textup{(C)} and \textup{(D)}. Their development $M_I$ on $S'$, together with a thin $C^\infty$ collar to the past of $S'$, has the properties \textup{(P1)} to \textup{(P3)}, where $\{p_*\}\times S^2$ is the sphere on which the shock starts, and $S'$ is $\{T=0\}$. Moreover, with a point $x$ above $S'$ the closed triangle $\{x'^\pm\le x^\pm(x),\ T\ge0\}$ is contained in $\mathcal Q$.
\end{lemma}

\begin{proof}
$M_I$ is the product of $S^2$ with the set called $\Pc$ in \cite[Proposition 4.11]{Paper2}, where the base curve is the given surface. (P1), the statement on triangles and the regularity are (a) to (c) there. In the collar the null coordinates are continued as functions that are constant along light rays, and everything is smooth. The sets on which the solution is not $C^\infty$ are $p_*$, $\Sigma$ and the ingoing sound ray that starts at $p_*$, for a gas also the streamline that starts there. They are timelike curves from $p_*$, so they lie in $\mathcal F(p_*)$. The points of $\Sigma$ are shock points by (d) there. By \cite[Theorem 4.7(ii)]{Paper2} the function $\hat A$ of the solution ahead is positive on $\Sigma$. So by \cite[Lemma 4.1(b)]{Paper2} this solution goes on beyond $\Sigma$. (P3) follows from the statement on triangles, since the points of the rectangle have $T\ge T(y)>0$.

For the last statement of (P2) consider the outgoing sound ray $\alpha=\alpha(p_*)$ in the labels of \cite[Section 4]{Paper2}. There $L_-R_+=P/A$, $L_+R_-=Q/B$ and $L_\pm R_\pm=F_\pm$, with $P,Q,F_\pm$ and $1/B$ bounded. As $u=\frac12(L_++L_-)$ and $\ell=\frac12(R_+-R_-)$,
\begin{equation}\label{eq:dblow}
u(\ell)=\frac P{4A}+O(1),\qquad u(p)=c_s\,(\eps+p)\,u(\ell).
\end{equation}
Before $p_*$ we have $A>0$ on this ray, and at $p_*$ $A=0$ and $P>0$. So $u(p)\to\infty$. For a gas $\ell$ is not a function of the state alone, but \cite[(4.5)]{Paper2} holds with $dp=c_s(\eps+p)\,d\ell$ along $u$ and along $e$, and the same computation gives $u(p)=\frac14c_s(\eps+p)P/A+O(1)$, where $P/A$ is $L_-\psi+(c_s(\eps+p))^{-1}L_-p$. For gases use Theorem~\ref{thm:gasshell} in place of the quoted statements.
\end{proof}

\begin{lemma}[changing data in a compact set]\label{lem:dchange}
Let $\hat M$ be a development of $\mathbf d$, let $U\subset S_0$ be open and let $\hat M$ be $C^\infty$ near $U$. Let $\mathbf d'$ be data on $S_0$ that are $C^\infty$ on $U$, with $\eps,\eps'>0$ on $U$, and equal to $\mathbf d$ outside a compact set $K\subset U$. Then $\mathbf d'$ has a development $\hat M'$ that is $C^\infty$ near $U$ and that near $S_0\setminus U$ is a part of $\hat M$.
\end{lemma}

\begin{proof}
Choose compact sets with $K\subset\intr K_1$, $K_1\subset\intr K_2$, $K_2\subset U$. Let $\xi$ be a $C^\infty$ future directed timelike vector field on $\hat M$ that near $K_2$ is the unit tangent field of the geodesics orthogonal to $S_0$, and let $t$ be the parameter of its integral curves with $t=0$ on $S_0$. So a neighbourhood of $S_0$ is a set of pairs $(t,x)$, $x\in S_0$, $|t|<\delta(x)$. Over $\intr K_2$ take the metric and the fluid of a local $C^\infty$ solution for $\mathbf d'$, written in the same way with its own orthogonal geodesics and proper time, and over $S_0\setminus K_1$ those of $\hat M$. By the uniqueness of $C^\infty$ solutions the two agree over $\intr K_2\setminus K_1$ for small $|t|$, uniformly, since the closure of this set is a compact subset of $U\setminus K$. So for a suitable $\delta$ we get a solution on $\{|t|<\delta(x)\}$. If $\delta$ is small, $dt$ is timelike and $S_0$ is met at most once by causal curves. Let $\hat M'$ be the domain of dependence of $S_0$ and use Lemma~\ref{lem:ddom}(a).
\end{proof}

\begin{proposition}[one piece of a shock is enough]\label{prop:piece}
Let $(\Pc,B,q_*)$ be a shock piece. Let $\mathbf d$ be data on $S_0$ with a development $\hat M$ that agree on an open set $S_1\subset S_0$ with the data of $B$, where $S_1$ is identified with $B$, and let $\hat M$ be $C^\infty$ near $S_1$.
\begin{enumerate}
\item $\mathbf d$ has a development $M=M_0\cup M_1$, where $M_0$ is an open neighbourhood of $S_0$ in $\hat M$, and $M_1$ is an open neighbourhood of $q_*$ in $\Pc$ that is contained in the domain of dependence of $S_1$ in $M$. For $y\in\{p_*\}\cup\Sigma$ let $\mathcal A_y=(\{y\}\times S^2)\cap M_1$. Then
\begin{equation}\label{eq:dJ}
J^+_M(\mathcal A_y)=M_1\cap(\mathcal F(y)\times S^2),
\end{equation}
and this set is closed in $M$ and contained in the future of $S_0$.
\item Let $q=(y_1,\omega_1)\in M_1$ with $y_1\in\Sigma$; this includes all $q$ near $q_*$ with $y_1\in\Sigma$. For a gas let \eqref{eq:gE} hold at $p_*$ and let $y_1$ be sufficiently close to $p_*$. Then there is a continuum of developments $M_\lambda$ of $\mathbf d$ that contain $M\setminus J^+(\mathcal A_{y_1})$, with the metric and the fluid of $M$, and a neighbourhood of $q$, and no two of which are isometric relative to $S_0$.
\item Let the fluid be radiation, or a gas for which $p_\eps$ lies strictly between $\frac13$ and $\frac23-c_s^2$ at $p_*$ and let $y_1$ be sufficiently close to $p_*$. Given a neighbourhood $\Uc$ of $q$, there is such a continuum on the manifold $M$ that is equal to $M$ outside $\Uc$, metric included.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \textup{(i)}]
\step{Choices.} By Lemma~\ref{lem:ddom}(b) $J^-(q_*)\cap B$ is compact. Let $B_2\Subset B_3\Subset B$ be open with $J^-(q_*)\cap B\subset B_2$, and let $M_1=D_{\Pc}(B_2)$. By the same lemma $M_1$ is open, $B_2$ is a Cauchy surface of it, and $q_*\in M_1$.

By the uniqueness of $C^\infty$ solutions there is an isometry $\phi$ of a neighbourhood of $S_1$ in $\hat M$ onto a neighbourhood of $B$ in $\Pc$ that preserves the fluid and the time orientation and is the given identification on $S_1$. Let $\xi$ and $t$ be as in the last proof, and let $\pi(t,x)=x$; we say that $(t,x)$ lies over $x$. The compact set $\overline{B_3}\subset B$ does not meet the closed set $\mathcal F(p_*)\times S^2$. So there is a neighbourhood $\mathcal N=\{|t|<\delta(x)\}$ of $S_0$ such that $\phi$ is defined on the part of $\mathcal N$ over $\overline{B_3}$ and maps it into $\Pc\setminus(\mathcal F(p_*)\times S^2)$, and such that $t$ increases strictly along future directed causal curves of $\mathcal N$. Let $M_0$ be the domain of dependence of $S_0$ in $\mathcal N$. By Lemma~\ref{lem:ddom}(a) it is open and $S_0$ is a Cauchy surface of it. Let
\[
\mathcal Y=\{y\in M_0:\ \pi(y)\in B_3,\ \phi(y)\in M_1\},\qquad M=(M_0\sqcup M_1)\,/\,(y\sim\phi(y),\ y\in\mathcal Y).
\]

\step{$M$ is Hausdorff.} Let $y_i\in\mathcal Y$ with $y_i\to y\in M_0$ and $\phi(y_i)\to y'\in M_1$. We have to show $y\in\mathcal Y$ and $\phi(y)=y'$. As $\pi(y)\in\overline{B_3}$, $\phi$ is defined at $y$, and $\phi(y)=y'$. The integral curve of $\xi$ from $y$ to $\pi(y)$ is mapped by $\phi$ to a timelike curve from $y'$ to $\phi(\pi(y))\in B$. Extend it to an inextendible causal curve of $\Pc$. This curve goes through $y'\in D(B_2)$, so it meets $B_2$, and it meets $B$ only once. So $\phi(\pi(y))\in B_2$, that is, $\pi(y)\in B_2\subset B_3$, and $y\in\mathcal Y$.

\step{$S_0$ is a Cauchy surface.} Let $\gamma$ be an inextendible causal curve of $M$. It has a point in $M_0$ or in $M_1$, and the part of $\gamma$ around this point in the open set $M_0$ or $M_1$ is inextendible there. So it meets $S_0$ or $B_2\subset S_0$. The futures of $S_0$ in $M_0$ and of $B_2$ in $M_1$ agree on $\mathcal Y$: the image of the integral curve of $\xi$ from $y\in\mathcal Y$ to $\pi(y)$ leads from $\phi(y)$ to $B_2$. The same is true for the pasts. So $M\setminus S_0$ is the union of two disjoint open sets $M^+$ and $M^-$, and a future directed causal curve that meets $S_0$ passes from $M^-$ to $M^+$. So it meets $S_0$ only once. Every point of $M_0$ or $M_1$ is connected to $S_0$ by a causal curve, so $M$ is connected, and $M$ is a development of $\mathbf d$. An inextendible causal curve of $M$ through a point of $M_1$ meets $B_2$, so $M_1$ lies in the domain of dependence of $S_1$.

\step{Proof of \eqref{eq:dJ}.} Let $Z=M_1\cap(\mathcal F(y)\times S^2)$. \emph{$Z$ is closed in $M$.} It is closed in $M_1$. If points $z_i\in Z$ converge to a point of $M_0$, then $z_i\in M_0$ for large $i$; but no point over $B_3$ is mapped into $\mathcal F(p_*)\times S^2$. \emph{$J^+(\mathcal A_y)\subset Z$.} Let a future directed causal curve start in $\mathcal A_y$. The set of parameters at which it is in $Z$ is closed, and it is open, because $M_1$ is open and $\mathcal F(y)\times S^2$ is a future set of $\Pc$. \emph{$Z\subset J^+(\mathcal A_y)$.} Let $(x,\omega)\in Z$. A future directed causal curve from $(x,\omega)$ stays in $\mathcal F(p_*)\times S^2$, which does not meet $B$. So $(x,\omega)\notin D^-(B_2)$, hence $(x,\omega)\in D^+(B_2)$. By (P3) two pieces of light rays lead in $\mathcal F(y)\times\{\omega\}$ from $(x,\omega)$ to the past to $(y,\omega)$. They do not meet $B$. So every past directed causal curve from a point of them without past endpoint meets $B_2$. Hence they lie in $D^+(B_2)\subset M_1$, $(y,\omega)\in\mathcal A_y$, and $(x,\omega)\in J^+(\mathcal A_y)$. We have seen that $Z\subset D^+(B_2)\setminus B_2\subset M^+$.
\end{proof}

For (ii) we need the \emph{wedge} of Section~\ref{sec:gas}. Behind a sphere of the shock, in a thin wedge that starts there, the solution is replaced by one with a constant density that is a little lower.

\begin{lemma}[a wedge over the cap]\label{lem:dwedge}
In the situation of Proposition~\textup{\ref{prop:piece}(ii)} let $\mathcal F_1=\mathcal F(y_1)$. For every $\lambda$ in a set of the power of the continuum there are an open square $\mathsf v_\lambda\subset\mathcal Q$ around $y_1$ in the $(x^+,x^-)$-plane, as small as we like, and a solution $g_\lambda$ on $\mathsf v_\lambda\times S^2$ for the same law such that the following holds.
\begin{enumerate}
\item[\textup{(a)}] On $(\mathsf v_\lambda\setminus\mathcal F_1)\times S^2$ metric and fluid are those of $\Pc$.
\item[\textup{(b)}] $T$ increases strictly along future directed causal curves of $g_\lambda$.
\item[\textup{(c)}] In $\mathsf v_\lambda\cap\mathcal F_1$ there are two timelike curves from $y_1$, the left wall and the right wall. Between them $\eps$ is a constant $\eps_\lambda$ and the metric is $C^2$. For $\lambda\ne\lambda'$ we have $\eps_\lambda\ne\eps_{\lambda'}$.
\item[\textup{(d)}] To the right of $\Sigma$ before $y_1$ and to the right of the right wall after $y_1$ the solution is the flow ahead of $\Sigma$, continued beyond $\Sigma$ up to the right wall. As a curve in this flow the right wall does not depend on $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is Theorem~\ref{thm:wedge} at the sphere $\{y_1\}\times S^2$. The construction there takes place near this sphere. It uses that $r>2m$, that the solution is $C^\infty$ on both sides up to $\Sigma$, that the flow ahead continues beyond $\Sigma$, that $\Sigma$ is faster than sound relative to the fluid ahead and produces entropy strictly, and for a gas that \eqref{eq:gE} holds behind $\Sigma$. All this is true here; \eqref{eq:gE} is an open condition, and the state behind $\Sigma$ near $p_*$ is close to the state at $p_*$. No centre and no sign of $m$ is used. The construction starts with a spherically symmetric metric $g_0$ of class $C^{1,1}$ that is equal to $g$ outside $\mathcal F_1$, since $\Sigma$ and the walls are slower than light. Near the sphere it has null coordinates in which its coefficients are $C^{1,1}$. Every light ray near $y_1$ comes from outside $\mathcal F_1$. So $x^+$ and $x^-$ can be continued as constants along the light rays of $g_0$. Outside $\mathcal F_1$ they and the other null coordinates are functions of each other of class $C^{2,1}$, because both conformal factors are $C^{1,1}$. Hence $g_0=-e^{2\varpi}dx^+dx^-+r^2d\Omega^2$ with $\varpi,r\in C^{1,1}$ on a square. In the last step $g_0$ is changed only between the walls, by an amount that is as small in $C^0$ as we like. For $g_0$ the covector $dT$ is timelike, so this is true for $g_\lambda$, and (b) follows. The other statements are contained in Theorem~\ref{thm:wedge}.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:piece}(ii)}]
Let $\mathcal A=\mathcal A_{y_1}$ and let $\Omega_0\ni\omega_1$ be a small disc in $S^2$ with $\mathsf v_\lambda\times\Omega_0\subset M_1$, where $\mathsf v_\lambda$ is so small that this set lies in $M^+$. As a manifold let
\[
\mathcal M_\lambda=\big(M\setminus J^+(\mathcal A)\big)\cup\big(\mathsf v_\lambda\times\Omega_0\big)\subset M .
\]
Its complement $J^+(\mathcal A)\setminus(\mathsf v_\lambda\times\Omega_0)$ is closed, so $\mathcal M_\lambda$ is open. By \eqref{eq:dJ} the two sets intersect in $(\mathsf v_\lambda\setminus\mathcal F_1)\times\Omega_0$. So with the metric and the fluid of $M$ on the first set and with $g_\lambda$ on the second $\mathcal M_\lambda$ is a solution. (We use the $C^{2,1}$ atlas in which $x^+,x^-$ are coordinates on $\mathsf v_\lambda\times\Omega_0$. It contains a $C^\infty$ atlas.)

\emph{A past directed causal curve $\gamma$ of $\mathcal M_\lambda$ that starts in $M\setminus J^+(\mathcal A)$ stays there.} Otherwise let $\gamma(\sigma)$ be its first point in $(\mathsf v_\lambda\cap\mathcal F_1)\times\Omega_0$. Just before it $\gamma$ is in $(\mathsf v_\lambda\setminus\mathcal F_1)\times\Omega_0$, where $g_\lambda=g$, and there $x^+$ and $x^-$ do not increase along $\gamma$. So $x^\pm\ge x^\pm(\gamma(\sigma))\ge x^\pm(y_1)$ there, a contradiction. \emph{A past directed causal curve from $q$ is in $M\setminus J^+(\mathcal A)$ immediately after its start,} because $T$ decreases strictly along it and $T\ge T(y_1)$ on $\mathcal F_1$.

So a causal curve of $\mathcal M_\lambda$ that ends on $S_0$ is, before that, a causal curve of $M$, and it meets $S_0$ only once. Let $M_\lambda$ be the domain of dependence of $S_0$ in $\mathcal M_\lambda$. By Lemma~\ref{lem:ddom}(a) it is open and $S_0$ is a Cauchy surface of it. A past directed causal curve from a point of $M\setminus J^+(\mathcal A)$ in the future of $S_0$, or from $q$, that has no past endpoint in $\mathcal M_\lambda$ has none in $M$, because such a point would lie in the past of points of $M\setminus J^+(\mathcal A)$. So it meets $S_0$. For points in the past of $S_0$ this is clear, because $J^+(\mathcal A)\subset M^+$. Hence $M_\lambda$ contains $M\setminus J^+(\mathcal A)$ and $q$, and with $q$ a neighbourhood of $q$. So $M_\lambda$ is a development of $\mathbf d$. That no two of them are isometric relative to $S_0$ is a special case of Theorem~\ref{thm:nocommon}(i), which is proved below: for an isometry $\psi:M_\lambda\to M_{\lambda'}$ relative to $S_0$ the maps $\psi$ and $\id$ embed both developments in $M_{\lambda'}$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:piece}(iii)}]
$q$ is a shock point of $M$ in the future of $S_0$. For a gas the condition on $p_\eps$ is open, so it holds behind $\Sigma$ near $p_*$, and by \cite[Lemma 3.6]{Paper2} the shock point $q$ has the property (W) of \cite[Definition 3.5]{Paper2}. So the statement is \cite[Corollary 3.8]{Paper2}. The construction behind it takes place in $\Uc$, and only there smoothness is needed.
\end{proof}

\subsection{Proof of Theorem \ref{thm:rest}}
(i) By Lemma~\ref{lem:shellpiece} the solution $M_I$ satisfies (P1) to (P3), and $J^+(X)=\mathcal F(p_*)\times S^2$ by (P3). So the hypotheses on $B$ and $q_*$ are (P4), and Proposition~\ref{prop:piece} gives the claim.

(ii) $S'$ is the set $\{T=0\}$ in $M_I$, with the collar added, so every causal curve meets it at most once, and it is a Cauchy surface. So $J^-(q_*)\cap S'\subset B$ implies $q_*\in D^+(B)$. By \cite[Proposition 5.1]{Paper2}, for gases Theorem~\ref{thm:gasshell}, all data that are $C^3$-close to $\mathbf d_0$ satisfy (C) and (D) with the same $S'$, and for gases the conditions on the state on $X$ are open. So it is enough to show that $J^-(q_*(\mathbf d))\cap S'\subset B$ for all $\mathbf d$ close to $\mathbf d_0$, where $q_*(\mathbf d)=(p_*(\mathbf d),\omega_0)$ and $p_*(\mathbf d)$ is the cusp for the data $\mathbf d$.

Suppose that there are $\mathbf d_j\to\mathbf d_0$ and points $b_j\in J^-(q_*(\mathbf d_j))\cap S'\setminus B$. Let $\mathcal T_j$ be the closed triangle in the $(x^+,x^-)$-plane that is bounded by $S'$ and the past light rays from $p_*(\mathbf d_j)$, $\mathcal T_0$ that for $\mathbf d_0$. By the proof of \cite[Proposition 5.1]{Paper2} the label solutions converge in $C^2$, $p_*(\mathbf d_j)$ converges, and so do its past light rays; so $\mathcal T_j\to\mathcal T_0$. Let $e>0$ and let $\mathcal T_j^e$ be the set of points of $\mathcal T_j$ at which $x^+$ or $x^-$ is smaller by at least $e$ than at the tip. With a point $\mathcal T_j^e$ contains the past light rays from it, and on this set $A,B\ge c(e)>0$ for large $j$. So there the light rays, the functions $x^\pm$ and $w_j:=e^{\varpi_j}/r_j$ converge uniformly to those for $\mathbf d_0$. Moreover the $w_j$ are bounded on $\mathcal T_j$ by one constant, since by Step 3 of the proof of \cite[Proposition 4.11]{Paper2} $2\varpi$ is a sum of integrals of bounded functions along light rays. Let $\gamma_j$ be causal curves from $q_*(\mathbf d_j)$ to $b_j$, with $-T$ as the parameter up to a constant. In the coordinates $(x^+,x^-,\omega)$ they satisfy
\[
dx^\pm\le0,\qquad|d\omega|\le w_j\,\sqrt{dx^+dx^-}\le\tfrac12w_j\,|dx^++dx^-| ,
\]
so they are Lipschitz with one constant. A subsequence converges uniformly to a curve $\gamma$ from $q_*(\mathbf d_0)$ to a point $b\in S'\setminus B$. Outside the tip $w_j\to w_0$ locally uniformly, so $\gamma$ is causal for $\mathbf d_0$. Hence $b\in J^-(q_*(\mathbf d_0))\cap S'\setminus B=\emptyset$, a contradiction. \qed

\subsection{Proof of Theorem \ref{thm:nocommon}}
Let $M$ be the development of Proposition~\ref{prop:piece}(i). Let $\iota:M'\to\mathcal X$ and $\iota':M''\to\mathcal X$ be embeddings of two developments of $\mathbf d$ as in (i), so $\iota=\iota'$ on $S_0$.

\step{Two embeddings.} \emph{Let $\mathcal V$ be a connected open set that contains points of $S_0$ and is a part of $M'$ and of $M''$ with the same metric. Then $\iota=\iota'$ on $\mathcal V$.} On $S_0$ the differentials agree on vectors tangent to $S_0$, and both map $\mathsf n$ to the future unit normal of the same surface. So $d\iota=d\iota'$ on $S_0$. As in the proof of \cite[Lemma 2.17]{Paper2}, the set where $\iota=\iota'$ and $d\iota=d\iota'$ is closed in $\mathcal V$, since $\mathcal X$ is Hausdorff, and open, because $\partial_a\partial_b\iota^d=\Gamma^c_{ab}\,\partial_c\iota^d-\Gamma^d_{ef}(\iota)\,\partial_a\iota^e\partial_b\iota^f$ is along curves an ordinary differential equation with a Lipschitz right side.

\step{\textup{(i)} for the family \textup{(a)}.} Let $M'=M_\lambda$, $M''=M_{\lambda'}$, and let $q$, $\mathcal A$ be as in Proposition~\ref{prop:piece}(ii). Let $\mathcal H$ be the part to the right of the right wall in a small neighbourhood of $q$. By Lemma~\ref{lem:dwedge}(d) it is contained in $M_\lambda$ and in $M_{\lambda'}$ with the same metric, if we identify its points as points of the flow ahead of $\Sigma$. Let $\mathcal V=(M\setminus J^+(\mathcal A))\cup\mathcal H$. It is connected: every point of $M\setminus J^+(\mathcal A)$ is connected to $S_0$ in this set by a causal curve, and from a point of $\mathcal H$ the ingoing light ray to the past leads out of $\mathcal F_1\times S^2$ without meeting the right wall. So $\iota=\iota'$ on $\mathcal V$, and by continuity at the points of the right wall near $q$. Let $x$ be such a point, not on $\mathcal A$. Embeddings between manifolds of the same dimension are open. So $\psi=\iota'^{-1}\circ\iota$ is defined near $x$, it is an isometry of class $C^2$, and it is the identity on the right wall and to the right of it. As it is injective, it maps the points to the left of the wall to points to the left. There both metrics are $C^2$, so $\psi$ maps the curvature, and therefore the energy tensor, of one metric to that of the other. The eigenvalue of $\mathbf T^a{}_b$ on its timelike eigenvector is $-\eps_\lambda$ for one and $-\eps_{\lambda'}$ for the other. So $\lambda=\lambda'$.

\step{\textup{(i)} for the family \textup{(b)}.} The elements are the solutions $g_{\mathsf A}$, $\mathsf A\subset\NN$, of \cite[Theorem 3.7]{Paper2} on the manifold $M$. They are equal to $M$ outside $\bigcup_{j\in\mathsf A}O_j$, where the $O_j\subset\Uc$ are open and connected, and their closures are compact, disjoint and converge to $q$. Let $\iota$ embed $(M,g_{\mathsf A})$ and $\iota'$ embed $(M,g_{\mathsf A'})$, with $\mathsf A\ne\mathsf A'$, and let $j\in\mathsf A\setminus\mathsf A'$; otherwise exchange the two. The set $M\setminus\overline{\bigcup_iO_i}$ is connected by \cite[Section 3.6]{Paper2} and contains $S_0$. So $\iota=\iota'$ on its closure, which contains $\partial O_i$ for all $i$. Let $\mathcal Z=\iota(\partial O_j)=\iota'(\partial O_j)$. The set $\iota(O_j)$ is open and connected, and its closure is the compact set $\iota(O_j)\cup\mathcal Z$. So it is a component of $\mathcal X\setminus\mathcal Z$, and so is $\iota'(O_j)$. \emph{They are equal.} Let $b\in\partial O_j$, $b\ne q$, and let $V$ be a neighbourhood of $b$ in $M$ that meets no other $\overline{O_i}$ and does not contain $q$. Let $o\in O_j\cap V$ be so close to $b$ that $\iota(o)\in\iota'(V)$, $\iota(o)=\iota'(o')$. If $o'\notin O_j$, then $\iota'(o')=\iota(o')$, so $o'=o$, a contradiction. So $\iota(o)\in\iota'(O_j)$, and the two components have a common point. Hence $\iota'^{-1}\circ\iota$ is an isometry of $O_j$ with $g_{\mathsf A}$ onto $O_j$ with the metric of $M$. It preserves the pressure, the threefold eigenvalue of $\mathbf T^a{}_b$. But the pressure of $g_{\mathsf A}$ in $O_j$ is lower than that of $M$ by an amount that is bounded from below. So the suprema on $O_j$ are different, a contradiction.

\step{\textup{(ii)}.} Consider the developments of $\mathbf d$ up to isometry relative to $S_0$, and write $M'\le M''$ if there is an embedding of $M'$ in $M''$ as in (i) that is the identity on $S_0$. By the first step such an embedding is unique, so this is a partial order. Let a chain be given, and let $\mathcal L$ be the union of its elements, glued by these embeddings. It is a connected manifold; its transition maps are of class $C^{2,1}$, since they are isometries of $C^{1,1}$ metrics. It is Hausdorff, because two points lie in one element of the chain. It has a countable basis: the points of $\mathcal L$ are the end points of broken geodesics from a point of $S_0$; those with $j$ pieces are described, by means of a parallel frame, by the points of an open subset of $\RR^{4j}$; so $\mathcal L$ is a countable union of continuous images of such sets, hence a Lindel\"of space. An inextendible causal curve of $\mathcal L$ has in one element of the chain an inextendible piece, which meets $S_0$. It does not meet $S_0$ twice, because a compact piece of it lies in one element. So $\mathcal L$ is a development. By Zorn's lemma every element of $\mathfrak F$ is contained in a maximal development. By (i) no two of them are contained in the same one, and so there is no development that contains all others.

\step{\textup{(iii)}: the common part.} For smooth data with $\eps>0$ we take for $\hat M$ a $C^\infty$ development. Let $X=\mathcal A_{p_*}$ and $M_-=M\setminus J^+(X)$. By \eqref{eq:dJ} $J^+(X)=M_1\cap(\mathcal F(p_*)\times S^2)$ is closed and contained in $M^+$. By (P2) $M$ is $C^\infty$ on $M_-$. As in \cite[Proposition 2.11]{Paper2}, whose proof uses only these facts, $S_0$ is a Cauchy surface of $M_-$, and $M_-$ is connected. So $M_-$ is a globally hyperbolic $C^\infty$ development, and by the theorem of Choquet-Bruhat and Geroch \cite{ChoquetBruhatGeroch1969}, which holds for smooth fluids with $\eps>0$, too, there is an isometric embedding $\Psi$ of $M_-$ onto an open subset of $M_{\max}$, the identity on $S_0$.

\step{\textup{(iii)}: a blow-up.} \emph{There is no sequence $y_i\in M_-$ with $y_i\to x\in M\setminus M_-$ for which $\Psi(y_i)$ converges in $M_{\max}$.} Suppose that $\Psi(y_i)\to y$. There is a point $z=(p_*,\omega)\in X$ with $x\in J^+(z)$. Let $z_j\to z$ be points $(a_j,\omega)$, $a_j$ on the timelike curve in (P2) that ends at $p_*$. Then $x$ is in the open set $I^+(z_j)$ of the points that can be reached from $z_j$ by future directed timelike curves. (This is true for $C^{1,1}$ metrics as for smooth ones, see \cite{ChruscielGrant2012,KunzingerEtAl2014}.) So there are $i(j)\ge j$ with $z_j\in J^-(y_{i(j)})$. The set $M_-$ contains the past of its points. So $z_j\in M_-$ and $\Psi(z_j)\in J^-(\Psi(y_{i(j)}))$. For large $j$ $z_j$ is in the future of $S_0$. As $M_{\max}$ is globally hyperbolic, the points of $J^+(S_0)$ in the past of the compact set $\{y\}\cup\{\Psi(y_i)\}$ form a compact set. So for a subsequence $\Psi(z_j)\to z'\in M_{\max}$. The function $u(p)$ is determined by the metric. It is continuous on $M_{\max}$, and at $\Psi(z_j)$ it has the same value as at $z_j$. By (P2) these values are unbounded, a contradiction.

\step{\textup{(iii)}: the extension.} Let $M_\sharp$ be an element of $\mathfrak F$. It contains $M_-$ as an open subset. For the family (b) this is so if $\Uc$ is contained in the interior of $J^+(X)$, and for the family (a) because $J^+(\mathcal A)\subset J^+(X)$. Let
\[
X_\sharp=(M_{\max}\sqcup M_\sharp)\,/\,(\Psi(y)\sim y,\ y\in M_-).
\]
\emph{It is Hausdorff.} Otherwise there are $y_i\in M_-$ with $y_i\to x\in M_\sharp\setminus M_-$ and $\Psi(y_i)$ converging in $M_{\max}$. As a manifold $M_\sharp$ is $M$ or, for the family (a), an open subset of $M$. So this contradicts the last step. \emph{$S_0$ is a Cauchy surface}, for the same reason as in the proof of Proposition~\ref{prop:piece}(i): an inextendible causal curve of $X_\sharp$ has an inextendible piece in $M_{\max}$ or in $M_\sharp$, and the futures and the pasts of $S_0$ in $M_{\max}$ and $M_\sharp$ agree on $M_-$. So $X_\sharp$ is a development of $\mathbf d$. It contains $M_{\max}$, and it contains the points of $M_\sharp\setminus M_-$, which are not in $M_{\max}$. If two of the $X_\sharp$, belonging to different elements of $\mathfrak F$, were isometric relative to $S_0$, both elements would be embedded in one of them, against (i). \qed

\begin{proof}[Proof of Corollary~\textup{\ref{cor:dunique}}]
We use Definition~\ref{def:un-dev} with $P=M\setminus J^+(X)$. This is a $C^\infty$ solution with $\eps>0$ and with the Cauchy surface $S_0$, as we have seen in the last proof. So the data are strong, and $M$ is a weak development. The gases satisfy \eqref{eq:un-G} by the proof of Theorem~\ref{thm:gsharp}. By \eqref{eq:dJ} $X$ is a closed subset of $M$: $J^+(X)$ is closed in $M$ and contained in $M_1$, and $X$ is closed in $M_1$. By (P2) every neighbourhood of every point of $X$ contains points of $\Sigma\setminus X$, where $\eps$ jumps, for a gas $s$. So Theorem~\ref{thm:un-sharp}(i) gives (i). For (ii) and (iii) the proof of Theorem~\ref{thm:gsharp} applies, with the following change. For $a\in\Sigma\setminus X$ close to $X$ let $\mathcal A$ be the piece in $M$ of the sphere of $a$, and let $M_\lambda$ be the developments of Proposition~\ref{prop:piece}(ii) for $q=a$. Near $a$ they are given by the metrics $g_\lambda$ of Lemma~\ref{lem:dwedge}, and $J^+(\mathcal A)$ is there the set on which $x^+$ and $x^-$ are at least as large as at $a$, by \eqref{eq:dJ}. This is all that was used of the $M_\lambda$. In (ii) such a point $a$ exists in $W\cap M$, because $W$ contains a point of $X$.
\end{proof}

\begin{remark}\label{rem:timeor}
In (i) the hypothesis on the time orientation is used only to exclude that $\iota$ and $\iota'$ map $\mathsf n$ to opposite normals. If they do, the second fundamental form of the surface $\iota(S_0)$ for one of these normals is $k$ and $-k$, and the momentum density is $j$ and $-j$. So for data with $k\ne0$ somewhere, or with $v\ne0$ at a point near which the fluid is continuous, the hypothesis is not needed.
\end{remark}

\subsection{The constraints and the Weyl tensor}\label{sec:dweyl}
The rest of the section proves Theorem~\ref{thm:dense} and the propositions. We write $w=\eps+p$. For a gas we write $p=\hat p(\eps,s)$, so that $\partial_\eps\hat p=c_s^2$, and use $(\eps,s,u)$ as the fluid variables.

With $\rho=\mathbf T(\mathsf n,\mathsf n)=w\gamma^2-p$ and $j=-\mathbf T(\mathsf n,\cdot)|_{S_0}=w\gamma^2v$ the constraints are
\begin{equation}\label{eq:dconstr}
16\pi\rho=R(\bar g)+(\tr k)^2-|k|^2,\qquad-8\pi j_i=\nabla^lk_{il}-\nabla_i\tr k .
\end{equation}

\begin{lemma}\label{lem:drho}
For fixed $s$ the map $(\eps,v)\mapsto(\rho,j)$ is a diffeomorphism from the set of all $(\eps,v)$ with $|v|<1$ onto an open set, and its inverse depends smoothly on $s$.
\end{lemma}

\begin{proof}
Since $\rho+p=w\gamma^2$, we have $v=j/(\rho+p)$, and $\eps$ is a zero of $F(\eps)=\eps-\rho+|j|^2/(\rho+p)$ in the interval on which $\rho+p>|j|$. There $F'=1-c_s^2|j|^2/(\rho+p)^2>0$. So there is at most one zero, and the claim follows from the implicit function theorem.
\end{proof}

So \eqref{eq:dconstr} can be read as the \emph{definition} of the fluid. If $(\bar g',k')$ are smooth and the resulting $(\rho',j')$ is close to that of given data, they define data, and bounds for $(\rho',j')$ in $C^0$, in $W^{1,\mathsf q}$ or for the gradient carry over to $(\eps',v')$.

\emph{The Weyl tensor.} From the equation of Gauss $R_{ikjl}[g]=R_{ikjl}[\bar g]+k_{ij}k_{kl}-k_{il}k_{kj}$, its trace and Einstein's equations one gets for the electric part relative to $\mathsf n$
\begin{equation}\label{eq:dE1}
E=\big[\mathrm{Ric}(\bar g)+(\tr k)\,k-k^2-4\pi w\gamma^2\,v\otimes v\big]_{\text{trace-free}} .
\end{equation}
By the equation of Codazzi the magnetic part is
\begin{equation}\label{eq:dB1}
B_{ij}=\text{the symmetric part of }\ \epsilon_i{}^{kl}\nabla_kk_{lj} .
\end{equation}
The trace of $\epsilon_i{}^{kl}\nabla_kk_{lj}$ is $0$, and by \eqref{eq:dconstr} its antisymmetric part is a linear function of $j$. So, for given $\bar g,\partial\bar g,k$ and fluid at a point, $(E,B,\rho,j)$ is equivalent to the values of all the expressions of Gauss and Codazzi; these are $14$ numbers. The matrix $\mathsf W=E+\mathrm iB$ is complex, symmetric and trace-free. A change of the frame acts on it by conjugation with an element of $SO(3,\mathbb C)$, and the boost from $\mathsf n$ to $u$ has the norm $\big(\frac{1+|v|}{1-|v|}\big)^{1/2}$ on vectors. So it changes the norm of $\mathsf W$, and of differences of such matrices, by a factor of at most $\frac{1+|v|}{1-|v|}$.

\subsection{The symmetric solution to compare with}\label{sec:dback}
Let $\eps_0,v_0,\kappa$ be the values of $\eps,v,k$ at $x_0$, and for a gas let $s_0=s(x_0)$. For a gas all of Sections~\ref{sec:dback} to~\ref{sec:dcusp} is about the barotropic law $\hat p(\cdot,s_0)$ with $n(\eps)$ from $dn/n=d\eps/w$. A $C^\infty$ solution for this law with constant entropy $s_0$ is a solution for the gas. Let $(\mu,\mathsf e)$ be a minimiser in \eqref{eq:dd}. The vector $\mathsf e$ is orthogonal to $u$; its direction has nothing to do with that of $v_0$.

\emph{The background.} Let $r_0>0$ be small. On $|r-r_0|\le\frac12r_0$ consider the polar data
\[
\eps=\eps_0,\qquad\psi=0,\qquad m(r)=r_0^3\Big(\frac{4\pi}3\eps_0-\frac\mu2\Big)+\frac{4\pi}3\eps_0\,(r^3-r_0^3) .
\]
Then $|2m/r|\le Cr_0^2<\frac12$. By \cite[Lemma 4.2]{Paper2}, applied in both directions of time, there is a $C^\infty$ spherically symmetric solution near this slice. We call it the background and mark its quantities by $\flat$. The mass may be negative, and there need not be a centre. In a spherically symmetric solution $B=0$ and
\[
E=\frac{\mu'}2\,(3e_1\otimes e_1-1),\qquad\mu'=-\frac{2m}{r^3}+\frac{8\pi}3\eps ,
\]
in every frame that contains the static frame $e_0,e_1$. (The component $R_{2323}=\frac{2m}{r^3}$ is the sum of $C_{2323}=-E_{11}$ and of $\frac{8\pi}3\eps$.) At $r=r_0$ we have $\mu'=\mu$.

\emph{The slice.} Let $O$ be the point of the background with $r=r_0$ on the slice $t=0$ and with the direction $\omega_0\in S^2$. There $u^\flat=e_0$. Identify the frames at $x_0$ and at $O$ by an isometry with $u\mapsto e_0$ and $\mathsf e\mapsto e_1$. In normal coordinates $y^0,y^i$ of $g^\flat$ at $O$ for which $\partial_0$ is the image of $\mathsf n$, let $S^\flat$ be the surface
\[
y^0=\tfrac12\kappa_{ij}y^iy^j+\tfrac16c_{ijk}y^iy^jy^k,\qquad c\ \text{totally symmetric},
\]
and let $(\bar g^\flat,k^\flat)$ be its data. Then $k^\flat(O)=\kappa$, the state at $O$ relative to $S^\flat$ is $(\eps_0,v_0)$, and $\partial_lk^\flat_{ij}(O)=c_{ijl}+$ terms that do not depend on $c$. We write $\mathbf d$ in normal coordinates $x$ of $\bar g$ at $x_0$ and the data of $S^\flat$ in normal coordinates $x$ of $\bar g^\flat$ at $O$, with the frames identified as above. We choose $c$ such that the totally symmetric part of $\partial_l(k^\flat-k)_{ij}$ vanishes at $x=0$.

\begin{lemma}\label{lem:dslice}
We have $\bar g^\flat-\bar g=\mathsf a+O(|x|^3)$ and $k^\flat-k=\mathsf b+O(|x|^2)$, where $\mathsf a$ is homogeneous of degree $2$, $\mathsf b$ of degree $1$, $|\mathsf a|\le C_0|x|^2\mathsf d(x_0)$, $|\mathsf b|\le C_0|x|\,\mathsf d(x_0)$ with $C_0=C_0(|v_0|)$, and
\begin{equation}\label{eq:dlin}
\partial_i\partial_j\mathsf a_{ij}-\Delta\tr\mathsf a=0,\qquad\partial_j(\mathsf b_{ij}-\delta_{ij}\tr\mathsf b)=0 .
\end{equation}
\end{lemma}

\begin{proof}
In normal coordinates $\mathsf a_{ij}=-\frac13\bar R_{ikjl}x^kx^l$, where $\bar R$ is the difference of the curvature tensors of $\bar g^\flat$ and $\bar g$ at $0$. In dimension $3$ it is determined by the difference of the Ricci tensors. As $k,\eps,v$ agree at $0$, this is by \eqref{eq:dconstr} and \eqref{eq:dE1} the trace-free matrix $E^\flat-E$. The first expression in \eqref{eq:dlin} is the linearised scalar curvature, so it is the difference of the scalar curvatures at $0$, which vanishes. The second one is the difference of the momentum constraints at $0$, and it vanishes, too. So the matrix $\epsilon_{ikl}\partial_k\mathsf b_{lj}$, whose trace is $0$, is symmetric and equal to $B^\flat-B$. As the totally symmetric part of $\partial\mathsf b$ is $0$,
\[
3\,\partial_k\mathsf b_{ij}=(\partial_k\mathsf b_{ij}-\partial_i\mathsf b_{jk})+(\partial_k\mathsf b_{ij}-\partial_j\mathsf b_{ki})
\]
is a linear function of this matrix. In the rest frame of the fluid $|E^\flat-E|+|B^\flat-B|=\mathsf d(x_0)$, because of the choice of $\mu$ and of the frame. By Section~\ref{sec:dweyl} the change to the frame of $\mathsf n$ costs a factor that depends only on $|v_0|$.
\end{proof}

\subsection{Replacement by a cut-off of potentials}\label{sec:dcut}
A cut-off function times $(\bar g^\flat-\bar g,k^\flat-k)$ would change the density of the fluid by an amount that does not tend to $0$, because the linearised constraints are destroyed. Therefore we cut off \emph{potentials}. For a symmetric matrix function $\mathsf F$ and a vector field $Z$ let
\[
(\operatorname{inc}\mathsf F)_{ij}=\epsilon_{ikl}\,\epsilon_{jmn}\,\partial_k\partial_m\mathsf F_{ln},\qquad(\mathcal LZ)_{ij}=\partial_iZ_j+\partial_jZ_i,\qquad\mathsf S\mathsf a=\mathsf a-\delta\tr\mathsf a,\quad\mathsf S^{-1}\mathsf a=\mathsf a-\tfrac12\delta\tr\mathsf a ,
\]
where $\delta$ stands here for $\delta_{ij}$. The matrix $\operatorname{inc}\mathsf F$ is symmetric and has divergence $0$. The equations \eqref{eq:dlin} say $\partial_i\partial_j(\mathsf S\mathsf a)_{ij}=0$ and $\partial_j(\mathsf S\mathsf b)_{ij}=0$.

\begin{lemma}\label{lem:dpot}
\textup{(a)} Let $\mathsf M$ be a symmetric matrix of homogeneous polynomials of degree $d$ with $\partial_j\mathsf M_{ij}=0$. Then $\mathsf M=\operatorname{inc}\mathsf F$ with a symmetric $\mathsf F$, homogeneous of degree $d+2$. \textup{(b)} There are a homogeneous cubic vector field $Z$ and symmetric homogeneous $\mathsf F$ of degree $4$ and $\mathsf H$ of degree $3$ with
\begin{equation}\label{eq:dpot}
\mathsf a=\mathcal LZ+\mathsf S^{-1}\operatorname{inc}\mathsf F,\qquad\mathsf b=\mathsf S^{-1}\operatorname{inc}\mathsf H .
\end{equation}
\end{lemma}

\begin{proof}
(a) Let $f$ be a homogeneous vector field of degree $d$ with $\operatorname{div}f=0$. Then
\begin{equation}\label{eq:dcurl}
\operatorname{curl}(f\times x)=3f+(x\cdot\partial)f-f=(d+2)f .
\end{equation}
Apply this to the rows of $\mathsf M$: $\mathsf M_{ij}=\epsilon_{jmn}\partial_m\beta_{in}$ with $\beta_{i\,\cdot}=\mathsf M_{i\,\cdot}\times x/(d+2)$. The symmetry of $\mathsf M$ gives $0=\epsilon_{pij}\mathsf M_{ij}=\partial_p\tr\beta-\partial_i\beta_{ip}$, so $\partial_i(\beta_{ip}-\delta_{ip}\tr\beta)=0$. By \eqref{eq:dcurl} for the columns $\beta_{in}=\epsilon_{ikl}\partial_k\zeta_{ln}+\delta_{in}\tr\beta$ with a homogeneous $\zeta$ of degree $d+2$. Hence
\[
\mathsf M_{ij}=\epsilon_{ikl}\,\epsilon_{jmn}\,\partial_k\partial_m\zeta_{ln}+\epsilon_{jmi}\,\partial_m\tr\beta .
\]
In the symmetric part the last term drops out, and $\zeta$ is replaced by its symmetric part.

(b) For $\mathsf b$ apply (a) to $\mathsf S\mathsf b$. Let $\mathsf v_i=\partial_j(\mathsf S\mathsf a)_{ij}$. Its degree is $1$, and $\operatorname{div}\mathsf v=0$. For every vector field $Z$
\[
\partial_j(\mathsf S\mathcal LZ)_{ij}=\Delta Z_i-\partial_i\operatorname{div}Z=-(\operatorname{curl}\operatorname{curl}Z)_i .
\]
By \eqref{eq:dcurl} $-\mathsf v=\operatorname{curl}\mathsf u$ with $\mathsf u$ of degree $2$. The Laplacian maps the cubic polynomials onto the linear ones, so there is a cubic $f$ with $\Delta f=-\operatorname{div}\mathsf u$. Then $\mathsf u+\nabla f$ has divergence $0$ and is $\operatorname{curl}Z$ with a cubic $Z$. So $\operatorname{curl}\operatorname{curl}Z=-\mathsf v$, the divergence of $\mathsf S(\mathsf a-\mathcal LZ)$ is $\mathsf v-\mathsf v=0$, and (a) applies.
\end{proof}

\emph{The cut-off.} Let $\hat\chi\in C^\infty(\RR)$ with $\hat\chi=0$ on $(-\infty,1]$ and $\hat\chi=1$ on $[2,\infty)$. For $0<\delta<e^{-1}$ let
\[
\chi_\delta(x)=\hat\chi\Big(\frac{\log|x|}{\log\delta}\Big),\qquad\mathfrak l=\frac1{|\log\delta|} .
\]
So $\chi_\delta=1$ for $|x|\le\delta^2$, $\chi_\delta=0$ for $|x|\ge\delta$, and $|\partial^i\chi_\delta|\le C_i\,\mathfrak l\,|x|^{-i}$ for $i\ge1$. Let
\[
\mathsf a_\delta=\mathcal L(\chi_\delta Z)+\mathsf S^{-1}\operatorname{inc}(\chi_\delta\mathsf F),\qquad\mathsf b_\delta=\mathsf S^{-1}\operatorname{inc}(\chi_\delta\mathsf H) .
\]
They satisfy \eqref{eq:dlin} \emph{exactly}. In $\mathsf a_\delta-\chi_\delta\mathsf a$ and $\mathsf b_\delta-\chi_\delta\mathsf b$ at least one derivative falls on $\chi_\delta$, so
\begin{equation}\label{eq:dcutest}
|\partial^i(\mathsf a_\delta-\chi_\delta\mathsf a)|\le C\,\mathfrak l\,|x|^{2-i}\ (i\le3),\qquad|\partial^i(\mathsf b_\delta-\chi_\delta\mathsf b)|\le C\,\mathfrak l\,|x|^{1-i}\ (i\le2).
\end{equation}

\begin{lemma}[replacement]\label{lem:dreplace}
Let
\[
\bar g_1=\bar g+\mathsf a_\delta+\chi_\delta(\bar g^\flat-\bar g-\mathsf a),\qquad k_1=k+\mathsf b_\delta+\chi_\delta(k^\flat-k-\mathsf b),
\]
and for a gas $s_1=s+\chi_\delta(s_0-s)$. For small $\delta$ they define by \eqref{eq:dconstr} $C^\infty$ data $\mathbf d_1$ near $x_0$ that are equal to $\mathbf d$ for $|x|\ge\delta$ and to the data of $S^\flat$ for $|x|\le\delta^2$, with
\begin{gather}
|\partial^2(\bar g_1-\bar g)-\chi_\delta\,\partial^2\mathsf a|+|\partial(k_1-k)-\chi_\delta\,\partial\mathsf b|\le C(\mathfrak l+\delta),\label{eq:dr1}\\
|\eps_1-\eps|+|v_1-v|+|s_1-s|\le C\delta,\qquad|\partial(\eps_1-\eps)|+|\partial(v_1-v)|+|\partial(s_1-s)|\le C .\label{eq:dr2}
\end{gather}
\end{lemma}

\begin{proof}
The functions $\bar g^\flat-\bar g-\mathsf a=O(|x|^3)$ and $k^\flat-k-\mathsf b=O(|x|^2)$ are smooth. Multiplied by $\chi_\delta$ they have second and first derivatives $O(|x|)$, and third and second derivatives $O(1)$. The terms of $\partial^2(\chi_\delta\mathsf a)$ and $\partial(\chi_\delta\mathsf b)$ in which $\chi_\delta$ is differentiated are $O(\mathfrak l)$. With \eqref{eq:dcutest} this is \eqref{eq:dr1}. Since $s_0-s=O(|x|)$, the statements on $s_1$ are clear.

Let $\mathsf h=\bar g_1-\bar g$ and $\mathsf k=k_1-k$. In the same way, since $\partial^3\mathsf a=0$ and $\partial^2\mathsf b=0$,
\[
|\partial^i\mathsf h|\le C|x|^{2-i}\ (i\le2),\quad|\partial^3\mathsf h|\le C\Big(1+\frac{\mathfrak l}{|x|}\Big),\qquad|\partial^i\mathsf k|\le C|x|^{1-i}\ (i\le1),\quad|\partial^2\mathsf k|\le C\Big(1+\frac{\mathfrak l}{|x|}\Big),
\]
and both vanish for $|x|\ge\delta$. Moreover $\bar g_{ij}-\delta_{ij}=O(|x|^2)$ and $\partial\bar g=O(|x|)$. \emph{The first constraint.} $R(\bar g+\mathsf h)-R(\bar g)$ is $\partial_i\partial_j\mathsf h_{ij}-\Delta\tr\mathsf h$ plus terms of the types
\[
(\bar g-\delta)\,\partial^2\mathsf h,\quad\mathsf h\,\partial^2\mathsf h,\quad\mathsf h\,\partial^2\bar g,\quad\partial\bar g\,\partial\mathsf h,\quad\partial\mathsf h\,\partial\mathsf h
\]
with smooth coefficients. These terms are $O(|x|^2)$. In their first derivatives $\partial^3\mathsf h$ occurs only with a factor $O(|x|^2)$, so these are $O(|x|)$. In the linear term $\mathsf a_\delta$ gives $0$, and the rest of $\mathsf h$ gives $O(|x|)$ with derivative $O(1)$. The terms quadratic in $k$ change by $O(|x|)$, with derivative $O(1)$. \emph{The second constraint.} The linear term $\partial_j(\mathsf S\mathsf k)_{ij}$ is $0$ for $\mathsf b_\delta$, and $O(|x|)$ with derivative $O(1)$ for the rest of $\mathsf k$. The other terms are of the types $(\bar g-\delta)\,\partial\mathsf k$, $\mathsf h\,\partial k$, $\mathsf h\,\partial\mathsf k$, $\partial\bar g\,\mathsf k$, $\partial\mathsf h\,k$, $\partial\mathsf h\,\mathsf k$. They are $O(|x|)$, and since $\partial^2\mathsf k$ occurs in their derivatives with a factor $O(|x|^2)$, these are $O(1)$. So $(\rho,j)$ changes by at most $C\delta$, with a bounded gradient, and Lemma~\ref{lem:drho} gives \eqref{eq:dr2}. For $|x|\le\delta^2$ we have $\bar g_1=\bar g^\flat$, $k_1=k^\flat$, $s_1=s_0$, and the fluid is that of the background by Lemma~\ref{lem:drho}.
\end{proof}

As $\mathsf a$ is quadratic and $\mathsf b$ is linear, Lemma~\ref{lem:dslice} and \eqref{eq:dr1} give
\begin{equation}\label{eq:dr3}
\sup|\partial^2(\bar g_1-\bar g)|+\sup|\partial(k_1-k)|\le C_0\,\mathsf d(x_0)+C(\mathfrak l+\delta),
\end{equation}
where $C_0=C_0(|v_0|)$ does not depend on the cut-off function. The change has its support in $|x|\le\delta$, and all derivatives in \eqref{eq:dnorm} are bounded. So the norms in \eqref{eq:dnorm} of $\mathbf d_1-\mathbf d$ are $O(\delta^{3/\mathsf q})$. \emph{We fix $\delta$ such that they are less than $\nu/2$, $C(\mathfrak l+\delta)<\nu/2$ and $K:=\{|x|\le\delta\}\subset U$.}

\begin{remark}\label{rem:dcut}
The logarithm keeps the constant in \eqref{eq:dr3} free of the cut-off function; the potentials keep the change of the fluid small. Potentials of polynomials are an elementary special case of solution operators for the linearised constraints with prescribed support, see \cite{MaoOhTao2023}. For the gluing of solutions of the constraints with matter see \cite{IsenbergMaxwellPollack2005}.
\end{remark}

\subsection{The pulse in null coordinates}\label{sec:dpulse}
In the ball $|x|<\delta^2$ the data are now those of the slice $S^\flat$ of the background. This slice is tilted and bent against all symmetric slices, also along the spheres, because $k(x_0)$ and $v(x_0)$ are arbitrary. So on it one sees a pulse at different times. We therefore follow the pulse as long as it is smooth, in coordinates in which the metric does not feel its steepness.

\emph{Gauge.} Let $x^\pm=T\pm z$, $\partial_\pm=\frac12(\partial_T\pm\partial_z)$ and
\[
g=e^{2\varpi}(-dT^2+dz^2)+r^2d\Omega^2=-e^{2\varpi}dx^+dx^-+r^2d\Omega^2 .
\]
Let $\hat\psi$ be the rapidity of $u$ relative to $e^{-\varpi}\partial_T$, $\ell=\int c\,d\eps/w$, $c=c_s=\tanh\theta$, $\hat R_\pm=\hat\psi\pm\ell$, and $L_\pm=u\pm c\nu$, where $\nu$ is the unit vector $\sinh\hat\psi\,e^{-\varpi}\partial_T+\cosh\hat\psi\,e^{-\varpi}\partial_z$. The mass is given by $1-\frac{2m}r=-4e^{-2\varpi}r_+r_-$. By \cite[(4.2), (4.42), (4.43)]{Paper2} Einstein's equations are
\begin{gather}
\varpi_{+-}=\frac14e^{2\varpi}\Big(\frac{2m}{r^3}-4\pi w\Big),\qquad r_{+-}=-\frac m{2r^2}\,e^{2\varpi}+\pi r\,e^{2\varpi}(\eps-p),\label{eq:dn1}\\
\mathcal C_\pm:=r_{\pm\pm}-2\varpi_\pm r_\pm+4\pi r\,\mathbf T_{\pm\pm}=0 .\label{eq:dn2}
\end{gather}
The connection form of the frame $e^{-\varpi}\partial_T,e^{-\varpi}\partial_z$ is $\mathsf c=\varpi_z\,dT+\varpi_T\,dz$, and as for \cite[(4.6)]{Paper2} the equations of the fluid are
\begin{equation}\label{eq:dn3}
L_\pm\hat R_\pm=-\mathsf c(L_\pm)\mp\frac{2c\,u(r)}r .
\end{equation}
\emph{If \eqref{eq:dn1} and \eqref{eq:dn3} hold, then $\partial_\mp(r\,\mathcal C_\pm)=0$.} Indeed, then the components of $G-8\pi\mathbf T$ along the spheres and its $(+-)$ component vanish by \eqref{eq:dn1}, and the other two are $-\frac2r\mathcal C_\pm$. Since $\nabla_aG^{ab}=0$, and $\nabla_a\mathbf T^{ab}=0$ by \eqref{eq:dn3}, the divergence of this tensor vanishes, which is $\partial_\mp(r^2\cdot\frac2r\mathcal C_\pm)=0$. So it is enough to have $\mathcal C_\pm=0$ on $T=0$.

\emph{A diagonal system.} The right sides of \eqref{eq:dn1} and \eqref{eq:dn3} contain no derivative of the fluid. So $\mathsf U=(\mathsf U_0;\mathsf U_1,\dots,\mathsf U_7)$ with $\mathsf U_0=\hat R_+$ and $(\mathsf U_j)_{j\ge1}=(\hat R_-,\varpi_+,\varpi_-,r_+,r_-,\varpi,r)$ satisfies
\begin{equation}\label{eq:dsys}
(\partial_T+\lambda_j\,\partial_z)\,\mathsf U_j=\mathsf f_j(\mathsf U),\qquad\lambda_0=\tanh(\hat\psi+\theta),\quad(\lambda_j)_{j\ge1}=\big(\tanh(\hat\psi-\theta),-1,1,-1,1,1,1\big)
\end{equation}
with smooth functions $\mathsf f_j$; for $\varpi$ and $r$ we use $\partial_+\varpi=\varpi_+$ and $\partial_+r=r_+$, and the relations $\partial_-\varpi=\varpi_-$, $\partial_-r=r_-$ persist, because $\partial_-\varpi_+=\partial_+\varpi_-$ and $\partial_-r_+=\partial_+r_-$. For states in a compact set
\begin{equation}\label{eq:dgap}
|\lambda_j-\lambda_0|\ge c_1>0\qquad(j\ge1).
\end{equation}
\emph{No other speed is equal to that of the pulse.} This is what the estimates below rest on.

\emph{Geometry at the scale $\tau$.} In the background let $T=0$ be the slice $t=0$, with $z=r-r_0$ on it. So on it $r_T=0$ and $\hat\psi=0$, and $O$ has $T=z=0$. The coordinates exist for $|T|+|z|\le4L$ with some $L>0$. Let $\varpi_0=\varpi(O)$, and let $y=(y^2,y^3)$ be normal coordinates of the unit sphere at $\omega_0$, multiplied by $e^{-\varpi_0}r_0$. At $O$ the metric is $e^{2\varpi_0}(-dT^2+dz^2+|dy|^2)$. Since $u^\flat(O)$ is parallel to $\partial_T$ and has the speed $|v_0|$ relative to the normal of $S^\flat$, this slice is near $O$ a graph
\begin{equation}\label{eq:dgraph}
T=F(z,y)=\varsigma\,z+\varsigma'\cdot y+O(z^2+|y|^2),\qquad\varsigma^2+|\varsigma'|^2=|v_0|^2<1 .
\end{equation}
Both $x$ and $(z,y)$ are smooth coordinates on it. Let $c_*,N_0$ be the values of $c$ and of the function $N$ of \eqref{eq:gG} at the density $\eps_0$; $N_0>0$ by \eqref{eq:gG}. At $O$ we have $\hat\psi=0$, so by the remark after \cite[(4.4)]{Paper2}
\[
\frac{\partial\lambda_0}{\partial\hat R_+}(O)=(1-c_*^2)\,\frac{N_0c_*}{1-c_*^2}=c_*N_0=:\frac1{\mathsf t_*},\qquad\text{and we put}\quad\mathsf p:=(\mathsf t_*,c_*\mathsf t_*,0)\in\RR^{1+3} .
\]
In units of $\tau$ the shock will start at $\mathsf p$. In Minkowski space with coordinates $(\tilde T,\tilde z,\tilde y)$ let $\mathsf J$ be the solid past light cone of $\mathsf p$ and $\Pi$ the plane $\{\tilde T=\varsigma\tilde z+\varsigma'\cdot\tilde y\}$; see Figure~\ref{fig:dscale}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.25,>={Stealth[length=5pt]}]
\fill[gray!18] (1.3,2.2)--(-1.283,-0.386)--(2.722,0.816)--cycle;
\draw[->] (-3.1,0)--(3.9,0) node[right]{$\tilde z$};
\draw[->] (0,-1.15)--(0,2.75) node[above]{$\tilde T$};
\draw[thick] (-2.9,-0.87)--(3.5,1.05) node[right]{$\Pi$};
\draw (1.3,2.2)--(-1.75,-0.85);
\draw (1.3,2.2)--(3.2,0.3);
\draw[line width=2.2pt,gray!75] (-0.42,-0.711)--(1.3,2.2);
\draw[densely dashed] (-2.9,1.75)--(3.5,1.75) node[right]{$\tilde T=\varkappa\,\mathsf t_*$};
\fill (1.3,2.2) circle (1.6pt) node[above right]{$\mathsf p$};
\node at (1.55,0.95) {$\mathsf J$};
\node[left] at (0.42,1.35) {\small beam};
\draw[very thick] (-1.75,-0.525)--(3.05,0.915);
\node[below] at (2.2,0.55) {\small $\mathsf B_1$};
\end{tikzpicture}
\caption{The geometry in units of $\tau$, one space dimension suppressed. On the slice of the given data ($\Pi$) one sees the pulse, which travels in the thin beam, at different times before it breaks at $\mathsf p$. The part of the solid past cone $\mathsf J$ above the slice is shaded. The data are changed only near $\mathsf J\cap\Pi$.}
\label{fig:dscale}
\end{figure}

\begin{lemma}\label{lem:dcone}
The point $\mathsf p$ lies above $\Pi$, and $\mathsf J\cap\Pi$ is compact and convex and contains $0$. There are $\varkappa<1$, $C_1>0$ and convex neighbourhoods $\mathsf B_1\Subset\mathsf B_2\Subset\mathsf B_3$ of $\mathsf J\cap\Pi$ in $\Pi$, which depend only on $c_*,N_0,\varsigma,\varsigma'$, such that $-C_1\mathsf t_*<\tilde T<\varkappa\,\mathsf t_*$ on $\overline{\mathsf B_3}$.
\end{lemma}

\begin{proof}
$\mathsf t_*-\varsigma\,c_*\mathsf t_*>0$. On $\Pi$ we have $|\tilde T|\le|v_0|\,|(\tilde z,\tilde y)|$, and in $\mathsf J$ we have $\mathsf t_*-\tilde T\ge|(\tilde z,\tilde y)|-c_*\mathsf t_*$. So $(1-|v_0|)\,|(\tilde z,\tilde y)|\le(1+c_*)\,\mathsf t_*$ on $\mathsf J\cap\Pi$. In $\mathsf J$ $\tilde T<\mathsf t_*$ except at $\mathsf p\notin\Pi$. So $\tilde T\le\varkappa_0\mathsf t_*$ on $\mathsf J\cap\Pi$ with some $\varkappa_0<1$. Take $\varkappa=\frac12(1+\varkappa_0)$ and small neighbourhoods. The origin is in $\mathsf J$ because $c_*<1$.
\end{proof}

\emph{The pulse.} Choose $\Theta\in C_c^\infty((-1,1))$ such that
\begin{equation}\label{eq:dTheta}
\Theta'\ge-1\ \text{with equality only at one point }\mathsf x_0,\qquad\Theta'''(\mathsf x_0)>0,\qquad\Theta'\le\frac1{2C_1} .
\end{equation}
For instance, with $\vartheta(x)=\exp\big(1-\frac1{1-x^2}\big)$ let $\Theta'(x)=-\vartheta\big(\frac{x-1/2}h\big)$ plus a positive bump in $(-1,0)$ with the same integral; for small $h$ the bump can be as low as required. So the pulse breaks at the time $\approx\mathsf t_*\tau$ in the future and not before $-2C_1\mathsf t_*\tau$ in the past. Its amplitude $\sigma$ and its width $\eta$ are
\begin{equation}\label{eq:dscales}
\sigma=\tau^{\mathsf m},\qquad\eta=\sigma\tau,\qquad\mathsf m\ge\mathsf q+2\ \text{an integer},
\end{equation}
with a small $\tau>0$. $C$ denotes constants that do not depend on $\tau$.

\emph{Data.} Let the \emph{pulse solution}, marked by $\sharp$, have on $T=0$
\[
\varpi,\ \varpi_T,\ \hat R_-\ \text{as in the background},\qquad\hat R_+=\hat R_+^\flat+\sigma\,\Theta(z/\eta),
\]
and let $(r,r_z,r_T)$ solve the equations $\mathcal C_\pm=0$, which are
\begin{equation}\label{eq:dode}
r_{Tz}=\varpi_Tr_z+\varpi_zr_T-4\pi r\,\mathbf T_{Tz},\qquad r_{zz}=\varpi_Tr_T+\varpi_zr_z-4\pi r(\mathbf T_{++}+\mathbf T_{--})-2r_{+-},
\end{equation}
with $r_{+-}$ from \eqref{eq:dn1}. This is an ordinary differential equation in $z$. We take the values of the background at $z=-\eta$. By finite speed $\mathsf U^\sharp=\mathsf U^\flat$ for $z+\eta\le-|T|$. Let $\mathsf U^\natural$ be the solution with the fluid and $\varpi,\varpi_T$ of the background on $T=0$ and with the solution of \eqref{eq:dode} that is equal to that of the pulse solution at $z=\eta$. On $T=0$ the values of $(r,r_z,r_T)$ in the pulse solution and in the background differ by at most $C\sigma\eta$. So $\mathsf U^\natural$ is $C\sigma\eta$-close to $\mathsf U^\flat$ in every $C^i$ on $|T|+|z|\le2L$, and $\mathsf U^\sharp=\mathsf U^\natural$ for $z-\eta\ge|T|$.

The \emph{beam} is the set of the points on characteristics of $\mathsf U^\sharp$ with the speed $\lambda_0$ that start in $\{T=0,\,|z|\le\eta\}$. Let $Y=\mathsf U^\sharp-\mathsf U^\flat$ and
\[
\mathcal R=\{-C_1\mathsf t_*\tau<T<\varkappa\,\mathsf t_*\tau,\ |z|<L\} .
\]

\begin{lemma}[the pulse before it breaks]\label{lem:dpulse}
For small $\tau$ the pulse solution exists on $\mathcal R$ and is $C^\infty$, and the width of the beam is at most $C\eta$. For all derivatives of order $i\le2$ in $T,z$
\begin{equation}\label{eq:dpest}
|\partial^iY_j|\le C\sigma\eta^{1-i}\ \ (j\ge1),\qquad|\partial^iY_0|\le C\sigma\eta^{-i}\ \text{ in the beam},\qquad|\partial^iY_0|\le C\sigma\eta^{1-i}\ \text{ off the beam}.
\end{equation}
\end{lemma}

\begin{proof}
Let $T\ge0$; the other sign is treated in the same way. All suprema are over times in $[0,T]$ and over $|z|\le2L-T$; no characteristic enters this set from the side. All times are at most $C\tau$. The equations give the derivatives by $T$, so it is enough to bound $\partial_z^i$. A diagonal system has a $C^\infty$ solution as long as its $C^1$ norm is bounded and its values stay in the domain. So by continuity we may prove the bounds under the assumption that they hold with constants twice as large, if afterwards $\tau$ is taken small.

\emph{At $T=0$} we have $Y_0=\sigma\Theta(z/\eta)$, and $Y_j=0$ for $\hat R_-,\varpi,\varpi_\pm$. By \eqref{eq:dode} the change of $(r,r_z,r_T)$ is $O(\sigma\eta)$, its first derivative $O(\sigma)$ and its second $O(\sigma/\eta)$. So \eqref{eq:dpest} holds.

\emph{Crossing time.} In the beam $|\partial_z\lambda_0|\le C\sigma/\eta=C/\tau$. So the distance of two characteristics in it changes at most by the factor $e^C$, and the width of the beam is at most $C\eta$. By \eqref{eq:dgap}, and since $\lambda_0$ varies by at most $C\tau$ over distances of order $\tau$, a characteristic with the speed $\lambda_j$, $j\ge1$, that meets the beam has relative to its edges a speed of at least $c_1/2$ with a fixed sign. So it is in the beam for a time of at most $C\eta$. A characteristic with the speed $\lambda_0$ is always in the beam or never.

\emph{Equations.} Let $\mathsf G_j=\mathsf f_j(\mathsf U^\sharp)-\mathsf f_j(\mathsf U^\flat)-(\lambda_j(\mathsf U^\sharp)-\lambda_j(\mathsf U^\flat))\,\partial_z\mathsf U_j^\flat$. This is a smooth function of $T,z,Y$ that vanishes for $Y=0$. With $\mathsf D_j=\partial_T+\lambda_j\partial_z$
\[
\mathsf D_jY_j=\mathsf G_j,\quad\mathsf D_j\partial_zY_j=-(\partial_z\lambda_j)\partial_zY_j+\partial_z\mathsf G_j,\quad\mathsf D_j\partial_z^2Y_j=-2(\partial_z\lambda_j)\partial_z^2Y_j-(\partial_z^2\lambda_j)\partial_zY_j+\partial_z^2\mathsf G_j .
\]
Let $m_i$ be the supremum of $|\partial_z^iY_j|$ over all $j\ge1$, $n_i$ that of $|\partial_z^iY_0|$ in the beam and $s_i$ off the beam.

\emph{Order $0$.} $n_0\le C\sigma+C\tau(n_0+m_0)$, $s_0\le C\tau(s_0+m_0)$, and $m_0\le C\sigma\eta+C\tau(m_0+s_0)+C\eta(n_0+m_0)$, because for $j\ge1$ the beam contributes only for a time $C\eta$. So $n_0\le C\sigma$ and $m_0+s_0\le C\sigma\eta$.

\emph{Order $1$, $\hat R_+$ in the beam.} $\lambda_0$ depends only on $\hat R_+$ and $\hat R_-$, and in the beam $|z|\le C\tau$, so $\partial\lambda_0/\partial\hat R_+=\mathsf t_*^{-1}+O(\tau)$ there. Hence $\mathsf y=\partial_zY_0$ satisfies along its characteristic
\[
\mathsf y'=-\big(\mathsf t_*^{-1}+O(\tau)\big)\,\mathsf y^2+O(1+m_1)\,\mathsf y+O(n_0+m_0+m_1),\qquad\mathsf y(0)=\tfrac1\tau\Theta'(\mathsf x),\quad\mathsf x=\tfrac z\eta .
\]
With $\mathsf y=\tau^{-1}\mathsf w$ and $T=\tau\mathsf t$ this is $\frac{d\mathsf w}{d\mathsf t}=-\mathsf t_*^{-1}\mathsf w^2+O(\tau)(1+\mathsf w^2)$, $\mathsf w(0)=\Theta'(\mathsf x)$. For $\tau\to0$ the solution tends to
\begin{equation}\label{eq:dburgers}
\frac{\Theta'(\mathsf x)}{1+\mathsf t\,\Theta'(\mathsf x)/\mathsf t_*} .
\end{equation}
For $0\le\mathsf t\le\varkappa\,\mathsf t_*$ the denominator is at least $1-\varkappa$, and for $-C_1\mathsf t_*\le\mathsf t\le0$ it is at least $\frac12$, by \eqref{eq:dTheta}. So $|\mathsf w|\le C$ for small $\tau$, that is, $n_1\le C/\tau=C\sigma/\eta$.

\emph{Order $1$, the rest.} Off the beam the right sides are at most $C(1+s_1+m_1)(s_1+m_1)+C\sigma\eta$, and the time is at most $C\tau$. For $j\ge1$ the beam contributes at most
\[
C\eta\,\big[n_0+m_0+(1+n_1+m_1)\,m_1+n_1+m_1\big]\le C\sigma+C(\sigma+\eta)\,m_1 .
\]
So $m_1\le C\sigma$ and $s_1\le C\sigma$.

\emph{Order $2$.} We have $|\partial_z^2\lambda_j|\le C(1+|\partial Y|+|\partial Y|^2+|\partial^2Y|)$ and $|\partial_z^2\mathsf G_j|\le C(|Y|+|\partial Y|+|\partial Y|^2+|\partial^2Y|)$, where $\partial=\partial_z$. In the beam the equation for $\partial_z^2Y_0$ is linear in it with a coefficient $O(1+n_1)$, whose integral over the time $C\tau$ is bounded. The other terms are $O(\sigma+n_1+n_1^2+n_1^3+(1+n_1)m_2)$, with an integral of at most $C(m_2+\tau^{-2})$. As $\tau^{-2}=\sigma^2/\eta^2$, we get $n_2\le C(\sigma/\eta^2+m_2)$. For $j\ge1$ the beam contributes at most
\[
C\eta\,\big[(1+n_1)m_2+(1+n_1+n_1^2+n_2+m_2)\,m_1+\sigma+n_1+n_1^2+n_2+m_2\big]\le C(\sigma+\eta)\,m_2+C\,\frac\sigma\eta ,
\]
since $\eta n_1=O(\sigma)$, $\eta n_1^2=O(\sigma/\tau)$ and $\eta n_2\le C(\sigma/\eta+\eta m_2)$. Off the beam the coefficients are bounded and the time is at most $C\tau$. So $m_2\le C\sigma/\eta$, and then $n_2\le C\sigma/\eta^2$ and $s_2\le C\sigma/\eta$.
\end{proof}

\subsection{The pulse in the slice}\label{sec:dinslice}
Let $\tau\mathsf B_i$ be the set of the points of the graph \eqref{eq:dgraph} for which $(z,y)/\tau$ lies in the projection of $\mathsf B_i$. For small $\tau$ the closure of $\tau\mathsf B_3$ lies in $\mathcal R\times S^2$ by Lemma~\ref{lem:dcone}, and in the ball $|x|<\delta^2$, where $\mathbf d_1$ is the data of $S^\flat$. \emph{The part of $\tau\mathsf B_3$ in the beam has a volume of at most $C\eta\tau^2$}: for fixed $y$ and an edge $z=\zeta(T)$ of the beam, the function $z-\zeta(F(z,y))$ has a derivative of at least $1-|v_0|-C\tau>0$.

Let $S^\sharp$ be the surface $T=F$ in the pulse solution, $(\bar g^\sharp,k^\sharp)$ its data, and on $\tau\mathsf B_3$, in the coordinates $x$, let $\mathsf h=\bar g^\sharp-\bar g^\flat$ and $\mathsf k=k^\sharp-k^\flat$. The metric $\bar g^\sharp$ is a smooth function of $x$ and of the values of $\varpi,r$ at $T=F$, and $k^\sharp$ depends also on $\varpi_\pm,r_\pm$. \emph{All these are unknowns $\mathsf U_j$ with $j\ge1$}, and the derivatives of $\varpi,r$ are again such unknowns. So by \eqref{eq:dpest}
\begin{equation}\label{eq:dhk}
|\mathsf h|+|\partial\mathsf h|+|\mathsf k|\le C\sigma\eta,\qquad|\partial^2\mathsf h|+|\partial\mathsf k|\le C\sigma,\qquad|\partial^3\mathsf h|+|\partial^2\mathsf k|\le C\sigma/\eta .
\end{equation}
In these coordinates the metric hardly notices the pulse. Let $\chi$ be a smooth function of $(z,y)/\tau$ that is $1$ on $\mathsf B_1$ and $0$ outside $\mathsf B_2$, and let
\begin{equation}\label{eq:dprime}
\bar g'=\bar g^\flat+\chi\mathsf h,\quad k'=k^\flat+\chi\mathsf k\ \text{ on }\tau\mathsf B_3,\qquad(\bar g',k')=(\bar g_1,k_1)\ \text{ elsewhere},
\end{equation}
and for a gas $s'=s_1$.

\begin{lemma}\label{lem:dprime}
For small $\tau$ \eqref{eq:dprime} and \eqref{eq:dconstr} define data $\mathbf d'$, $C^\infty$ near $x_0$. On $\tau\mathsf B_1$ they are the data of $S^\sharp$. For $\tau\to0$ $\mathbf d'-\mathbf d_1$ tends to $0$ in $C^2\times C^1\times C^0\times C^0$, and $\eps'-\eps_1$ and $v'-v_1$ tend to $0$ in $W^{1,\mathsf q}$.
\end{lemma}

\begin{proof}
As $|\partial^i\chi|\le C\tau^{-i}$, \eqref{eq:dhk} gives $|\partial^2(\chi\mathsf h)|\le C(\sigma+\sigma\eta\tau^{-2})\to0$ and $|\partial(\chi\mathsf k)|\le C(\sigma+\sigma\eta\tau^{-1})\to0$. Let $(\rho^\flat,j^\flat)$ and $(\rho^\sharp,j^\sharp)$ be the states of the two surfaces. We claim that the state that belongs to \eqref{eq:dprime} is
\begin{equation}\label{eq:drhoj}
(1-\chi)(\rho^\flat,j^\flat)+\chi(\rho^\sharp,j^\sharp)+\mathsf r,\qquad|\mathsf r|+|\partial\mathsf r|\le C\sigma/\tau .
\end{equation}
The scalar curvature is of the form $a(\bar g)\,\partial^2\bar g+b(\bar g)\,\partial\bar g\,\partial\bar g$. So $R(\bar g^\flat+\chi\mathsf h)-(1-\chi)R(\bar g^\flat)-\chi R(\bar g^\flat+\mathsf h)$ consists of terms with a derivative of $\chi$, which are at most $C(|\partial\chi||\partial\mathsf h|+|\partial^2\chi||\mathsf h|+|\partial\chi||\mathsf h|)$, and of terms that are at least quadratic in $\mathsf h$, such as $\mathsf h\,\partial^2\mathsf h$. Together they are at most $C(\sigma\eta\tau^{-2}+\sigma^2\eta)$. Their derivative is at most $C(\sigma\tau^{-1}+\sigma\eta\tau^{-3}+\sigma^2)$; the first term comes from $\partial\chi\,\partial^2\mathsf h$ and the last from $\mathsf h\,\partial^3\mathsf h$. As $\eta=\sigma\tau$ and $\sigma\le\tau$, this is $O(\sigma/\tau)$. The terms quadratic in $k$ and the second constraint are treated in the same way; the largest term there is $\partial\chi\,\partial\mathsf k$ in the derivative.

The difference $(\rho^\sharp-\rho^\flat,j^\sharp-j^\flat)$ is a smooth function of $x$ and of the values of $\mathsf U^\sharp,\mathsf U^\flat$ at $T=F$. By \eqref{eq:dpest} it is $O(\sigma)$, and its gradient is $O(1/\tau)$ in the beam and $O(\sigma)$ outside. As $\sigma/\tau\to0$, the data exist by Lemma~\ref{lem:drho} and are close in $C^0$. By Lemma~\ref{lem:drho} they are those of $S^\sharp$ where $\chi=1$. Finally
\[
\big\|\partial(\rho'-\rho^\flat,j'-j^\flat)\big\|_{L^{\mathsf q}}^{\mathsf q}\le C\Big(\tau^{-\mathsf q}\,\eta\,\tau^2+\Big(\frac\sigma\tau\Big)^{\mathsf q}\tau^3\Big)\le C\big(\tau^{\mathsf m+3-\mathsf q}+\tau^3\big)\to0 .\qedhere
\]
\end{proof}

By \eqref{eq:dr3}, the choice of $\delta$ and Lemma~\ref{lem:dprime}, $\mathbf d'$ has the properties (i), (ii) and (v) of Theorem~\ref{thm:dense} if $\tau$ is small.

\subsection{The cusp}\label{sec:dcusp}
We pass to the labels of \cite[Section 4.2]{Paper2}: $\alpha$ is constant on outgoing and $\beta$ on ingoing sound rays, $\partial_\alpha=AL_-$, $\partial_\beta=BL_+$, and $V=(A,R_+,P,r,m)$, $W=(B,R_-,Q)$ with $P=\partial_\alpha R_+$, $Q=\partial_\beta R_-$ satisfy $V_\beta=\Phi(V,W)$, $W_\alpha=\Psi(V,W)$. Here $R_\pm=\psi\pm\ell$, and $\psi$ is the rapidity of $u$ relative to the static frame. The unknown $P$ is large in the pulse. It enters $\Phi$ and $\Psi$ only linearly, and the equations for $R_+,r,m,R_-$ not at all. More precisely, by \cite[(4.7) to (4.11)]{Paper2}
\begin{equation}\label{eq:dlab}
\begin{gathered}
A_\beta=-\tfrac12NPB+[1],\qquad P_\beta=[1]P+[1],\qquad(R_+,r,m)_\beta=[1],\\
B_\alpha=[1]P+[1],\qquad Q_\alpha=[1]P+[1],\qquad R_{-\alpha}=[1],
\end{gathered}
\end{equation}
where $[1]$ stands for smooth functions of the unknowns other than $P$. For the pulse solution we put $\alpha=-z$ and $\beta=z$ on $T=0$. The rapidity of $\partial_T$ relative to the static frame is $\zeta$ with $\tanh\zeta=r_T/r_z$, so $\psi=\hat\psi+\zeta$. From $\partial_z=BL_+-AL_-$ one gets on $T=0$, as in \cite[(4.13)]{Paper2},
\begin{equation}\label{eq:dABini}
A=\frac{e^\varpi\cosh(\hat\psi+\theta)}{2\sinh\theta},\quad B=\frac{e^\varpi\cosh(\hat\psi-\theta)}{2\sinh\theta},\quad P=BF_+-\partial_zR_+,\quad Q=\partial_zR_-+AF_- .
\end{equation}
In the background $\zeta=0$ on $T=0$. In the pulse solution $\zeta=O(\sigma\eta)$ there, and by \eqref{eq:dode} $\zeta_z$ is a smooth function of $r,r_z,r_T,\varpi,\varpi_T,\varpi_z$ and the state. So $Q$ is bounded and
\[
P=-\frac1\tau\,\Theta'(z/\eta)+O(1) .
\]
Let $A_0,B_0$ be the values of the background at $O$. As $\hat\psi=0$ there, $A_0=B_0=e^{\varpi_0}/2c_*$. Let
\[
\mathsf b_*=\frac{2A_0}{N_0B_0}=\frac2{N_0},\qquad\mathsf l_1=2\mathsf b_*,\qquad\mathsf l_2=\frac{4\mathsf b_*}{c_*},\qquad\mathsf l_3=\mathsf l_2+2\,\mathsf l_1 .
\]

\begin{lemma}\label{lem:dcusp}
For small $\tau$ the label solution of the pulse solution exists, is $C^\infty$ and has $B\ge\frac12B_0$ on $\{|\alpha|\le\mathsf l_3\tau,\ \beta\le\mathsf l_3\tau,\ 0\le\alpha+\beta\le\mathsf l_1\tau\}$. In this set there is a polar slice $\mathcal S_0$ with $0<\alpha+\beta\le C\tau^2$, and the polar data on $\mathcal S_0$ satisfy the conditions \textup{(C)} and \textup{(D)} of \cite[Definition 4.3]{Paper2}, where $J$ is the interval $|\alpha|\le\mathsf l_2\tau$. The cusp $p_*$ lies at $\alpha=-(\mathsf x_0+o(1))\,\eta$, $\beta=(\mathsf b_*+o(1))\,\tau$.
\end{lemma}

\begin{proof}
\emph{Outside the beam.} For $\alpha\le-\eta$ the label solution is that of $\mathsf U^\natural$, for $\beta\le-\eta$ that of the background. Both are bounded in every $C^i$ uniformly in $\tau$. So there $A=A_0+O(\tau)$ and $B=B_0+O(\tau)$.

\emph{The box $|\alpha|,|\beta|\le\eta$.} Let $\alpha=\eta\alpha_1$, $\beta=\eta\beta_1$ and $P=\tau^{-1}P_1$. As $\eta/\tau=\sigma$ and $\eta=\sigma\tau$, \eqref{eq:dlab} becomes a system whose right sides are $\sigma$ times smooth functions of the unknowns and of $\tau$. By \eqref{eq:dode} and \eqref{eq:dABini} the data on $\alpha_1+\beta_1=0$ are smooth in $(\beta_1,\sigma,\tau)$ up to $\sigma=\tau=0$, where they are constant except for $P_1=-\Theta'(\beta_1)$. By \cite[Lemma 4.2(b)]{Paper2} the solution exists for small $\sigma,\tau$ and is smooth in $(\alpha_1,\beta_1,\sigma,\tau)$. At $\sigma=\tau=0$ all unknowns are constant except for $P_1=-\Theta'(-\alpha_1)$.

\emph{The beam after the box:} $|\alpha_1|\le1$, $\beta=\eta+\tau\beta_2$, $0\le\beta_2\le\mathsf l_1+1$. Now \eqref{eq:dlab} becomes
\[
A_{\beta_2}=-\tfrac12NP_1B+\tau[1],\quad P_{1,\beta_2}=\tau([1]P_1+\tau[1]),\quad(R_+,r,m)_{\beta_2}=\tau[1],\quad W_{\alpha_1}=\sigma([1]P_1+\tau[1]) .
\]
$V$ is given at $\beta_2=0$ by the box, and $W$ at $\alpha_1=-1$ by $\mathsf U^\natural$, both smoothly in $(\sigma,\tau)$. At $\sigma=\tau=0$ the solution of this problem is $W=\mathrm{const}$ and
\begin{equation}\label{eq:dA0}
A=A^0:=A_0\Big(1+\frac{\beta_2}{\mathsf b_*}\,\Theta'(-\alpha_1)\Big),\qquad P_1=-\Theta'(-\alpha_1) .
\end{equation}
So for small $\tau$ the solution exists and is close to this one in every $C^i$ in $(\alpha_1,\beta_2)$; the proof is that of \cite[Lemma 4.2]{Paper2}.

\emph{Behind the beam:} $\eta\le\alpha\le\mathsf l_3\tau$, $-\eta\le\beta\le\mathsf l_1\tau$. $V$ is given on $\beta=-\eta$ by the background and $W$ on $\alpha=\eta$ by the first two steps. These data are bounded, $P$ included, and the sides have the length $O(\tau)$. So the solution exists, $V(\alpha,\beta)=V(\alpha,-\eta)+O(\tau)$ and $W(\alpha,\beta)=W(\eta,\beta)+O(\tau)$, and $A=A_0+O(\tau)$, $B=B_0+O(\tau)$. The four regions cover the set in the lemma.

\emph{Polar slices} are the curves with $\frac{d\beta}{d\alpha}=-\frac{\cosh(\psi-\theta)}{\cosh(\psi+\theta)}\frac AB$ \cite[(4.16)]{Paper2}. On $T=0$ this is $-1+O(\sigma\eta)$ by \eqref{eq:dABini}. So outside the beam the slope is $-1+O(\tau)$ for $0\le\alpha+\beta\le\mathsf l_1\tau$, and in the beam it is bounded. Along a polar slice $\alpha+\beta$ therefore changes by at most $O(\tau^2)+O(\eta)=O(\tau^2)$. Let $\mathcal S_0$ be the polar slice over $|\alpha|\le(\mathsf l_1+\mathsf l_2)\tau$ that starts at the left end with $\alpha+\beta=C_2\tau^2$, $C_2$ large. On it $0<\alpha+\beta\le2C_2\tau^2$, so $\beta<\mathsf l_3\tau$, and $A\ge\frac12A_0$. We take $r$ as the variable on $\mathcal S_0$. Definition 4.3 of \cite{Paper2} uses labels that are $-r$ and $r$ on the initial slice. If we pass to them, the functions $A$ and $B$ are divided by positive smooth functions of $\alpha$ and of $\beta$, respectively. This changes neither the slices and light rays nor the conditions (C) and (D).

(C0) The polar slice that starts at $\alpha=-\mathsf l_2\tau$ with $\alpha+\beta=\frac34\mathsf l_1\tau$ keeps $\alpha+\beta=\frac34\mathsf l_1\tau+O(\tau^2)$. The set $\mathcal K$ in (C) consists of the points between $\mathcal S_0$ and this slice with $|\alpha|\le\mathsf l_2\tau$. As the past set $G$ we take the union of the triangles over $\mathcal S_0$ with the tips $(\alpha_i,\mathsf l_1\tau-\alpha_i)$, where $\alpha_i=-\mathsf l_2\tau+\frac i8\mathsf l_1\tau$, $i=0,1,\dots$, as long as $\alpha_i\le(\mathsf l_1+\mathsf l_2)\tau$. In such a triangle $\alpha\le\alpha_i$, $\beta\le\mathsf l_1\tau-\alpha_i$ and $\alpha+\beta>0$. So on $G$ we have $|\alpha|,|\beta|\le(\mathsf l_1+\mathsf l_2)\tau$ and $0<\alpha+\beta\le\mathsf l_1\tau$, and the solution exists there, with $B>0$. For $(\alpha,\beta)\in\mathcal K$ the interval $(\alpha,\mathsf l_1\tau-\beta)$ is contained in $[-\mathsf l_2\tau,(\mathsf l_1+\mathsf l_2)\tau]$, because $\alpha\ge-\mathsf l_2\tau$ and $-\beta<\alpha\le\mathsf l_2\tau$. Its length is at least $\frac14\mathsf l_1\tau-O(\tau^2)$, for small $\tau$ more than the distance $\frac18\mathsf l_1\tau$ of neighbouring $\alpha_i$. So it contains one of the $\alpha_i$, and $(\alpha,\beta)$ is a point of the triangle with this tip that lies on neither of its two upper sides. Hence $\mathcal K$ lies in the interior of $G$, relative to the set of the points on and above $\mathcal S_0$.

(C2) The function $A^0$ in \eqref{eq:dA0} satisfies $A^0=A^0_{\alpha_1}=0$, $A^0_{\alpha_1\alpha_1}=A_0\Theta'''(\mathsf x_0)>0$ and $A^0_{\beta_2}=-A_0/\mathsf b_*<0$ at $(-\mathsf x_0,\mathsf b_*)$. The map $(A,A_{\alpha_1})$ has there a Jacobian determinant $\ne0$. So $A$ has exactly one such point $p_*$ near it, and $N>0$ there because the state is close to that at $O$.

(C1) In the beam the polar slice through $p_*$ is a graph $\beta_2=\mathsf g(\alpha_1)$ with $|\mathsf g'|\le C\sigma|A|$, since $\eta/\tau=\sigma$. Shift $p_*$ to $0$. Then $|\mathsf g'|\le C(|\mathsf g|+\alpha_1^2)$ near $0$, hence $|\mathsf g|\le C|\alpha_1|^3$, and $A\ge\frac14A_{\alpha_1\alpha_1}(0)\,\alpha_1^2>0$ on the slice near $p_*$, except at $p_*$. Below it $A$ is larger, because $A_{\beta_2}<0$. In the rest of the beam below the slice $A^0$ has a positive minimum by \eqref{eq:dTheta} and \eqref{eq:dA0}, and $A$ and $\mathsf g$ are close to $A^0$ and $\mathsf b_*$. In the box and outside the beam $A\ge\frac12A_0$. Outside the beam $\alpha+\beta=(\mathsf b_*+o(1))\tau$ on this slice, so it lies strictly between $\mathcal S_0$ and the slice in (C0).

(D) On outgoing light rays $\frac{d\beta}{d\alpha}=-\varrho\frac AB$ and on ingoing ones $-\frac1\varrho\frac AB$, $\varrho=\frac{1+c}{1-c}$. Outside the beam $A/B=1+O(\tau)$, and in the beam $\beta$ changes by at most $C\eta$ along a ray. So the two rays from $p_*$ to the past reach $\mathcal S_0$ at
\[
\alpha=(1+o(1))\,\mathsf b_*\tau\,\frac{1-c_*}{2c_*}\qquad\text{and}\qquad\alpha=-(1+o(1))\,\mathsf b_*\tau\,\frac{1+c_*}{2c_*} .
\]
Both are in $|\alpha|\le\frac12\mathsf l_2\tau$.
\end{proof}

\subsection{End of the proof of Theorem \ref{thm:dense}}\label{sec:dend}
By Lemma~\ref{lem:dcusp} and \cite[Theorem 5.3(ii)]{Paper2}, for a gas by Theorem~\ref{thm:gasshell}, the polar data on $\mathcal S_0$ have a development with a shock that starts at $p_*$. It is $\mathcal W\times S^2$, where $\mathcal W$ is the set called $\Pc$ in \cite[Proposition 4.11]{Paper2} for the part $|\alpha|<\mathsf l_2\tau$ of $\mathcal S_0$ as the base curve; we add to it a thin collar below this curve, with the pulse solution there. We extend $x^+=T+z$ and $x^-=T-z$ from $\mathcal S_0$ to $\mathcal W$ as constants along the ingoing and the outgoing light rays. On $\mathcal S_0$ they are smooth strictly monotone functions of $r$. So by Lemma~\ref{lem:shellpiece} $\mathcal W$ becomes a subset of the $(T,z)$-plane, and $\mathcal W\times S^2$ has the properties (P1) to (P3), with triangles over $\mathcal S_0$.

\begin{lemma}\label{lem:dtime}
$(T,z)(p_*)=\tau\,(\mathsf t_*,c_*\mathsf t_*)+o(\tau)$. In the triangle between $p_*$ and $\mathcal S_0$ that is bounded by the past light rays of $p_*$ we have $|T|+|z|\le C\tau$, $\varpi=\varpi_0+O(\tau)$ and $r=r_0+O(\tau)$.
\end{lemma}

\begin{proof}
On $\mathcal S_0$ we have $|T|\le C\tau^2$, and the past light rays of $p_*$ start on $\mathcal S_0$ at $|\alpha|\le\frac12\mathsf l_2\tau$. So $|T|+|z|\le C\tau$ in the triangle. On $\mathcal S_0$ the functions $\varpi_\pm$ are bounded by \eqref{eq:dpest}, and $r_\pm=r_\pm^\flat(O)+O(\tau)$. By \eqref{eq:dn1} $\varpi_{+-}$ and $r_{+-}$ are bounded. So in the triangle $\varpi=\varpi_0+O(\tau)$, $r=r_0+O(\tau)$ and $r_\pm=r_\pm^\flat(O)+O(\tau)$, hence $\zeta=O(\tau)$. By the proof of Lemma~\ref{lem:dcusp} $R_\pm$ and $B$ are $o(1)$-close to their values in the background at $O$. So $\hat\psi=\psi-\zeta=o(1)$ and $c=c_*+o(1)$. On the line $\alpha=\alpha(p_*)$, which starts on $\mathcal S_0$ at a point with $|T|+|z|=O(\tau^2)$, we have $\partial_\beta=BL_+$, so
\[
\partial_\beta T=Be^{-\varpi}(\cosh\hat\psi+c\sinh\hat\psi)\to\frac1{2c_*},\qquad\partial_\beta z=Be^{-\varpi}(\sinh\hat\psi+c\cosh\hat\psi)\to\frac12 .
\]
The length of this line in $\beta$ is $(\mathsf b_*+o(1))\tau$, and $\frac{\mathsf b_*}{2c_*}=\frac1{c_*N_0}=\mathsf t_*$, $\frac{\mathsf b_*}2=c_*\mathsf t_*$.
\end{proof}

\step{The shock piece.} Let $\mathcal Q=\mathcal R\cup\mathcal W$, $\Pc=\mathcal Q\times S^2$, $B=\tau\mathsf B_1\subset S^\sharp$ and $q_*=(p_*,\omega_0)$. We show that for small $\tau$ this is a shock piece.

\emph{The solutions on $\mathcal R$ and $\mathcal W$ agree on $\mathcal R\cap\mathcal W$.} In the collar this is so by definition. Let $y$ be a point of $\mathcal R\cap\mathcal W$ above $\mathcal S_0$. The triangle between $y$ and $\mathcal S_0$ bounded by the past light rays of $y$ lies in $\mathcal W$. It lies also in $\mathcal R$, because $|z|\le C\tau$ on $\mathcal W$. Since $\varkappa<1$, Lemma~\ref{lem:dtime} gives $T(p_*)>\varkappa\,\mathsf t_*\tau$ for small $\tau$. So $T<T(p_*)$ in this triangle, and it does not meet $\mathcal F(p_*)$. So both solutions are smooth in it. They have the same data on $\mathcal S_0$ and are written in the same coordinates $x^\pm$. So they are equal. This gives (P1), and (P2) is clear because $\mathcal R$ does not meet $\mathcal F(p_*)$. (P3): let $y\in\{p_*\}\cup\Sigma$ and $x\in\mathcal F(y)$. As $T(x)\ge T(p_*)$, $x\in\mathcal W$. The points of the rectangle have $T\ge T(p_*)>\sup_{\mathcal S_0}T$, so they lie in the triangle between $x$ and $\mathcal S_0$, and this triangle is contained in $\mathcal W$.

(P4) In the coordinates $(\tilde T,\tilde z,\tilde y)=(T,z,y)/\tau$, for bounded values of them, on $\mathcal R$ and on the triangle in Lemma~\ref{lem:dtime}, the metric is $\tau^2e^{2\varpi_0}$ times a metric that differs by $O(\tau)$ from the Minkowski metric, and $S^\sharp$ is a graph that differs by $O(\tau)$ in $C^1$ from $\Pi$. So there $T-F$ increases strictly along future directed causal curves, with a rate of at least $\frac12(1-|v_0|)$ relative to $T$. A causal curve that meets $\tau\mathsf B_1$ twice would stay in between in such a region, because $T$, $x^+$ and $x^-$ are monotone along it and $|dy|\le C\,dT$. So there is no such curve. On $\tau\mathsf B_1$ we have $T<\varkappa\,\mathsf t_*\tau<T(p_*)$, so $B$ does not meet $\mathcal F(p_*)\times S^2$. Now let $\gamma$ be a past directed causal curve from $q_*$ without past endpoint in $\Pc$. As long as $T\ge F$ on $\gamma$, it stays in units of $\tau$ in a small neighbourhood of the compact part of $\mathsf J$ above $\Pi$. There it is in a compact subset of $\Pc$: above $\mathcal S_0$ it stays over the triangle of $p_*$; below $\mathcal S_0$ we have $-C_1\mathsf t_*\tau<F\le T\le C\tau^2$, so it is in $\mathcal R\times S^2$. $T$ decreases strictly along $\gamma$. So by \cite[Lemma 5.2]{Paper2} $\gamma$ cannot stay in this compact set. Hence it reaches a point with $T=F$, and this point lies in units of $\tau$ in a small neighbourhood of $\mathsf J\cap\Pi$, so in $\tau\mathsf B_1$. Therefore $q_*\in D^+(B)$.

\step{Conclusion.} We fix a small $\tau$. (i), (ii) and (v) were proved in Section~\ref{sec:dinslice}; the ball in (v) is a part of $\tau\mathsf B_1$. By Lemma~\ref{lem:dchange} $\mathbf d'$ has a development that is $C^\infty$ near $U$ (if $U$ is small) and equal to $\hat M$ near $S_0\setminus U$. On $S_1=\tau\mathsf B_1$ the data $\mathbf d'$ are those of $B$. So Proposition~\ref{prop:piece} applies, with this development in place of $\hat M$, and with $X=\mathcal A_{p_*}$ it gives (iii), except for the smoothness in the domain of dependence of $K$ and for the last sentence, and (iv). In (iv) the conditions at $p_*$ hold because the state at $p_*$ is as close to the state at $x_0$ as we like.

\emph{Smoothness in the domain of dependence of $K$.} In the proof of Proposition~\ref{prop:piece}(i) we choose $\delta(x)$ for $x$ in the compact set $K$ so small that the given development is $C^\infty$ at all points of $\mathcal N$ over $K$. Let $x\in M$ be a point outside $J^+(X)$ such that every past directed causal curve from $x$ without past endpoint meets $K$. If $x\in M_0$, one such curve begins with the integral curve of $\xi$ from $x$ to $\pi(x)\in S_0$. It meets $S_0$ only once, so $\pi(x)\in K$, and $M$ is $C^\infty$ near $x$. If $x\in M_1$, $M$ is $C^\infty$ near $x$ by (P2) and \eqref{eq:dJ}. For future directed curves the argument is the same.

\emph{Outside $J(K)$.} $J(K)$ is closed, by the argument in the proof of \cite[Proposition 2.11]{Paper2}. Let $x\in M\setminus J(K)$ be in the future of $S_0$ and let $\gamma$ be a past directed causal curve from $x$. It does not meet $J^+(K)$. If it meets $J^-(K)$ at a point $z$ in the future of $S_0$ or on $S_0$, then $z\in K$, because $J^-(K)\setminus K$ lies in the past of $S_0$; this is excluded. So $\gamma$ stays in $M\setminus J(K)$ until it reaches $S_0$, and it reaches $S_0$ outside $K$. The past of $S_0$ is treated in the same way. So $S_0\setminus K$ is a Cauchy surface of $M\setminus J(K)$, and there $\mathbf d'=\mathbf d$. \qed

\subsection{The Weyl tensor and closeness in \texorpdfstring{$C^2$}{C2}}\label{sec:dC2}

\begin{lemma}\label{lem:typeD}
If a $C^\infty$ solution is locally symmetric near a point $x'$ with $\eps(x')>0$, then $\mathsf d(x')=0$.
\end{lemma}

\begin{proof}
The orbits have dimension $2$ and the algebra has dimension $3$, so there is a Killing field $\xi\ne0$ with $\xi(x')=0$. Let $\mathsf z$ be a vector field orthogonal to the orbits. We differentiate $g(\mathsf z,\xi)=0$ at $x'$ and get $\mathsf z_a\nabla_b\xi^a=0$. So the antisymmetric map $\nabla\xi(x')$ vanishes on the normal plane of the orbit, and it is an infinitesimal rotation of the tangent plane of the orbit. It is not $0$, because a Killing field with $\xi=0$ and $\nabla\xi=0$ at a point vanishes. The flow of $\xi$ preserves $g$, so also $\mathbf T$ and $u$, since $u$ is the only future directed timelike unit eigenvector of $\mathbf T$. Therefore $u(x')$ lies in the normal plane. Let $e_1$ be a unit vector of this plane orthogonal to $u$. $E_u$ and $B_u$ are symmetric, trace-free and invariant under the rotations about $e_1$. So both are multiples of $3e_1\otimes e_1-1$.

It remains to show $B_u=0$. Near $x'$ $u$ and $e_1$ are invariant vector fields. The part of $[u,e_1]$ that is tangent to the orbits is invariant, so at every point it is a vector that is fixed by the rotation, and it is $0$. So the normal planes are integrable. The flows of $u$ and $e_1$ commute with the Killing fields and map orbits to orbits. They change the metric of an orbit, which is homogeneous and isotropic, only by a constant factor. So near $x'$ the metric is $\mathsf g+\mathsf r^2d\sigma^2$, where $\mathsf g$ is a metric and $\mathsf r$ a function on the surface of the orbits, and $d\sigma^2$ has constant curvature. The reflection of $d\sigma^2$ in a geodesic through the point defines a local isometry of $g$ that fixes $u$ and $e_1$ and reverses the orientation. It maps $B_u$ to $-B_u$, and it fixes $3e_1\otimes e_1-1$. So $B_u=0$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:sharp}}]
Let $\varDelta$ be the left side of the inequality, and let $x'\in U_0$ be the point near which the solution of $\mathbf d'$ is locally symmetric. We may assume that $\varDelta$ is bounded by a fixed number larger than $c_0\mathsf d(x_0)$. By \eqref{eq:dE1} and \eqref{eq:dB1} $(E,B)$ depends linearly on $(\partial^2\bar g,\partial k)$, with coefficients that are continuous in $\bar g,\partial\bar g,k,\eps,v$. So at $x'$ the difference of $(E,B)$ for $\mathbf d'$ and for $\mathbf d$ is at most $C\varDelta+o(1)$, where $o(1)$ tends to $0$ with $\nu_0$; in normal coordinates at $x_0$ and for small $U_0$ $C$ is a number. The boosts to the rest frames of the two fluids are close to each other and bounded in terms of $|v(x_0)|$. So after an identification of the rest frames $|E'_{u'}-E_u|+|B'_{u'}-B_u|\le\varDelta/c_0+o(1)$ at $x'$, with $c_0=c_0(|v(x_0)|)>0$. As a function of $(E,B)$, $\mathsf d$ is a minimum of functions with the Lipschitz constant $1$ for the norm $|E|+|B|$. For $\mathbf d'$ we have $\mathsf d(x')=0$ by Lemma~\ref{lem:typeD}. So for $\mathbf d$ we get $\mathsf d(x')\le\varDelta/c_0+o(1)$, and $\mathsf d(x')\to\mathsf d(x_0)$ if $U_0$ shrinks to $x_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:meagre}}]
The last statement follows from the first one by Lemma~\ref{lem:typeD}. Let $\mathsf W=E+\mathrm iB$ and $\mathsf W_u=E_u+\mathrm iB_u$. In orthonormal frames $\mathsf W_u=\Lambda\,\mathsf W\,\Lambda^{-1}$, where $\Lambda\in SO(3,\mathbb C)$ belongs to the boost from $\mathsf n$ to $u$ and depends smoothly on $v$.

\step{Open.} By \eqref{eq:dconstr} to \eqref{eq:dB1} and Lemma~\ref{lem:drho} $\mathsf W$ and $v$ at a point $x$, and therefore $\mathsf d(x)$, depend continuously on $x$ and on the data. So the minimum of $\mathsf d$ on the compact set $K_0$ is a continuous function of the data.

\step{Ten directions at a point.} Let $\mathbf d$ be given, let $x_1\in K_0$, let $x$ be normal coordinates of $\bar g$ at $x_1$ and $\varphi\in C^\infty$ a cut-off function that is $1$ near $x_1$ and has compact support in the domain of these coordinates. For symmetric trace-free matrices $E_1,B_1$ let $R^1$ be the algebraic curvature tensor in dimension $3$ with the Ricci tensor $E_1$, and let
\[
\mathfrak h_{ij}=-\tfrac13\,\varphi\,R^1_{ikjl}x^kx^l,\qquad\mathfrak k_{ij}=\tfrac13\,\varphi\,\big(\epsilon_{mki}(B_1)_{mj}+\epsilon_{mkj}(B_1)_{mi}\big)x^k .
\]
We add $\mathfrak h$ to $\bar g$ and $\mathfrak k$ to $k$ and keep $s$. At $x_1$ this does not change $\bar g,\partial\bar g$ and $k$, and $E_1$ is added to $\mathrm{Ric}(\bar g)$, because at the centre of normal coordinates the curvature is linear in $\partial^2\bar g$. There $\partial_j\mathfrak k_{ij}=0$, $\partial_i\mathfrak k_{jj}=0$ and $\epsilon_{ikl}\,\partial_k\mathfrak k_{lj}=(B_1)_{ij}$. As $\tr E_1=0$, $\rho$ and $j$ are not changed at $x_1$ by \eqref{eq:dconstr}, and so $\eps$ and $v$ are not changed. By \eqref{eq:dE1} and \eqref{eq:dB1} $E_1+\mathrm iB_1$ is added to $\mathsf W$ and $\Lambda(E_1+\mathrm iB_1)\Lambda^{-1}$ to $\mathsf W_u$. All complex symmetric trace-free matrices occur here, and they form a real vector space of dimension $10$.

\step{A finite family.} Near $x_1$ we write $\mathsf W_u$ in the orthonormal frame that arises from a fixed smooth frame by the method of Gram and Schmidt. At $x_1$ this frame does not change with $\mathfrak h$. So there is a neighbourhood $\Oc$ of $x_1$ with compact closure and with the following property: for all $x\in\overline\Oc$ the derivatives of $\mathsf W_u(x)$ at $\mathbf d$ in the ten directions that belong to $x_1$ and to a basis of the space of the pairs $(E_1,B_1)$ span the space of all complex symmetric trace-free matrices. Finitely many such neighbourhoods $\Oc_1,\dots,\Oc_h$ cover $K_0$; each of them has its own frame. Let $(\mathfrak h_a,\mathfrak k_a)$, $1\le a\le10h$, be the directions that belong to their centres, and for small $\mathfrak a\in\RR^{10h}$ let
\[
\mathbf d_{\mathfrak a}:\qquad\bar g+\sum_a\mathfrak a_a\mathfrak h_a,\qquad k+\sum_a\mathfrak a_a\mathfrak k_a,\qquad s .
\]
By Lemma~\ref{lem:drho} these are $C^\infty$ data with $\eps>0$, since the changes have compact support, and they tend to $\mathbf d$ in every $C^j$ for $\mathfrak a\to0$. By continuity and since the sets $\overline{\Oc_i}$ are compact, for all $i$, all $x\in\Oc_i$ and all small $\mathfrak a$ the derivative by $\mathfrak a$ of $\mathsf W_u(x)$, written in the frame on $\Oc_i$, is surjective.

\step{Dense.} We have $\mathsf d(x)=0$ if and only if $\mathsf W_u(x)=\frac\mu2(3\,\mathsf e\otimes\mathsf e-1)$ for some $\mu\in\RR$ and $\mathsf e\in S^2$; this does not depend on the frame. Let $1\le i\le h$. For $x\in\Oc_i$ and in the frame on $\Oc_i$ these are $10$ real equations for $(\mathfrak a,x,\mu,\mathsf e)$, and their differentials are linearly independent, because this is so for the derivatives by $\mathfrak a$. So the solutions with $x\in\Oc_i$ form a manifold of the dimension $(10h+3+1+2)-10=10h-4$. Its image under the projection to $\RR^{10h}$ is a null set, because the projection is smooth and $10h-4<10h$. There are finitely many $i$, and the $\Oc_i$ cover $K_0$. So for almost all small $\mathfrak a$ the data $\mathbf d_{\mathfrak a}$ satisfy $\mathsf d>0$ on $K_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:twokilling}}]
\step{The curvature of an orbit.} Let a solution have two commuting Killing fields with spacelike orbits. The orbits are flat. Let $e_2,e_3$ be an orthonormal frame of the orbits that is parallel on each orbit, and let $e_0,e_1$ be an orthonormal frame of the normal planes, all invariant. Let $\mathrm{II}_{CD}$ be the second fundamental form of the orbit, with values in the normal plane, $\omega_C=g(\nabla_{e_C}e_0,e_1)$, $\mathsf je_0=e_1$, $\mathsf je_1=e_0$, and $(\mathsf a_i)_{CD}=g(\mathrm{II}_{CD},e_i)$ for $i=0,1$. The equations of Gauss, Codazzi and Ricci for the orbit are
\begin{equation}\label{eq:dorbit}
\begin{gathered}
g(R(e_2,e_3)e_3,e_2)=-g(\mathrm{II}_{22},\mathrm{II}_{33})+g(\mathrm{II}_{23},\mathrm{II}_{23}),\\
\big(R(e_2,e_3)e_C\big)^\perp=\omega_2\,\mathsf j\,\mathrm{II}_{3C}-\omega_3\,\mathsf j\,\mathrm{II}_{2C},\qquad g(R(e_2,e_3)e_0,e_1)=[\mathsf a_0,\mathsf a_1]_{23} .
\end{gathered}
\end{equation}
The second one holds because the invariant normal field $\mathrm{II}_{DC}$ has constant components on the orbit and $\nabla^\perp_{e_C}=\omega_C\,\mathsf j$ on such fields. These six components of the curvature are the only ones that are determined by first derivatives of the metric.

\step{Solving \eqref{eq:dorbit} at a point.} Prescribe the curvature at one point by $(E,B)$ relative to $e_0$ and by a state $(\eps_0,v_0)$. Put $\omega_2=1$, $\omega_3=0$. As $\mathsf j^2=1$, the second equation gives $\mathrm{II}_{23}$ and $\mathrm{II}_{33}$. The other two are then linear equations for the two components of $\mathrm{II}_{22}$, with the determinant $\pm g(\mathrm{II}_{23},\mathrm{II}_{33})$. This is a polynomial in $(E,B)$, and it does not vanish identically, because its part of second order in $B$ is $\pm B_{12}B_{13}$. So for an open and dense set of $(E,B)$ there is a solution.

\step{Data with this curvature.} On $\RR\times\RR^2$ take data $\bar g(x^1)$, $k(x^1)$, polynomials in $x^1$, with $\bar g_{11}=1$, $\bar g_{1C}=0$ and $\bar g_{CD}(0)=\delta_{CD}$. The numbers $\bar g_{CD}'(0)$, $k_{CD}(0)$ and $k_{1C}(0)$ are equivalent to $\mathrm{II}$ and $\omega$ at $x^1=0$. The $14$ expressions of Gauss and Codazzi of the slice are equivalent to $(E,B,\rho,j)$. Six of them are those in \eqref{eq:dorbit}. The other eight contain linearly, with a coefficient $\pm\frac12$ or $\pm1$ and up to terms of first order, the second derivatives $\bar g_{CD}''$ (in $R_{1C1D}$), $k_{CD}'$ (in the symmetric part of $R_{0C1D}$) and $k_{1C}'$ (in $R_{011C}$). So all $14$ can be prescribed at $x^1=0$. The constraints then define near this plane a fluid with the state $(\eps_0,v_0)$ on it, and there is a $C^\infty$ solution near it with the two Killing fields.

\step{Conclusion.} Let $(E,B)$ and $(\eps_0,v_0)$ be the values for $\mathbf d$ at $x_0$ relative to $\mathsf n$. Choose $(E_1,B_1)$ in the open and dense set with $|E_1-E|+|B_1-B|\le\nu$, and the solution of the last step for $(E_1,B_1,\eps_0,v_0)$. Take in it the slice through the chosen point that is constructed as in Section~\ref{sec:dback}, with $k=k(x_0)$ at the point and a suitable $c$. Lemma~\ref{lem:dslice} holds with $|\mathsf a|\le C\nu|x|^2$ and $|\mathsf b|\le C\nu|x|$, with a number $C$, because its proof uses only the values of $\eps,v,k,E,B$ at the point. Lemma~\ref{lem:dreplace} gives data that are those of this slice for $|x|\le\delta^2$ and equal to $\mathbf d$ for $|x|\ge\delta$, and their distance from $\mathbf d$ in $C^2\times C^1\times C^0\times C^0$ is at most $C\nu+C(\mathfrak l+\delta)$. For a gas the solution is isentropic with the entropy $s(x_0)$.
\end{proof}

\subsection{Remarks}\label{sec:dremarks}

\begin{remark}[the topology]\label{rem:dtop}
(1) The changes have compact support. So Theorem~\ref{thm:dense} gives density also in the topology that is defined by the norms \eqref{eq:dnorm} for all $\mathsf q<\infty$ together, since a neighbourhood in it involves only finitely many of them, and in the corresponding fine (Whitney) topology.
(2) In the pulse the gradient of the fluid is of the order $1/\tau$. Something like this cannot be avoided if $U$ is arbitrarily small: the shock has to form in the domain of dependence of $U$, that is, after a time that is at most of the order of the size of $U$. If the density and the velocity of $\mathbf d'$ stayed bounded in $H^s$ near $x_0$ for some $s>\frac52$, together with $\bar g'$ in $H^{s+1}$ and $k'$ in $H^s$, while $U$ shrinks to $x_0$, then by the classical existence theorem (see \cite{Disconzi2024}) the solution would stay smooth for a fixed time, a contradiction. For $\mathsf q=2$ \eqref{eq:dnorm} contains the energy norm $H^2\times H^1$ of $(\bar g,k)$.
\end{remark}

\begin{remark}[what the results say about determinism]\label{rem:dmeans}
For smooth solutions the maximal globally hyperbolic development is unique \cite{ChoquetBruhatGeroch1969}; for a proof without Zorn's lemma see \cite{Sbierski2016}. In the class of space-times with a $C^{1,1}$ metric, bounded fluid variables and the entropy inequality, which contains the solutions with ordinary shocks, this is false for a dense set of smooth data, for the fluids in Theorem~\ref{thm:dense}. This does not contradict the strong cosmic censorship conjecture, which is about generic data and about extensions beyond a Cauchy horizon. By Theorem~\ref{thm:nocommon}(iii) the maximal smooth development of a fluid that forms shocks can be extended \emph{inside} the domain of dependence. So it is not the object with which one can ask what the data determine, and in the class in which one can go on there is no largest development. Whether the maximal developments in this class can be extended beyond the domain of dependence of $S_0$ is not studied here.
\end{remark}

\begin{remark}[what is not claimed]\label{rem:dnot}
(1) \emph{No open set.} We do not show that data without symmetry and with several futures contain an open set, and we do not claim that such data are generic. By \cite[Corollary 3.8]{Paper2}, which needs no symmetry, it would be enough for radiation, and for the gases in Theorem~\ref{thm:dense}(iv)(b), to have an open set of data on a small ball whose solution contains one ordinary shock point, with both sides smooth, in the interior of the domain of dependence of the ball. Nothing about the shape of the shock or about later times is needed. To our knowledge no theorem on the development of a shock without symmetry is available for the full equations, with or without gravity; the restricted problem in \cite{Christodoulou2019} neglects the jump of the entropy. (2) \emph{Density in $C^2\times C^1$} is not proved here where $\mathsf d(x_0)\ne0$. By Proposition~\ref{prop:sharp} it needs solutions that are not locally symmetric; see the text after Proposition~\ref{prop:twokilling}. (3) \emph{Other laws.} We say nothing about points at which \eqref{eq:gG} fails or $\eps=0$, or about data with vacuum for which no development is known. For gases without \eqref{eq:gE} only Theorem~\ref{thm:dense}(iv)(a) is open; the other parts need only \eqref{eq:gG}, and the condition in (iv)(b) implies \eqref{eq:gE}. Futures with an unchanged metric outside small sets, as in (iv)(b), are not known to us for laws $p(\eps)$ other than radiation, for the other ideal gases, among them those with $\frac43<\Gamma<\frac53$ and $c_s^2\ge\frac53-\Gamma$, and for the monatomic gas of kinetic theory. (4) \emph{Size and duration.} The nearer $q$ is to the start of the shock, the weaker are the shock and the difference of the futures \cite[Remark 5.7]{Paper2}. We give no lower bound for either, nor for the duration. (5) $M$ itself is one of the futures, and near the start of the shock it is the only spherically symmetric one with an ordinary shock, in the class of \cite[Theorem 4.7(iv)]{Paper2}. In the others the velocity is rough in an open set behind the shock. A finer model of matter, for instance with viscosity, may select one of them.
\end{remark}

\begin{remark}[earlier work]\label{rem:dlit}
\emph{Dense sets of data.} For the compressible Euler equations without gravity the data with infinitely many admissible solutions are dense, in $L^p$ or in the energy space \cite{ChenVasseurYu2021,ChiodaroliFeireisl2024b,ChiodaroliFeireisl2024,BoutrosMarkfelder2026}; the notion of admissibility is not the same in these papers. In \cite{ChiodaroliFeireisl2024b} convex integration starts from smooth local solutions. In \cite{ChiodaroliFeireisl2024} solutions of Riemann problems are pasted into such solutions, and the data are piecewise smooth. That density depends on the topology and on the class of data is shown by \cite{FeireislKlingenbergMarkfelder2020}: for a certain class of such data the complement of the closure is open and dense in $L^1$. In none of these results are the data that are constructed smooth. Here they are $C^\infty$, Einstein's equations hold, and the topology \eqref{eq:dnorm} is finer. The idea to change the data in a small set and to use the finite speed of propagation is also that of \cite{ChiodaroliFeireisl2024}.

\emph{Several developments.} For dust, continuations beyond a shell crossing in the sense of the integrated equations are not unique in general \cite{Nolan2003}; piecewise smooth spherically symmetric weak solutions are unique under a condition of determinism \cite{Smith2026}. Certain subluminal quasilinear wave equations have several maximal globally hyperbolic developments, superluminal ones have only one \cite{EperonReallSbierski2019}. This is a statement about smooth solutions and the cones of the equation. The mechanism here is different: for the light cones the maximal smooth development is unique, and the solutions branch behind a shock, in a class of weak solutions. In the literature on fluids ``globally hyperbolic'' often refers to the sound cones. In that sense a weak solution can differ from the classical one even inside the maximal classical development, see \cite{AbbresciaBlueSbierskiSpeck2025} for a model equation.

\emph{Shocks without symmetry.} All of the following is without gravity. The formation of shocks from open sets of smooth data was proved in \cite{Christodoulou2007} for relativistic irrotational fluids, in \cite{Speck2016} for quasilinear wave equations, and for the Euler equations with vorticity in \cite{LukSpeck2018,LukSpeck2024,BuckmasterShkollerVicol2023a,BuckmasterShkollerVicol2023b}; in \cite{KlainermanWangYangYu2026} it is proved for all small irrotational perturbations with compact support of a constant state in three dimensions. The set of the first singularities is studied in \cite{AbbresciaSpeck2022,ShkollerVicol2024}. For the structure of the relativistic Euler equations see \cite{DisconziSpeck2019,Disconzi2024}. We quote these works for the main results that they state and have not checked their proofs.
\end{remark}

%% file: sections/ai.tex
\section{Verification and use of AI}\label{sec:ai}

The results and proofs in this paper were developed with an AI system (Claude, by Anthropic) that was directed by the author. The author chose the questions and organised the work and the checks; the mathematical arguments, the computations and the drafts of the text were produced by the AI system.
\responsibility{The author takes responsibility for the content. At the date of this text no human expert has checked the proofs.}

\emph{Readings.} Sections~\ref{sec:unique}, \ref{sec:gas} and~\ref{sec:density} are based on three manuscripts. These were read by sessions of the AI system that had not written them: the first by one session, the second and the third by three each. In their judgement the main results stand. They found two false side statements and several missing hypotheses in the theorems on dense data, wrong or missing steps in proofs of all three manuscripts, a wrong quotation from the literature, and summaries that were stronger than the theorems. All of this has been corrected. The three sections were then written anew from the corrected manuscripts, with changes, and the new texts have been read as a whole by two further sessions. The first of them also wrote the introduction, Theorem~\ref{thm:gsharp} and Corollary~\ref{cor:dunique}; it did not check every estimate by an independent derivation. The second one had written no part of this paper. It followed every proof by hand, derived many of the formulas again, and compared the quotations of \cite{Paper1,Paper2} with those texts. It found no error in Theorems~\ref{thm:I} to~\ref{thm:IV} and in the results on which they rest. It found that Proposition~\ref{prop:meagre}, as it was then stated, had no content for finite $j$, and that some hypotheses and half-sentences were missing. This has been repaired. All readers were sessions of the same AI system. So they are not independent like human referees, and their errors may be correlated.

\emph{What has been read least.} After the last reading of the whole text wording and notation were changed in some places, and the following was written anew: Proposition~\ref{prop:meagre} in its present form with its proof; the choice of the set $G$ in step (C0) of the proof of Lemma~\ref{lem:dcusp}; the paragraph on the smoothness in the domain of dependence of $K$ in Section~\ref{sec:dend}. These passages were read by one further session, which had written no part of this paper. It derived the ten directions and the dimension count in the proof of Proposition~\ref{prop:meagre} again, compared step (C0) with the definitions in \cite{Paper2}, and looked at all other changes. It found no error in them and made some steps of the first two passages more explicit. It also changed a few sentences of the introduction, references to \cite{Paper2}, one sentence of Remark~\ref{rem:glit} and the present section. These last changes were read by another session, which had made none of them and had written no part of this paper. It found no error in them and changed only the present passage. Since then only the abstract and three introductory sentences of Sections~\ref{sec:unique} to~\ref{sec:density} were changed: they now repeat the condition of Theorem~\ref{thm:II} that a common region contains its own past. The whole text has not been read again. No other result depends on Proposition~\ref{prop:meagre}. Theorem~\ref{thm:gsharp} and Corollary~\ref{cor:dunique}, and with them Theorem~\ref{thm:II} in its full extent, have been read by one session that had not written them. For radiation the content of Theorem~\ref{thm:gsharp} is that of Theorem~\ref{thm:un-sharp}, whose proof was read more often. The following was read by one such session, too, because it was written after the readings of the manuscripts. In Section~\ref{sec:unique}: Lemma~\ref{lem:un-past} in its present form, the countable basis in Step~6 of Section~\ref{sec:un-global}, and the case of liquids, $\eps_s>0$. In Section~\ref{sec:gas}: Proposition~\ref{prop:gnoway}(ii) in its present form and Remark~\ref{rem:gregions}; the inequality $\frac1{c_v}>\frac13$ in Remark~\ref{rem:gkin}; the passage on the functions $G_j$ in Step~5 of the proof of Theorem~\ref{thm:gcusp}; the smoothness of the null coordinates beyond $\Cc$ and $\mathcal L$ in the proof of Proposition~\ref{prop:gspace}; the construction of the wedge in one piece, and the arguments on the $C^\infty$ structure and the Cauchy surface, in Steps 2 to 4 and 7 of the proof of Theorem~\ref{thm:wedge}. In Section~\ref{sec:density}: Proposition~\ref{prop:piece}(ii) and the last two steps of the proof of Theorem~\ref{thm:nocommon} in their present form. A reader who wants to find an error should begin with these passages, with Step~5 of the proof of Theorem~\ref{thm:gcusp}, on which existence, strength and uniqueness of the shock do not depend, and with Sections~\ref{sec:dcusp} and~\ref{sec:dend}.

\emph{What the theorems depend on.} All statements that there are several developments, or a continuum of them, depend on Theorem~B and Lemma~5.4 of \cite{Paper1}. The construction of shocks depends on \cite[Sections~4 and~5]{Paper2}. Neither text has been refereed by human experts. Of \cite{Paper2} we use only Sections~1 to~5. Theorem~\ref{thm:I} depends on \cite{Paper2} only through elementary facts, and not on \cite{Paper1}. Of the theorems quoted from the literature, the facts (C1) to (C4) of Section~\ref{sec:unique} were compared with the statements in the papers cited; none was proved again.

\emph{Computations.} The following formulas were checked by programs, by computer algebra or numerically without error bounds. This tests formulas and not proofs. In Section~\ref{sec:unique}: \eqref{eq:un-shift}, \eqref{eq:un-div}, \eqref{eq:un-gasdiv} and the inequalities of Lemma~\ref{lem:un-coercive}, with random data. In Section~\ref{sec:gas}: \eqref{eq:gcon} and \eqref{eq:gAB} and their compatibility in Lemma~\ref{lem:glabels}(c); the expansions in Lemma~\ref{lem:gweak}; the identities and inequalities in Proposition~\ref{prop:kinetic} and Remark~\ref{rem:gkin}; the algebra in Proposition~\ref{prop:gnoway}; \eqref{eq:gvrein}, \eqref{eq:gvrbianchi} and the formula for the Gauss curvature in the proof of Theorem~\ref{thm:wedge}. The iteration in the proof of Theorem~\ref{thm:gcusp} was carried out numerically for three ideal gases; the jumps of $r$, $m$ and $\mathfrak q$, which are not imposed, tend to $0$ at the order of the scheme, and \eqref{eq:gsc} is confirmed to about three digits. In Section~\ref{sec:density}: \eqref{eq:dE1}, \eqref{eq:dB1} and the algebra of the ten directions in the proof of Proposition~\ref{prop:meagre} were checked with exact fractions for random data. The equations \eqref{eq:dn1} to \eqref{eq:dn3} were compared with the full four-dimensional Ricci tensor and with $\nabla_aT^{ab}$. The estimates of Lemma~\ref{lem:dreplace} were tested for random data without symmetry, with $\delta$ down to $10^{-4}$: the change of $(\rho,j)$ falls at least like $\delta$, its gradient stays bounded, and the second derivatives tend to those of $\mathsf a$ and $\mathsf b$. For radiation the bounds \eqref{eq:dpest} for $j\ge1$ and for $\hat R_+$ in the beam were found to hold with constants that do not grow when $\sigma$ and $\eta$ are halved, up to $0.6$ of the breaking time, and the position of the cusp in Lemma~\ref{lem:dcusp} was reproduced. The equations \eqref{eq:dorbit} were checked for random metrics with two commuting Killing fields. The gluing in Section~\ref{sec:dpiece} was not computed.

\emph{Formal proofs.} Parts of \cite{Paper1} and of \cite[Section~3]{Paper2} have been proved formally in Lean~4, with the restrictions that are named in these texts. These formal proofs are in \cite{Package}. No theorem of the present paper has a formal proof, and \cite{Package} does not contain the programs for the computations named above.